\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm,headheight=16pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage{xcolor,microtype,fancyhdr,xurl}
\definecolor{ink}{HTML}{162F42}
\definecolor{teal}{HTML}{006464}
\definecolor{muted}{HTML}{405D71}
\definecolor{sky}{HTML}{EBF5F5}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  bookmarksopen=true,bookmarksopenlevel=1,bookmarksnumbered=true,
  pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={A nonunitality criterion for autonomous quantum memory},
  pdfauthor={Qizheng Duan},pdfsubject={Working paper on open quantum systems},
  pdfkeywords={autonomous quantum memory, Lindblad dynamics, nonunitality}}
\newtheoremstyle{claim}{7pt}{7pt}{\normalfont}{}{\sffamily\bfseries\color{teal}}{.}{.48em}{}
\theoremstyle{claim}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\allowdisplaybreaks[1]
\setlist[itemize]{itemsep=2pt,parsep=2pt,leftmargin=1.5em,topsep=3pt}
\setlist[enumerate]{itemsep=2pt,parsep=2pt,leftmargin=1.8em,topsep=3pt}

\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathcal E}
\newcommand{\J}{\mathcal J}
\newcommand{\LL}{\mathcal L}
\newcommand{\T}{\mathcal T}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\Z}{\mathbb Z}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\kb}[1]{\ket{#1}\bra{#1}}
\newcommand{\dn}[1]{\lVert #1\rVert_{\diamond}}
\newcommand{\op}[1]{\lVert #1\rVert_{\infty}}
\newcommand{\boldhead}[1]{\par\noindent{\sffamily\bfseries\color{teal}#1.}\enspace}
\newcommand{\boxtext}[1]{\par\noindent\begingroup\setlength{\fboxsep}{9pt}\colorbox{sky}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep}\color{ink}#1\end{minipage}}\endgroup\par}

\newcommand{\N}{\mathcal N}
\newcommand{\Real}{\operatorname{Re}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\ketbra}[2]{\ket{#1}\bra{#2}}

\begin{document}
\phantomsection\pdfbookmark[1]{Abstract}{abstract}
{\noindent\color{teal}\sffamily\footnotesize\bfseries MATHEMATICAL PHYSICS
\hfill WORKING PAPER \enspace / \enspace 4 JANUARY 2027\par}
\vspace{8pt}
{\noindent\raggedright\sffamily\bfseries\color{ink}\fontsize{23}{26}\selectfont
A nonunitality criterion for autonomous quantum memory\par}
\vspace{8pt}
{\noindent\sffamily\bfseries Qizheng Duan\quad
\href{https://orcid.org/0009-0000-9292-3790}{\footnotesize ORCID 0009-0000-9292-3790}\par}
{\noindent\sffamily\small University of Science and Technology of China, Hefei, China\par}
{\noindent\sffamily\small Correspondence\quad \href{mailto:duanqizheng@mail.ustc.edu.cn}{duanqizheng@mail.ustc.edu.cn}\par}
\vspace{12pt}
\noindent{\sffamily\bfseries\color{teal}Abstract}\par\nobreak
\noindent Can a reservoir that degrades every data qubit also supply the
resources needed to protect it? We study a four-dimensional
lattice on which every spin is subject to the same prescribed
one-qubit Lindblad generator at its original rate. The only
design variables during storage are static periodic fields and
nearest-neighbor pair interactions. We give a proof that robust
storage is possible exactly when the generator moves the maximally
mixed state. The device stores six logical qubits in a toric code
of side $L$, starts with maximally mixed auxiliaries and uses a single
ideal readout. At time $t$ the diamond norm error is at most
$C(1+t/L)\exp(-caL)$, where $a=\min(1,\alpha)$. The incident
perturbation strength, weighted by $\exp(\alpha |Y|)$ for system
support $Y$, may be as large as $c_0a^4$. One design works for every
$\alpha>0$, even with a shared finite environment initially correlated
with the input. For unital generators, weak local resets destroy
distinguishability in logarithmic time. Conversely, biased relaxation
selects resonant transitions that implement local repairs. A bound on
sets of faults retains coherence across unobserved intervals. We also
give a uniform construction for bounded families separated from
unitality.

\medskip
\noindent{\sffamily\bfseries\small\color{teal}Keywords}\enspace
{\small Autonomous quantum memory, Lindblad dynamics, toric code,
fault tolerance, nonunital noise, quantum error correction.}

\medskip
\boxtext{\small\textbf{Scope and status.}
This working paper presents a proposed analytic proof for independent
scrutiny. Encoding and readout are ideal. No bound on practical
device size is claimed. The argument has not undergone peer review
or end-to-end formal verification.}

\clearpage
\tableofcontents
\clearpage

\section{A criterion for robust storage}\label{sec:main}

A qubit relaxing towards a biased state loses information about its
input. That same loss prepares a fresh source of polarization. Can a
memory exploit the second effect quickly enough to survive the first?

This question becomes particularly sharp when the reservoir is fixed
in advance. A reset available on an auxiliary spin acts with exactly
the same strength on an exposed data spin. The auxiliaries start
maximally mixed. There is no initial stock of polarized spins to
bridge the time until the first repair, and no external clock to
schedule subsequent repairs. We ask whether one static local
Hamiltonian can sustain storage under these conditions, even in the
presence of weak perturbations coupled to a common environment.
For the broader question of autonomous storage, see
Drechsler, Oreg and Aharonov (\href{https://arxiv.org/abs/2610.05589v1}{arXiv:2610.05589v1}, Sec.~1.8).

The dividing line is visible in the motion of one spin at time zero.
For a one-qubit generator $\B$, the velocity at $I/2$ is $\B(I)/2$.
If this vanishes, arbitrarily weak depolarization defeats every
Hamiltonian. If it is nonzero, the construction uses many spatially disjoint
opportunities for a rare transition. The issue is to turn this
short-time bias into a statement about a logical channel at arbitrarily
late times, while keeping the device fixed.

\boldhead{Reading the proof}
Theorem~\ref{thm:main} concerns one prescribed generator.
Its necessity argument is in Section~\ref{sec:reset-necessity},
with the entropy facts proved in Section~\ref{sec:converse-information}.
Sections~\ref{sec:rule}--\ref{sec:scale-ledger} construct the memory.
Section~\ref{sec:limits} measures the distance to the obstruction.
Theorem~\ref{thm:universal} allows spatial variation of unknown
reservoirs. Its additional construction starts in
Section~\ref{sec:uniform-blind}.

\subsection{Model}\label{sec:model}
Fix a single-qubit Lindblad generator $\B$ in the
Schr\"odinger picture. Our convention is
\[
 \D[J](W)=JWJ^\dagger-\tfrac12\{J^\dagger J,W\}.
\]
For a positive integer period $b$ and an integer $L\ge 5$, take
$\Lambda=(\Z/(bL)\Z)^4$, with one spin-$1/2$ per site and no
other internal degrees of freedom. A cell is a translate of
$\{0,\ldots,b-1\}^4$ by $b$ times a coarse lattice vector.
The physical law is
\begin{equation}\label{eq:law}
 \LL_*=-i[H,\cdot]+\sum_{i\in\Lambda}\B_i,\qquad
 H=\sum_{i}H_i+\sum_{\{i,j\}:\,\dist(i,j)=1}H_{ij}.
\end{equation}
Each $\B_i$ is exactly $\B$ on its spin, tensored with identity
maps elsewhere. The two sums defining $H$ contain arbitrary
Hermitian fields and pair terms with a fixed periodic
specification. Every microscopic site, unused spins included,
has the same prescribed dissipative law with the same coefficient.
We allow no time dependence in \eqref{eq:law}.

Let $E$ be any finite environment. The actual generator during
an experiment on $[0,t]$ is
\begin{equation}\label{eq:noise}
 \LL(s)=\LL_*+\B_E(s)+\sum_{\emptyset\ne Y\subseteq\Lambda}
              \V_Y(s),\qquad 0\le s\le t.
\end{equation}
Here $\B_E$ acts only on $E$. It and $\LL$ are instantaneous
Lindblad generators. Each $\V_Y$ is a complex-linear map acting
only on $Y$ and $E$. Terms with the same $Y$ may be listed
separately. In any one experiment lists are finite and
coefficients are bounded and piecewise continuous. There is no
bound on the environment dimension, speed or range of its
connections. An individual term need neither preserve Hermiticity
nor annihilate the trace. Only the joint and isolated
environment generators must be Lindblad at each time,
in addition to the specified native laws.
We use the incident strength
\begin{equation}\label{eq:strength}
 \eta_\alpha=\sup_{s,\,i\in\Lambda}\sum_{Y\ni i}
                   e^{\alpha|Y|}\dn{\V_Y(s)}.
\end{equation}
Our convention is
\[
 \dn{\Phi}=\sup_{R,\ \|W\|_1=1}
             \|(\Phi\otimes\id_R)(W)\|_1 ,
\]
where $R$ ranges over finite reference spaces and $W$ over all
complex operators on the input extended by $R$. This is the
completely bounded trace norm with no
factor of $1/2$. A small change in a jump is included since
$\dn{\D[J+D]-\D[J]}\le4\op J\op D+2\op D^2$.

Designate six data spins in each cell. Encode a total of six
logical qubits on these $6L^4$ spins by the four-dimensional
toric code. The other spins start in
a product state, independent of the logical input and $E$.
For the main question each is maximally mixed. The input
may have arbitrary correlations with $E$. At time $t$ discard
all but the data and apply a single fixed recovery, including
decoding. Call this channel from the logical register and $E$
to the logical register $\N_t$. Encoding and readout are ideal.

\begin{theorem}[Fixed-reservoir criterion]\label{thm:main}
The following are equivalent.
\begin{enumerate}
\item $\B(I)\ne0$.
\item There exist a period $b$, a Hamiltonian specification
as above, a recovery and $c_0,c,C>0$, all independent of $L,t$,
with the following property. For every $\alpha>0$, writing
$a=\min(1,\alpha)$, every experiment with
$\eta_\alpha\le c_0 a^4$ satisfies
\begin{equation}\label{eq:result}
    \dn{\N_t-\Tr_E}\le \min\{2,C(1+t/L)e^{-caL}\}.
\end{equation}
\end{enumerate}
All coefficients, rates, periods and the recovery rule can be
fixed before choosing $\alpha$, the volume, the experiment or
any external reference.
\end{theorem}

\boldhead{What is fixed}
The interaction period, all laboratory coefficients and the
decoding rule are chosen for $\B$ once. The parameter $\alpha$
measures the perturbation and can be chosen after this design.
The pair restriction in \eqref{eq:law} applies to the engineered
Hamiltonian. The supports $Y$ in \eqref{eq:noise} may extend across
the lattice. Their cardinalities count physical spins, with no
charge for the dimension of $E$. Complete positivity is imposed on
the full evolution and the isolated bath evolution. Treating the
summands $\V_Y$ individually as event rates would change the model.

\boldhead{An example with a tunable bias}
Let $\gamma>0$, $0\le p\le1$ and $\tau_p=\diag(p,1-p)$. Consider
\[
 \B_p(W)=\gamma(\tau_p\Tr W-W),\qquad
 e^{s\B_p}(W)=e^{-\gamma s}W+(1-e^{-\gamma s})\tau_p\Tr W.
\]
The semigroup formula follows from idempotence of the reset.
All these reservoirs contract traceless inputs at the same rate.
Yet $\B_p(I)=\gamma(2p-1)Z$, so the criterion distinguishes the
midpoint $p=1/2$ from every other $p$, including the two pure
resets. Replacing $\B_p$ by $\B_{1/2}$ on every site costs
$e^\alpha\gamma|2p-1|$ in \eqref{eq:strength}. Indeed the
difference tensors the partial trace with
$\gamma(\tau_{1/2}-\tau_p)$, whose trace norm is
$\gamma|2p-1|$. Section~\ref{sec:global-cost} shows that with
trivial bath even collective terms cannot make the full generator
unital more cheaply. Corollary~\ref{cor:endpoint} gives
$c_0<e\gamma|2p-1|$ whenever the criterion holds. Thus identical
decay rates can coexist with arbitrarily different upper bounds
on the admissible noise.

\boldhead{Reading the time scale}
For perturbations of arity at most $k\ge1$ take $\alpha=1/k$.
The unweighted incident sum may be as large as $c_0/(e k^4)$,
since $e^{|Y|/k}\le e$. For any target $0<\varepsilon<2$,
\eqref{eq:result} then bounds the error by $\varepsilon$ throughout
\[
   0\le t\le L\left(\frac{\varepsilon}{C}e^{cL/k}-1\right)
\]
whenever the right endpoint is nonnegative. For fixed $k$ and
$N=(bL)^4$ this gives a storage time $\exp(\Omega(N^{1/4}))$.
The constant can be very small. The estimate concerns each choice
of a single readout time, with the same recovery rule for all choices.

When $\alpha$ varies with $L$ the scale in the exponent is $aL$.
For example, $a=L^{-1/2}$ gives a guarantee through
$t=\exp(c\sqrt L/2)$ at threshold for sufficiently large $L$.
If $aL$ remains bounded the error bound may be trivial.

\subsection{One design for a family of reservoirs}
The next statement allows arbitrary, static variations outside
the designated regions. The design can make the designated volume fraction
as small as desired. The preparation assumption is a symmetry of the
whole state under the indicated local permutations.

\begin{theorem}[One specification without calibration]\label{thm:universal}
Fix $M<\infty$, $\delta_0>0$ and $0<\zeta<1$. Consider
the family
\begin{equation}\label{eq:family}
 \mathcal F=\{\B\text{ a one-qubit Lindblad generator}:
       \ \dn{\B}\le M,\quad \op{\B(I)}\ge\delta_0\}.
\end{equation}
Suppose it is nonempty. There is a \emph{single}
periodic Hamiltonian, data placement, encoding and
recovery as in Theorem~\ref{thm:main}, with constants
$c_0,c,C>0$, for the following model.
\begin{enumerate}
\item The design fixes a cube inside each cell $v$, of side at
most $\zeta b$. The cubes are translates. On all sites of
the cube use a common law $\B_v\in\mathcal F$. Each
cube can have a different choice. On every remaining site,
including every data site, allow \emph{any} one-qubit
Lindblad generator of diamond norm at most $M$. These
assignments are static and may be made after the design.
They replace the one-site sum in \eqref{eq:law}.
\item The initial joint state of the non-data spins is
independent of the logical and environment input. It may
be any state invariant under the group generated by
permutations of sites within individual prescribed cubes.
No other preparation condition is imposed. The cubes
can be entangled with each other.
\end{enumerate}
Under \eqref{eq:noise} and \eqref{eq:strength} the
conclusion \eqref{eq:result} holds with the same
$c_0,c,C$ for all these choices.
\end{theorem}

In particular one can simply put the \emph{same unknown}
law from \eqref{eq:family} on every site, including data
and unused sites, and start the auxiliary spins maximally
mixed. No one-site Hamiltonian intrinsic to that law
needs to be canceled.

The bound away from unitality is also necessary
for a common positive threshold over bounded nonempty
homogeneous families. In fact Section~\ref{sec:common-threshold}
will give a strict upper bound in terms of the infimum
of the drift. For the sufficiency statement the additional
construction begins in Section~\ref{sec:orient}, using
the parity mechanism of Section~\ref{sec:uniform-blind}.

\subsection{Necessity from local resets}\label{sec:reset-necessity}

Take a one-dimensional environment, $\B_E=0$, and use natural
logarithms. Set $N=(bL)^4$, $D_N=2^N$, $\tau=I/D_N$ and
\[
 S(\rho)=-\Tr\rho\log\rho,\qquad
 F(\rho)=D(\rho\Vert\tau)=N\log 2-S(\rho),
 \qquad D(\rho\Vert\sigma)=\Tr\rho(\log\rho-\log\sigma).
\]
The usual support convention applies. Only the physical register
must mix. Section~\ref{sec:converse-information} derives
the entropy inequalities below. Earlier depolarization bounds
and the chain rule argument appear in \cite{limit09,shearer}.
A contradiction on two logical states without a reference
already disproves a universal diamond norm estimate.

Let $R_i\rho=I_i/2\otimes\rho_{\bar i}$, with factors restored
to their original positions. One identity will also be useful
for nonunital laws. For every state,
\begin{equation}\label{eq:reset-gains}
 \sum_i D(\rho\Vert R_i\rho)
 =\sum_i\bigl(S(R_i\rho)-S(\rho)\bigr)\ \ge\ F(\rho).
\end{equation}
Indeed $\supp\rho\subseteq\supp(R_i\rho)$ because the positive
matrix $\rho$ has zero trace on the subspace with $\bar i$
in the kernel of $\rho_{\bar i}$. Thus
$\log(R_i\rho)$ has equal expectations in $\rho$ and
$R_i\rho$ on their support, and $S(R_i\rho)=\log 2+S(\rho_{\bar i})$.
Write $S(\rho_{\bar i})$ by the chain rule in a fixed order.
For each $j\ne i$, its summand is the conditional entropy of
$j$ given its predecessors with $i$ omitted. Strong subadditivity
bounds this below by the entropy given all its predecessors.
Summing gives $\sum_i S(\rho_{\bar i})\ge (N-1)S(\rho)$, even
when some conditional entropies are negative.

We differentiate first for positive definite inputs. At any
finite time the propagator of a bounded piecewise continuous
Lindblad equation is positive and invertible as a linear map.
Indeed the linear differential equation can be solved backwards
for its inverse. Positivity of the inverse is unnecessary.
An invertible linear map is open on the Hermitian space, so a
positive such map preserves the interior of the positive cone.
All derivative inequalities below hold almost everywhere.
For a singular input first evolve $(1-u)\rho_0+u\tau$ with
$0<u<1$ under the same law, then pass to $u\downarrow0$ at
fixed $N,t$ by continuity of entropy and trace norm.

Suppose the native law annihilates $I$ at each time. Data
processing for a frozen infinitesimal native step gives
$\dot F_{\rm native}\le0$ since the step fixes $\tau$.
Add the generators $\nu(R_i-\id)$, $\nu>0$, on all spins.
The contribution from each is
\begin{equation}\label{eq:reset-production}
 \nu\Tr[(R_i\rho-\rho)\log\rho]
 =-\nu\bigl(D(\rho\Vert R_i\rho)+D(R_i\rho\Vert\rho)\bigr).
\end{equation}
This uses the same expectation identity as \eqref{eq:reset-gains}.
It follows that $\dot F\le-\nu F$. Since $F(\rho_0)\le N\log2$,
integration and Pinsker's inequality give
\begin{equation}\label{eq:unital}
 \|\rho_t-\tau\|_1\le \sqrt{2N\log2}\,e^{-\nu t/2}.
\end{equation}

Each added generator is Lindblad. Indeed $R_i$ is the equal
mixture of the four Pauli conjugations, so
$\nu(R_i-\id)=(\nu/4)\sum_{P=X,Y,Z}\D[P_i]$.
Its diamond norm is at most $2\nu$ by the channel triangle
inequality. In fact it is $3\nu/2$, by the Pauli expression
and a matching test on half of a maximally entangled pair,
where the four conjugations give orthogonal states.

If $\B(I)=0$, the Hamiltonian and every prescribed one-site
generator in \eqref{eq:law} annihilate the identity. Given any
proposed constants, take $\alpha=a=1$ and
$\nu=c_0/(4e)>0$. One constant singleton term per site gives
$\eta_1\le 2e\nu\le c_0$, including at unused sites.
For $t_N=2\log(N)/\nu$, \eqref{eq:unital} and trace norm
contractivity under the same readout give, on orthogonal logical
states $\omega_0,\omega_1$,
\[
 \|\N_{t_N}(\omega_0)-\N_{t_N}(\omega_1)\|_1
 \ \le\ 2\sqrt{2\log 2/N}.
\]
But $\Tr_E$ is now the identity, so \eqref{eq:result} would
bound the left side below by $2-2C(1+t_N/L)e^{-cL}$.
The upper bound tends to zero and the lower bound to two since
$b$ is fixed and $t_N=O(\log L)$. This proves necessity even for
arbitrary encoding into the device and a common readout with
access to every spin.

\subsection{How this criterion relates to autonomous correction}\label{sec:prior}

\boldhead{A supply of purity}
A reservoir that irreversibly damages a code can also prepare
auxiliaries. Ben-Or, Gottesman and Hassidim (\href{https://arxiv.org/abs/1301.1995v1}{arXiv:1301.1995v1}, Thm.~6.1)
exploit this in circuits with weak nonunital noise at a fixed
bias. Shtanko and Sharma \cite[Def.~2 and Thm.~1]{ss} give a
geometrically local circuit construction. The connection to
a prescribed generator is quite direct. In Bloch coordinates
let $\dot r=Kr+v$, $v\ne0$, and $Q=-(K+K^{\mathsf t})/2$.
Testing both signs of a unit vector $x$ at the boundary gives
$x^{\mathsf t}Qx\ge|x\cdot v|$. Hence $Q\ge0$. A unit null
vector would be perpendicular to $v$, and testing the direction
of $x+\epsilon v$ there would bound an order-$\epsilon$ term
by an order-$\epsilon^2$ term. Thus $Q\ge gI$ for some $g>0$.
Every step of length $s>0$ contracts trace distance by at most
$e^{-gs}$ and has the same unique, biased fixed point
(by commutation of the steps). Since
$\dn{e^{s\B}-\id}\le s\dn{\B}$, for $gs\le1$ the loss of
distinguishability per unit channel strength is bounded below
by $g/(2\dn{\B})$. This explains the circuit resource.
The ability to schedule gates remains a major additional
hypothesis. Trivedi and Cirac \cite[Eq.~(4), Thm.~2]{trivedi}
treat continuous-time computation with time-dependent couplings
and a specified class of biased noise. In the present problem
the data are already deteriorating while the auxiliary register
is still acquiring its first polarization.

\boldhead{Local correction dynamics}
The directed square rule below is due to Ahn
\cite[Sec.~7.2.3, p.~105, before (7.17)]{ahn}. The five
functions in her Eq.~(7.17) are relevant to the geometric
argument. Pastawski, Clemente and Cirac
\cite[Sec.~IV and Secs.~IX.C--G]{pcc} study engineered
dissipation, with numerical evidence for their four-dimensional
example. The anticommuting flip is essential. We follow their
verbal rule, taking $X$ checks and $Z$ flips in the primal
sector. In their conventions the $Z$ checks in (29) require
an $X$ flip, an apparent mismatch with the symbols in (32)--(33).
Moreover, for the trigger $\Pi$ and Hermitian Pauli $P$,
the two-outcome channel $\mathcal C$ in \eqref{eq:vote} satisfies
\[
 \mathcal C-\id=\D[P\Pi]+\D[\Pi].
\]
This follows by expanding $(I-\Pi)W(I-\Pi)$.
The second dissipator vanishes on diagonal blocks but acts as
$-1/2$ on $\Pi W(I-\Pi)$. The single-jump description
in \cite[Eqs.~(37)--(38)]{pcc} and the channel update thus
have the same intended classical action and different coherence
dynamics. We use the actual isometry of the channel update.

Drechsler, Oreg and Aharonov (\href{https://arxiv.org/abs/2610.05589v1}{arXiv:2610.05589v1}, Def.~6.2, Cor.~3 and Thm.~4)
analyze synchronous and periodically driven memories with
Pauli noise. A closely related model is due to Douglas and Mghirbi
(\href{https://github.com/Apsiape/autonomous-toom-quantum-memory/blob/db6735439fb6091fbcb6fd8abdd35cac5f7294be/paper/11-general.tex}{preprint v1.0.0}, Thm.~10.1). They give exponential storage on the
four-dimensional torus with exact, continuously acting
many-spin Toom jumps and a sufficiently weak additive, static,
finite-range Lindblad noise generator. Their noise can already
be coherent or nonunital. Its local pieces need not separately
generate channels. Their theorem requires the added sum itself
to generate one and leaves general changes of the correction
jumps and general quantum baths outside its scope.
We owe much to their definite-syndrome histories and geometry,
and to the charge construction of Swart, Szab\'o and Toninelli
\cite[Thms.~22 and 33]{sst}. We prove the version needed for
our histories, including a lift test and correlated signed errors.
Our microscopic generator has no engineered correction jumps.
The result here does not transfer automatically to the
perturbed ideal Toom generator.

D\"unnweber, Styliaris and Trivedi (\href{https://arxiv.org/abs/2601.20818v3}{arXiv:2601.20818v3}, pp.~4--5, 35)
obtain a two-dimensional cellular-automaton construction and
describe asynchronous implementation by engineered update
channels. We use four dimensions and derive bounds on the
specified faults from the physical generator. The distinction
between a bound on a sum over all paths with specified faults
and a sum of bounds on fully specified paths is foundational
in fault-tolerance theory \cite{akp,preskill}.
Here a single environment may interact with all regions,
and even an individual local term on the two sides of the
density matrix may have no stochastic interpretation.

\boldhead{The role of equilibrium}
Morris and Malz (\href{https://arxiv.org/abs/2612.50839v1}{arXiv:2612.50839v1}, Thms.~2.5 and 2.7, Eqs.~(2.12), (2.17), (2.23)--(2.24)) also obtain
bounds linear in time and exponentially small in a length
scale, including for the four-dimensional toric code. Their
Hamiltonian perturbation norm weights arity exponentially.
They assume Gibbs stationarity and use a thermal encoding.
Their dynamical norm and our incident norm \eqref{eq:strength}
control different objects. Our setting imposes no equilibrium
condition. The three-dimensional thermal question, for which
see also Balasubramanian, Davydova and Lin (\href{https://arxiv.org/abs/2605.10943v1}{arXiv:2605.10943v1}, Thm.~3.16), has different requirements.

\boldhead{A precise implication}
Consider the existence and stability questions in
Drechsler, Oreg and Aharonov (\href{https://arxiv.org/abs/2610.05589v1}{arXiv:2610.05589v1}, Secs.~1.5.1 and 1.8). Choose
$\B(W)=\tau\Tr W-W$ with $\tau=\diag(3/4,1/4)$.
Group the $b^4$ spins of each cell into one finite-dimensional
site. The ideal law is then local, time independent and invariant
under all cell translations. Weak general local perturbations
of bounded arity and incidence are covered by the fixed-arity
bound above. In particular a sum of independent Pauli flip
rates of at most $c_0/(2e)$ per microscopic spin suffices.
For a one-qubit test fix the other five inputs and discard
their outputs. On $0\le t\le e^{cL/2}$, the loss of pure-state
overlap in the sense of Drechsler, Oreg and Aharonov (\href{https://arxiv.org/abs/2610.05589v1}{arXiv:2610.05589v1}, Defs.~2.19--2.20) is at most
$C(1+e^{cL/2}/L)e^{-cL}/2$, by testing the target projector
and using $\alpha=1$. This holds at each possible readout time.

Even Gibbs stationarity for the physical Hamiltonian can be
excluded in this example. Add a periodic transverse field
$\epsilon\sum_i X_i$ with $|\epsilon|=c_0/(4e)$, retaining
half the threshold at $\alpha=1$. At a fixed position $i$
of the unit cell define
\[
 h_i=H_i+\sum_{j:\,\dist(i,j)=1}
           \Tr_j[(I_i\otimes\tau)H_{ij}] .
\]
This Hermitian matrix is independent of $L$. Choose the sign
of $\epsilon$ so that $\epsilon\Tr(X_i h_i)\ge0$. The marginal
on $i$ of the commutator with $\tau^{\otimes|\Lambda|}$ is
$[h_i+\epsilon X_i,\tau]\ne0$, because the transverse
$X_i$ component is nonzero. Any stationary state
commuting with the new Hamiltonian would have to be stationary
for the sum of resets alone. Its semigroup converges to the
product reset, by taking the product of the one-site semigroups.
This contradicts the choice of field. This construction answers
an existence question with a fixed finite cell and a specified
perturbation budget. It gives neither a conversion of arbitrary
synchronous processes nor invariance under single microscopic
translations.

\boldhead{Microscopic costs}
Continuous cooling, dissipative auxiliaries and Hamiltonian
simulation of jump operators have many precedents
\cite{sarovar,kcs,kash}. In \cite[Eq.~(2)]{kash} separate
amplitude-damped auxiliaries realize a small-coupling limit.
Pair gadgets and low-energy effective Hamiltonians
\cite{ot,bdl,hutter}, spin buses \cite{oh1,oh2} and transfer
through unpolarized chains \cite{yao} are related techniques.
Here the links repeatedly couple to data across populated
energy sectors, starting out fully mixed, with transitions
during operation. Even transient access to information beyond
the desired parity can be harmful \cite{hk}. We allow local
attempts to fail and bound their joint consequences.
Learning-based optimization of measurement-free circuits,
including for the four-dimensional toric code \cite{park},
addresses a complementary design problem.

\boldhead{The point of comparison}
The criterion concerns the joint restrictions in
\eqref{eq:law}--\eqref{eq:strength}. The model fixes the reservoir on
the protected spins, fixes it also on every component that implements
the correction, and allows the input to share a quantum state with
the source of subsequent faults. Each restriction enters the proof.
The first sets a short deadline for correction, the second
constrains how the deadline can be met, and the third constrains
how failure amplitudes can be added. All the estimates used to
pass from the microscopic generator to the logical channel are
developed below.

\subsection{Proof strategy and notation}\label{sec:guide}
There are two different time scales even before we choose the
large energy scales. The data can tolerate exposure to the
unmodified reservoir for a short time $T$ in normalized units.
A typical single auxiliary takes much longer to refresh.
We use many disjoint blocks in parallel. Only very rare strings
of auxiliary spins enable a transition. The strings are selected
so that enough gates fire during $T$, yet a joint occupation of
two competing transitions is unlikely. This balance must also
hold near time zero. After a local disturbance a finite interval
is available to restore it.

\begin{enumerate}
\item Sections~\ref{sec:rule}--\ref{sec:activity} realize the
two outcomes of a syndrome test by a coherent transition.
The transition is ended by an ordinary event of the reservoir.
The difficult estimates concern whole sets of gates even
when a known past has corrupted all their internal states.
\item Sections~\ref{sec:square}--\ref{sec:wires} implement the
required couplings on a nearest-neighbor grid. They exploit
a common scalar multiplier generated by the links. It changes
the pulse angle without detuning the target resonance. The
accuracy of a link in a single interval will be used locally.
\item Sections~\ref{sec:combine}--\ref{sec:joint} convert those
two finite-time estimates into a bound on a signed map.
The key formula \eqref{eq:main-joint} controls a prescribed
collection of faults with all other faults unrestricted.
The construction of the two sides of this map in
Section~\ref{sec:bothsides} is essential when the bath is
shared. An unrestricted interval may carry quantum coherence.
\item Sections~\ref{sec:geom}--\ref{sec:closing} separate
histories that can affect a logical observable from those
that cancel. A wrong history forces a short walk with many
faults. Summing maps with the same sparse support avoids
a volume factor for every possible starting point.
Section~\ref{sec:scale-ledger} fixes all constants and
finishes the proof of Theorem~\ref{thm:main}.
\item Section~\ref{sec:limits} sharpens the converse.
Sections~\ref{sec:uniform-blind}--\ref{sec:erase} build
the family version. They replace the known-axis pulse,
population and lead estimates and explain why the cost
of conditioning at startup stays local.
\end{enumerate}

We write $\op A$ for operator norm and $\|W\|_1$ for trace
norm. All logarithms in exponents and entropies are natural
unless indicated otherwise. Constants in local estimates
may depend on already fixed sizes and coefficients.
The letter $b$ denotes the cell period outside local
matrix formulas. The integer $h$ counts selector spins
(called tags), $k$ in the construction is a wire length,
and $\rho$ in the time conversion is a positive rate.
A \emph{date} is one interval of length $T$ in the analysis,
possibly cut short at final readout. A \emph{record}
indexes Kraus operators in a representation of an evolution.
A \emph{flag} specifies a failure event or a selected
difference in an expansion. None of the dates, records or
flags is an additional physical operation. The two choices
of energy frame at the endpoints will also be accounted for.

\section{What the local repair must accomplish}\label{sec:rule}
The data are qubits on the $6L^4$ square faces of the periodic grid.
The checks are $A_e$, the product of $X$ on the six faces incident
to an edge, and $B_c$, the product of $Z$ on the six faces of a
three-cube. They commute. Represent a data Pauli, up to phase,
by two face sets, one for $Z$ on the grid and the other for $X$
on its dual. In either case its syndrome, the negative checks it
produces from the code, is the mod-two boundary of that set.
In particular every syndrome has an even number of edges incident
at each vertex. Both sectors use the same positive coordinate directions.

Let $C_d$ be the binary $d$-chains and $\partial_d$ their
cellular boundary maps. The check matrices have ranks
$\operatorname{rank}\partial_2$ and $\operatorname{rank}\partial_3$.
The checks commute by $\partial_2\partial_3=0$ and their group
excludes $-I$, since the $X$ and $Z$ products can be grouped
separately with no sign. Taking the trace of the group average
shows that the code has log-dimension in bits
\[
 \dim C_2-\operatorname{rank}\partial_2-\operatorname{rank}\partial_3
 =\dim H_2=6 .
\]
Indeed the binary chain complex of one periodic grid circle
splits into one vertex, the sum of all edges and contractible
pairs. Take all but one edge as the degree-one vectors of those
pairs and their independent boundaries in degree zero. In the
fourfold tensor product every summand containing a pair is
contractible, leaving one degree-two generator for each choice
of two circle directions. The resulting primal sheets pair
with complementary dual sheets. Bounding primal face sets give
products of $B_c$ and bounding dual face sets give products
of $A_e$. They act as identity on the code, up to any separately
accumulated phase.

\boldhead{Vote}
A label $j$ consists of a sector and a square in that sector. Test
the two syndrome edges directed into the square's upper corner.
On signs with both negative, flip the square by $P_j$, a $Z$ in the
primal sector and an $X$ in the dual sector. Otherwise leave it
unchanged. A flip changes just the four signs on the boundary of
this square, in the tested sector. Write $\Pi_{j,b}$ for the
joint projector prescribing which of the two checks are negative,
$b\in\{0,1\}^2$. The ideal channel for the main construction is
\begin{equation}\label{eq:vote}
   \mathcal C_j(W)=(I-\Pi_{j,11})W(I-\Pi_{j,11})
       +P_j\Pi_{j,11} W\Pi_{j,11}P_j .
\end{equation}
One can also resolve both signs separately, replacing the first
term by $\sum_{b\ne 11}\Pi_{j,b}W\Pi_{j,b}$. Both versions send
each definite-syndrome ket to the prescribed output in exactly
one branch. This is all the history argument uses.
The work set $D_j$ consists of the data of the two checks, including
the target. Write $j\sim k$ when $D_j\cap D_k\ne\emptyset$ and
$\Gamma_j=\{k:k\sim j\}$. This includes $j$. The size, incidence
and radius of these neighborhoods are bounded by absolute constants.

\boldhead{Decoder}
At readout measure all checks once. In each sector handle each
connected component of negative edges separately. Lift its
vertices along a spanning tree, giving a positively oriented
edge its positive unit increment. Check that all additional
edges agree and that the width in each coordinate, in steps,
is strictly less than $L$. Any two such lifts differ by one
common period translation. A component passing these tests is
an even cycle in its smallest integer coordinate box. This
cubical box is contractible, so solve the binary boundary
equation for a face filling inside it. Take the first solution
in a fixed order relative to the box minimum, then project to
the torus. The resulting Pauli correction is independent of
the chosen lift.
If a test fails one may instead solve the boundary equations
for the whole syndrome on the torus with a fixed tie rule.
Indeed the primal edge syndrome of a nonzero outcome is
orthogonal to every check relation in $\ker\partial_2^{\mathsf t}$,
hence is in $\operatorname{im}\partial_2$, and the dual
statement is identical. The two corrections therefore return
the data to the code. Finally invert the encoding.

We will use each local rule in a coherent transition. Suppress the
label temporarily and write $A,B$ for the two checks, $P$ for
the flip, $\Pi=(I-A)(I-B)/4$ and
\[
             K_0=I-\Pi,\qquad K_1=P\Pi .
\]
In particular $K_0^\dagger K_0+K_1^\dagger K_1=I$.
\subsection{A triangular system}\label{sec:triangular}
Within this construction we reuse the letter $D$ with a
numerical index for a single-spin Pauli. It will always be
clear from the index whether it denotes an operator or a work set.
Let $D_1,\ldots,D_6$ be the one-qubit factors of $A$ and
$D_7,\ldots,D_{12}$ those of $B$, and let $D_{13}=P$.
For a data vector $x$ use the recurrence
\begin{align}
 x_0&=x, \qquad x_i=D_i x_{i-1}\quad (1\le i\le6),\nonumber\\
 x_7&=D_7(x_0-x_6)/2,\qquad x_i=D_i x_{i-1}\quad (8\le i\le12),\label{eq:logic}\\
 x_{13}&=D_{13}(x_0-x_6-2x_{12})/4.\nonumber
\end{align}
Then $x_6=Ax$, $x_{12}=B(I-A)x/2$ and
\[
    K_0 x=3x/4+x_6/4+x_{12}/2,\qquad K_1 x=x_{13}.
\]
The isometry $Vx=(K_0x,K_1x)$ maps the entrance space to the
two exit spaces.

Multiply each equation on the left by its $D_i$. Since $D_i^2=I$,
the equations are a triangular system $T_{\rm b}\mathbf x=b x$ for
$\mathbf x=(x_1,\ldots,x_{13})$. The diagonal of $T_{\rm b}$ is $D_i$,
all strict lower entries are scalar multiples of identity, and
$b$ is scalar on the data. In this notation
\[
  V=d+cT_{\rm b}^{-1}b,\qquad d=(3I/4,0)^{\mathsf t},\qquad
  c\mathbf x=(x_6/4+x_{12}/2,x_{13}).
\]
We will synthesize three matrices. Separate
the three entrance and exit positions, called the boundary, from
two internal banks of thirteen positions each. Put
\begin{equation}\label{eq:blocks}
 R=\begin{pmatrix}0&T_{\rm b}^\dagger\\T_{\rm b}&0\end{pmatrix},
 \qquad C=\begin{pmatrix}0&-c^\dagger\\ b&0\end{pmatrix},
 \qquad A_0=\begin{pmatrix}0&d^\dagger\\ d&0\end{pmatrix}.
\end{equation}
Here $C$ maps the boundary into the two banks.

With $T_{\rm b}$ as in \eqref{eq:blocks}, the right-hand
side vector $b$ has coefficients $1,1/2,1/4$ in rows
$1,7,13$ and vanishes elsewhere. The exceptional lower
entries of the triangular matrix are $1/2$ at $(7,6)$,
$1/4$ at $(13,6)$ and $1/2$ at $(13,12)$, with $-1$
on the chain steps in rows $2$--$6$ and $8$--$12$.
All diagonal entries are invertible Pauli operators. No
commutation of these entries is needed to obtain
\[
 R^{-1}=\begin{pmatrix}0&T_{\rm b}^{-1}\\
                   (T_{\rm b}^\dagger)^{-1}&0\end{pmatrix},
 \qquad (A_0-C^\dagger R^{-1}C)_{\rm exit,entry}
       =d+cT_{\rm b}^{-1}b=V.
\]
Both diagonal blocks of the Schur complement vanish.

\section{A useful resonance in a noisy register}\label{sec:target}

Suppose henceforth that $\B(I)\ne0$. First consider an
intermediate device with bounded range in coarse cells. Call
its spins the original spins to distinguish them from the
spins on exchange paths added later. It still uses $\B$ with
the same coefficient at every spin. Its engineered terms will
all acquire the same multiplier when the paths are substituted.
The multiplier is a property of the analysis of the paths.
We specify no external schedule.

\subsection{Choosing the reset basis}\label{sec:axis}
If a jump is $J+cI$ with $\Tr J=0$, set
$A_c(J)=(\bar c J-cJ^\dagger)/2$. Direct expansion gives
\[
 \D[J+cI]=\D[J]+[A_c(J),\cdot].
\]
The Hamiltonian contribution is $i A_c(J)$. Include it
with the intrinsic Hamiltonian before cancelling that sum by
a static field on each engineered auxiliary spin. The entire
data generator, including its intrinsic field, stays in the
one-site data class. Unused sites keep their given law.
Write the traceless jumps as
$J_s=\mathbf v_s\cdot\boldsymbol\sigma$, with complex
vectors $\mathbf v_s$ and Pauli triple $\boldsymbol\sigma$.

Put
\[
   G=\sum_s\Real(\mathbf v_s\mathbf v_s^\dagger),\qquad
   \B(I)=\mathbf b\cdot\boldsymbol\sigma.
\]
Choose a unit vector $n$ so that
\[
 n^\top G n=\Tr G/3,\qquad
 n\cdot\mathbf b>0,\qquad
 \sum_s|\bra{1_n}J_s\ket{0_n}|^2>0
\]
where $\ket{0_n}$ has eigenvalue $+1$ along $n$. Indeed
$\B(I)=\sum_s[J_s,J_s^\dagger]$ and $\Tr G>0$.
Independently choosing the signs of the coordinates $\pm 1/\sqrt{3}$ in an orthonormal eigenbasis of $G$ achieves a
strictly positive dot product with $\mathbf b$. The tangential
gradient at this point is $2(Gn-(n^\top Gn)n)$. Since no
coordinate vanishes, it can vanish only for scalar $G$. In
the nonscalar case the level set on the sphere is locally a
curve by the implicit function theorem. In the scalar case
it is the whole sphere. A nonzero traceless two-by-two matrix
has at most two eigenlines, including in the defective case.
The open positive-dot-product condition thus leaves a point
at which a chosen nonzero jump sends $\ket{0_n}$ partly into
$\ket{1_n}$. This ensures a strictly positive excitation rate.

Write $J_s=z_s Z+b_s^-\ketbra{0}{1}+b_s^+\ketbra{1}{0}$
in this basis and put $w=\sum_s|z_s|^2$,
$u_\pm=\sum_s|b_s^\pm|^2$. Temporarily take all rates in laboratory units. In the chosen
frame $w=n^\top G n$ and
\[
  2\Tr G=2w+u_-+u_+,\qquad
  u_--u_+=\bra{0_n}\B(I)\ket{0_n}>0.
\]
Put $\rho=u_-+u_+=4w>0$, $p=u_+/\rho$ and $\mu=1-2p$.
Use the time variable $u=\rho s$ for laboratory time $s$.
All jumps in the following calculation are divided by
$\sqrt{\rho}$, all generator terms by $\rho$, with
time-dependent terms evaluated at $s=u/\rho$. In these
units $\sum_s|z_s|^2=1/4$ and $0<p<1/2$.
In the normalized model we continue to write $\B$ and
$\eta_\alpha$ for the rescaled quantities until we return to
laboratory units in Section~\ref{sec:scale-ledger}.
On separating the three frequencies of a large $Z$ field,
the dissipative generator becomes

\begin{equation}\label{eq:reset}
 (1-p)\D[\ketbra{0}{1}]+p\D[\ketbra{1}{0}]+\tfrac14\D[Z]
 =\sum_{\ell,r=0}^1p_r\D[\ketbra r\ell],\qquad
 (p_0,p_1)=(1-p,p).
\end{equation}
This is a rate-one reset to $\tau_1=\diag(1-p,p)$. The equality
uses $\sum_r p_r\D[\kb r]=\D[Z]/4$. The four reset
operators have total effect $I$ and recycling map
$W\mapsto\tau_1\Tr W$.
We will take frequency averages more carefully in a degenerate
block. Averages concern auxiliary propagators on bounded
intervals and will have explicit finite-scale errors.

\subsection{The intended transition}\label{sec:pulse}
Take a date length $0<T<1$ and a large odd $h$. Each vote label
has its own group of many disjoint blocks. The number and
types of blocks are given in Section~\ref{sec:uniform-tags}.
They can all act on the label's data. A block has $h$ tag
spins and 29 program spins. Number the program positions by an
extra position $0$, two exits $E_0,E_1$, and two banks
$A_i,B_i$ for $i=1,\ldots,13$. Only $A_i,B_i$ with the same
index are called matched. The tags have a target string $q$.
In \emph{relative coordinates} write their bit values as $x$,
with the bits of $q$ subtracted modulo two. The program string
is $z$. For the local construction only, $a$ will also denote a
basis position, distinct from the scalar noise parameter.
Put
\[
 a=(0^h,0),\qquad b_d=(1^h,e_{E_d})\quad(d=0,1),
\]
where $e_j$ is the unit string at position $j$.
We call $x=0^h$ low and $x=1^h$ high. Together the two tag
values, with the whole program space, form the extreme sector.
Write $f(u)=1-e^{-u}$ for the common multiplier at elapsed time
$u$. On an isolated extreme block our target Hamiltonian on
the three positions is
\begin{equation}\label{eq:ideal}
 h f(u)\sum_{d=0}^1
       \left(\ketbra{b_d}a\otimes K_d+
                    \ketbra a{b_d}\otimes K_d^\dagger\right).
\end{equation}
There is no data interaction at unlisted low positions or at
nonextreme positions. Arbitrary interactions on the other
high positions are harmless during a good episode.

\boldhead{How this repairs a square}
A tag flip into the low state will reveal the program string
in an auxiliary Kraus representation. At $z=0$, suppose no
other block sharing the work set is extreme and no program
jump or other data intervention occurs. The no-jump evolution,
apart from a scalar, sends $\ket a y$ after a wait $s$ to
\begin{equation}\label{eq:pulse}
 \cos(\phi)\ket a y-i\sin(\phi)
             \sum_{d=0}^1\ket{b_d} K_d y,\qquad
 \phi=h\int_u^{u+s} f(v)\,dv .
\end{equation}
The two displayed directions are orthogonal with equal norm
since $V$ is isometric. Every tag tick observes the old side,
even a tick which leaves its bit unchanged. Such a tick leaves
the vector in one of the two directions and the next wait is
again just a rotation. A flip out from the low side gives the
identity. A flip out from the high side reads $d$, completing a
vote with Kraus operator $K_d$. At other low program strings
an isolated excursion just acts by a scalar on the data.
There is no classical processing of any of these records.
Our bounds use only a mathematical representation of the
channel. We next derive both the Hamiltonian and the records.

\section{Isolating the transition with pair fields}\label{sec:local}

We construct a static Hamiltonian of bounded range in coarse
cells before multiplication by $f$. For any fixed number of
tags and blocks all estimates below are uniform in $L$.
Large constants may depend on this fixed architecture.

\subsection{The first diagonal}
The selected set is
\begin{equation}\label{eq:selected}
 \A=\{a\}\cup\{(1^h,e_j):j\text{ a program position}\}
        \cup\{(1^h,e_{A_i}+e_{B_i}):1\le i\le 13\}.
\end{equation}
Its 43 elements will be degenerate. In this section a bit in
a Hamiltonian denotes its number projection in design coordinates.
Set
\begin{align}
 D(x,z)&=\sum_i d_i x_i+\sum_j e'_j z_j+
              \sum_{i,j}l_{ij}x_i z_j+\sum_{j<r} F_{jr}z_j z_r ,
                     \label{eq:diagonal}\\
 e'_j&=-\sum_i(d_i+l_{ij}),\qquad l_{ij}=2a_i' b'_j,\nonumber\\
 F_{jr}&=\begin{cases}\sum_i d_i& j,r\text{ matched},\\
                        2b'_j b'_r &\text{otherwise}.
          \end{cases}\nonumber
\end{align}
Use generic positive $a'_i,b'_j,d_i$. We need only finitely
many nonzero polynomial evaluations. The monomials $d_i,l_{ij}$
and the nonmatched $F_{jr}$ are linearly independent as
polynomials over the rationals.

\begin{lemma}[Gaps]\label{lem:gaps}
$D$ vanishes exactly on $\A$. All other energies are simple
within this block, ignoring the data. Each tag's oriented flip
gap is positive and distinguishes the full string $z$. For
each program bit no two of its nonzero oriented flip gaps
are negatives of one another. Its only zero gaps are the
edges between a matched double and a constituent single in
\eqref{eq:selected}.
\end{lemma}

\begin{proof}
For \eqref{eq:diagonal} let $m(z)$ be the number of occupied
matched pairs. In the energy polynomial the coefficients of
$d_i$, $l_{ij}$ and the nonmatched $F_{jr}$ are respectively
\[
 x_i-|z|+m(z),\qquad (x_i-1)z_j,\qquad z_j z_r .
\]
The monomials represented by these symbols are distinct
up to their fixed scalar factors. A nonzero middle array
recovers all of $x,z$ from its rows and columns.
If the array vanishes and $z=0$, the first array is $x$.
If it vanishes with $z\ne0$, then $x=\mathbf1$.
If a nonmatched pair is occupied, one recovers the entire
support of $z$ by taking the union of all such pairs, since
each position has at most one partner. In their absence the
support is a singleton or a matched pair, both at zero energy.
This proves that no unintended coincidence is a polynomial
identity. For a program flip at $j$ the oriented gap
has coefficients $x_i-1$ on $l_{ij}$,
$z_r$ on nonmatched $F_{jr}$, and $-1$ plus the occupancy of
the possible partner on every $d_i$. Their fixed signs rule
out opposite gaps except when both coefficient lists vanish.
Vanishing requires $x=\mathbf1$ and precisely the partner
occupied among the other positions. For a tag flip the gap
$g_i(z)=d_i+\sum_j l_{ij}z_j$ is positive and distinguishes
$z$ as a polynomial. All undesired equalities form a finite
union of proper polynomial zero sets, which cannot cover
the positive orthant. Fix coefficients outside this union.

\end{proof}

Add the transverse field $\theta\sum_i X_i$ on the tags
with $\theta>0$ small. At fixed $z$ the tags separate.
Diagonalize each $g_i(z)x_i+\theta X_i$ by a real rotation
near the identity. Call the change of frame $U_\theta$.

The two eigenvalues of the $i$th tag field at fixed $z$ are
\[
 \lambda_{i,b}(z)=\frac{g_i(z)+(2b-1)
                    \sqrt{g_i(z)^2+4\theta^2}}2,\qquad b=0,1 .
\]
Let $E^*(x,z)$ denote $D(x,z)$ plus
$\sum_i(\lambda_{i,x_i}(z)-x_i g_i(z))$. Retune by adding
a constant $\kappa$, number fields $\xi_j$ and matched
products $\zeta_{jr}$ to this energy, where
\begin{align*}
 \kappa&=-E^*(0^h,0),\\
 \xi_j&=-E^*(\mathbf1,e_j)-\kappa,\\
 \zeta_{jr}&=-E^*(\mathbf1,e_j+e_r)-\kappa-\xi_j-\xi_r .
\end{align*}
Call the retuned diagonal $D_\theta$. The corrections are $O(\theta^2)$ and independent of $x$. They preserve
the tag eigenvectors and leave the new oriented tag gap
$\sqrt{g_i(z)^2+4\theta^2}$ strictly positive and separating.
Every specified zero of $D_\theta$ holds exactly. Every strict
test on the finite list of energies and gaps persists by
continuity for small $\theta>0$. This does not require
distinct nonzero gaps to be separated uniformly as
$\theta\downarrow0$.

Take the real eigenvectors in a continuous sign convention
near the original basis. Their expansions at a single tag are
$\ket0-\theta\ket1/g_i(z)+O(\theta^2)$ and
$\ket1+\theta\ket0/g_i(z)+O(\theta^2)$.
Let $\chi_{i,b}(z)$ be the normalized tag eigenvectors
just described, using the signs fixed above. The tag overlap
\[
 \gamma(\theta)=\prod_i
 \langle\chi_{i,1}(e_0)\mid\chi_{i,0}(0)\rangle
\]
in the matrix element of $X_0$ from $a$ to the high
single $0$ has leading term
$\prod_i(1/g_i(e_0)-1/g_i(0))$ times $\theta^h$.
Every factor is nonzero. The sign is allowed in the
coefficient $\Lambda_0/\gamma(\theta)$.
Any low-to-high overlap is $O(\theta^h)$ and every
high-to-high overlap is $1+O(\theta^2)$ at fixed $h$.

\subsection{The links on the selected set}
Use $\Delta$ times the retuned physical field as the leading
Hamiltonian. We describe the desired additional matrix in the
rotated $D_\theta=0$ space, leaving the common multiplier implicit.
First take the 29 retained positions consisting of $a$, the two
exits and the bank singles. In the boundary and bank ordering
of \eqref{eq:blocks}, the intermediate goal is
\begin{equation}\label{eq:goal29}
       H_g=h\begin{pmatrix}A_0&gC^\dagger\\ gC&g^2R\end{pmatrix}.
\end{equation}
Only the links between matched bank positions carry data
operators, namely $c_iD_i$, $c_i=hg^2$.

The remaining 14 positions in \eqref{eq:selected} are the
single $0$ and the matched doubles. Give these auxiliary
positions common detuning $\Lambda_0^2$. Choose a matrix with
rows $Y_0,Y_1,\ldots,Y_{13}$ on the retained positions.
Take $Y_0$ equal to one on $a$ and to the negative of the
corresponding entrance link $(H_g)_{a,j}$ at every other
position $j$. In $Y_i$ put $D_i$ on $A_i$, $-c_i I$ on
$B_i$ and zero elsewhere. With $Y$ the resulting row matrix,
use on $\A$
\begin{equation}\label{eq:goal43}
 H_\A=
 \begin{pmatrix}H_g+Y^\dagger Y&\Lambda_0Y^\dagger\\
               \Lambda_0Y&\Lambda_0^2 I\end{pmatrix}.
\end{equation}
The row $Y_0$ meets only $E_0,B_1,B_7,B_{13}$ besides
$a$, so its products create no matched bank links.
Every off-diagonal entry in the upper-left block is now
a scalar between \emph{nonmatched} singles. Its $a$-links
and the matched links have canceled. All its diagonal entries
are scalar.

The physical interactions giving \eqref{eq:goal43} up to a
vanishing error after the first rotation and energy compression
are as follows.
\begin{enumerate}
\item A field $\Lambda_0 X_0/\gamma(\theta)$ on the extra
program bit gives the $a$ to $0$ link. The bit $0$ occurs in
no double. Thus even though this field diverges as $\theta$
decreases, its selected matrix element is exact and there are
no other selected entries.
\item Every scalar link between singles uses $X_jX_r$ with
the requested coefficient. This includes the $0$ to single
links. A double creation from $a$ cannot reach a listed double
since the bits are nonmatched, and two listed doubles have
disjoint supports. The single-to-single overlaps tend to one.
\item Use $\Lambda_0 X_{B_i}D_i$ and
$-\Lambda_0 c_i X_{A_i}$ to join each matched double to its
two constituents. These terms may also connect $a$ to singles
with coefficients $O_{g,\Lambda_0}(\theta^h)$, which we
include in the small error.
\item A scalar sets the diagonal at $a$, number fields then
set each single, and number products on matched pairs set
the doubles. We may freely ignore global scalars in the
physical specification.
\end{enumerate}
Off $\A$ each energy is simple on the private register.
There the only data-dependent physical terms in this
construction, $X_{B_i}D_i$, change a program bit even after
the conditional tag rotation. Their diagonal compression
vanishes. Thus no data term survives on any off-selected
position. The large bit-$0$ field can have large off-energy
elements, which must be treated at fixed positive $\theta$.

\subsection{A finite change of frame}\label{sec:framerot}
All rotations act at finite scales on the full Hilbert space.
We record some details because the storage time is not fixed.

\begin{lemma}[Local rotation bookkeeping]\label{lem:rot}
At fixed architecture and for any prescribed tolerance, there
is a bounded-depth circuit of gates near identity on blocks and
their data. In its frame the engineered Hamiltonian, up to a
sum of arbitrarily small local remainders, is
\[
            f(u)\left(\Delta\sum_i D_{\theta,i}
                          +H_{\rm ref}\right).
\]
Here $i$ runs over the blocks. The terms of $H_{\rm ref}$ are
independent of $\Delta$. On an isolated block these are
\eqref{eq:ideal} without $f$, an arbitrary matrix on the other
selected high states, and data-independent diagonal terms off
$\A$. Every term involving several blocks is supported on a
connected family in the overlap graph of their data work sets,
is sandwiched on both sides by the $\A$-projection of each
participating block, and uses only their data. All remainder
supports, the circuit light cones and their reverse incidences
are bounded independently of the numerical tolerance. At any
fixed exponential weight in the support size, the remainders
and the change of each native generator and endpoint circuit
can have arbitrarily small incident sum.
\end{lemma}

\begin{proof}
All rotations below are changes of coordinates on the full
space. The underlying static specification is periodic.
The coloring used to arrange a proof circuit may depend on
the finite torus. The maximum number of neighbors of a block
is bounded by the fixed architecture, so greedy coloring
bounds the depth independently of $L$.

After the conditional tag rotation, let $O_i$ be the part of
the added Hamiltonian of block $i$ connecting different
energies of $D_{\theta,i}$. Put
\[
 S_i=\sum_{E\ne E'}\frac{P_E O_i P_{E'}}{E-E'} .
\]
Then $S_i^\dagger=-S_i$, $[S_i,D_{\theta,i}]=-O_i$ and
$[S_i,D_{\theta,j}]=0$ for $j\ne i$. Private registers are
disjoint, and the leading diagonal has no data support.
Conjugate by the layered product of $\exp(S_i/\Delta)$.
For each initial term, expand through its finite sequence of
overlapping gates. The first derivative on
$D_{\theta,i}$ at $1/\Delta=0$ is $-O_i$.
After multiplying by $\Delta$, the second and higher orders
cost $O_{g,\Lambda_0,\theta}(\Delta^{-1})$. The change of
each added term costs the same order. These bounds follow by
differentiating the finite product twice and using the norm
bound on the finitely many generators in its cone. They need
no spectral gap for a sum of leading fields on distant blocks.

Twice we conjugate a Hermitian matrix by a unitary
$\exp(K/\lambda)$, with $R'$ invertible Hermitian and
\[
 H'=\begin{pmatrix}A'&\lambda C'^\dagger\\
    \lambda C'&\lambda^2 R'\end{pmatrix},\qquad
 K=\begin{pmatrix}0&-C'^\dagger R'^{-1}\\
                      R'^{-1}C'&0\end{pmatrix}.
\]
The first commutator cancels the order-$\lambda$ part.

If $D'=\diag(0,R')$ and
$B'=\left(\begin{smallmatrix}0&C'^\dagger\\ C'&0\end{smallmatrix}\right)$,
then $[K,D']=-B'$. The order-one correction is
\[
 \tfrac12[K,B']=
 \begin{pmatrix}
 -C'^\dagger R'^{-1}C' & 0\\
 0 & (R'^{-1}C'C'^\dagger+C'C'^\dagger R'^{-1})/2
 \end{pmatrix}.
\]
The remainder in norm is $O(1/\lambda)$ with fixed
$A',B',D'$. The first elimination on \eqref{eq:goal43}
thus gives $H_g$ on the retained space and
$\Lambda_0^2 I+YY^\dagger$ on the fourteen removed
positions, with error $O_g(1/\Lambda_0)$. The next
elimination on \eqref{eq:goal29}, with $h$ factored out,
acts as identity on those fourteen positions and yields
$h\left(\begin{smallmatrix}0&V^\dagger\\V&0\end{smallmatrix}\right)$
on the three boundary positions, up to $O_h(1/g)$.
The remaining bank term acts on high positions only.
Both layers commute exactly with all $D_{\theta,i}$ since
they are identity off their own selected subspace.

Here is an explicit way to separate simultaneous contacts.
Start from the exact model terms \eqref{eq:goal43} and
off-selected scalar diagonals after extracting the already
bounded errors. In the last two layers, for a term rooted
at block $i$ apply its own gates exactly and expand all
other gates by
\[
  X\longmapsto X+(U_j X U_j^\dagger-X).
\]
The branch with no differences gives the single-block
calculation. For a new $j$, the old term acts as identity
on its private register and $U_j-I$ is supported on
$\A_j$ on both sides. The difference is therefore sandwiched
by $P_{\A_j}$, and it vanishes unless a data site is shared
with the preceding family. All these projections commute
with every subsequent gate. Off-selected scalar diagonals
commute through the entire pair of layers. This proves, by
induction even for repeated visits, the connectedness and
all the selected-space sandwiches claimed in
Lemma~\ref{lem:rot}. The resulting multi-block terms are
Hermitian, finite at the frozen scales, independent of
$\Delta$, and retained without a smallness claim.

To quantify the local estimate, denote by $M$ an upper bound
on a cone's size and by $N$ an upper bound on the number of
initial terms or gates whose cones contain any one site.
These can be taken uniform by iterating bounded incidence
through the bounded depth. For instance, depth $d$
with gates on at most $q$ sites enlarges any set by at most
a factor $q^d$, and the reverse circuit gives the same bound
for the number of single-site cones reaching a given site. All terms arising from a fixed
root can be counted with another fixed factor depending only
on this depth and cone size. For a unitary channel $\U$
of a gate $U$, one has $\dn{\U-\id}\le 2\op{U-I}$ and
\[
 \dn{\U\mathcal J\U^{-1}-\mathcal J}
        \le 4\op{U-I}\dn{\mathcal J}.
\]
Apply the second bound only to native generators of fixed
norm. External terms remain intact under unitary conjugation
on their enlarged supports. A Hamiltonian error $E$ costs
at most $2\op E$ as a commutator. Any fixed support weight
$e^{\xi |Y|}$ on these local errors contributes at most
$e^{\xi M}$ for $\xi\ge0$. Thus the per-site cost on a date
of length at most $T$, including both endpoints if present,
is bounded by a fixed architectural factor times
\[
 \frac{C_h}{g}+\frac{C_{h,g}}{\Lambda_0}
       +C_{h,g,\Lambda_0}(\theta+\theta^h)
       +\frac{C_{h,g,\Lambda_0,\theta}}{\Delta}.
\]
Constants can absorb the prescribed one-qubit law, $T$, the weight and
the bound on $|f|$. They are independent of the external environment.
Previous small Hamiltonian errors are
carried through later unitaries intact in norm. In particular
one can first increase $g$, then $\Lambda_0$, then decrease
$\theta>0$, and finally increase $\Delta$. The last choice
can also meet the distinct free-interval error budget below.
Only the common factor $f(u)$ is used when multiplying all
engineered original Hamiltonian terms. No derivative of a
circuit enters because the rotations are time independent.

\end{proof}

\boldhead{What the lemma does not discard}
The retained cross terms may contain large diagonal and
off-diagonal entries. A nonzero action on a definite sector
history requires simultaneous extreme blocks sharing data.
The estimate on such overlaps will therefore have to concern
the total Hamiltonian during a collision. We cannot charge the
norm of the collision itself as a small perturbation.

\section{The records of a block}\label{sec:program}

\subsection{A finite-time comparison}
Write $F_i$ for the original block's unaveraged free generator,
which contains $\Delta f(u)D_{\theta,i}$ and the traceless-jump
dissipators on its spins. For clarity Hamiltonians in expressions
for generators stand for their commutators with coefficient
$-i$. Let $\bar F_i$ contain the same field and the frequency
average of the dissipators under $D_{\theta,i}$. For projections
$P_E$ onto its distinct energies, this replaces each $\D[J]$
by $\sum_\omega\D[J_\omega]$, where
\[
     J_\omega=\sum_{E-E'=\omega}P_E J P_{E'}.
\]
Indeed the terms with unequal frequencies disappear in both
the jump and the anticommutator. Denote the propagators by
$F_i(v,u)$ and $\bar F_i(v,u)$ as well.

\begin{lemma}[Cost per free interval]\label{lem:gapcost}
At fixed $\theta>0$ the error
\[
   \delta_b=\sup_{i,\,u\ge0,\,u\le v\le u+T}
             \dn{F_i(v,u)-\bar F_i(v,u)}
\]
tends to zero as $\Delta$ grows. More precisely it is
$O(\Delta^{-1/2})$ also for any common multiplier satisfying
$f'=1-f$ with a fixed bound on $|f(0)|$.
\end{lemma}

\begin{proof}
Use the bare traceless jumps in $F_i$. Their changes under
the fixed rotations have already been charged. In the
interaction frame of $\Delta f D_{\theta,i}$ write the
generator as
\[
 A(s)=A_0+\sum_{\omega\ne0} e^{i\Delta\omega\Phi(s)}A_\omega,
 \qquad \Phi(s)=\int_0^s f(v)\,dv .
\]
Here $A_0$ denotes the average generator in this calculation.
The average retains exactly the pairs of equal jump frequencies,
giving $\sum_\omega\D[J_\omega]$ for each original jump $J$.
The frequencies in the sum are differences of transition
frequencies, including those from the anticommutator.
Coincident frequencies are grouped before estimating the
oscillations. For $\Delta\ge4$ put $\eps=\Delta^{-1/2}$.
If $f'=1-f$ with real initial value, then $f$ is constant
or monotone, and $|f|\le\eps$ holds for a set of length
at most $2\eps/(1-\eps)$. The complement in any interval
has at most two pieces. On each, integration by parts using
$1/f$ costs at most $3/(\Delta|\omega|\eps)$, from two
endpoints and variation at most $1/\eps$. In particular
\[
 \sup_{u\le s}\left|\int_u^s e^{i\Delta\omega\Phi(v)}\,dv\right|
        \le (4+6/|\omega|)\Delta^{-1/2}.
\]
This controls a date starting at zero even when $f(0)=0$.

Let $M_0$ bound $\dn{A(s)}$ and $\dn{A_0}$ in this frame.
The corresponding propagators $U,\bar U$ are channels.
In Duhamel's formula the factor
$U(v,s)A_\omega\bar U(s,u)$ has diamond norm at most
$\dn{A_\omega}$, and its derivative in $s$ costs at most
$2M_0\dn{A_\omega}$. Integrating against the primitive
starting at $u$ therefore gives, in the notation of
Lemma~\ref{lem:gapcost},
\[
 \delta_b\le
 (1+2M_0T)\Delta^{-1/2}
 \max_i\sum_{\omega\ne0}(4+6/|\omega|)\dn{A_\omega}.
\]
The right-hand side uses finitely many block types at frozen
$\theta$. External perturbations and bath dynamics do not
enter the oscillatory integral. For the withheld contacts
of \eqref{eq:blockbracket}, the number of participants and
the incident reference Hamiltonian norms are already fixed
independently of $\Delta$. Thus the displayed bound can
meet any prescribed value of
$\delta_b\exp(2^{w_0}TJ_0)$. One must use the free-interval
comparison only in gaps between contacts.

\end{proof}

\subsection{An instrument for the averaged block}\label{sec:instrument}

Use the physical reset basis for replacement probabilities
and then interchange the two bit names at target coordinates
equal to one. For a fixed spin and a fixed nonzero frequency
the allowed transitions all have the same orientation, by
the gap tests. The jump component is a scalar times a
partial permutation of strings implementing the indicated
bit flip. Its domain projection is diagonal even for repeated
gaps. The squared scalar sums for replacement by $r$ are
$p_r$. For a tag the zero-frequency part consists solely
of $z_s Z$ and can be replaced by the two jumps
$\sqrt{p_r}\kb r$. Summing the effects of all records with
a fixed old and new bit $(\ell,r)$ gives $p_r\kb\ell$,
tensored with identity on the other spins. A tag therefore
has a rate-one clock. A genuine flip reads the whole program
because its frequency distinguishes $z$. A no-change tick
measures only the old bit.

For a program bit $j$, let $P_j^*$ project onto the endpoints
of its zero-gap flip edges, with zero projection if there are
none. These endpoints are high matched doubles and their
constituent bank singles. In particular they exclude every
low position, both exits and every nonextreme tag string.
The zero-frequency jumps have the form
$L_s=z_s Z+T_s$, with $T_s=P_j^*T_sP_j^*$.
Unitary mixing of the list, allowing zero padding, makes
the coefficient vector
$(\sqrt{p_0}/2,-\sqrt{p_1}/2,0,\ldots)$ because its
squared norm is $1/4$. Shift the first two jumps by
$c_0'I,c_1'I$ with $c_r'=\sqrt{p_r}/2$. To keep the same
generator include the compensating Hamiltonian
$-i\sum_s A_{c_s'}(L_s)$, using zero shifts thereafter.
All diagonal contributions to this correction vanish because
the shifted coefficients are real. The correction is
sandwiched by $P_j^*$. The shifted zero-frequency jumps
are block diagonal relative to $P_j^*$ and are the two
no-change jumps on its complement, with additional zeros.

On each spin the nonzero-frequency effects are diagonal. The sum of all
effects for a program bit is therefore identity on the
complement of $P_j^*$ with no off-diagonal coupling to
$P_j^*$. On this complement the effect for replacement
by $r$ is $p_r I$ after restriction. For such inputs a reset places its
output in the specified bit subspace. In the nonextreme
tag sectors the intervening Hamiltonian on the program
is diagonal, so this subspace persists until the next
reset of the same bit. All these are operator identities
valid with arbitrary spectators.

For an explicit uniform intensity bound put
$M_J=\sum_s J_s^\dagger J_s$ on one spin in reset units.
Before the scalar shifts, the sum of the effects is the
energy pinching of $M_J\otimes I$, by orthogonality of the
target projections in each frequency component. Its norm
is bounded by $\op{M_J}$. By
$(A+B)^\dagger(A+B)\le2A^\dagger A+2B^\dagger B$ and
$\sum_s|c_s'|^2=1/4$, one can take
\[
              R_{\rm pr}=29(2\op{M_J}+1/2).
\]
This bound is independent of $h$ and all the detunings.
The no-jump loss from the program is exactly $-29I/2$
on low positions and on $b_0,b_1$, with no leakage through
the loss. The tag contribution is $-hI/2$ everywhere.

\subsection{Decoding a jump record}\label{sec:injection}

The sector partition consists of one extreme sector and
one per nonextreme tag string. Between jumps the retained
terms preserve the sectors. Program jumps preserve the
tag string. For a fixed tag record the input sector and
the recorded old bit determine the input tag string,
since the two strings in the extreme sector are opposite
at every site. The output sector and new bit likewise
determine the output string. Replacing the indicated bit
is reversible given both bit values. Each record therefore
acts by a partial injection on sectors, even though it
can act coherently inside a sector. Composing these injections
recovers a continuously monitored history from its final
sector and its records. This argument justifies orthogonal
sector resolutions for probabilities on that window.
It gives no permission to dephase the physical input as
a map identity or to restore a forgotten sector after a
gap of unmonitored evolution.

Suppose a tag flip enters the low side in vacuum, with
no program jump, no other extreme sharing its data, and
no other operation on the active block or its data until
the next tag tick. Terms involving several blocks and
containing the active block vanish because a connected
family would require an extreme neighbor. Any retained
term involving a different participant on these data
also requires that participant to be extreme, except for
the scalar-on-data diagonals. The same argument applies
to a withheld multi-block contact during a protected
opportunity. If its normalized Hermitian operator $H$
annihilates the protected subspace, then the completion
$\sqrt{I-H^2}$ is identity there by spectral calculus.

Define two isometries on the data by
$L_a y=\ket a y$ and
$L_b y=\sum_{d=0}^1 \ket{b_d} K_d y$.
They have orthogonal ranges. On their span the retained
Hamiltonian is
$h f(u)(L_bL_a^\dagger+L_aL_b^\dagger)$, and the loss
operator is scalar. Thus the no-jump evolution from
$L_a y$ has the direction in \eqref{eq:pulse}. From
$L_b y$ the same formula holds interchanging $L_a,L_b$.
An arbitrary operation on a disjoint system, even a
conditioned Kraus operator on a system entangled with
$y$, intertwines both isometries in exactly the same
way. Conditional on every nonzero such branch the high
probability from $L_a$ at the first tick is $\sin^2\phi$.
There is no independence assumption on the initial data.

A no-change tick projects onto one of the two directions
without learning $d$. A genuine departure from the low
side acts as identity on the data up to scalar. A departure
from the high side distinguishes $d$ and leaves $K_d y$
up to scalar. If entry was at a different low program string,
the retained data action is scalar throughout that clean
excursion. All these assertions concern the averaged
comparison on the stated clean interval. Off-axis changes,
finite-detuning remainders, external insertions, program
jumps at extremes, collisions and unmonitored intervals
are handled by their own exclusions or costs.

\section{Simultaneous guarantees for local repairs}\label{sec:activity}

Fix $0<T<1$, $0<p<1/2$ and large odd $h$. A date has
length $T$ except for a possibly shorter last date, and
date zero begins at initialization. Put $\nu=h^{-2/3}$.
The estimates in this section allow constants depending on
$p,T$. The number of elementary tests at a cell and date will
be bounded by an absolute constant.

\boldhead{Meaning of a probability}
We estimate a conjunction of recorded events in a positive
comparison. Each required absence of a disturbing operation
is part of the conjunction. We use the following local properties
of Section~\ref{sec:program}, with their application to the
comparison given in Section~\ref{sec:bothsides}.
\begin{enumerate}
\item A monitored block has one sector for all its extreme
positions and one for each other tag string. Between its jumps
every operation preserves these sectors. Each recorded jump
is a partial injection on them. Each tag site has a unit clock
with a fresh physical bit of law $(1-p,p)$, with the old bit read
before replacement. The old side in the extreme sector may
have an arbitrary conditional distribution at every tick.
The program jump intensity there is at most $R_{\rm pr}$.
\item For a vote test, off the extreme sector the program sites
also have unit reset clocks. Each replacement fixes the program
bit, which remains fixed until its next reset or entry into the
extreme sector. At an isolated low entry in vacuum, up to the
next tag tick, program jump or loss of isolation, the two
directions of \eqref{eq:pulse} evolve as stated there. Operations
outside the protected block and data may act on an entangled
system.
\end{enumerate}
The required properties include all extra instruments with
their outcomes accepted. A dropped test can still be performed.
Requiring additional success outcomes in this same completed
process can only decrease the joint probability. We never
normalize by the probability of such a success.

For a continuously monitored window, condition on the past and
fix the jump records and other Kraus indices in the window.
The product $M$ on the state space takes distinct incoming
sector tuples to orthogonal final sectors whenever both survive.
Record masks diagonal in those sectors preserve this property.
Writing $P_x$ for the incoming sector projections, one has
\[
    \Tr(M\rho M^\dagger)
     =\sum_x \Tr(MP_x\rho P_xM^\dagger).
\]
Thus within this trace we can sample the incoming sectors once
and keep an arbitrary joint conditional state. This identity
does not authorize measuring sectors as part of the physical
channel. We will apply it separately to disjoint windows by
working backwards from the last one.

\boldhead{Causal sampling}
The relevant clocks and fresh bits admit independent random
streams even for an entangled input. At one tag site, summing
all effects with physical old bit $\ell$ and new bit $r$ gives
$p_r P_\ell$ where $P_\ell$ projects onto its old bit. For a
program reset the sum over the old bit and refinements is
$p_r I$ on each nonextreme sector. Consequently clocks can
be sampled before the state-dependent refinements. In the
extreme sector every tag site reads the same two complementary
old-side projections. For a tick of the combined rate-$h$ clock
first read the side, then sample the departure indicator and
site as described below. These assertions follow by conditioning
on just the history up to the tick. Sum unobserved Kraus labels
of the no-jump propagator when sampling this history, keeping
a conditional density matrix. Between records the trace derivative
of that unnormalized state is almost everywhere minus the sum of
the jump intensities times its trace, using intensities evaluated
at the normalized conditional state.
The specified clocks have constant intensities while their
conditions hold. Other bounded intensities may be sampled by
independent upper-rate proposals and thinning at the conditional
rate. This reproduces the waiting law and the conditional
distribution of the next record, also across deterministic
operations by restarting from the resulting conditional state.
All unused random variables remain hidden from the choices of
operations. In particular there is no conditioning on future
measurements of an entangled system.

\subsection{Tag blocks starting in the maximally mixed state}
\label{sec:uniform-tags}

\boldhead{Targets}
Use the common physical reset basis and write $\pi_v$ for the
product law of $h$ independent Bernoulli $v$ bits. Passive
resets send this law at elapsed time $s$ to $\pi_{p+(v-p)e^{-s}}$.
Set
\[
    r(s)=p+(1/2-p)e^{-s},\qquad q_*=r(T/4),\qquad
    M_l=\Big\lfloor\nu\binom hl\Big\rfloor
    \quad(0\le l\le\lfloor hq_*\rfloor).
\]
In the group of each vote label use $M_l$ disjoint copies of
a block with any fixed target of weight $l$. The positions of
the one bits can be chosen alike for those copies. Use the
fields of Section~\ref{sec:local} in coordinates relative to
this target, interchanging the two basis vectors on each one
bit. The physical law stays fixed. Index the copies in a
group by $i$. Their low and high extremes are $q_i,\bar q_i$.
Let $E_i$ be this pair and, locally in this subsection,
$D_i^-,D_i^+$ their respective Hamming distance one sets,
$D_i=D_i^-\cup D_i^+$.

Uniformly for $p\le v\le1/2$ one has
\begin{align}
   \sum_i\pi_v(q_i)&\le\nu,&
   \sum_i\pi_v(\bar q_i)&\le\nu e^{-ch},\label{eq:ut-masses}\\
   \sum_i\pi_v(D_i)&\le Ch\nu,&
   \sum_i\pi_v(D_i^+)&\le Ch\nu e^{-ch}.\label{eq:ut-near}
\end{align}
Before rounding, division of the first two sums by $\nu$ gives
binomial lower tails at $\lfloor hq_*\rfloor$ with respective
parameters $v,1-v$. Since $q_*<1/2$ the latter is exponentially
small. For $v\le r(9T/20)<q_*$ the former is at least
$1-e^{-ch}$ and floor losses in the original sum are at most
$(h+1)(1-p)^h$. Hence in this range $\sum_i\pi_v(q_i)\ge\nu/2$
for large $h$. A neighbor has mass between $p$ and $1/p$
times that of its target.

\subsubsection*{A tree containing every controlled path}

Off the extreme sector run passive resets to the first visit
to $E_i$. An initial extreme counts as a visit at zero.
At any visit start a node with a fresh rate-$h$ clock and
a fresh independent uniform at each tick. If the old side
is $b$, let $d_k(b)$ be the probability of changing physical
bit $k$ on that side. The conditional departure probability
is $\bar d(b)=h^{-1}\sum_k d_k(b)\in[p,1-p]$. An actual
departure occurs for a uniform below $\bar d(b)$ and its
site is then sampled with probabilities $d_k(b)/(h\bar d(b))$.
On a stay use the complementary conditional site law.
At every tick, through and including the first with uniform
below $p$, generate both possible departure children with
their own site draws, one for each side. Each starts a passive
segment at its resulting neighbor, with the same recursion
on a new visit. The parent lasts through that last tick.
At the actual tick choose the old side with its conditional
law before reading the uniform. The controlled path follows
the appropriate child on departure and otherwise continues
in the parent. Further records are sampled conditionally.
Unused children stay in the tree. Conditional on fixed starting
sectors the trees are independent over blocks, even when
the choices of sides are correlated.

Write $P_s$ for the passive kernel. For $x\in D_i$ and
$0\le s=O(\log h)$,
\[
 P_s(x,D_i)\le a_h(s)
   :=C(1+h\min\{s,1\})e^{-ch\min\{s,1\}} .
\]
Indeed $h-1$ bits initially agree with a target. Their independent
disagreement probabilities are between $p(1-e^{-s})$ and
$(1-p)(1-e^{-s})$. Having at most one disagreement gives
the displayed bound, by summing over zero or one exception.
Against the opposite target all those probabilities are at
least $p$. An entrance from $D_i$ has rate at most one for
large $h$, since at most one site can make the required flip.
Thus from a neighbor the first entrance density is bounded
by $a_h$. Its integral over the stated horizon is $O(h^{-1})$.
Stopping first on hitting $D_i$ gives the same integrated
bound from any nonextreme string. In this last assertion we
only use the probability bound.

A node has survival $e^{-phs}$ and mean birth density of
children $2h e^{-phs}$, including those born at its last
tick. The density of new nodes in the next generation is
bounded by
\[
         K_h=(2h e^{-ph\,\cdot})*a_h .
\]
On the horizon in use, $\|K_h\|_1\le C/h$ and
$\|K_h\|_\infty\le C$. Truncation by generation followed by
monotone convergence therefore bounds both the expected
number of nodes and the expected number of passive segments
by a constant per block. In particular the tree is finite
almost surely on this interval.

\subsubsection*{Regeneration after arbitrary prior damage}

Let $\tau$ be the least multiple of $T$ at least $3\log(h+1)$.
Choose a fixed large integer $B$ below and set $D_h=(B+2)\tau$.
Look back from the start $u$ of a date for $D_h$ units of time,
clipping at initialization. Time within the lookback will be
measured from its own start. For $s\ge\tau$,
$P_s(x,\cdot)\le2\pi_p$ for every $x$ and large $h$, since
each bit has density ratio at most $1+e^{-\tau}/p$.

In a clipped window the initialized sectors have the law induced
by independent uniform strings. There are in expectation at
most $C\nu$ initial extreme nodes. The aggregate first entrance
density at positive times is bounded by $Ch\nu$, by evolving
the initial strings passively and using \eqref{eq:ut-near}.
Killing a segment on its first visit can only reduce this
upper bound. Convolving the initial atom and this density
with $\sum_{n\ge0}K_h^{*n}$, whose zeroth term is a unit atom,
gives a positive-time density bounded by $Ch\nu$. Here the
first convolution of the atom uses the supremum bound for $K_h$.
Convolution with node survival gives expected extreme occupancy
at most $C\nu$ at every time, counting all live nodes.

For a full window fix any starting sectors. Set
$b_i=\pi_p(E_i)\ge p^h$. Classify a node by its ancestry up to
entry. If that ancestry contains a passive segment of length at
least $\tau$, estimate first the entries ending such a segment.
Given its birth time and initial string, the first entrance
density at age $s\ge\tau$ is at most
$2\pi_p(D_i)\le Ch b_i$. The sum at any fixed time over all
potential birth times costs only the bounded expected number of
segments, by conditioning at each birth before sampling that
segment. Adding all descendants by the convolution series
gives an upper bound $Ch b_i$ on this part of the entry density
and $C b_i$ on occupancy.

For the remaining nodes every ancestral passive segment ending
in a visit has age below $\tau$. Use a weight $e^{\lambda_h s}$
on elapsed time, $\lambda_h=\zeta h/\tau$, with fixed small
$\zeta>0$. The initial entry measure with the short-segment
restriction has weighted mass at most $e^{\lambda_h\tau}$,
including an atom at zero. The weighted child birth density has
mass $2h/(ph-\lambda_h)$. Further,
\[
       \int_0^\tau e^{\lambda_h s}a_h(s)\,ds\le C/h .
\]
On $[0,1]$ the weight uses at most half the exponential decay
rate for large $h$. On $[1,\tau]$ it is at most $e^{\zeta h}$,
and one takes $\zeta<c/2$ for the exponent in $a_h$.
Multiplying these bounds in successive convolutions shows that
the total weighted entry mass is at most $C e^{\lambda_h\tau}$.
The weighted survival function is at most one. Thus both the
expected number of these entries after $B\tau$ and the expected
occupancy from them at any specified time after $B\tau$ are at
most $C e^{-\zeta(B-1)h}$. Take
$\zeta(B-1)>\log(1/p)$ so this is bounded by $C b_i$.
This last bound on late entries is a mass bound, sufficient
even on very short subintervals.

Summing over the group, expected occupancy after $B\tau$ is
at most $C\nu$ by \eqref{eq:ut-masses}. In any interval of
length $\ell$ starting after $B\tau$ the expected number
of trees with a visit is at most $C\nu(1+h\ell)$, by occupancy
at its left endpoint and the two entry bounds above. The same
conclusions in a clipped window hold from time zero.

Let $0\le g_i\le1$ vanish on $E_i$. At window end $u$, sum
$g_i$ on all live passive segments, counting multiplicities.
Its expectation is at most
\begin{equation}\label{eq:ut-leaves}
   C\sum_i\pi_v(g_i)
   +Ch\nu\int_0^{D_h}
      \sup_i\max_{x\in D_i}(P_sg_i)(x)\,ds .
\end{equation}
In a clipped window use $v=r(u)$. The first term covers initial
segments, and the density of all child births is at most $2h$
times expected occupancy. In a full window take $v=p$.
Every segment of age at least $\tau$ is covered by the first
term using the relative kernel estimate at that age and summing
over births. All younger segments are children born after
$B\tau$, where the occupancy estimate applies. In each of
these upper bounds one may drop the condition of survival
of the passive segment until $u$.

\subsubsection*{The profile at the start of a date}

For a nonextreme string $x$ put $B_{i,s}(x)=P_s(x,D_i)$.
Write $H_i(x)$ for the probability of a first passive entrance
to the high side by $T$, and $L_i(x)$ for the probability of
a first passive entrance to the low side at a time in
$I=[9T/20,11T/20]$. In both cases the first hit of
$E_i$ must have the specified side and time.
Set all these functions to zero on $E_i$.
In particular $H_i,L_i\le C/h$ by the stopped bound. Call
the profile of incoming sectors healthy when
\begin{align*}
  \#\{\text{extreme blocks}\}&\le h\nu,&
  \sum_i B_{i,s}(x_i)&\le C_0h\nu
     \quad(s=0,1/h,\ldots,\lceil hT\rceil/h),\\
  \sum_i H_i(x_i)&\le C_0\nu,&
  \sum_i L_i(x_i)&\ge c_0 h\nu .
\end{align*}
Here $C_0$ is large and $c_0>0$ small, locally to this profile.
This is a deterministic test of the sectors. The adjacency
bound extends to every $s\in[0,T]$ with a factor $e$ by requiring
no tick until the next grid point.

For $g_i=B_{i,s}$, the first term in \eqref{eq:ut-leaves} is
at most $Ch\nu$ by \eqref{eq:ut-near}. The integral before the
prefactor is at most $\int_0^{D_h}a_h(w+s)\,dw=O(1/h)$ by
dropping the zeroing on $E_i$ in the inner kernel.
For $g_i=H_i$ the first term is bounded by $ChT\nu e^{-ch}$
by the high adjacency rate. The analogous integral is at most
\[
   \int_0^{D_h}\int_0^T a_h(w+s)\,ds\,dw
       \le \int_0^{D_h+T} z a_h(z)\,dz=O(h^{-2}).
\]
The actual contributions are bounded by the corresponding
maxima on the live passive leaves of each tree, taking zero
for an empty set. The extreme indicator is bounded by the
presence of any live extreme node. These bounds are independent
over trees, with the prescribed initialization in the clipped
case and conditional on fixed incoming sectors at the window
start in the full case. Their sums of means are bounded by
$Ch\nu,C\nu/h+ChT\nu e^{-ch},C\nu$, respectively.
Scale $H_i$ by $h/C$ to put every summand in $[0,1]$. For
independent such summands with sum $S$,
$\mathbb E e^{\lambda S}\le
\exp((e^\lambda-1)\mathbb E S)$ by convexity.
Using a fixed positive $\lambda$, large $C_0$ and a union
bound over the grid proves a failure bound $e^{-ch\nu}$
for the upper tests.

For the lower test one has
\begin{equation}\label{eq:ut-low}
        \sum_i\pi_v(L_i)\ge ch\nu
                   \qquad (p\le v\le1/2).
\end{equation}
Start passive strings in this law. For $s\in I$ their parameter
is at most $r(9T/20)$, so the low target masses sum to at
least $\nu/2$. Each of the $h$ neighbors has mass at least
$p$ times its target's and entrance rate at least $p$.
The expected number of low entries over $I$ is at least
$|I|p^2h\nu/2$. The expected number of blocks with a first
visit by $T$, including initial extremes, is at most
$C(\nu+hT\nu)$ by the upper bounds. After each departure
the chance of a further visit by $T$ is at most $C/h$.
Geometric summation bounds the total expected number of
reentries by $C\nu$. Subtraction proves \eqref{eq:ut-low},
including the zero convention on initially extreme strings.

\boldhead{A common coupling for different failed tests}
In a full lookback, stop the tree construction at $u-\tau$,
revealing all past choices but no future randomness. For
each block draw a fresh passive stream over the final $\tau$.
If the actual path is nonextreme, use this stream for its
current passive leaf until the next visit. Continue the stream
hypothetically without stopping for the passive comparison.
If the actual path is already extreme, count a visit and use any
starting string with the stream solely for comparison. Give
all other live leaves independent fresh continuations and use
fresh randomness for all nodes and descendants as required.
Conditional on the past, the completed forests have exactly
the ordinary independent continuation laws. Giving one of the
independent streams to the actual leaf does not change those
laws, since the leaf is selected before the new draws. For
extreme nodes use memorylessness of the Poisson process and
fresh uniforms.

In the passive lower sum retain a block only if all its sites
were refreshed during $\tau$. Its summand is zero on a failed
refresh. The refresh event has probability
$(1-e^{-\tau})^h\ge1/2$, and on it the final string has law
$\pi_p$, independent of the history. Thus the retained
summands have independent laws that do not depend on the past.
In a clipped lookback do the comparison from initialization
using all passive strings without a refresh requirement.
For an initially extreme sector use a hypothetical uniform
choice on $E_i$ for this passive comparison and count a visit.
The comparison strings have law $\pi_{r(u)}$ independently,
also when $u=0$. By \eqref{eq:ut-low} and the preceding
exponential-moment estimate with fixed negative $\lambda$,
the probability that the passive sum is below $2c_0 h\nu$
is at most $e^{-ch\nu}$ for small $c_0$.

Except in trees with a visit during the comparison, including
occupancy at its start, every retained lower contribution agrees
with the actual one. The expected number of such trees is
at most $Ch\nu\log h$. The tree indicators are independent,
so the probability of more than $h^{2/3}$ is at most
$e^{-ch\nu}$. Losing all their contributions otherwise costs
at most $Ch^{-1/3}$, since $L_i\le C/h$. Dropping unretained
summands can only decrease the comparison lower sum.

These estimates multiply across disjoint groups at the same
window end. On this single probability space assign each
failure to an upper test on its trees, too many visiting trees,
or a small passive lower sum. For a fixed assignment in a full
window, condition at $u-\tau$. The passive sums in the last
class have past-independent laws and use streams independent
of the future trees in the other classes. After integrating
out those sums, the remaining events depend only on ordinary
independent trees, since the conditional continuation law
depends just on the respective past trees. In a clipped
window the joint construction uses independent initial strings
and streams. Summing the assignments, including the polynomial
grid size, gives a probability at most $e^{-ch\nu n}$ for
$n$ specified profile failures. The bound holds for arbitrary
joint input in the full case. The clipped case uses the
prescribed initialization with outcomes of other instruments
summed whenever their success is dropped.

\subsection{Ordinary tests on the ket records}\label{sec:events}

Put $W=D_h/T=O_{p,T}(\log h)$. A group is available in a
date if all its blocks are available in the sense of
Section~\ref{sec:combine}. Each listed test requires availability
of the indicated groups on the tested date. Only the profile
failure itself requires group availability on preceding dates.
An unmet availability requirement has its own explanation.
Assign a test
on several groups to a fixed one of them, breaking ties by a
fixed order. Use the following elementary flags.
\begin{enumerate}
\item Test separately for an extreme in a group at initialization
on date zero and for a failed incoming profile on any date.
For the latter require the group's availability also through
the preceding $W$ dates, clipped at initialization.
\item Test a healthy group for an extreme at the end of a
date. On a shorter last date require also no incoming extreme.
\item For a healthy group without an incoming extreme, test
for a first entry to the high side, a repeat visit by a block,
or a program jump while its own block is extreme. Each is a
separate existential test over the copies. Test also for a
collision, meaning a simultaneous extreme in two distinct
blocks in one or two such groups belonging to a common
$\Gamma_j$. Use one test per group or pair and event type.
Use a fixed endpoint convention. Distinct random clocks
almost surely have no simultaneous ticks.
\item On a full date at label $j$, require availability,
healthy profiles, no incoming extremes and none of the
events of item~3 throughout $\Gamma_j$. Require also no
genuine insertion on the data $D_j$ of Section~\ref{sec:rule}
and usability of all wires incident on those data as in
Section~\ref{sec:combine}. Flag the absence of any departure
by a tag flip from the high side of an extreme in group $j$.
This reads no logical observable.
\end{enumerate}
In items 2--4 a healthy profile is simply a value of the
incoming test, even if a preceding date was damaged.
All these predicates can be imposed at the end of the tested
date by the partial injection property. They require no
physical controls.

\boldhead{One-date upper bounds}
Fix healthy entering sectors with no incoming extreme.
The aggregate first entrance density is at most $Ch\nu$ by
the adjacency test. Adding further tree entries by convolution
with $K_h$ preserves this bound. Expected occupancy at any
time is at most $C\nu$ by convolution with node survival.
These bounds hold also for a bounded number of such groups.
A collision requires entry in one tree during occupancy in
a distinct tree. Sum over ordered pairs of distinct blocks.
Independence of those trees bounds the expected count by
the integral of the product of the aggregate entry density
and occupancy bounds, at most $Ch\nu^2$. A program jump at
an extreme is covered by an independent rate-$R_{\rm pr}$
proposal at an occupied time and hence costs at most $C\nu$.
Repeat visits cost at most $C\nu$ by the first-entrance bound
and $\|K_h\|_1\le C/h$. First high entrances cost at most
$C_0\nu$ by the $H_i$ test.

The end of a short date costs at most $C\nu$ by occupancy.
For a full date the same analysis applies to the nonextreme
incoming blocks alone. Each of at most $h\nu$ initially
extreme blocks contributes at most $e^{-phT}+C/h$ by
survival or the presence of any descendant. The resulting
end cost is again at most $C\nu$. At initialization alone
the probability of any extreme is bounded by $C\nu$ by
\eqref{eq:ut-masses}. This accounts for starts separately
from failures of the incoming profile.

\boldhead{A full-date vote}
Use only the central group of a test in item~4. Fix its
healthy sectors with no incoming extreme. For each block
sample its first passive entrance stream. Require a first
low entrance in $I$, of probability $L_i(x_i)$. In the
independent program reset streams require exactly one reset
per site in $[0,T/8]$ of the date, setting that site to zero,
and no additional reset up to entry. Conditional on the
passive entrance time this costs a probability at least
\[
       \rho_T=\big[(T/8)e^{-T}(1-p)\big]^{29}>0 .
\]
Off the extreme sector all the recorded replacements remain
fixed, including through refinements of intervening tag flips.
On these events the program is in vacuum at entry regardless
of its initial state.

Let $v$ be absolute entry time and set $f_*=1-e^{-9T/20}$.
Then $f_*\le f(v)\le1$. Require that the first extreme wait
$s$, exponential of rate $h$, obey
\[
         \pi/(3f(v))\le hs\le 2\pi/(3f(v)).
\]
This has probability at least
$\rho_f=\min_{f_*\le z\le1}
(e^{-\pi/(3z)}-e^{-2\pi/(3z)})>0$.
Choose $h$ so large that
\[
     2\pi/(3hf_*)<9T/20,\qquad
     2\pi^2/(9hf_*^2)<\pi/12 .
\]
The trial then ends in the same date. Since $|f'|\le1$,
the angle in \eqref{eq:pulse} differs from $hsf(v)$ by at
most $hs^2/2<\pi/12$. Its squared sine is at least $1/2$.
The same choices suffice for $f=1$.

For clarity, during a protected trial write $R$ for everything
outside the block and $D_j$. A conditional vector $y$ can
be arbitrary on $D_j\otimes R$. Applying any remote Kraus
operator replaces $y$ in both directions of
\eqref{eq:pulse} by $(I\otimes M)y$. The resulting two
directions still have equal norm, since $\sum_d K_d^\dagger K_d=I$.
To justify this description, fix the monitored sectors in
each inter-jump interval, allowing them to change at recorded
jumps. Any other single-block reference term acting nontrivially
on $D_j$ would require a second extreme in $\Gamma_j$. For
a cross term using $D_j$, some participant in $\Gamma_j$ must
be extreme. If that participant is the active block,
connectedness forces another extreme neighbor. These are
collisions. A withheld touching contact vanishes on the
protected sector tuple for the same reason, and its
completion is identity there.

The restricted no-jump map on the three positions and $D_j$
tensored with the remaining systems therefore factors as
$\operatorname{Ad}_{U}\otimes\mathcal M$, with
$\operatorname{Ad}_U(X)=UXU^\dagger$ for the pulse propagator
and the common scalar loss absorbed in the remote completely
positive map $\mathcal M$. Indeed the program and tag losses
on the three positions are $-29I/2$ and $-hI/2$ on kets, and
the two generators on disjoint factors commute at all times.
Every Kraus operator of the full map, restricted to these input
spaces, belongs to the span of $U\otimes M_a$ for any Kraus
list $(M_a)$ of $\mathcal M$. The vectorizations of either
restricted list span the range of the same positive Choi matrix.
Thus the preceding equal-norm argument also covers an arbitrary
Kraus refinement, interval by interval. Other allowed jumps
during the protected wait act on the remote systems. Up to
the first loss of protection the conditional high-side
probability at the stipulated tick is at least $1/2$, also
for mixed input by purification. This assertion concerns the
conditional state at the tick, before any future selection.

Use an independent uniform to sample the high-side event
by its actual conditional threshold, and require this uniform
below $1/2$. Require also an independent departure uniform
below $p$. Then on every history retaining the prerequisites
the first tick reads high and departs to a relative zero,
recording a completed vote. If a program jump, collision or
another disqualifying operation intervenes, the tested
conjunction already fails. Each block's sufficient random
event was defined entirely on its passive stream, program
reset times and new bits, first extreme wait and two uniforms.
These can all be drawn in advance and used only as reached.
Their events are independent with probabilities at least
$L_i(x_i)\rho_T\rho_f p/2$. The no-vote flag implies none
occurred and hence has probability at most
\[
        \exp[-\rho_T\rho_f p c_0 h\nu/2].
\]
No division by the probability of isolation or any other
prerequisite has been used.

\begin{lemma}[Simultaneous ordinary flags]\label{lem:ord}
In the positive comparison, $d$ prescribed distinct elementary
ordinary flags have joint probability at most $e^{-A_h d}$
with $A_h\to\infty$ for fixed $p,T$. The bound allows ignored
tests to be retained with both outcomes accepted, subject to
the stated local record and protection conditions.
\end{lemma}

\begin{proof}
Retain the more numerous of profile failures and all other
flags. If retaining profile failures, keep a largest residue
class of their date indices modulo $W+2$. The retained
windows, including their tested dates, are disjoint in time
except for equal end dates. At each such date the group
bound above costs $e^{-ch\nu}$ per retained failure. Only
the earliest window can need the clipped initialization law.

Otherwise, separately at each date, join tests whose required
group sets intersect. This graph has an absolute coloring
bound $\chi$, since each group belongs to boundedly many
overlap neighborhoods and each test concerns groups, with
no separate tests per copy. Retain a largest color class
at each date. Given the incoming sector tuple, tests with
failed prerequisites are impossible. The other tests admit
the independent tree, proposal or potential-success streams
above on disjoint sets of blocks. Thus the probability is
at most $Ch^{-1/3}$ per retained test, multiplicatively,
since $h\nu^2=h^{-1/3}$. Initial extreme tests read the
initial sectors themselves. Integrate the uniform bounds
for the other tests first, then use the independent
initialized sectors for these initial extreme tests. Their
individual cost $C\nu$ suffices.

For both selections, perform every dropped measurement with
all outcomes accepted and complete any contractions as in
Section~\ref{sec:bothsides}, including the success requirement
in the original event. Evaluate the last retained window
first in the trace. At each window without an initialization
requirement the bound holds conditional on any earlier record
for every positive input and scales by its trace. Equivalently
its acceptance map $\mathcal R$ obeys
$\mathcal R^\dagger(I)\le qI$ for the asserted price $q$.
Positivity permits this substitution in the backwards evaluation,
leaving all earlier coherences intact. Gaps with all outcomes
accepted preserve the trace. Iterate backwards, using the
prescribed initial marginal only where stipulated. Previous
records can be carried as classical indices, and ignored
measurements within a window preserve its monitored sectors.
There is no inference about a sector trajectory across an
unmonitored gap. A valid exponent for sufficiently large $h$
is
\[
      A_h=\min\left\{\frac{ch^{1/3}}{2(W+2)},
           \frac{(\log h)/3-\log C}{2\chi}\right\}.
\]
Both terms diverge.
\end{proof}

\section{Reducing all interactions to signed squares}\label{sec:square}

Each original spin in the final device has at most eight
neighbors. A separate path ending at each old pair would be
too expensive. Instead, implement a fixed finite list per cell
of interactions of the form
\begin{equation}\label{eq:square}
            s\left(\sum_i P_i\right)^2,\qquad s=\pm1 ,
\end{equation}
where each $P_i$ is a single-spin Hermitian matrix with its
real weight absorbed. A terminal of such a path is an occurrence
of one of these matrices at one original spin. We combine
coincident occurrences within a square. Scalar terms in a
$P_i$ are allowed. Any residual one-site field $A$ after
removing its trace uses one additional terminal since
$(I+A)^2/2$ equals $A$ up to a scalar. We need the common
multiplier on all engineered terms including fields. Only
cancellation of the intrinsic one-spin Hamiltonian in the
traceless-jump representation is performed directly.

\subsection{Incidence count}\label{sec:incidence}
Apply this synthesis to the physical Hamiltonian
\emph{before} the rotations of Lemma~\ref{lem:rot}.
\begin{enumerate}
\item The collective part of \eqref{eq:diagonal} is
\[
       \Delta\Big(\sum_i a'_i x_i+\sum_j b'_j z_j\Big)^2
                   -\Delta\Big(\sum_i a'_i x_i\Big)^2.
\]
It gives the desired $l_{ij}$ and nonmatched products. Each
matched pair uses a separate square to correct its coefficient,
including the retuning and the weaker diagonal field on its double.
Indeed $(z_j+c z_r/2)^2$ realizes $c z_j z_r$ plus number
fields. Thus each tag and matched program spin has two
incidences and each other program spin one.
\item The four nonzero entries $r_j$ of $Y_0$ off $a$ occur
at $E_0,B_1,B_7,B_{13}$ by \eqref{eq:logic}. All the requested
$0$-to-single links and their mutual compensation links are
the cross terms of
\[
                  \tfrac12\left(\Lambda_0 X_0+
                                   \sum_j r_j X_j\right)^2 .
\]
The diagonal compensation is set by fields. The $a$-to-$0$
field is also a one-spin term.

Each remaining scalar $XX$ link uses one square with two
terminals. For transparency, the terminal pairs are
\begin{align*}
 &(A_{i-1},B_i)\quad(2\le i\le6,\ 8\le i\le12),\\
 &(A_6,B_7),\ (A_6,B_{13}),\ (A_{12},B_{13}),\\
 &(A_6,E_0),\ (A_{12},E_0),\ (A_{13},E_1).
\end{align*}
They are read directly from the lower entries and outputs of
the triangular system. Including the previous square gives at
most three scalar-link incidences per program spin.
\item Collect all data taps with a particular data spin $y$
and Pauli $P$ across \emph{all} blocks into
\[
       \left(P_y+\sum_j (t_j/2) X_j\right)^2
                  -\left(\sum_j (t_j/2) X_j\right)^2 ,
\]
where $t_j$ is the requested coefficient. Each $B_i$ is
tapped only once, costing two incidences. The data spin has
at most three incidences, one per Pauli.
\item Use at most one further terminal per spin to supply
all remaining one-spin fields. This includes the transverse
tag fields $\Delta\theta X_i$ and the scalar legs on the $A_i$.
\end{enumerate}
The largest degree is at most $2+3+2+1=8$.
In particular the three scalar-link incidences at $B_{13}$
include the square for $Y_0$. Its one data tap costs two
more, and the diagonal and remaining field fit into the
last three. Each path type
uses a fixed finite list of terminal types at fixed coarse
offsets. Different translates of the \emph{same} type have
disjoint terminal spins. For a data-centered sum this follows
because the index of a particular tap in a particular block
determines the offset to its data site. All other sums are
internal to a single block. Thus we can assign positive integer
colors to the finitely many path types so paths sharing an
original spin have different colors. There is a single layer
of paths. In particular a path never supplies a term required
to implement another path.

\subsection{Routing the paths}\label{sec:route}
For every sufficiently large $k=2^r-1$ we can put the original
spins and paths on a nearest-neighbor grid with even period
$b$, one qubit per site. Each path has $k$ new spins. The
terminal edges connect original spins to distinct odd positions
along their assigned path. Different paths are vertex disjoint
except for their incidences with original spins. Every coarse
footprint is bounded independently of $k$.

To see this, work on the continuous four-torus with one
macroscopic unit cell, with a prescribed lift for each terminal
occurrence. Use disjoint small closed rational cubes about
the original spins, and one additional private cube for the
tail of each path type. Scale by an even integer $b$ from a
fixed sequence of multiples so that old centers have even
parity and all cube half-sides are even integers.

At an old center $y$ with half-side $N$ assign distinct signed
axes $r'=\pm e_i$ to its at most eight incidences.
The corresponding port is $y+r'$. Lead it to the two boundary
points
\[
                y+Nr',\qquad y+Nr'+(N/2)e_{i+1}
\]
using cyclic coordinates. Take the radial segment for the
first arm. For the second arm move first along $+e_{i+1}$ for
$N/2$ steps and then radially. After leaving a port each bent
arm uses two coordinates with support $\{i,i+1\}$, identifying
$i$. Opposite radial signs separate the two orientations. All
arms thus meet only at their assigned ports. Omit the incoming
arm of the first port of each path and start vertex counting
there at one. All other ports have odd indices by parity.

Use the radial gate for the outgoing arm and the bent one
for the incoming arm. The gates have fixed rational macroscopic
coordinates. Give each tail cube one gate in the middle of a
face. Join the outgoing gate of each port to the incoming gate
of the next, with the last one going to its own tail gate.

For explicit control of the lifts, extend every gate a
short rational distance along its outward normal. The
complement of the periodic closed cubes is path connected
in the cover. In fact a bounded segment meets only finitely
many cubes, and detours can be made around their boundaries
in disjoint small open collars. Connect the prescribed pairs
of stub tips by polygonal arcs in this open complement.
Their lifts implement the required coarse offsets. Subdivide
to lengths less than $1/4$ and insert free vertices next
to both fixed tips of each connector. Move all free vertices
slightly within the open complement. Only finitely many
integer translates meet the bounded region under consideration.
For nonadjacent segments with independent free endpoints,
intersection would require affine dependence of the four
endpoints in four-space, a proper algebraic constraint.
For a movable segment against a fixed stub one may also
exclude the affine span of the stub and the prescribed
segment tip, a set of dimension at most two. If the fixed
tip lies on the stub line but outside that stub, it suffices
to exclude collinearity. Segments with a common vertex in
the cover need only be noncollinear at the joint. A segment
and any nonzero translate of itself, or of an adjacent
segment, are disjoint by the length bound, using equally
short stubs. These exclusions admit rational choices by
density. The resulting connectors have no intersections
modulo the period except the prescribed joints.

Enlarge the fixed multiple for $b$ to clear the remaining
denominators. Traversing coordinate crossings of a segment
in order, resolving ties one axis at a time, gives an edge
path within bounded microscopic distance of the segment.
The stubs themselves use exact grid edges. Compact disjoint
pieces have positive macroscopic separation. Possible
staircase loops near a joint can be erased within its lift,
in a neighborhood disjoint from other joints and all
nonadjacent pieces. None of the internal port edges is
lost. The paths now cost $O(b)$ sites each. With $b$
comparable to $k^{2/3}$ in this sequence, the straight
inward approach to a two-dimensional square in the private
tail cube still leaves the length below $k$. Traverse the
square from a corner in alternating rows and stop at site
$k$, possible since the square has $\Omega(b^2)$ sites.
Every port is adjacent to an even center and thus has odd
parity. Counting from the first port at index one gives
odd indices at every port. Translation by $b$ or $bL$
preserves parity also for odd $L$. Disjointness modulo the
unit period proves disjointness on each quotient, and the
finite chosen lifts bound all spans uniformly in $k$.
Unused sites can have zero engineered fields and couplings.

Every unused spin still carries its prescribed law and
is included in the perturbation budget.

\section{Nearly equivalent sites of an exchange chain}\label{sec:spin}

We require a path on which all chosen terminals couple almost
equally to \emph{every} spin multiplet. Ground-space
perturbation theory for a spin bus \cite{oh1,oh2} motivates the
calculation. Here it is important that the other occupied
sectors are also usable.

Take $s_i=\boldsymbol\sigma_i/2$ on site $i$, let
$S=\sum_i s_i$ and put
\[
 H_{\rm ex}=\sum_{i=1}^{n-1} j_i\,s_i\cdot s_{i+1},\qquad
                     j_i=j_{n-i}>0.
\]
Take $\hbar=1$, so the spin Casimir on a spin-$J$
space is $J(J+1)$. Call a spectrum simple when each energy space is a single spin
multiplet. At odd $n$ each spin $J$ is half-integral and
positive. On an energy projection $P_\lambda$ of a simple
spectrum there are real coefficients
\begin{equation}\label{eq:port}
          P_\lambda s_i P_\lambda
                     =c_{\lambda i} S P_\lambda .
\end{equation}
Indeed the vector representation occurs exactly once in
$J\otimes J^*$ by the spin addition rule.
For specificity, the rule here follows by decomposing a unitary
spin representation into irreducibles by highest weights.
On a highest vector of weight $J$ the successive lowering
steps have squared factors $(J+m)(J-m+1)$ at weight $m$,
from $[S_+,S_-]=2S_z$. Thus the weights run once from $J$
to $-J$ and subtraction of the generated invariant space
allows the argument to repeat. Multiplying two such weight
lists and subtracting the longest remaining list gives
precisely the spins $|J_1-J_2|,\ldots,J_1+J_2$ once.
Applying this to the operators on a multiplet gives the
asserted multiplicity. The compressed vector is a real multiple
of the spin by covariance and Hermiticity. Equivalently the
coefficient is the expectation of $Z_i$ in the weight-$1/2$
state of the multiplet. Reflection commutes with rotations
and the Hamiltonian. It has definite sign on the multiplet,
hence $c_{\lambda i}=c_{\lambda,n+1-i}$.

\begin{lemma}[Port equivalence]\label{lem:path}
If $n=2^r-1$, $r\ge1$, then for every $\eta>0$ there are
positive mirror couplings with simple spectrum and
\[
           |c_{\lambda i}-c_{\lambda l}|<\eta
 \quad\text{for every multiplet and every pair of odd sites }i,l .
\]
\end{lemma}

\subsection{Generic simplicity}
First we show simplicity is generic among mirror couplings for
every odd $n$. For all odd $n\ge5$ we will also obtain
$c_{\lambda1}\ne0$ and $T_\lambda\ne0$ for all $\lambda$,
where with $d=s_1-s_n$ we define
\begin{align*}
 w_{\lambda\gamma}
    &=\frac{\sum_{a=1}^3\Tr(P_\lambda d^a P_\gamma d^a)}
                  {2J_\lambda+1},\\
 T_\lambda
    &=\sum_{\gamma\ne\lambda}
       \frac{J_\lambda(J_\lambda+1)+2-J_\gamma(J_\gamma+1)}
             {(E_\lambda-E_\gamma)^2}\, w_{\lambda\gamma}.
\end{align*}

It suffices to exhibit a witness for each condition at each
size, with different witnesses allowed. Simplicity is a
nonzero discriminant test in the $S_z=1/2$ sector, containing
one vector per multiplet. At simple spectrum the full
projections are given by Lagrange interpolation in $H_{\rm ex}$.
Their traces and their normalized traces against the spin
Casimir give $2J_\lambda+1$ and $J_\lambda(J_\lambda+1)$.
Thus the products over $\lambda$ of the end coefficients,
and of the $T_\lambda$, are symmetric rational functions of
the distinct eigenvalues with coefficients rational in the
couplings. Clearing denominators gives the desired genericity,
since a nonzero polynomial has no open set of zeros.

\boldhead{Extension by two spins}
Start with a simple odd chain with every end coefficient
nonzero. Add two outside spins $L',R'$ with equal end
couplings $\epsilon>0$. Fix a core multiplet of spin $J$ and
end coefficient $c$. At first order the perturbation there is
\[
                c S\cdot(s_{L'}+s_{R'}).
\]
The outer singlet keeps total spin $J$ with shift zero. The
outer triplet gives total spins $K=J+1,J,J-1$ with respective
shifts $cJ,-c,-c(J+1)$, omitting the last if $J=1/2$.
The shifts are distinct. To justify the small-parameter
expansions one may restrict to $S_z=1/2$ of the enlarged
chain. The separated cluster projection is analytic near
zero by the resolvent formula. Identify its range analytically
with the unperturbed one by projecting a basis and
orthonormalizing it. After subtracting the old energy and
dividing by $\epsilon$ the limiting matrix has simple
spectrum. Its individual projections are therefore analytic as
well. In particular the extension has simple spectrum for
small enough $\epsilon$.

In a triplet branch the new end coefficient at zero is
\begin{equation}\label{eq:spinfrac}
                  \frac{K(K+1)+2-J(J+1)}{4K(K+1)} .
\end{equation}
Dot the sum of the outer spins with the full spin and use
reflection. This expression is nonzero for every allowed pair.
For the singlet branch the new end coefficient is
\begin{equation}\label{eq:spinsing}
       \frac{\epsilon^2 T_\lambda}{16J(J+1)}+O(\epsilon^3).
\end{equation}
In fact replace one end by half the sum of the ends using
reflection. This sum annihilates the singlet on both sides,
so only first-order triplet amplitudes are needed. The
coupling taking the singlet to the triplet is
$\tfrac12(s_{L'}-s_{R'})\cdot d$. There is no correction
inside the same core multiplet because the opposite outer
reflection parity forbids it. In a different core multiplet
$\gamma$ the first-order vector is the projected coupling
divided by $E_\lambda-E_\gamma$. The three vectors
$(s_{L'}^a-s_{R'}^a)\ket{\text{singlet}}$ are orthonormal,
so the squared norm of this coefficient averaged over the
initial spin weights is
$w_{\lambda\gamma}/(4(E_\lambda-E_\gamma)^2)$. Each image
still has total spin $J$. Different core projections commute
with the outer spin and are orthogonal. Applying
\eqref{eq:spinfrac} with core $J_\gamma$ and total $J$
proves \eqref{eq:spinsing}.

For the new $T$'s, the $\epsilon^{-2}$ coefficient comes only
from branches with the same old core. The new end difference
$s_{L'}-s_{R'}$ switches singlet and triplet. Each triplet
branch has a nonzero weight to the singlet branch and the
angular numerator is nonzero by \eqref{eq:spinfrac}. From
the singlet the weights to triplet $K$ are
$(2K+1)/(2J+1)$, since the three components on the outer
singlet give an orthonormal basis of the triplet. Up to
a nonzero common factor the sum with angular numerators and
inverse squared shifts is
\[
   -\frac{2J+3}{J}+(2J+1)+\frac{2J-1}{J+1}
            =(2J+1)\left(1-\frac3{J(J+1)}\right).
\]
It cannot vanish for half-integral $J$, including $1/2$.
Thus the new $T$'s are nonzero for small positive $\epsilon$
even without the old $T$ condition.

\boldhead{An analytic starting chain}
At length three take both couplings equal to one. Write
$h=s_2$ (locally in this calculation), $U=s_1+s_3$ and $d=s_1-s_3$, so that
$H_{\rm ex}=h\cdot U$. For the singlet of the two ends
the energy is zero, the total spin is $1/2$ and the end
coefficient vanishes. For their triplet, the branches of
total spin $1/2,3/2$ have respective energies $-1,1/2$
and nonzero end coefficients by \eqref{eq:spinfrac}.
All three $T$'s are nonzero. Indeed $d$ interchanges the
singlet and triplet of the ends. From the singlet the weights
are $1,2$ to the two triplet branches, respectively, and the
reverse weights are both one. To see this directly, the three components of
$d$ take a normalized singlet to an orthonormal triplet basis.
Tracing over the spectator spin gives weights equal to the
respective dimensions divided by two. The reverse weights
follow by interchanging the projections in the trace. Hence $T$ is $-6$ on the
singlet branch and $2,20$ on the other two.

Add two new ends with common coupling $\epsilon$ and write
$U'=s_{L'}+s_{R'}$, $d'=s_{L'}-s_{R'}$. The preceding
extension argument treats both nonzero-energy clusters
separately. For the zero-energy cluster the perturbation
$V=(U'\cdot U+d'\cdot d)/2$ acts on the old singlet of the
ends through $d'\cdot d/2$ alone. Its first-order compression
vanishes. The reduced resolvent at zero on the old triplet
is $R=-I-2h\cdot U$, by its two energies. If $P$ projects
onto the old singlet of the ends with all other spins free,
the second-order matrix on its range is
\[
             P V R V P
          = \tfrac14\bigl(-(d')^2-2 h\cdot U'\bigr)P .
\]
Indeed, for that old singlet $\ket{o}$, the orthonormal
triplet basis $\ket{a}=d^a\ket{o}$ obeys
$\bra a U^c\ket b=-i\varepsilon_{abc}$, with
$\varepsilon_{abc}$ the alternating tensor. Contracting
$\bra a R\ket b=-\delta_{ab}I+2i\sum_c\varepsilon_{abc}h^c$
against $(d')^a(d')^b/4$ gives the formula by
$[(d')^a,(d')^b]=i\sum_c\varepsilon_{abc}(U')^c$.

In this cluster the limiting new outer singlet and the
new outer triplets of total spin $1/2,3/2$ have respective
second-order shifts $-3/4,1/4,-1/2$. They are distinct.
The same analytic cluster argument applies upon division
by $\epsilon^2$. To see the second-order coefficient,
the first correction outside $P$ is $RVP$ by the
eigenvalue equation, and projecting back gives $PVRVP$.
In particular \eqref{eq:spinfrac} still gives the limiting
triplet end coefficients. The derivation of
\eqref{eq:spinsing} still applies because opposite reflection
parities exclude mixing in the old core between the new
outer singlet and triplet. Thus the new singlet branch has
end coefficient $-\epsilon^2/2+O(\epsilon^3)$.

For the same three branches the coefficients of
$\epsilon^{-4}$ in the new $T$'s are respectively
\[
       \frac{2}{1^2}-\frac{2}{(1/4)^2}=-30,\qquad
       \frac{2}{1^2}=2,\qquad \frac{5}{(1/4)^2}=80 .
\]
Here $d'$ gives the same limiting transition weights as
$d$ above. Other core energies stay separated. Thus at
length five all three conditions hold simultaneously for
sufficiently small positive $\epsilon$. Repeated weak
extension proves them at every larger odd length.
Length one is already simple.

\subsection{Proof of Lemma~\ref{lem:path}}
Use induction starting with one spin. At length $2n+1$ use
two length-$n$ chains with identical couplings in reflected
order and a decoupled central spin. Perturb arbitrarily
little within mirror symmetry to positive couplings with
simple spectrum. Any limit of a converging subsequence of
normalized eigenvectors of weight $1/2$ lies in a single
energy space of the unperturbed sum of left and right chains.
For a difference of $Z$ operators on odd sites of the left
half, compression to that energy space kills terms between
different left energies. Indeed distinct corresponding
right energies are orthogonal. Within a fixed left energy
\eqref{eq:port} bounds the compressed norm by $n$ times the
left tolerance. The same is true on the right, and reflection
equates each right port with its left mirror exactly.
The central spin is at an even index. Choosing the old
tolerance smaller than $\eta/(2n)$ gives the result by
compactness and the characterization of the coefficients at
weight $1/2$. \hfill$\square$

\section{Rapid recovery of the path populations}\label{sec:mix}

Write $\tau=\tau_1^{\otimes k}$. Use any orthonormal basis of
$k$ spins diagonalizing $\tau$, for example joint eigenvectors
of exchange energy and magnetization. Label these vectors by
$x$, with probability $\pi(x)=\bra x\tau\ket x$. Consider the
classical chain on the labels obtained by resetting each
individual spin at rate one and resolving the basis after
each reset. This is the population process that will arise
from frequency averaging.

\begin{lemma}[Uniform smoothing]\label{lem:smooth}
The kernel $P_t$ of this reversible chain satisfies
\[
        P_t(x,y)\le C_p\pi(y)\qquad
        (t\ge C'_p\log(k+1))
\]
for all $x,y$ uniformly in the basis. In particular, after such
a waiting time the chance of a visit to any set $D$ during the
next interval of length $T$ is at most
$C_p(1+kT)\pi(D)$ from arbitrary initial labels.
\end{lemma}

Dimension-free tensorization of quantum logarithmic Sobolev
inequalities, as in Dong, Gao, Ou, Yao and Zhou (\href{https://arxiv.org/abs/2606.17729v3}{arXiv:2606.17729v3}, Thms.~1.1 and 1.3), is directly
relevant to this estimate. On the diagonal algebra commuting
with $\tau$ the weighted quantum norms reduce to the classical
ones. We provide an elementary argument for the precise
compression needed here.

\begin{proof}
Identify functions with diagonal matrices in the chosen basis.
Before compression the Heisenberg reset generator is
\[
       \sum_i(E_i-I),\qquad
       E_i(F)=I_i\otimes\Tr_i[(\tau_1\otimes I)F]
\]
in the tensor ordering with $i$ first. Both $E_i$ and
pinching to the chosen diagonal are orthogonal projections
for $\langle F,G\rangle=\Tr(\tau F^\dagger G)$.
In particular the classical compression is reversible. Expand
a real diagonal function $F$ using products of a one-site
orthonormal basis $I,F_1,F_2,F_3$ for the corresponding
weighted inner product. For support $S$ and local choices
$\beta$ let $c_{S,\beta}$ be its coefficients. The classical
Dirichlet form is
\[
  \mathcal E(F,F)=\sum_{S,\beta}|S|\,|c_{S,\beta}|^2
                    \ \ge\ \operatorname{Var}_\pi F,
\]
since $I-E_i$ selects precisely terms containing $i$.

For the cutoff $A=F_{\le d}$ to supports of size at most $d$,
\begin{equation}\label{eq:four}
       \Tr\tau(A^\dagger A)^2\le(24/p)^{2d}\|F\|_2^4.
\end{equation}
In the product expansion a term containing a site in exactly
one of its four supports vanishes by centering. Each other
term costs the product of the absolute coefficients times
$p^{-1/2}$ per one-site factor, since
$\op{F_j}\le p^{-1/2}$. Majorize the sum by the fourth moment
of the real polynomial
\[
 Q=\sum_{|S|\le d} a_S\prod_{i\in S}Y_i,\qquad
 a_S=p^{-|S|/2}\sum_\beta|c_{S,\beta}|
\]
in independent variables with values $2,-1$ of probabilities
$1/3,2/3$. Their first four moments are $0,2,2,6$, so all
nonzero terms in this expansion have the required sign and
weight. For real $a,b$,
$\mathbb E(a+bY)^4\le(a^2+8b^2)^2$, using
$8|ab^3|\le4a^2b^2+4b^4$. Condition on all but the last
variable and apply the triangle inequality in $L^2$ to
$a^2+8b^2$. Induction gives
$\|Q\|_4^2\le\sum_S 8^{|S|}a_S^2$. Apply Cauchy--Schwarz
to the at most $3^{|S|}$ coefficients per support to obtain
\eqref{eq:four}. The same bound holds for the diagonal entries
of $A$ since $|\bra x A\ket x|^4\le
\bra x(A^\dagger A)^2\ket x$.

Put $B=2(24/p)^2$, and normalize $\|F\|_2=1$.
For $F^2>B^d$, either the modulus of the diagonal entry of
$F-A$ is at least $|F|/2$, or that of $A$ exceeds $|F|/2$.
The first part costs at most four times the squared weighted
norm of $F-A$, since diagonal pinching is an orthogonal
projection. On the second part $F^2\le 16|\bra x A\ket x|^4/B^d$.
Thus \eqref{eq:four} gives
\[
 \pi[F^2\ind_{\{F^2>B^d\}}]
 \le 4\sum_{|S|>d,\beta}|c_{S,\beta}|^2+16\,2^{-d}.
\]
Since $\log_+ z\le\log(B)\sum_{d\ge0}\ind_{\{z>B^d\}}$,
summing yields
\[
       \pi[F^2\log_+ F^2]\le\log(B)(4\mathcal E(F,F)+32).
\]
Use the value zero at $z=0$ for $\log_+z$.

Set $\operatorname{Ent}_\pi(Z)=
\pi[Z\log Z]-\pi[Z]\log\pi[Z]$.
To estimate $\operatorname{Ent}_\pi(F^2)$ we may assume
$F\ge0$ since absolute value decreases the Markov energy.
With $G=F-\pi[F]$ let $v=\pi[G^2]\le1$. If $v=0$ the
entropy vanishes. Otherwise set
$\phi(t)=t^2\log t^2-t^2+1$. On $[0,2]$,
$\phi(t)\le(t^2-1)^2\le9(t-1)^2$, and
$\pi[(F-1)^2]=2(1-\pi[F])\le2v$.
For $F>2$ we have $1<G\le F\le2G$, giving
$\phi(F)\le4G^2(\log 4+\log_+(G^2/v))$.
Applying the last display to $G/\sqrt v$ and using
$v\le\mathcal E(F,F)$ gives, by homogeneity,
\[
 \operatorname{Ent}_\pi(F^2)\le D_p\mathcal E(F,F),
 \qquad D_p=18+4\log4+144\log B .
\]

For $F>0$ differentiate $\log\|P_sF\|_{r(s)}$ with
$r(s)=1+\exp(4s/D_p)$. Writing $A=P_sF$, multiplication
of this derivative by $r^2\pi[A^r]$ gives
\[
   r'\operatorname{Ent}_\pi(A^r)
          -r^2\mathcal E(A,A^{r-1}).
\]
For each pair of states use
$(a-b)(a^{r-1}-b^{r-1})\ge
4(r-1)(a^{r/2}-b^{r/2})^2/r^2$,
by Cauchy--Schwarz on the interval between $a,b$.
The entropy bound applied to $A^{r/2}$ now makes the
derivative nonpositive. Positivity of the kernel and
continuity yield $\|P_s\|_{2\to r(s)}\le1$.
At $s=(D_p/4)\log(k+1)$, $r(s)=k+2$.
Since $\pi_{\min}\ge p^k$ this implies
$\|P_s\|_{2\to\infty}\le p^{-1}$. Reversibility and
composition give $\|P_{2s}\|_{1\to\infty}\le p^{-2}$.
Apply this to $\ind_{\{y\}}/\pi(y)$ and use the
semigroup property for later times. Thus we may take
$C'_p=D_p/2$ and $C_p=p^{-2}$.

Retain all rate-$k$ Poisson reset attempts, including
self-transitions. The embedded kernel preserves $\pi$, so a
law dominated by $p^{-2}\pi$ remains so after any fixed
number of attempts. Their future times are independent of
the embedded steps. Count the initial point and every
post-attempt visit during the next $T$ to obtain the factor
$1+kT$.
\end{proof}

\section{Implementing a signed square with noisy spins}\label{sec:wires}

We call each $k$-spin path together with its terminal edges a
wire. All wire spins have the prescribed generator with the
same coefficient as every other spin. Cancel their intrinsic
Hamiltonians as in Section~\ref{sec:axis}. Write $a_i$ for the
distinct odd ports assigned to a square \eqref{eq:square},
$S_z=\sum_{a=1}^k Z_a/2$ for the wire magnetization, and
$s=\pm1$ for the sign of the square. Choose $H_{\rm ex}$ by
Lemma~\ref{lem:path}. Set $\Omega_j=d_j\Omega$ with $d_j$
the positive integer color of wire $j$. On this wire the
engineered physical Hamiltonian is
\begin{equation}\label{eq:wire}
    \Theta H_{\rm ex}+s\Omega_j S_z+
        \sqrt{k\Omega_j/\mu}\sum_i X_{a_i}\otimes P_i .
\end{equation}
Every term here is on one spin or on an edge of the grid.
In particular the large first term is just a sum of
nearest-neighbor exchanges. The sum of \eqref{eq:wire} over
wires, with the intrinsic cancellations, completes the
specification of the lab Hamiltonian.

\subsection{Two large fields}\label{sec:wire-fields}
At any fixed $k$ and original architecture, take $\Omega$
large and then $\Theta$ sufficiently large relative to it.
We claim that after small changes of frame, keeping both fast
fields, the Hamiltonian in joint wire label $(\lambda,m)$
has the additional term
\begin{equation}\label{eq:square-exact}
        s\,\frac{2km}{\mu}\left(\sum_i c_{\lambda a_i}P_i\right)^2,
\end{equation}
with an arbitrarily small local remainder. Here $m$ is the
eigenvalue of $S_z$.

Fix $k$, the exchange couplings, and all original coefficients.
Write $H_j$ for the exchange Hamiltonian on wire $j$,
$D_j^{\rm w}=s_jd_j S_{z,j}$ and
\[
  V_j^{\rm raw}=\sqrt{k d_j/\mu}
                  \sum_i X_{a_i}\otimes P_i,\qquad
  V_j=\sum_\lambda P_{\lambda,j}V_j^{\rm raw}P_{\lambda,j}.
\]
In this calculation the index $j$ enumerates wires, and
$s_j$ is their sign. The physical engineered terms on this wire are
$\Theta H_j+\Omega D_j^{\rm w}+\sqrt{\Omega} V_j^{\rm raw}$.
Take $K_j$ anti-Hermitian with zero energy diagonal and
$(K_j)_{\lambda\gamma}=(V_j^{\rm raw})_{\lambda\gamma}/
(E_\lambda-E_\gamma)$ for $\lambda\ne\gamma$.
Its commutator with $H_j$ is $V_j-V_j^{\rm raw}$ and it
commutes with all other $H_l$. Use an ordered bounded-depth
circuit of $\exp(\sqrt{\Omega} K_j/\Theta)$.
At $\Omega\ge1$ and $\Theta\ge\Omega^2$ this gives the same
fields and the transverse terms $\sqrt{\Omega}V_j$, up
to an error per cone bounded by
\[
  K\left(\Theta(\sqrt{\Omega}/\Theta)^2+
        (\Omega+\sqrt{\Omega})\sqrt{\Omega}/\Theta\right)
       \le K'\Omega^{3/2}/\Theta .
\]
Indeed the first derivative on $\Theta H_j$ contains only
the commutator with its own generator. All second derivatives
on $H_j$ and first derivatives on the weaker terms are
bounded on fixed finite cones. Here and below constants
can depend on $k$ and the fixed couplings.

Put $r=\Omega^{-1/2}$. In an exchange multiplet define
$C_{j,\lambda}=\sum_i c_{\lambda a_i}P_i$. There
\[
  V_j=\sqrt{k d_j/\mu}(S_{+,j}+S_{-,j})\otimes C_{j,\lambda},
 \qquad
  A_j=s_j\sqrt{k/(\mu d_j)}
                (S_{+,j}-S_{-,j})\otimes C_{j,\lambda}.
\]
Use the direct sums over $\lambda$ in these formulas.
The generators $A_j$ commute with every exchange Hamiltonian.
With $D^{\rm w}=\sum_jD_j^{\rm w}$ one has
$[A_j,D^{\rm w}]=-V_j$. Apply $\exp(rA_j)$ in layer
order, writing $j<l$ if $j$ acts first and breaking ties
arbitrarily among disjoint gates. On
$r^{-2}D^{\rm w}+r^{-1}\sum_j V_j$ the order $r^{-1}$
terms cancel. The order-one coefficient is exactly
\[
 \sum_{j,l}[A_j,V_l]
 -\tfrac12\sum_j[A_j,V_j]
 -\sum_{j<l}[A_l,V_j]
 =
 \tfrac12\sum_j[A_j,V_j]+\sum_{j<l}[A_j,V_l].
\]
These equalities involve local sums on finite tori.
The self term is
$2s_j k S_{z,j}\otimes C_{j,\lambda}^2/\mu$ since
$[S_+-S_-,S_++S_-]=4S_z$. This proves
\eqref{eq:square-exact}, including the sign and scale.
The Taylor tail per cone is $O(r^{-2}r^3+r^{-1}r^2)=O(r)$.

A nonzero mixed term $B_{jl}=[A_j,V_l]$ requires a shared
terminal and preserves both exchange labels. Every nonzero
matrix element changes both magnetizations by one in
absolute value. Its gap under $D_j^{\rm w}+D_l^{\rm w}$ is
$\pm s_j d_j\pm s_l d_l$ and has magnitude at least one.
With $u,v$ denoting distinct eigenvalues of this two-wire
longitudinal field, set
$(M_{jl})_{uv}=(B_{jl})_{uv}/(u-v)$, with vanishing diagonal.
This anti-Hermitian operator commutes with all exchange
terms, and $[M_{jl},D^{\rm w}]=-B_{jl}$.
Layer $\exp(r^2 M_{jl})$ by a coloring of their bounded
intersection graph. Their first commutators cancel the
mixed terms, with additional error $O(r^2)$ per cone.
The previously obtained errors persist with bounded support
and unchanged individual norms. No higher-order resonance
requires division by a gap.

The three families of gates have distances to identity
$O(\sqrt{\Omega}/\Theta)$, $O(r)$ and $O(r^2)$.
Using the original-rotation cone bounds also on the final
supports, the resulting path implementation cost per site
per date is at most
\[
    K_{\rm path}
       \left(\Omega^{-1/2}+\Omega^{3/2}/\Theta\right),
      \qquad \Theta\ge\Omega^2,\quad \Omega\ge1 .
\]
This includes the change in the native dissipators and
the ordered differences at both endpoints, with the full
weight $\exp(|Y|)$ of Section~\ref{sec:combine}. The constant can be
very large but is fixed before either fast field.
The norm of the largest field never multiplies the gate
error on a native dissipator. The Hamiltonian estimates
already handled the large fields. In the comparison of
external terms conjugate each whole map exactly by the
ordered circuit. Its diamond norm is unchanged, and
the two circuit cone bounds apply to its support and
reverse incidence even for widely separated input sites.
This uses no estimate on the speed of the shared environment.

\subsection{Free wire propagation}\label{sec:wire-average}
Denote by $G_j$ the free generator of the two fields in
\eqref{eq:wire} and the bare traceless-jump dissipators on
wire $j$. Its comparison $\bar G_j$ keeps the fields and
uses the joint frequency average of these dissipators with
respect to $H_{\rm ex},S_z$. For fixed $k$,
\[
 \delta_w=\sup_{j,\,0\le v\le T}
          \dn{e^{v G_j}-e^{v\bar G_j}}
\]
can be made arbitrarily small in the same order of choices.
The fields commute. The same primitive estimate as in
Lemma~\ref{lem:gapcost} applies to the interaction-frame
dissipator.

For wire $j$, write $\nu=(\xi,\zeta)$ for the exchange and
magnetization frequency differences of two jump components.
Then $\phi_\nu'=\Theta\xi+\Omega s_jd_j\zeta$.
These pairs form a finite set. If $\xi=0$ and $\zeta\ne0$,
the magnitude is at least $\Omega$ since $\zeta$ is integral.
For $\xi\ne0$ take $\Omega$ large enough at fixed $k$ that
$\Omega|\xi|\ge 2d_j|\zeta|$ for every such pair.
With $\Theta\ge\Omega^2$ the magnitude is at least
$\Theta|\xi|/2$. Each primitive is bounded by twice the
inverse magnitude, so $\delta_w\le K_w/\Omega$ uniformly
on all free gaps of a date. The only surviving pairs agree
in both frequencies, even when individual frequencies
have degeneracy.

One may first average under $S_z$ and use the reset operators
$K_{a,r\ell}=\sqrt{p_r}(\ketbra r\ell)_a$ of
\eqref{eq:reset}, where the subscript $a$ denotes the
single spin on which the matrix acts. Write
$e(x)=(E_\lambda,m)$ for the joint eigenvalue of label
$x=(\lambda,m)$ and $\Pi_x$ for its rank-one projection.
The refined operator at frequency pair $\xi$ is
\[
 J_{a,r\ell,\xi}
 =\sum_{e(y)-e(x)=\xi}\Pi_y K_{a,r\ell}\Pi_x .
\]
Each $K_{a,r\ell}$ already has a definite magnetization
frequency. The exchange average keeps precisely the terms
with matching remaining frequencies in both parts of the
dissipator. Retain $a,r,\ell,\xi$ in the record. Since the
joint spaces are lines with distinct pairs, $J$ is a weighted
partial injection on labels, even at repeated transition
frequencies. For each site $a$,
\[
 \sum_{r,\ell,\xi}J_{a,r\ell,\xi}^{\dagger}J_{a,r\ell,\xi}
 =\sum_x\Pi_x\Big(\sum_{r,\ell}K_{a,r\ell}^{\dagger}
                      K_{a,r\ell}\Big)\Pi_x=I .
\]
The transition weight from $x$ to $y$ at this site is
$\sum_{r,\ell}|\bra y K_{a,r\ell}\ket x|^2$, the compressed
reset kernel of Lemma~\ref{lem:smooth}. In particular the
wire clock has rate $k$, including resets leaving the label
unchanged. A final label and the retained record determine at
most one label path, separately on each side, as in
Section~\ref{sec:injection}. No input measurement is required.
The joint probability calculation below also allows controls
diagonal in the monitored labels with overlapping terminal
supports.

\subsection{Switching on from a maximally mixed wire}\label{sec:wirezero}

A product of unbiased spins suffices even though the argument
for the stationary wire divides by a polarization. In this subsection
$u$ denotes elapsed time in single-spin reset units. Set
\[
 \mu(u)=\mu(1-e^{-u}),\qquad f(u)=1-e^{-u},\qquad
 \sigma=k^{-3/8}.
\]
We implement all engineered one-site terms on the old device by
the same paths as for signed squares. Indeed,
$(I+A)^2/2$ differs from $A$ by a scalar for any traceless
Hermitian one-qubit matrix $A$, with the identity summand giving
just a field on a port. Cancellation of the intrinsic one-site
Hamiltonians is left static and direct. We will produce the same
factor $f(u)$ on every engineered old Hamiltonian coefficient,
using only static microscopic terms.

\begin{lemma}[Start of a wire]\label{lem:wirezero}
From $2^{-k}I$, on an uninterrupted initial window of length
$C\log(k+1)+2T$, the free population process satisfies
\begin{equation}\label{eq:wireinitial}
  |2m/k-\mu(u)|\le \sigma,\qquad
  \max_{a\ {\rm odd}}|2m c_{\lambda,a}-\mu(u)|\le 2\sigma
\end{equation}
throughout the window except on an event of probability at most
$\exp(-c k^{1/4})$ for large $k$. For any fixed $C>0$ take the port tolerance
at most $\sigma/(2k)$. On labels satisfying
\eqref{eq:wireinitial}, the effective interaction of a wire of
sign $s$ differs from $s f(u)(\sum_i P_i)^2$ by an operator with
norm at most
\[
 C_\mu\left(\sum_i\|P_i\|\right)^2
  \left(\sigma+k\sigma^2
       {\bf1}_{\{u\le C'_\mu\sigma\}}\right).
\]
The bound has integral $O_{\mu,T,P}(k^{-1/8})$ over any one date.
\end{lemma}

\begin{proof}
Write $O$ for the odd sites. For $B=O$ or the whole wire put
$N=|B|\ge k/2$, $A_B=N^{-1}\sum_{a\in B}Z_a$ and
$g_B(x)=\bra x A_B\ket x$. These two tests are the expected
odd-site mean and $2m/k$, respectively. For every odd $a$,
\[
 |2m c_{\lambda,a}-g_O(x)|
 \le 2|m|\max_{b\in O}|c_{\lambda,a}-c_{\lambda,b}|
 \le \sigma/2 .
\]

The free population law at $u$ is the diagonal of
$R_u=((I+\mu(u)Z)/2)^{\otimes k}$. Indeed this solves the
ordinary reset equation, and both $R_u$ and its derivative
are scalar on each magnetization space. Pinching the equation
in the wire basis therefore gives the compressed equation
with the prescribed initial condition. The expected number
of jumps into a set $D(u)$ in $du$ is
\[
  k\,du\sum_{x\in D(u)}\bra x\bar R_u\ket x,\qquad
  \bar R_u=\frac1k\sum_a R_u^{(a)}=R_u+\frac1k R'_u ,
\]
where $R_u^{(a)}$ replaces spin $a$ by $\tau_1$. This
intensity uses the sum over all sites. A single prescribed
replacement need not be diagonal in the wire basis.

For $S=R_u$ or $\bar R_u$ and real $\theta$, scalar Jensen
in each basis vector gives
\begin{align*}
 \sum_x\bra x S\ket x e^{\theta(g_B(x)-\mu(u))}
 &\le \Tr S e^{\theta(A_B-\mu(u)I)}\\
 &\le \exp\left(\frac{|\theta|}N+\frac{\theta^2}{2N}\right).
\end{align*}
The first inequality uses diagonality of $S$. For the second
one, expand $S$ as a mixture of products. One replacement
shifts the test mean by at most $1/N$. For a centered spin
outcome the log moment generating function has second
derivative at most one, since this is the variance of a
tilted law on two values at distance two. Independence within
each product gives the bound. Since $1/N\le\sigma/12$ for
large $k$, use $\theta=\pm N\sigma/4$ to bound the
two-sided tail beyond $\sigma/3$ by $2e^{-k^{1/4}/64}$.

For $H=C\log(k+1)+2T$ use a deterministic mesh on $[0,H]$
of spacing at most $\sigma/4$ with at most $2+4H/\sigma$
points. Test both means there and at every postjump value.
By the intensity formula and the union bound the total
failure probability is at most
\[
    4(2+4H/\sigma+kH)e^{-k^{1/4}/64}.
\]
From the last mesh point or jump onward the label stays
fixed until the next one, and $|\mu'|\le1$. Hence the
errors of the two means stay within $\sigma/3+\sigma/4$,
also for left limits. The odd-port bound now implies
\eqref{eq:wireinitial}. For sufficiently large $k$ the
displayed probability is at most $e^{-k^{1/4}/128}$.

Set $r=2m/k$, $x_a=2m c_{\lambda,a}$ and
$M=\sum_i\|P_i\|$. For every ordered pair of ports,
\[
 2km c_{\lambda,a}c_{\lambda,b}
 =\frac{x_a x_b}{r}
 =x_a+x_b-r+\frac{(x_a-r)(x_b-r)}{r}.
\]
On the specified labels the linear part differs from $\mu(u)$
by at most $5\sigma$ and the last term has modulus at most
$9\sigma^2/|r|$. Odd $k$ gives $|r|\ge1/k$. If
$4\sigma/\mu\le1$ then for $u\ge4\sigma/\mu$ we have
$\mu(u)\ge 2\sigma$ and $|r|\ge\sigma$. Thus the norm error
is at most
\[
 \frac{M^2}{\mu}
 \left(14\sigma+9k\sigma^2\ind_{\{u\le4\sigma/\mu\}}\right).
\]
Integrating twice this bound on any date gives at most
$(2M^2/\mu)(14T\sigma+36k\sigma^3/\mu)=O_{\mu,T,P}(k^{-1/8})$.
On every label $|x_a|\le1$ by \eqref{eq:port}, so even the
unrestricted norm error is at most $(1+k/\mu)M^2$.
\end{proof}

\subsection{A test usable after arbitrary past damage}
Use a whole number $W_w$ of dates with
$W_wT=C_{p,T}\log(k+1)+O(T)$, long enough for
Lemma~\ref{lem:smooth} and
$\mu e^{-W_w T}\le\sigma/4$. A wire is \emph{available}
on a date when the averaged choice outside a difference
of Section~\ref{sec:combine} is used and no
insertion changing its population sectors is allowed.
A bad-wire observation tests for failure of
\eqref{eq:wireinitial} at any time of the date, including
the incoming label. It requires availability in this date
and over the preceding $W_w$ dates, clipped at initialization.
Make separate tests on the ket and the bra.

\begin{lemma}[Wire flags]\label{lem:joint-wires}
On a positive comparison using the indicated free population
laws, the joint probability of $d$ distinct specified
bad-wire observations on one side is at most
\[
              \exp\{-c k^{1/4}d/(W_w+2)\}.
\]
Here and below the statement about one side means the
probability bound for the corresponding positive trajectory
in a dilation.
\end{lemma}

\begin{proof}
We estimate the unnormalized probability of the specified
events together with any other required successes. Normalizing
on a success which filters the wire labels can bias their law.

For a single classical wire whose window is clipped at
initialization, Lemma~\ref{lem:wirezero} gives the required
bound. One may take
$W_w=\lceil C\log(k+1)/T\rceil$ with
$C\ge\max\{3,C'_p\}$ from Lemma~\ref{lem:smooth}.
For a full window, throughout the tested date
$|\mu(u)-\mu|\le\sigma/4$. Define a fixed set $D$ by the
condition that either the total mean or the expected odd-site
mean deviates from $\mu$ by more than $\sigma/2$.
Outside $D$ the two errors in \eqref{eq:wireinitial} are at
most $3\sigma/4$ and $5\sigma/4$, using the odd-port bound.
Under $\tau$ the same exponential moment argument with no
replacement gives $\pi(D)\le4e^{-k^{1/4}/16}$.
Lemma~\ref{lem:smooth} bounds the probability of a visit on
this date, from any incoming label at the start of the
lookback, by
$4p^{-2}(1+kT)e^{-k^{1/4}/16}$. For all sufficiently large
$k$ the single-wire bounds in both cases are at most
$q=\exp(-k^{1/4}/128)$.

Keep a largest residue class of end dates modulo $W_w+2$.
At one retained end date let $B$ be the distinct tested wires.
The corresponding window has common length $\ell$ including
the lookback and the possibly short last date. Write $x$
for a tuple of incoming labels on $B$ and $\Pi_x$ for its
projection tensored with identity on everything else.
Let $b_j(x_j)$ be the free probability of the required
bad-wire event on $j$ on the final date alone, with the given
absolute times and input label. We claim that the effect of
the success operation $\mathcal T_B$ on this side obeys
\[
   \mathcal T_B^*(I)\ \le\
         \sum_x \Pi_x\prod_{j\in B} b_j(x_j).
\]
Other systems here may include a shared bath, earlier
records and any reference.

To prove the claim, fix just the jump times and refined
jump labels on $B$. Keep all other records as fresh
orthogonal outputs, with their full sum or integral in the
squared norm. Between these specified jumps the omitted
jump terms leave a scalar loss $-k|B|\id$ in the density
generator, since the effects on each retained site sum to
identity. After factoring out $e^{-k|B|\ell/2}$ on amplitudes,
the other physical evolution dilates to isometries preserving
the tuple of labels. All additional accepted operations are
contractions preserving the tuple, including any diagonal
date masks. This argument uses the stack of the other
outcomes and does not bound each individual jump density
by one.

On input sector $x$ each specified jump contributes its
matrix entry on the uniquely determined label path, or
zero. The output sectors for distinct $x$ are orthogonal
by partial injectivity, for this fixed retained record.
Thus its success effect is bounded on each $\Pi_x$ by
$e^{-k|B|\ell}$ times the product of squared moduli of
the specified entries and the indicators of the retained
events. The other masks can only decrease this bound.
Sum and integrate over the specified records. Interleavings
partition the product of the single-wire ordered time
simplices up to null sets. The resulting classical weights
factor over $j\in B$, proving the claim. Equivalently,
one can do the argument first for finitely many jumps,
then use monotone convergence of the positive sums.

On every full window the right side is bounded by
$q^{|B|}I$. Work backwards, passing each scalar bound through
the intervening trace-nonincreasing operations. This allows
arbitrary coherent damage and re-entry between windows.
There is at most one clipped window and it is first. In
that case evaluate its diagonal bound against the initial
product marginal on its wires, giving the same factor
$q^{|B|}$ by the initialized estimate. Initial endpoint
operations touching these wires are excluded. Finally
at least $d/(W_w+2)$ tests were retained. This proves
the assertion without any equality constraint between
the two sides of a matrix element.
\end{proof}

Use \emph{usable} on an individual date to mean that the wire
is available there and both sides stay within the tolerances
throughout that date. This requires no preceding availability.
If a wire is unusable then there is either a bad-wire
observation or unavailability on this date or within its
preceding lookback. A single-sided test would be insufficient
for discarding the exceptional Hamiltonian in a matrix element
between two different sectors.

\section{Composing the two finite-time comparisons}\label{sec:combine}

We must compare the physical device with the processes used for
the estimates. In particular, the comparisons on different
blocks sharing data cannot be multiplied as if the blocks
evolved separately. We use differences of the entire
chronological product with one binary choice per register
and date.

\subsection{Decomposition in a fixed frame}
Apply the wire rotations first, then the original rotations
of Lemma~\ref{lem:rot} on the original spins alone. At the two
endpoints this is a change of frame, with the inverse at the
other end. For each path subtract its prescribed
$s f(u)(\sum P_i)^2$ from \eqref{eq:square-exact}, before the
original rotations. Split this difference by the wire label
test \eqref{eq:wireinitial} and conjugate on the original spins.
Call the result $C_j(u)+Q_j(u)$, with $C_j$ the part on good
wire labels and $Q_j$ the part on the exceptional ones.
Both are Hermitian and diagonal in the wire labels. Both have
the same declared original site set $R_j$, the union of
the original rotation cones of all the terminals.
This list of supports, their spans in coarse cells and their
incidence are fixed before $k$. On any one date
\begin{equation}\label{eq:cintegral}
 \int 2\op{C_j(u)}\,du \le C_{\rm orig} k^{-1/8}
\end{equation}
by Lemma~\ref{lem:wirezero}, where the constant can depend on
all the original coefficients. The exceptional norm is only
required to be finite at fixed $k$, independently of
$\Omega,\Theta$.

The exact generator in this frame has the following form.
We use $\mathfrak h(A)=-i[A,\cdot]$ to make the Hamiltonian
terms explicit.
\begin{align}
 \LL'={}&\B_E+\sum_i F_i+\sum_j G_j+\LL_{\rm idle}
             +\mathfrak h(f H_{\rm ref})\nonumber\\
        &+\sum_j\mathfrak h(Q_j)+
            B_{\rm data}+E_{\rm orig}+\sum_j\mathfrak h(C_j)
                            +E_{\rm path}+\V'. \label{eq:framed}
\end{align}
The sums $F_i,G_j$ are the unaveraged free generators.
$\LL_{\rm idle}$ is the law on unused spins. The last five
terms in the second line will be expanded in Duhamel lists,
with the following conventions.

\begin{enumerate}
\item $B_{\rm data}$ is the sum of the unrotated native data
generators, one per site. Each occurrence places a unit at
its data spin.
\item $E_{\rm orig}$ comprises the remainders confined to
original sites, including the change of the original native
generators under the original rotations. Each occurrence places
a unit at every declared original site. The same class includes
$\mathfrak h(C_j)$, with a unit only at each site of $R_j$.
Although it acts on wire $j$ as well, it preserves its labels.
\item $E_{\rm path}$ comprises the remaining implementation
errors including rotated dissipators. It places a unit at each
declared microscopic site touched, using the full final support.
\item $\V'$ contains each external $\V_Y$ conjugated intact.
It places units at all sites of an enlarged support $Y'$,
including $Y$, obtained by the two circuits. The diamond
norm is unchanged. For a fixed finite $J_*$ each single site
has at most $J_*$ sites in its enlarged support, and each
site occurs in at most $J_*$ such one-site enlargements.
For many sites take their union. There is no restriction on
how far apart the different sites of $Y$ are.
\end{enumerate}
The sets give upper bounds on supports and are chosen once,
even if a tensor factor could be omitted at special times.
An incident sum charges a term once per declared site.
We use four classes of units. Additional units in the last
class used for estimates below can only increase its counts.
At either endpoint expand each gate channel into identity and
its difference from identity, in order. The latter counts as
an original or path implementation insertion, respectively,
at the first or last date. Old-only differences need not be
conjugated through the path gates. We simply expand the ordered
product at each endpoint. The experiment with $t=0$ is exact.

\boldhead{Smallness conventions}
For the two implementation classes use the sum at each site
of the norms of its incident terms integrated over one date
and of all incident endpoint differences occurring on that
date (summing both endpoints when $\rho t\le T$ in the fixed-law construction), with weight
$e^{|Y|}$ for their declared unit sets $Y$. Use $2\op{C_j}$
as the norm cost for the conditional commutator.
The original class can be made arbitrarily small, first for
its original errors at fixed block architecture, then for
its conditional terms by \eqref{eq:cintegral} at fixed original
coefficients and large $k$. The path class can be made
arbitrarily small after fixing $k$. Even a bound on an
integral of an incident sum is sufficient here.

\subsection{Exact expansion}\label{sec:expand}
At fixed lists of these insertions on a date, first consider
each wire untouched by a path implementation or external
insertion. For it replace the choice of free generator by
\[
       [G_j]=[\bar G_j]+\big([G_j]-[\bar G_j]\big).
\]
Brackets refer to evaluations in the \emph{whole} product
on this date, with the indicated free generator between
contacts. For example the expansion with two second choices
has four terms with alternating signs. It is an identity by
multilinearity of summation over the binary evaluations.
Call the second choice a wire difference and flag it on
that wire and date. An untouched wire in the first choice
is available. Keep its records and resolve the sectors on
both sides as in Section~\ref{sec:injection}. Determine its
usability on this date. A failed label tolerance alone does
not make a wire unavailable. The conditional insertions are
diagonal on it. All other allowed terms preserve its labels
between wire jumps.

Now take a block $i$ free from any unit insertion on its own
spins, with all incident wires usable. A wire is incident
when $R_j$ meets these spins. Make the same difference choice
\[
             [F_i]=[\bar F_i]+\big([F_i]-[\bar F_i]\big).
\]
Call the second choice a block difference and flag it.
The first gives an available block and its records and sector
histories. Blocks failing the prerequisites keep $F_i$ and are
unavailable. In the no-vote test also require no genuine
insertion on $D_j$ and usability of every wire whose declared
original set meets $D_j$. The split on a block cannot change
the already specified wire record and label rules, since
it acts on original sites alone. On usable wires the $Q_j$
terms vanish on both histories. This proves that the record
preservation assumptions of Section~\ref{sec:injection}
are valid for each available block.

We have four flag classes, the ordinary observations of
Section~\ref{sec:events}, block differences, bad-wire
observations and wire differences. In each class keep one
binary flag per coarse cell and date if any of its elementary
flags there occurs. Assign a path to its anchoring cell and a
block to its label's cell. There are at most $N_o,N_b,2N_w,N_w$
elementary choices per location, respectively. Here $N_o$
is absolute, $N_b=12\sum_l M_l$ and $N_w$ is the number of
wires per coarse cell. Both $N_b$ and $N_w$ are fixed before
choosing $k$.

\boldhead{The identity to which the geometry applies}
The resulting expansion, with its true insertion lists, differences,
jumps, and two sector histories, is the one used to classify
ket errors. In particular a difference does not become available
in its negative evaluation. A block dormant for lack of usable
wires has no undeclared averaged records. Wires are tested first
in this definition, on both sides, even for a ket error.
In Section~\ref{sec:joint} we resum only to estimate maps specified
by observations on this expansion. The comparison lists used
for those estimates need not themselves have a geometric
interpretation.

All equalities are at finite volume and finite time. One can
also expand every remaining Hamiltonian contact and every
jump in time order, inserting basis resolutions on all
monitored registers. The resulting series are absolutely
convergent by the exponential bound on finite chronological
lists. The number of choices of a difference on a register
and date is bounded independently of the number of jumps.
The same justification applies with any fixed bounded complex
multipliers on the true insertions. We can therefore rearrange
the expansions freely. Their absolute bounds at fixed volume
are used only for these identities. The uniform estimates
below require resumming the unobserved terms.

\section{The cost of specified faults}\label{sec:joint}

This section proves the joint estimate that replaces any
assumption of independent physical errors. In each unit class
use a separate grid of space-time tiles of dyadic side $d$ in
the four coarse coordinates and the date index, aligned at zero
and clipped at the ends. Use a variable $z_Q$ for each tile.
The contribution of one insertion to the ordinary counts is
encoded by the monomial $m$ with one factor per unit, with
repetition. Take $z_Q=1$ off the chosen tile set of the class.

\subsection{Generating maps and the arity discount}\label{sec:discount}
For each of the first three classes multiply an insertion
by its monomial, and on selected tiles take $|z_Q|=e$.
For the external class put $\beta=a/J_*$ and take
$|z_Q|=e^{\beta/2}$. Take one polynomial for each occurrence at its actual time,
with $m=1$ when no site is marked. Before forming the lists replace the
external term $\V'_Y$ of norm $v=\dn{\V_Y}$ by
\begin{equation}\label{eq:mark}
         (2m-m^2)\V'_Y+2v(m-1)\id .
\end{equation}
At all variables one this is the original generator term.
In its power series a genuine external insertion now has
either its ordinary counts or twice those counts. Scalar
insertions can add ordinary counts or none. These have no
physical effect and are ignored in every test, ban and
difference choice. They are retained even for a forbidden
external label. These coefficients need not be positive.
Write $G_{\bf H}(z)$ for the resulting map with all specified
binary flags in the four sets $\mathbf H=(H_o,H_b,H_p,H_w)$
present and all other flags unrestricted. Include encoding
and readout. Use $P_D,P_I,P_N,P_V$ for the selected tiles
of the data, original, path and external classes.

\begin{lemma}[Joint estimate]\label{lem:joint}
With parameters chosen in the order below,
\begin{equation}\label{eq:main-joint}
 \dn{G_{\bf H}(z)}
 \le\exp\left[-\sum_{r=o,b,p,w} A_r |H_r|
                +\sum_{r=D,I,N,V}\lambda_r d_r^5|P_r|\right].
\end{equation}
Here each $\lambda_r d_r^5$ can be made at most one.
The following order of choices is allowed.

\begin{enumerate}
\item Specify $A_o,d_D$ arbitrarily large. Choose $T$ small
and $h$ large. This fixes the block architecture, lookback
$W$ and terminal lists, including coarse routing spans.
\item Specify $A_b,A_p,d_I$ arbitrarily large. Choose all
original coefficients, then the wire length $k$ and exchange
couplings and the wire lookback $W_w$.
\item Specify $A_w,d_N$ and $d_*$ arbitrarily large, where
$d_V$ is the smallest dyadic side at least $d_*/\beta$.
Choose the remaining wire fields and impose
$\eta_\alpha\le c_0a^4$ with $c_0>0$ sufficiently small.
\end{enumerate}
Except for $d_V$ and the generating variables, these choices
can all be made independently of $\alpha$.
\end{lemma}

\subsection{Resumming everything outside the tests}\label{sec:resum}

For each required cell-date flag with elementary indicators $I_e$, $e\in\mathcal I$, use
\[
  1-\prod_{e\in\mathcal I}(1-I_e)
  =\sum_{\varnothing\ne F\subseteq\mathcal I}(-1)^{|F|+1}\prod_{e\in F} I_e .
\]
A difference indicator refers to the choice of a signed difference,
including its negative averaged evaluation. Only the separate
first, averaged choice gives availability. Fix one term of this
inclusion-exclusion expansion in every required location.
The following sets are deterministic for this selection and vary
by date.
\begin{itemize}
\item Let $U$ list the blocks required available by the ordinary
observations, including their specified lookbacks, and let $S$
list the chosen block differences. Let $D$ be the union of the
protected data sets of the chosen missing-vote tests on this date.
\item Let $A$ consist of all wires $j$ for which $R_j$ meets
$U$, $S$ or $D$, using all private spins of each listed block.
Every wire in $A$ must be usable on this date.
\item Let $U_w$ be $A$ together with the wires required available
for the chosen bad-wire observations, including their lookbacks.
Let $S_w$ list the chosen wire differences.
\end{itemize}
A conflict $U\cap S\ne\varnothing$ or
$U_w\cap S_w\ne\varnothing$ gives zero. Put
$X=U\cup S\cup D\cup U_w\cup S_w$ as a set of physical spins.
At fixed lists, data, original and path implementation insertions
and genuine external insertions must avoid $X$ in their declared
supports, including at the endpoints. For the special original
insertions $\mathfrak h(C_j)$ use just $R_j$ in this test.
Thus these insertions are banned exactly for $j\in A$.
The scalars in \eqref{eq:mark} are always allowed.

\boldhead{Identity at fixed lists}
Given these exclusions and the required usability on $A$, the
specified choices are eligible. Every remaining nontrivial
predicate on a date is a test of its own monitored records and
sectors in $U,U_w$. In particular the lookbacks in
Section~\ref{sec:events} and Lemma~\ref{lem:joint-wires} require
availability on the earlier dates, with the resulting incident
wire usability requirements. They do not test other results on
those dates. The exclusions within a missing-vote test read only
the monitored groups in its own neighborhood.

To see the matrix identity, first hold fixed the wire records
and the sector resolutions on the two sides for every available
wire. Restore the unforced blocks one at a time. Sum any
unrestricted sector resolutions independently on the two sides,
using
\[
                 \sum_{r,s} P_r Z P_s=Z .
\]
Sum the common jump records of an unrestricted averaged block.
With all other insertions and contacts fixed, an unrestricted
eligible block contributes
$[\bar F_i]+([F_i]-[\bar F_i])=[F_i]$ in the entire product.
An ineligible block already contributes $[F_i]$. Eligibility
here depends only on the true lists and the fixed wire data.
On each eligible block the incident exceptional terms have
zero matrix elements along the prescribed usable wire paths.
Make this restriction before using block-sector preservation.
We may expand all nonfree contacts first, so the identity holds
with arbitrary intervening operations on shared data. The only
wire usability requirements now left by the block choices are on
$A$. Restore all wires outside $U_w\cup S_w$ by the same
record summation and cancellation. On a wire in $A$ the
exceptional Hamiltonian $Q_j$ vanishes in every surviving
matrix element. Indeed it is diagonal in its wire labels and
each allowed pair of paths stays good on both sides. This
deletes even a one-sided occurrence of $Q_j$. Nothing requires
different wires to have disjoint terminals.

For precision, let $\omega$ specify the common monitored jumps
on the date, including their times. Write $P_r$ for the final
joint sector projections of $U,U_w$. On each side the final
sector and $\omega$ determine the history if it exists, by
Section~\ref{sec:injection} and the wire injection property.
Thus the remaining masks give projections
$P_L(\omega),P_R(\omega)$, each a sum of the appropriate $P_r$.
The date map has the form
\[
       Z\longmapsto \int P_L(\omega)\,
           \mathcal T_\omega(Z)\,P_R(\omega)\,d\omega .
\]
Here the integral includes counting over jump types and the
empty record. The linear map $\mathcal T_\omega$ has the
specified monitored jump maps at those times and the remaining
evolution between them. At this stage it may be signed.
The two projections may differ. No sector dephasing is inserted. The displayed equality is one of
maps on the full physical system and bath, so the next date
can have a different set of monitors, with arbitrary coherent
evolution before a later test of the same register. All these
fixed-experiment rearrangements are absolutely convergent,
locally uniformly in the marking variables. At fixed volume
each additional interaction, jump or resolution has finitely
many labels of bounded total norm, and ordered time integrals
give the exponential majorant. We use this majorant only for
the identities.

\subsection{A physical comparison and its corrections}\label{sec:compress}

Write $fH_{\rm ref}=\sum_\xi H_\xi$, with individual Hermitian
terms as in Lemma~\ref{lem:rot}. Let $\Xi_S$ be the terms with
a participating block in $S$. On the present date set
\[
 \mathcal L_0=\LL'-\sum_\xi\mathfrak h(H_\xi)
                   -\sum_j\mathfrak h(C_j+Q_j)
\]
at unmarked coefficients. This generator is Lindblad since the
subtraction is Hamiltonian. For a fixed density matrix $\rho_X$
write $\Pi_X(M)$ for the map
$Z\mapsto\Tr_X M(\rho_X\otimes Z)$ on the complement,
extended by the identity map on $X$. Then
$\dn{\Pi_X(M)}\le\dn M$. For a frozen instantaneous generator,
$\Pi_X(e^{s\mathcal L_0})$ is a channel and equals
$\id+s\Pi_X(\mathcal L_0)+O(s^2)$. Taking its $n$th power
at $s=v/n$ and passing to the limit proves that
$\Pi_X(\mathcal L_0)$ generates channels. This argument
uses no positivity of the individual perturbation labels.

A term supported outside $X$ is unchanged. Each compressed
free block, free wire or forbidden data law is wholly inside
$X$ and vanishes by trace annihilation. An implementation or
external label meeting $X$ can leave a nonzero remnant,
even one acting on the bath. Its norm is bounded by the bare
norm of that label. Keep all such remnants in the physical
comparison initially.

For example, let $\mathcal R_x,\mathcal R_y$ be reset channels
at two distinct sites, and take the two labels
$\epsilon(\mathcal R_x-2\id)$ and $\epsilon\mathcal R_y$.
Their sum is Lindblad and the incident strength at any given
weight tends to zero with $\epsilon$. Deleting the first
label gives trace growth $e^{\epsilon s}$ over time $s$ in
this part of the evolution. Compressing $x$ retains
$-\epsilon\id$, precisely the term that must be subtracted
again when the first label is banned.

Include in the comparison, apart from the selected free
difference registers,
\begin{align*}
 \mathcal L_{\rm cmp}={}&
 \Pi_X(\mathcal L_0)+\sum_{i\in U}\bar F_i
                 +\sum_{j\in U_w}\bar G_j\\
 &+\sum_{\xi\notin\Xi_S}\mathfrak h(H_\xi)
   +\sum_{j\notin A\cup S_w}\mathfrak h(C_j+Q_j).
\end{align*}
This is a physical generator off $S,S_w$. Its extra
Hamiltonians preserve the monitored sectors. All monitored
jump maps are exactly those of the indicated averaged laws.

Let $L_\ell$ run over the unmarked data, original and path
implementation and external generator insertions, excluding
the separately displayed conditional commutators. Put
$c_\ell=m_\ell$ internally and $c_\ell=2m_\ell-m_\ell^2$
externally. Write $\mathcal I_+$ for labels avoiding $X$ and $\mathcal I_-$ for
the forbidden ones. For each evaluation of the selected
differences add its free $F_i$ or $\bar F_i$ on $S$ and
$G_j$ or $\bar G_j$ on $S_w$ to $\mathcal L_{\rm cmp}$.
The complete remaining generator correction is
\begin{align*}
 &\sum_{\xi\in\Xi_S}\mathfrak h(H_\xi)
        +\sum_{j\in S_w}\big[\mathfrak h(Q_j)
                              +m_j\mathfrak h(C_j)\big]\\
 &+\sum_{j\notin A\cup S_w}(m_j-1)\mathfrak h(C_j)
   +\sum_{\ell\in\mathcal I_+}(c_\ell-1)L_\ell
   -\sum_{\ell\in\mathcal I_-}\Pi_X(L_\ell)
   +\sum_{Y}2v_Y(m_Y-1)\id .
\end{align*}
Here $m_j$ on a conditional term denotes the monomial for $R_j$.
The last sum runs over all external labels. This expression
follows term by term, keeping the first line as the withheld
block and wire contacts. In particular $j\in S_w$ implies
$R_j$ misses $U,S,D$, and its contact is charged exactly
once at its full marked value. For $j\in U_w\setminus A$
the conditional correction on the second line is still
diagonal on the monitored wire. Forbidden conditional
Hamiltonians cost no compression remnant.

Insert the corrections by time-ordered expansion. This gives
the required equality also with the record masks. For fixed
$\omega$, subtract the specified monitored jump maps from
the generators on both sides and use the same expansion on
each interval between those jumps. More explicitly, writing $\mathcal G$ for the comparison
including the chosen free evaluations and $\mathcal I$ for
the correction, the target between specified jumps is generated by
\[
    \left(\mathcal G-\sum_\alpha\mathcal J_\alpha\right)+\mathcal I,
      \qquad \mathcal J_\alpha(Z)=J_\alpha Z J_\alpha^\dagger .
\]
The masks, common jump maps and jump times stay fixed.
One need not identify individual Kraus columns of two different
realizations of an unobserved channel. At each endpoint a forbidden gate
gives the identity and an allowed gate channel $\mathcal U$
gives, in the actual circuit order,
\[
  \id+m(\mathcal U-\id)
        =\mathcal U+(m-1)(\mathcal U-\id).
\]
The unmarked gate on the right is free. This applies even
when the gate lies between two forbidden ones.

\boldhead{Geometry of a withheld contact}
Consider an isolated protected opportunity in a missing-vote
test at label $j$. All blocks of $\Gamma_j$ are in $U$.
A single-block contact on $S$ consequently misses both these
private spins and $D_j$. A cross contact involving the active
block or using $D_j$ has a participant in $\Gamma_j$. Every
participant must be extreme for the contact to act. If the
participant is different from the active block this entails
a collision. If it is the active block, connectedness gives
an adjacent, different participant, also in $\Gamma_j$ and
extreme. This too is a collision. The same reasoning holds
for either side of a commutator and for the retained cross
Hamiltonians. A conditional wire term touching the protected
sites has already been excluded. In particular a contact
overlapping the protected pulse is zero there on the
stipulated histories. A disjoint single-block contact can have
a nonzero diagonal off its own extreme sector.

\subsection{A difference costs once per selected register}\label{sec:telescope}

Fix the ordered correction list, times and commutator sides.
Only the first line of the above correction can meet a
selected difference register. Every intervening operation,
including every monitored jump and record mask, commutes with
the free propagation on that register. Combine its free
pieces into the gaps before, between and after its contacts,
keeping the original time arguments, and place each gap
immediately before its next contact or at date end. A shared
contact admits all incident gap factors in any fixed order
because they act on distinct registers.

For a register with $n$ contacts write $B_g,\bar B_g$ for
the two channel evaluations of gap $g=0,\ldots,n$. Within the
whole ordered product, its difference is the sum over $g$
with $B_g-\bar B_g$ in that gap, the earlier gaps averaged
and the later ones original. Applying this identity successively
for every selected register replaces exactly one gap of each.
There are $\prod_i(1+n_i)$ choices. Extract $\delta_b$ or
$\delta_w$ per replaced gap by the local diamond bounds. A
zero difference contributes zero. No independence of the
shared data or of the selected channels' inputs is required.

Let $w_0$ bound the number of participating blocks per
reference term and let
$J_0=\sup_{i,u}\sum_{\xi\ni i}2\op{H_\xi(u)}$.
These are finite independently of $\Delta$ at fixed preceding
parameters. Since $1+n\le 2^n$, each block contact pays at
most $2^{w_0}$ times the sum of the costs of its two
commutator sides. Summing ordered lists over a date costs at
most
\begin{equation}\label{eq:blockbracket}
 b_{\rm err}^{|S|},\qquad
 b_{\rm err}=\delta_b\exp(2^{w_0}TJ_0).
\end{equation}
Each wire contact meets only one selected wire and no
selected block. Its commutator sides cost at most
$2(\op{Q_j}+e^{|R_j|}\op{C_j})$ before the factor two
for the incident gap choices. Thus the wire cost is at most
\begin{equation}\label{eq:wirebracket}
 w_{\rm err}^{|S_w|},\qquad
 w_{\rm err}=\delta_w\exp\left(4T\sup_{j,u}
   [\op{Q_j(u)}+e^{|R_j|}\op{C_j(u)}]\right).
\end{equation}
The exponent is finite at fixed $k$ independently of the
last two fields. Interleavings with every other correction
list cost no additional factor. Integrating over their
separate ordered simplices and ordering the union counts
each interleaving once, up to null boundaries. These two
prices extract the contact and difference costs only. The
following argument bounds the remaining masked map for
every such list.

\subsection{From a linear map to probabilities}\label{sec:bothsides}
We justify retaining the ordinary and wire probability costs
in the contact estimates. Fix each list, its times, each split
side of a commutator and each telescope choice. Extract all
the preceding elementary norm costs. What remains has a
two-sided dilation by contractions, with fresh record spaces.

\boldhead{A local dilation for a signed map}
A linear map $\Psi$ on the stated support, possibly including
the entire bath, with $\dn\Psi\le1$, has the form
\[
                 \Psi(Z)=\Tr_K(V Z W^\dagger)
\]
for contractions $V,W$ with a common extra output $K$.
All other systems can be spectators.

Here is a finite-dimensional proof. Put
$J=\sum_{a,b}\Psi(\ketbra a b)\otimes\ketbra a b$,
with the output first. For $A,B\ge0$, put
$u_A=(I\otimes\sqrt A)\sum_a\ket a\ket a$ and likewise
$u_B$. The diamond bound on $\ketbra{u_A}{u_B}$ gives
\[
  \|(I\otimes\sqrt A)J(I\otimes\sqrt B)\|_1
                         \le\sqrt{\Tr A\,\Tr B}.
\]
Consider the upward closed convex set of pairs
\[
 (\Tr_{\rm out}Y+R,\Tr_{\rm out}Z+S),\qquad
 \begin{pmatrix}Y&J\\J^\dagger&Z\end{pmatrix}\ge0,\quad R,S\ge0 .
\]
This set is closed because bounded pairs bound the traces of
all four positive matrices, giving compactness on bounded
subsets. If $(I,I)$ were outside, strict separation would
give $A,B\ge0$ such that for every feasible block
\[
 \Tr[(I\otimes A)Y]+\Tr[(I\otimes B)Z]
                    \ge\Tr A+\Tr B+\varepsilon
\]
for some $\varepsilon>0$. Positivity of the separating
matrices follows from upward closure. We may take both
positive definite by adding sufficiently small multiples
of identity and decreasing $\varepsilon$.
Put $M=(I\otimes\sqrt A)J(I\otimes\sqrt B)$.
The block with diagonal entries $\sqrt{MM^\dagger}$ and
$\sqrt{M^\dagger M}$ and off-diagonal entries $M,M^\dagger$
is positive by the singular value decomposition. Undo the
two invertible weights by congruence to obtain a feasible
block with cost $2\|M\|_1\le 2\sqrt{\Tr A\,\Tr B}
\le\Tr A+\Tr B$, a contradiction.

Thus take a positive block with both partial traces at most
$I$. Factor it as a sum of outer products of stacked
vectors $(\operatorname{vec} V_l,\operatorname{vec} W_l)$,
vectorizing in output-input order. Then
$\Psi(Z)=\sum_l V_l Z W_l^\dagger$, and its two diagonal
partial traces are the transposes of $\sum_l V_l^\dagger V_l$
and $\sum_l W_l^\dagger W_l$. Stacking the lists with an
output index $l$ proves the claim. In particular partial
tracing this index costs no factor with any further reference.

\subsubsection{One record space for both sides}\label{sec:recordspace}
Fix the normalized comparison list as above, including its
endpoint choices. A zero cost gives a zero term. Use the norm
fact for discrete linear factors off the monitored registers
and protected data, including moved gap differences. For a
contact acting on a monitored register, extract the scalar
coefficient and split the commutator into its two products.
Each product uses a Hermitian contraction $H$ on one side
and identity on the other, at total cost twice the operator
norm before normalization. In particular do this for
$(m-1)\mathfrak h(C_j)$ on $j\in U_w\setminus A$.
All discrete factors use fresh outputs.

Split time at date boundaries and at these discrete operations.
On each interval the remaining physical evolution has the
explicit monitored jumps $\mathcal J_\alpha$ of $U,U_w$.
The free factors on $S,S_w$ have been moved to discrete
operations outside this generator. Subtracting the monitored jump
maps leaves the no-jump propagator $\mathcal S(v,u)$, which
is completely positive and trace non-increasing. Indeed the
other Lindblad part is physical, the Hamiltonians are
Hermitian, and for each monitored jump the remaining loss is
$-\{J_\alpha^\dagger J_\alpha,\cdot\}/2$. Products of the
corresponding infinitesimal evolutions give the assertion.
The Hamiltonians, losses and unmonitored dynamics preserve
every monitored sector. Thus each Kraus matrix $M$ of
$\mathcal S(v,u)$ commutes with the monitored projections
$P$, since
\[
    \sum_M\|(I-P)MP\|_{\rm HS}^2
       =\Tr\big[(I-P)\mathcal S(v,u)(P)(I-P)\big]=0
\]
and the same holds for the complementary projection.
Use Kraus columns of the positive Choi square root. They
are measurable since the propagator is Lipschitz in its
endpoints for this bounded finite experiment.

For each tuple of jump counts on these intervals take the
product of their ordered jump-time simplices with Lebesgue
measure. Take the disjoint union over counts and count the
marks and all auxiliary Kraus indices. Each zero-jump simplex is an atom of
mass one. At successive times insert the specified jump and
between them a Kraus column of $\mathcal S$, using the same
indices on both sides. At a discrete cross factor use the
same fresh index for the two possibly different columns of
its contractions. At each date end apply the individual
required projections on each side, diagonal in the final
monitored sectors for this record. They commute. The
partial injections on sectors reconstruct even the incoming
profiles, and lookbacks require only the already fixed
availability on earlier dates. Apply the projections before
releasing any monitor. No extra sector label is copied.
This keeps all allowed matrix elements between distinct
sectors, even if the register is monitored again much later.

Write $\xi$ for the full list of integration variables and
indices, with measure $d\varpi$. Include the common encoding,
a purification of the prescribed product initialization
and the readout, with discarded outputs included among the
fresh indices. Let $\mathcal H_{\rm in}$ contain the logical input and
environment and let $\mathcal H_{\rm out}$ be the logical
output. For $s=\ell,r$ write $K_s(\xi)$ for the resulting
chronological matrix on side $s$. Define
\[
   (V_s x)(\xi)=K_s(\xi)x,\qquad
   V_s:\mathcal H_{\rm in}\longrightarrow
          \mathcal H_{\rm out}\otimes L^2(\varpi).
\]
For clarity, put
$\Lambda_{\rm mon}=\sup_u\sum_{\alpha\ {\rm monitored\ at}\ u}\|J_\alpha\|^2$.
Write $u_{\rm end}$ for the elapsed time in the units
of these jumps, equal to $\rho t$ for the prescribed law
in reset units and $t$ in the later laboratory-unit argument.
The integral of $K_s^\dagger K_s$ over more than $M$ monitored
jumps is bounded in operator order by
\[
                   I\sum_{n>M}(\Lambda_{\rm mon} u_{\rm end})^n/n! .
\]
For fixed times sum the unobserved columns as trace
non-increasing maps and use $\|J_\alpha\|^2$ per jump.
Ordering across the deterministic cuts gives the single
simplex volume $u_{\rm end}^n/n!$. Summing the full jump instrument
without restrictions on each interval recovers its physical
channel by Duhamel's formula. Since all the intervening
factors on each side are contractions or channels,
$V_s^\dagger V_s\le I$.

The masks are Borel. On each constant-label sojourn
\eqref{eq:wireinitial} tests containment in a closed interval
of valid times, possibly empty or a singleton, since $\mu(u)$
is monotone. Include incoming labels and actual deterministic
endpoints, using the specified weak inequalities. The empty
record retains the entire test. Jump coincidences and jumps
at fixed cuts, coefficient breaks or tolerance endpoints are
null sets. Ordered endpoint operations keep their specified
order. No continuity of an indicator across a threshold is
needed. Thus the exact normalized cross map satisfies
\begin{align*}
 \mathcal T(X)&=\int K_\ell(\xi)XK_r(\xi)^\dagger\,d\varpi(\xi)
       =\Tr_{L^2(\varpi)} V_\ell X V_r^\dagger,\\
 \dn{\mathcal T}&\le\sqrt{\mathfrak p_\ell\mathfrak p_r},
       \qquad \mathfrak p_s=\|V_s^\dagger V_s\|.
\end{align*}
Indeed trace duality gives this bound after tensoring both
$V_s$ with identity on any spectator. The same argument
bounds the diamond norm of the omitted jump tail by the
displayed scalar tail. These convergence constants need only
be finite in each experiment. In the outer integral over
insertion times one can use the original unnormalized maps
directly. Their finite-jump formulas are Borel by the
propagator, insertion and mask formulas, and the series
converge absolutely at fixed experiment and fixed list length.
The choice of cross contractions is needed only for a
pointwise norm bound. No measurable choice of optimizers is
required.

\subsubsection{Which outcomes can be ignored}\label{sec:ignore}
Each $\mathfrak p_s$ is the supremum of a positive success probability
over incoming logical and environment states, with the same
prescribed auxiliary initialization. On this side, complete
a discrete contraction $V$ by the extra outcome
$(I-V^\dagger V)^{1/2}$ on the same support. Complete each
test $P$ by $I-P$. Require every original outcome for
success. The monitored jump instrument on a time interval is
already complete, so its no-jump factors receive no separate
completions. On failure continue with precisely the same
future operations, with no control by failure bits. The
prescribed exclusions and the deletion of $Q_j$ on $A$
remain fixed even on these extra histories. Dropping any
requirements now means accepting both outcomes of their
instruments. This enlarges a probability by positivity.
For instance, a $Z$ measurement on $\ket{+}$ with
outcome ignored gives probability $1/2$ in a subsequent
$X=+1$ test. Omitting the measurement gives probability one.
It is equally unsafe to retain a copy of a sector indefinitely
and then trace it out.

In the positive probability one may sum unused Kraus
indices as soon as they are produced. In particular one
never has to announce a Kraus index of a future no-jump
interval. From normalized conditional state $\rho$ at $u$,
the survival probability to $v$ is
$g(v)=\Tr\mathcal S(v,u)(\rho)$, and almost everywhere
\[
       -g'(v)=\sum_\alpha
          \Tr\mathcal J_\alpha\mathcal S(v,u)(\rho).
\]
These summands are the first-jump densities, with the
corresponding normalized postjump states. Composition of
$\mathcal S$ gives the same law on stopping earlier at any
fixed cut. This constructs the chronological conditional
law from the very same integral, including the survivor
atom at the next cut. All extra outcomes are accepted when
deriving a marginal clock law.

For a retained window, take only the sectors continuously
monitored throughout it that are needed by its retained
tests. For every common record in that window, distinct
incoming sector tuples have orthogonal outgoing sectors by
partial injection. The extra Kraus operators preserve these
sectors, including $(I-H^2)^{1/2}$ for a split contact.
Hence the effect of the window success event is block
diagonal in those incoming sectors. Its probability can be
computed by sampling them, leaving arbitrary conditional
states on the rest. Stop just after the end test, before
any release or readout, with all later outcomes summed.
In backward induction over disjoint retained windows, a
uniform conditional bound $q$ means a window effect at most
$qI$. Propagating this inequality through a gap uses only
that its channel has unital adjoint. More explicitly, for
a gap channel $\mathcal C$, an earlier success map $\mathcal A$
and a later effect $0\le F\le qI$,
\[
   \mathcal A^*\mathcal C^*(F)\le q\mathcal A^*(I).
\]
For earlier continuous records the same inequality holds
for each fixed past. The future operators act pointwise on
the associated $L^2$ representation, leaving its index
unchanged. Integrate against the squared norms of the input
fibers. Thus no pinching is carried across a gap or through
coherent re-entry. For the first window clipped at
initialization, the specified
endpoint exclusions leave the independent initial marginals
on its registers intact.

\subsubsection{Checking the positive laws}\label{sec:positive}
For precision, on one side of the fixed-list dilation take
a retained set $B$ from the proof of Lemma~\ref{lem:joint-wires}. These wires
belong to $U_w$ throughout their tested window. The
compressed evolution and its subtracted remnants act off
$B$. The free differences moved in the telescopes also act
off $B$, since the relevant registers are disjoint. On
$B\cap A$ the usability masks on both sides have already
allowed deletion of $Q_j$, and $C_j$ is excluded. On
$B\setminus A$ the restored Hamiltonian $C_j+Q_j$ is
diagonal in the wire label. The two split terms of the
marked correction use normalized $C_j$ on one side and
identity on the other. Each is a contraction preserving
the label. Other restored Hamiltonians, jumps outside
$B$, allowed endpoint gates and all record masks preserve
the labels on $B$ between their resets. Earlier classical
records, if retained, can be carried in the spectator
space. Thus the effect bound in Lemma~\ref{lem:joint-wires}
applies separately to the left and right success
probabilities of this very dilation. In particular no
conditional independence after normalizing on the other
successes is needed.

For the ordinary estimate resolve the incoming sectors
of the blocks retained in this window. Other monitored
systems can remain coherent. Their records can be sampled
by thinning at the actual conditional intensities, without
assigning definite sectors to those systems.
On the retained blocks the rate-one tag clocks and the new-bit
laws are unchanged. At an extreme the old side is selected
from the actual conditional state. The program rate there
remains bounded by $R_{\rm pr}$. Off the extremes, the
remaining program evolution between resets is diagonal on
the program, and the effects for a specified replacement
bit still sum to $p_r I$ for that bit's clock. Cross contacts
involving the block vanish there and their completions act
as identity. These conditional laws admit independent clock
and replacement streams, with refinements sampled from the
conditional state. Extreme program jumps can be obtained by
thinning independent rate-$R_{\rm pr}$ proposals. A rejected
proposal has no action on the state, which follows the actual
no-jump evolution between events.

During an isolated attempt in a no-vote test, restrict to
the specified sectors of $\Gamma_j$ and to the subspace
spanned by the two directions of \eqref{eq:pulse} as the
data vector varies on $D_j$. Until a collision, a program
jump on the active block or its next tag tick, the no-jump
map on this subspace factors as the pulse unitary channel
times a scalar loss and a map on the rest. The active loss
on density matrices is $-(h+29)$ and compression removes
the protected data from the residual dynamics. Every other
Hamiltonian involving the active block or acting
nontrivially on $D_j$ vanishes there by
Section~\ref{sec:compress}. The other factors act only on
the rest. The same factorization holds at the
level of each restricted Kraus column, since the Choi range
on the pulse factor is one-dimensional. A withheld contact
vanishing here has identity completion here. Intervening
jumps elsewhere that maintain isolation act alike on the two
directions. Thus even conditional on the past through the
instant before the first active tag tick, the high-side
probability is $\sin^2\phi$ on the stipulated histories.
Use the independent threshold uniform of
Section~\ref{sec:uniform-tags} at that tick. An earlier
interference invalidating this opportunity already excludes
the requisite no-vote event. No conditioning on the absence
of future interference is needed. These are precisely the
hypotheses for Lemma~\ref{lem:ord} on the left side.

Let $d_o,d_\ell,d_r$ count selected elementary ordinary, left
bad-wire and right bad-wire flags. The preceding argument,
after extracting the list costs, gives three bounds on the
\emph{same} norm. For an ordinary requirement use only
$\mathfrak p_\ell$ and bound $\mathfrak p_r$ by one.
For each of the two wire requirements use only its own side.
The square root in the contraction bound halves every exponent.
A geometric mean of the three estimates divides each by three
again, even when one count is zero. The result is
\begin{equation}\label{eq:geomean}
     \exp\left[-A_h d_o/6
         -\frac{c k^{1/4}}{6(W_w+2)}(d_\ell+d_r)\right].
\end{equation}
There is no independence assumption between old and wire
events. Keeping both exponents matters because the number
of wires in a cell can grow extremely rapidly in $h$.

\subsection{Summing the marked lists}\label{sec:prices}

Let $\epsilon_I,\epsilon_N$ denote the two weighted incident
bounds in Section~\ref{sec:combine}, and let $n_0$ be the
number of original spins per cell. For an allowed internal
label with declared site set $Y$, the shift from its unmarked
coefficient vanishes unless $Y$ meets a selected tile of
its class. Otherwise $|m-1|\le 2e^{|Y|}$. This includes a
conditional commutator with $Y=R_j$, priced using
$2\op{C_j}$, except that its full value on a selected wire
difference was already charged in \eqref{eq:wirebracket}.
An allowed endpoint gate contributes its unmarked channel
and the same shift times its gate difference. Summing its
two costs uses $1+x\le e^x$. Forbidden gates give only
the identity. In particular unmarked gates do not cause
a volume-dependent cost.

For a selected tile count the full shift price once at
each of its touched sites as an upper bound. The tile has
at most $d^5$ cell-dates. Each cell has six data spins,
$n_0$ original spins and $b^4$ microscopic sites. Summing
the ordered correction lists with these prices permits
\begin{equation}\label{eq:internal-price}
 \lambda_D=12eT\dn{\B},\qquad
 \lambda_I=2n_0\epsilon_I,\qquad
 \lambda_N=2b^4\epsilon_N .
\end{equation}
Here $\B$ and the perturbation budget are in reset time
units. Any endpoint differences at both ends of one date
are included in its incident budget.

\boldhead{External labels}
Every scalar in \eqref{eq:mark} commutes with the entire
product and affects no test or exclusion. Hold the nonscalar
lists fixed. Integrating the scalar times over all interleavings
gives the common factor
\[
 \exp\left(\int\sum_Y 2v_Y(u)(m_Y(u)-1)\,du\right),
\]
including the forbidden labels, with all quantities taken at
the time of integration in reset units. This uses the ordered
exponential series for scalar functions and permits switches
in the coefficients. Only $2v\Real(m-1)$ enters the log norm. On an allowed label the genuine correction is
$-(m-1)^2\V'_Y$. Its ordered lists contribute at most
$v|m-1|^2$ per unit time to the log norm. The sum is
\begin{equation}\label{eq:discount}
 v\big(|m-1|^2+2\Real(m-1)\big)
      =v(|m|^2-1)=v(e^{\beta q}-1)
      \le v\beta q e^{a|Y|},
\end{equation}
where $q$ counts the sites of $Y'$ in selected external
tiles at that time. Indeed $\beta q\le a|Y|$.
On a forbidden label the genuine correction is absent.
The same upper bound holds because dropping $v|m-1|^2$
can only decrease the left side.
Its compressed remnant has a separate bare norm cost.
Taking an absolute value of the scalar generator before
the exponential would lose the cancellation.

For any physical site $x$ let $C(i)$ denote the single-site
enlargement of $i$. Reverse incidence and $a\le\alpha$ give
\[
 \sum_{Y:\ x\in Y'} v_Y e^{a|Y|}
 \le \sum_{i:\ x\in C(i)} \sum_{Y\ni i}v_Y e^{\alpha|Y|}
 \le J_*\eta_\alpha .
\]
This counts repeated labels separately. Applying the bound
to the $q$ selected sites and integrating gives
\[
       \lambda_V=b^4 T J_*\beta\eta_\alpha
                        \le b^4 T c_0 a^5 .
\]
The norm bounds for the non-scalar lists use the exponential
series on the full union of ordered times. The uniform factor
\eqref{eq:geomean} survives since it was proved for every
fixed ordering and every choice of sides and free gaps.

\subsection{Closing the joint estimate}\label{sec:joint-close}

Write $d_b,d_w$ for the numbers of selected block and wire
differences, and $d_{\rm all}=d_o+d_b+d_\ell+d_r+d_w$.
For the successive dates let $X$ denote the compressed
sites as above. There are constants $K_I,K_{\rm all}$
such that
\[
 \sum_{\rm dates}|X\cap\{\text{original spins}\}|
          \le K_I(d_o+d_b),\qquad
 \sum_{\rm dates}|X|\le K_{\rm all} d_{\rm all}.
\]
Indeed one ordinary observation uses at most a fixed
multiple of $(h+29)N_b(W+2)$ original site-dates plus a
bounded protected data set. A block difference uses one
block-date. Wire observations and wire differences alone
require no original sites. Thus $K_I$ is fixed before
choosing the path length. Each of these original sites
has a fixed number of incident paths, and a wire selection
uses at most $k(W_w+1)$ wire site-dates. This fixes
$K_{\rm all}$ before choosing the last two fields.

The missing original implementation labels therefore have
total remnant log cost at most $K_I\epsilon_I(d_o+d_b)$.
The missing path and external labels cost at most
$K_{\rm all}(\epsilon_N+T J_*\eta_\alpha)d_{\rm all}$,
using the same reverse incidence bound without weights.
Overlaps only reduce the size of the excluded union.
There is no remnant for a data law, conditional commutator
or endpoint. Require
\[
       K_I\epsilon_I\le\tfrac12,\qquad
       K_{\rm all}(\epsilon_N+T J_*\eta_\alpha)\le\tfrac12 .
\]
All remnants then cost at most $\exp(d_{\rm all})$.

Combining this with \eqref{eq:blockbracket},
\eqref{eq:wirebracket} and \eqref{eq:geomean}, and summing
absolute inclusion-exclusion prices over each nonempty
subset at a required location, gives the following factors
in addition to the tile prices.
\begin{center}
\begin{tabular}{ll}
\toprule
Class & Bound per required location\\
\midrule
Ordinary & $(1+e^{1-A_h/6})^{N_o}-1$\\
Block difference & $(1+e\, b_{\rm err})^{N_b}-1$\\
Bad wire & $(1+\exp[1-c k^{1/4}/(6(W_w+2))])^{2N_w}-1$\\
Wire difference & $(1+e\, w_{\rm err})^{N_w}-1$\\
\bottomrule
\end{tabular}
\end{center}
Each elementary flag belongs to a single location and
class, using the fixed assignment of pair tests. Dropping
incompatibilities only increases this positive sum. Hence
the product of these factors holds at overlapping locations
as well.

Take $T$ small for $\lambda_D d_D^5\le1$, then $h$ large
for the first price to be at most $e^{-A_o}$. Reserve
positive margins in the original implementation budget
for $\lambda_I d_I^5\le1$ and the first remnant condition.
Choose the original fields as in Lemma~\ref{lem:rot},
using $\Delta$ last to obtain the second price at most
$e^{-A_b}$. Its contact exponent is independent of
$\Delta$. At these coefficients take $k$ large for
\eqref{eq:cintegral} and the remaining original budget,
and for the third price at most $e^{-A_p}$. Here $N_w$
is already fixed and $W_w=O_{p,T}(\log k)$. Choose the
last fields in the order $\Omega,\Theta$ for
$\lambda_N d_N^5\le1$, $K_{\rm all}\epsilon_N\le1/4$
and the fourth price at most $e^{-A_w}$. The incidence
constants and the wire contact exponent are fixed before
those choices. Finally require
\[
       K_{\rm all}T J_*c_0\le\tfrac14,\qquad
       b^4 T c_0(2d_*J_*)^5\le1 .
\]
Since $d_V<2d_*/\beta$ and $\beta=a/J_*$, this suffices
for the last remnant condition and $\lambda_Vd_V^5\le1$
uniformly in $\alpha$. This proves \eqref{eq:main-joint}.
\hfill$\square$

\subsection{From complex variables to local counts}\label{sec:round}

For internal tiles use exact counts. Integrating $z^{-v}$
against the generating map on $|z|=e$ extracts count $v$
at cost $e^{-v}$. For each external tile independently
choose $U_Q$ uniform on $0,\ldots,r_0-1$, where
$r_0=\lceil2/\beta\rceil$. For its enlarged count $c_Q$
in \eqref{eq:mark} put
$y_Q=\lfloor(c_Q+U_Q)/r_0\rfloor$. These shifts affect
only coefficient selection and never a flag.
For $R=e^{\beta/2}$ and $z=Re^{i\theta}$ use
the finite Laurent polynomial
\[
 K_v(z)=\frac{z^{-r_0v}}{r_0}
   \left(\sum_{u=0}^{r_0-1}z^u\right)
   \left(\sum_{j=0}^{r_0-1}z^{-j}\right),
   \qquad v=0,1,\ldots .
\]
The constant term of $z^{c_Q}K_v(z)$ is the fraction
of shifts with $r_0v\le c_Q+U_Q<r_0(v+1)$.
Cauchy--Schwarz and orthogonality give
\begin{align*}
 \int_{-\pi}^{\pi}|K_v(z)|\,\frac{d\theta}{2\pi}
 &\le \frac{R^{-r_0v}}{r_0}
  \left(\sum_{u=0}^{r_0-1}R^{2u}
        \sum_{j=0}^{r_0-1}R^{-2j}\right)^{1/2}\\
 &= R^{-r_0v}\frac{\sinh(r_0\beta/2)}{r_0\sinh(\beta/2)}
 \le C_{\rm ext}e^{-v},\qquad
 C_{\rm ext}=\frac{\sinh(3/2)}{3/2}.
\end{align*}
Here $1\le r_0\beta/2\le3/2$ and $\sinh x/x$ is increasing
on $x>0$. In particular the price stays bounded when the
external contour tends to the unit circle.

Let $\Phi(\mathbf H,\mathbf P,y)$ denote the maps with
the indicated flags and the specified values on the
selected tiles, averaged over the shifts. All other
counts are unrestricted. Product integration is legitimate
by absolute convergence at fixed experiment and the finite
number of tiles. Taking the norm after averaging and using
$\lambda_r d_r^5\le1$ gives
\begin{equation}\label{eq:coefficient}
 \sum_y e^{|y|/2}\dn{\Phi(\mathbf H,\mathbf P,y)}
 \le\exp\left[-\sum_r A_r|H_r|+ C_1\sum_r|P_r|\right],
\end{equation}
where $C_1=1+\log(\max(1,C_{\rm ext})/(1-e^{-1/2}))$
and $|y|$ is the total observed count. The constant is
absolute even as $\beta$ tends to zero.

\section{From a wrong logical state to a short walk}\label{sec:geom}

\subsection{Which data can be affected}
Work in the original chronological expansion of
Section~\ref{sec:combine}, with the additional monomials of
\eqref{eq:mark}. A genuine external occurrence supplies at
least one copy of its ordinary units. For the present argument
use one copy, omit the scalar identity insertions, and keep
the flags before any averaging or rounding. Expand the two
evaluations of each difference with their signs and keep its
flag in both evaluations. A register not made available is allowed to
have arbitrary internal behavior for the geometric argument.
All statements about votes concern the ket.

\boldhead{Dirty labels}
Each flag or unit marks a bounded neighborhood of vote labels
as dirty, including the date of the mark. An entire binary
flag at a cell can be used regardless of which of its elementary
events occurred. The following upper bounds on the additional
dates will suffice.
\begin{itemize}
\item Ordinary flags and data-law units use one subsequent
date and an absolute spatial radius.
\item Block differences, bad-wire observations and original
implementation units use $W+2$ subsequent dates. Their radius
is fixed after the block architecture, original rotation cones
and coarse wire anchors are specified, before choosing $k$. In particular a bad-wire flag here
concerns failure on its own date. It does not explain a
failure of availability at a later time, which is why no
wire lookback enters this reach.
\item Wire differences, path implementation units and genuine
external units use $W+W_w+4$ subsequent dates. The radius can
also include the distance from each wire spin to its anchor.
\end{itemize}
All neighborhoods are clipped to the actual dates. Assign an
endpoint insertion to the first or last date as applicable,
including both when there is a single date. One can take any
larger radii fixed at the same respective stages.

Here is an explicit rule for choosing the radii. To protect
$j$ use all groups in $\Gamma_j^{(2)}=\bigcup_{k\in\Gamma_j}
\Gamma_k$, the data $D_j$ and the ordinary tests below. Allow
the locations of all tests on those groups, including the
location of a pair test at either group. For the second list
include every wire anchor whose $R$ set meets the private
spins of such a group or $D_j$. For the third include the
spins of those wires as well. Take the maximum coarse distance
to $j$ for the corresponding lists, allowing also direct
insertions on those sites. These maxima have the indicated
bounds by locality of $D_j$, the declared rotation cones and
the routing. When an insertion touches several sites, use
its units separately, without joining their positions. An
original conditional insertion on a wire preserves its label
and is charged at each site of its $R$ set.

To verify the rule, an unavailable wire has a wire difference
or a true touch on that date. Unusability is explained by
such unavailability at most $W_w$ dates back or by a bad-wire
observation on either side in the current date. An unavailable block has
a block difference, a true insertion on its spins or an
incident unusable wire. An unhealthy entrance has its own
ordinary flag or a missing availability prerequisite at most
$W$ dates back. An incoming extreme occurs at initialization
or at the end of the preceding full date. Its test there
either gives an ordinary flag or is covered by the availability
or entrance failures just described. This accounts for one
more date, and needs no further recursion since the end test
on a full date permits an incoming extreme.

A clean $j$ therefore has availability, healthy entrance and
no incoming extreme throughout $\Gamma_j^{(2)}$ on the
current date. The ordinary tests exclude first entries on the
high side, repeated visits, program jumps during an extreme
and two simultaneous extreme blocks with labels in $\Gamma_j$.
They also exclude a collision of a block of any $k\in\Gamma_j$
with a distinct block of any label in $\Gamma_k$.
This includes different copies of the same label.
No episode of $j$ remains open at the date end, including a
short final date. There is no true insertion on $D_j$, and all
wires with $R$ meeting it are usable. The missing-vote test
thus ensures at least one high-side departure of group $j$
on every full date.

\boldhead{Clean episodes and Pauli terms}
Put one terminal at each data face and date in any dirty work
set or directly hit by a genuine insertion. It is shared by
arbitrarily many actions there. A terminal here is a point of
a history, unrelated to the ports of a physical wire.

A retained cross term of Lemma~\ref{lem:rot} can act on a
definite ket sector only if every participating block is
extreme. Each of its participants then has another extreme
participant with overlapping work set by connectedness. In
particular every participating label is dirty.
More precisely, if a cross term uses a datum of a clean
$D_j$, one of its participants has label $k\in\Gamma_j$
and a different participant has label in
$\Gamma_k\subseteq\Gamma_j^{(2)}$. Both are monitored,
and their collision has been excluded. This suffices even
if more distant participants have no observed sector. The exceptional
wire term vanishes on a usable wire, and any of its data sites
on an unusable wire are likewise covered. During an episode
of a clean $j$, a different one-block interaction using
$D_j$ would require an extreme in $\Gamma_j$ simultaneously
with the active block. Thus, on the specified ket sectors,
only the intended evolution of this block can act on its
data and private spins during that episode.

Fix the time lists, sectors and shared jump records.
Inside an extreme sector retain the coherent evolution between
ticks. A tag flip into the low side specifies a program string.
For a nonzero string its isolated low evolution is scalar on
the data. From the zero string the two directions in
\eqref{eq:pulse} rotate into one another since
$\sum_d K_d^\dagger K_d=I$. The no-jump loss is scalar there.
A tag tick with no bit change selects a side without resolving
the exit index on the high side. A genuine flip out of the
low side leaves the data unchanged, while a flip out of the
high side resolves $d$ and applies $K_d$, up to a scalar.
The latter is therefore a completed vote. These identities
hold on arbitrary entangled vectors. The bra may follow a
different sector history with the same record.

In this calculation the time lists used to fix a history do
not include individual expansion terms of the clean rotation.
First sum those terms on the selected sector history.
Between jumps, true occurrences and date cuts, factor the
clean left no-jump generators out of the evolution equation
on the ket sectors, assigning their private scalar losses
to them. They commute with all right multiplications,
including those on the same data.
Indeed other ket actions during the rotation act on disjoint
systems, and the flags and counts do not inspect intermediate
states within the extreme sector. Overlapping clean episodes
have disjoint supports. Thus each completed operation may be
placed at its exit time. Other blocks might become extreme outside a clean
episode, but every clean block is nonextreme at both ends
of its date. It has no surviving partial pulse at a cut.
All remaining ket actions on data
are supported at terminals. To see this for arbitrary signed
terms, resolve linear maps into left and right factors on their
declared supports, expand any remaining interacting generators
chronologically, and expand those ket factors in a data Pauli
basis with operator coefficients on the other systems. At
fixed finite experiment the expansion is justified by absolute
convergence, and no uniform norm bound is taken on the Pauli
terms.

Starting in the code, every resulting ket term has definite
syndrome, independently of the logical vector. Every nonzero
clean vote is an identity or a legal flip by
\eqref{eq:vote}. Serialize all other Pauli toggles at their
terminals, retaining the original order of operations and
fixing any internal order within a Pauli product. A ket is
good if its resulting Pauli followed by the measured syndrome's
decoder correction acts as a scalar on the code.

\subsubsection{No uncharged delay}\label{sec:delay}
In either sector include the incoming and outgoing states of
each date and every intermediate serialized state, even at
one instant. Call a negative edge live. Suppose an edge is
live throughout a full date and that no outgoing edge at its
upper vertex $v$ is ever live in that date. Some terminal lies
on a face containing $v$ in this sector. Otherwise only legal
flips can change the incident edges. A flip with lower corner
$v$ would introduce outgoing edges, and a flip with $v$ as an
intermediate corner requires an outgoing live edge there.
A flip with upper corner $v$ only removes incoming edges.
The final incoming set is nonempty and even, so at least two
of its edges were live throughout. They define the tested pair
of a unique square. Its label is clean since a dirty label
would put a terminal on that square. Its required vote on this
full date would have removed the pair, a contradiction.

\begin{lemma}[A walk]\label{lem:walk}
If a ket is not good, a walk on coarse cells and dates visits
$m\ge L$ distinct face--date terminals in at most $3000m$
slots. A slot permits holding or taking one coordinate step,
periodic in space.
\end{lemma}
\begin{proof}
Work separately in each sector. Index dual vertices by the
lower corners of the corresponding primal four-cubes.
A live edge has a lifetime from its birth to its disappearance
or readout. A rebirth starts a fresh lifetime even if it occurs
at the same instant. An edge live at a shared date boundary
has a portion in each adjoining date, even when one portion
consists just of that boundary state.
Use the following finite directed graph.
\begin{enumerate}
\item Put one sink at each terminal in the sector, located on
its face, and one node on each edge for each date portion of
a lifetime. Include distinct portions separated by a death
and rebirth.
\item A birth at a serialized toggle points to its terminal.
A birth at a legal vote points to both tested edges just before
the flip. Their lower endpoints are the lower endpoint of the
new edge plus one or the other positive unit vector of the
square.
\item A continuation across a date boundary points to the
preceding portion of the same edge. If that portion was
already live at the start of its date, it persisted throughout
a full date, since only the last date can be short. In that case add an
arrow to an outgoing edge live at any time at the upper vertex
in that earlier date if possible, and otherwise to a terminal
containing that vertex by the preceding argument.
\item For every pair of simultaneous incident edge portions
in a date put a contact at their common vertex pointing to
both. For each edge extinguished by a serialized toggle put
a contact at one endpoint pointing to the edge portion and
the corresponding terminal. No other node points to a contact.
\end{enumerate}
All arrows lead to predecessors. Excluding contacts and sinks,
they go to an earlier date or strictly earlier in the order
of births within the date, so there are no directed cycles.

\boldhead{Lifting}
Insert nodes with predecessors first, adding the arrows of a
node at its insertion. Keep a lift to integer coordinates of
each undirected component obtained by forgetting orientations.
A node occupies a point, an edge or a square. Two predecessors
have a specified common point, namely the upper corner at a
vote birth, the upper vertex of the continuing edge, or the
chosen contact point. For predecessors in separate components
translate one lift by periods to identify this point. Within
a single component two different lifts of that point would
already require some width at least $L$. The new node can now
be placed in the coordinate hull of its predecessors. In the
one-predecessor case it lies on or in that predecessor.

Stop as soon as some width of a component is at least $L$.
All widths of the stopped component are at most $2(L-1)$,
since two prior components were aligned at a shared point.
The component includes every predecessor of its nodes.

If neither sector stops, assign each flip to a final graph
component. At a serialized toggle its four incident edge
lifetimes are joined to its terminal at birth or extinction.
At a vote the two tested edges meet, an already live untested
edge meets a tested edge before the flip, and every newborn
edge points to both tested edges. Thus all four boundary edges
are present in the same component with consistent lifts. In
fact the box of width less than $L$ has at most one lift of
each of their vertices. The lifted square lies in that box.
For a component sum its assigned squares modulo two. Every
finished lifetime appears once at birth and once at death,
with its portions joined across dates, and cancels. Its sum
has boundary exactly the surviving edges in that component.
Contacts connect each final syndrome component within a single
graph component. Its lift passes the decoder's tests and its
minimal box lies in the graph component's box. Hence its
chosen filling lifts into the latter box as well. After adding
all such fillings the lifted sum is a cycle in a contractible
box and bounds. Projecting to the torus and summing over
components shows that the corrected ket acts as a scalar on
the code. This proves that a bad ket forces a stop.

\subsubsection*{Seven paths}
Fix a stopped component and a coordinate $i$ of width at
least $L$. Write $[l_b,u_b]$ for the coordinate intervals
of a node and $H=\sum_{b=1}^4 l_b$. Use a deletion construction
in the tradition of Toom contours \cite{sst} and the
\href{https://github.com/Apsiape/autonomous-toom-quantum-memory/blob/db6735439fb6091fbcb6fd8abdd35cac5f7294be/paper/04-contours.tex}{construction of Douglas and Mghirbi}.
For types $b=1,\ldots,4$ choose a predecessor with $l_b$
no larger. Type five chooses either tested edge at a vote
birth. At a continuation it takes the extra predecessor
whenever present, otherwise the same edge in the earlier
date. At a contact it chooses either predecessor. The remaining
two types choose a nonincreasing $l_i$ and a nondecreasing
$u_i$ respectively. All these coordinate choices exist by
the hull property.

Start types one through five together at any node of latest
date. Start the last two at nodes attaining the minimum $l_i$
and the maximum $u_i$, respectively. Group the seven paths as
one formal source for counting. Delete nonterminals in reverse
insertion order. In each remaining undirected component keep
exactly one endpoint of each type. Advance any endpoints at
the deleted node to their chosen predecessors. A split leaves
exactly two pieces with one predecessor in each, since all
nodes pointing to the deleted node have already gone. Create
one auxiliary source at that node and send one new path of
each type to the predecessor in the piece missing that type.
This forced first step can disregard its usual choice rule.
The endpoint invariant is restored, even if no path had
previously reached the deleted node.

At the end each remaining component is a single terminal.
The bipartite multigraph with sources and terminals as vertices
and completed paths as links has exactly one link of every
type at every vertex. Keep its connected component containing
the formal source. It has equally many sources and terminals,
say $m$ of each. The sinks are distinct face--date pairs.
At an auxiliary source the two extreme paths may first choose
different parents, but their intervals overlap. Thus the
increasing path's upper coordinate minus the decreasing path's
lower coordinate is nonnegative after that first step and
cannot decrease later. For the formal source the difference
starts at least $L$. Summing over sources and pairing the two
arrivals at each terminal gives
\begin{equation}\label{eq:width}
 L\le\sum_{\text{retained terminals }z}(u_i(z)-l_i(z))
 \le m ,
\end{equation}
since every terminal is a square.

Remove the formal source and its links temporarily. In any
remaining component the number of lost links is seven times
the excess of terminals over auxiliary sources, by summing
degrees on the two sides. It is positive by original
connectivity, and there are only seven lost links. Thus the
remainder is connected. Replacing links by their actual paths
and restoring the formal source's paths with their separate
starting positions gives a connected spatial and temporal
network. Zero-length paths cause no difficulty. No movement
between the three formal starting positions is needed.

\boldhead{Travel and waiting}
Measure spatial displacements by the lower corners. Call a
step exceptional if it is the first at an auxiliary source,
starts at a contact or ends at a terminal. There are at most
$3m$ such steps per type, since a contact has no incoming
arrow. Each costs at most three spatial steps and decreases
the date by at most one. The largest spatial allowance covers
going from an edge's lower endpoint to its upper endpoint and
then to the minimum corner of a face there. All other steps
are spatial holds or positive coordinate steps. At a vote
in a square of minimum $x$, a newborn edge starts at $x$
and the tested edges start at $x+e_r$ and $x+e_s$. A
continuation either keeps the edge or goes to one starting
at its upper endpoint unless it ends at a terminal.

Sum the changes of $-l_b$ on type $b\le4$ and of $H$ on
type five. Together they telescope to zero since these five
types start together at each source and arrive once each at
every terminal. Away from the exceptions, the first four
contributions are nonnegative and the fifth pays one per
spatial move. Hence type five makes at most $5\cdot 9m=45m$
ordinary spatial moves and its total signed change of $H$
is at most $54m$. The total signed change on any other type
differs only by the starting heights at the formal source,
by at most $8(L-1)\le 8m$. Adding $9m$ to cover negative
exceptional increments and $9m$ for their actual travel
bounds the spatial length per type by $80m$.

Dates are nonincreasing. A nonexceptional type-five hold
across a date boundary must enter a portion born in the
earlier date, since otherwise type five would take the extra
predecessor. Its very next step is therefore a birth arrow,
which is a spatial move or an exception. Charge that hold to
this next step, at most once per step. Thus type five drops
at most $2(45m+3m)=96m$ dates. Every other type drops no
more in total, since the initial five start at a latest date
and all types have identical auxiliary starts and terminal
multisets.

Project the resulting network to the periodic cell and date
lattice and replace each displacement by a unit-step route.
Its length is at most $7(80+96)m$. For a dual face spanning directions $r,s$
with minimum $x$, the primal data face has minimum $x+e_r+e_s$
in this indexing. Connect it with two unit steps, at most
$2m$ more in all.
Traverse a spanning tree twice, inserting a separate hold
for each terminal if necessary. Including the initial slot
uses fewer than $3000m$ slots.
\end{proof}

\section{From local counts to a logical error bound}\label{sec:closing}

We show exactly what the counting argument requires of the
preceding sections. Fix a finite experiment and work in reset
time $\tau$, a fixed positive multiple of laboratory time $t$.
At $t=0$ readout is exact. Otherwise there are
$n=\lceil\tau/T\rceil$ dates, including the possibly short last
one. All distances below are on the four periodic cell
coordinates and the ordinary date coordinate. For balls use
maximum distance. A walk has one site per slot and may hold or
move by one coordinate step between slots.

Use the eight classes of Section~\ref{sec:combine}. A flag
location has one bit, even if many elementary flags occur
there. An individual unit is an occurrence at one charged site,
so separate units of the same insertion may have arbitrarily
distant locations. We use the following inputs together.
\begin{enumerate}
\item At unit generating variables the marked histories sum to
$\N_t$. They admit the input-independent ket resolutions of
Section~\ref{sec:geom}. The local observations on these histories
satisfy \eqref{eq:coefficient} simultaneously for every choice of
required flag locations and observed unit tiles. All unselected
observations are unrestricted. The external shifts are averaged
before norms are taken.
\item Every nonzero resolved ket which fails scalar correction
has the walk of Lemma~\ref{lem:walk}. Each of its distinct
face--date terminals has an explanation by a flag or an ordinary
unit with the class-specific reach of Section~\ref{sec:geom}.
For external insertions only genuine insertions and one copy of
their ordinary units are used in this implication.
\end{enumerate}
For precision, start with all variables present, keeping
signs and monomial choices separate. Suppressing a tile sets
its variable to one and sums its unused shift. A scalar pair
with no remaining mark cancels without changing any test.
The record dilations used to bound grouped maps need not have
individual terms matching their Pauli refinements.
The resolutions may refine a history without changing its
observations. Only the identities at fixed experiment use
absolute convergence of the refined expansion. All norm
estimates below use the grouped maps of \eqref{eq:coefficient}.

\subsection{Finding a short piece of the walk}\label{sec:piece}

Assign one explanation to each of the $m\ge L$ terminals and use
a class explaining at least $m/8$ of them. Write $R$ for an
upper bound on the coordinate-step distance from such a terminal
to its assigned object. Each object can explain at most $M$
distinct terminals for a constant depending only on this reach.
Indeed its neighborhood contains boundedly many cell--dates and
there are only six data faces per cell per date in the sector.
Take $M=12(2R+1)^5$ for both sectors together.
The number of operations on one face does not enter $M$.

Detour from the walk and back to visit each distinct assigned
object of this class once as an observation. Include holds when
objects coincide. Detours can stay in the date interval. There
are $N\ge \xi m$ observations in distinct slots of a walk with
at most $D m$ slots, where $\xi=1/(8M)$ and $D$ depends only
on the walk constant and this class's reach. Partition the
observations in order into full groups of
$q=\lceil\xi L\rceil$ and a possible remainder. There is at
least one full group, and $\lfloor N/q\rfloor\ge N/(2q)$.
The slot intervals from first to last observation of distinct
full groups are disjoint. Some group thus fits in at most
$2Dq/\xi\le C_2 L$ slots with a fixed $C_2\ge1$. For example, with
$D=3000+2R+3$, one may take $C_2=4D/\xi$.
Use just its observations and pad the piece by holds to the
least dyadic $S\ge C_2 L$. These constants and $S$ can be
specified for each class before seeing any history.

\subsection{Extracting a witness from counts}\label{sec:thin}

For flags use $d=1$ and $\gamma=1$. For unit classes take
$\gamma=1$ internally and $\gamma=\beta=a/J_*$ externally,
with $J_*\ge1$. Let $d$ be the least dyadic integer at least
$d_0/\gamma$, with $d_0\ge1$ fixed per unit class. For now
suppose every $d\le L$. Use the grids of Section~\ref{sec:joint},
aligned at zero and clipped in all five coordinates.

In the external class the piece visits at most $C_v L/d$
distinct tiles. Indeed a piece of $d$ slots stays in a ball
of radius $d$ and there are at most $\lceil S/d\rceil$ such
pieces. At every scale $r$, a ball of radius a fixed multiple
of $r$ meets only boundedly many aligned side-$r$ cubes. In
each spatial coordinate cut the periodic interval at the seam,
or take the entire coordinate if covered. Each resulting
interval of length $O(r)$ meets $O(1)$ grid intervals, including
the clipped last one. The date coordinate needs no seam cut.
For integer $s\ge1$ a ball of radius $sr$ meets at most
$F_s=(2s+6)^5$ such cubes, by the two-piece bound in each
coordinate. Consequently $C_v=2C_2 F_1$ suffices.

For the external class retain $\lfloor q_Q/r_0\rfloor$ of the
observed slots in each tile with $q_Q$ observations, using
$r_0=\lceil 2/\beta\rceil\le3/\beta$. Their number is at least
\[
  q/r_0-C_v L/d\ \ge\ \xi\gamma L/3-C_v L/d .
\]
They are dominated tile by tile by the rounded counts for
\emph{every} shift. The marked monomials of genuine insertions
supply at least the chosen ordinary counts, and scalar
insertions can only add counts. Other classes keep all $q$
observations at this step. Set $C_v=0$ for internal units.

For $r=d,2d,\ldots,S$ in increasing order, partition the padded
slot interval into aligned intervals of $r$ slots. Delete all
remaining observations of an interval if it has fewer than
$K\sqrt{r/d}$. The total loss is at most
\[
 \sum_r (S/r)K\sqrt{r/d}
   \le C_s K L/d,\qquad C_s=2 C_2/(1-2^{-1/2}).
\]
For flags choose $K>0$ with $C_s K\le\xi/2$. For units
allow any large $K$ and then take $d_0$ so large that
$(C_v+C_sK)/d_0\le\xi/6$. Thus with $\kappa=\xi/6$ at
least $b_0=\kappa\gamma L$ observations remain in each case.
Here and below constants such as $\kappa$ are local to the
class under consideration.

Call a nonnegative integer tile vector $w$ a witness if it is
binary for flags and satisfies all three conditions below.
\begin{enumerate}
\item Its mass $|w|=\sum_Q w_Q$ is at least $b_0$.
\item Some walk of at most $S$ slots visits all tiles in
$\supp w$.
\item For each occupied tile $Q$ and each indicated scale $r$,
\[
  \sum_{Q'\,:\,\dist(Q,Q')\le r} w_{Q'} \ge K\sqrt{r/d}.
\]
Here the distance is the minimum maximum-coordinate distance
between sites of the two tiles.
\end{enumerate}
The survivor counts form a witness. An interval containing a
surviving observation passed its test, and no later deletion
can remove part of it because all later partitions are coarser
and nested. Its observations are within $r$ steps of each
other. Consequently a failing ket has counts dominating a
witness in at least one class for each shift.

\subsection{Inverting the support indicators}\label{sec:inversion}

For class $j$ let $f_j(y)$ indicate that its count vector
dominates a witness, using only the fixed geometric parameters.
Insert $F=1-\prod_j(1-f_j)$ into the marked expansion at unit
variables and average over all shifts to define the map $\E$.
Here $F$ may also select histories with good kets. This choice
allows an exact algebraic expansion for signed maps.

Within one class write $f=f_j$. On a nonempty support $P$
and strictly positive integer values $x$ there, define
\[
 u_P(x)=\sum_{B\subseteq P}(-1)^{|P|-|B|} f(x\ind_B)
\]
by zero extension, using only $x=\ind_P$ for flags.
As $f(0)=0$, inclusion--exclusion gives
\[
 f(y)=\sum_{\emptyset\ne P\subseteq\supp y}u_P(y|_P),
 \qquad |u_P(x)|\le2^{|P|}.
\]
Indeed the term indexed by $B$ cancels on summing over all
intermediate $P$ unless $B=\supp y$. If $u_P(x)\ne0$, every
$Q\in P$ belongs to some witness dominated by $x$. Otherwise
the summands with and without $Q$ cancel in pairs. For each
contributing $P$ choose one $x$ minimizing $b_P=|x|$ subject
to $u_P(x)\ne0$. A single witness covering all of $P$ need
not exist.

Expand $F$ into nonempty products of distinct $f_j$ with
alternating signs, and expand each $f_j$ as above. For fixed
supports in such a product, require the flags in the specified
flag supports. At the selected unit tiles sum over their
positive values $y$, with the actual coefficients $u_P(y|_P)$.
Everything outside these supports is unrestricted. This is a
linear combination of exactly the maps $\Phi$ in
\eqref{eq:coefficient}. In particular at fixed values the
coefficients do not depend on the shifts, so the shift averages
are taken inside the linear combination before any norm bound.
Every nonzero term has total selected unit count at least
$\sum_{\text{unit }j} b_{P_j}$. Pull this much exponential
decay out of the weighted sum in \eqref{eq:coefficient}.
The resulting diamond norm at fixed supports is at most
$\exp(\sum_j h_j(P_j))$, where
\[
 \begin{aligned}
 h_j(P)&=-(A_j-\log 2)|P| &&\text{for flags},\\
 h_j(P)&=-b_P/2+(C_1+\log 2)|P| &&\text{for units}.
 \end{aligned}
\]
The minimizing vector only bounds the mass. It never replaces
the observed vector inside an inverse coefficient. This use of
the simultaneous estimate allows overlapping supports.

\subsection{Coding a support that can have several witnesses}\label{sec:coding}

Fix a contributing support $P$ and its minimizing $x$. Choose
one representative site per tile by a fixed rule. For each
$Q\in P$ choose a dominated witness through $Q$ and a walk
visiting its support. All representatives of the witness
lie in the ball of radius $3S$ about the representative of
$Q$, since $d\le S$. Take a maximal disjoint subfamily of these
balls, of size $p_*\ge1$. Every representative in $P$ is within
$6S$ of some selected center. The selected witnesses have
disjoint tile supports, so we can subtract them simultaneously
from $x$. If the residual mass is $e$ then
\[
                b_P\ge p_* b_0+e.
\]

For any indicated $r$ let $N_r$ be the number of occupied
aligned side-$r$ cubes, meaning cubes containing a tile of
$P$. We claim
\begin{equation}\label{eq:near}
 N_r\le C_3\left(\frac{p_* L}{r}+
                    \frac{e}{K\sqrt{r/d}}\right).
\end{equation}
Indeed, the cubes within distance $4r$ of the selected walks
are covered by considering $\lceil S/r\rceil=O(L/r)$ pieces
per walk, each of at most $r$ slots. Each piece and its
neighborhood meet only boundedly many cubes by the clipping
argument above. In each farther cube take an occupied tile
$Q$. Its own witness supplies at least $K\sqrt{r/d}$ counts
in tiles at distance at most $r$ from $Q$. None of those tiles
was used in the subtraction. A selected walk visiting one
would be at distance at most $r+d$ from the cube.
Each residual count can be charged by only boundedly many
cubes at this scale, since its representative is within $2r$
of each charging cube. This proves \eqref{eq:near}. Hence
\[
 |P|=N_d\le \sum_{r=d,2d,\ldots,S}N_r
   \le C_4(p_* L/d+e/K).
\]

There is a prefix-free binary description of $P$ whose length
$\ell(P)$ in nats satisfies
\begin{equation}\label{eq:prefix}
 \ell(P)\le p_*\log\!\big(C_5(1+\tau/(TL))\big)
                     +C_5(p_* L/d+e/K).
\end{equation}
Give $p_*$ in unary with a stop bit. Give the side-$S$ cube
of each chosen center by a fixed-length binary index. There
are only $\lceil L/S\rceil^4\lceil n/S\rceil
\le 2+\tau/(TL)$ such cubes. Repeated indices are allowed.
The decoder forms the union of all side-$S$ cubes within
distance $6S$ of the recorded cubes. This list has $O(p_*)$
members and contains every occupied top cube. Send one
occupancy bit per member in a fixed order. In a fixed traversal
from each occupied top cube down to side $d$, send a $32$-bit
mask of the children of each occupied nonleaf cube, recording
absent clipped children as empty. Alignment at zero makes these
partitions nested even at the clipped boundaries. The masks
specify when the traversal ends and recover $P$ without any
walk or mass data. Multiplying bit lengths by $\log 2$ and
using the preceding sum gives \eqref{eq:prefix}. Fix one code
per support. Decoding determines its own stopping point, so
the associated binary cylinder sets are disjoint and
$\sum_P\exp(-\ell(P))\le1$. The constants $C_3,C_4,C_5$ use
only the fixed class geometry and the dimension. In particular
they are independent of $K,d_0,\gamma,T$ once the reach and
walk constant are specified. For explicit upper bounds use
\[
 C_3=\max(2C_2 F_5,F_3),\quad C_4=C_3/(1-2^{-1/2}),\quad
 C_5=\max\{2^{17},32(\log 2)C_4\}.
\]
The $F_5$ term counts cubes near a walk using one cube
neighborhood per piece. The $F_3$ term bounds the reverse
charge to a residual unit. There is a single spatial top cube since $S\ge L$.
Two different date indices with gap $j$ are separated by
at least $(j-1)S+1$ sites in date, even with clipping.
Hence at most thirteen candidates per selected center
need occupancy bits.

The remaining four bits per center cover the unary count,
the index rounding and the factor two in the top-cube bound.

\subsection{Summing the costs}\label{sec:witness-sum}

For flags $|P|=b_P\ge p_*\kappa L+e$ and $d=1$. Choose
\[
 A_j\ge\log 2+1+C_5\max(\kappa^{-1},K^{-1}).
\]
Then $h_j(P)+\ell(P)\le p_*\log(C_5(1+\tau/(TL)))-p_*\kappa L$.
For units set $C_6=C_5+(C_1+\log 2)C_4$. We have
\[
 \begin{aligned}
 h_j(P)+\ell(P)
 &\le p_*\log\!\big(C_5(1+\tau/(TL))\big)
       -\tfrac12(p_*\kappa\gamma L+e)\\
 &\hspace{22mm}{}+C_6(p_*L/d+e/K).
 \end{aligned}
\]
Take $K\ge4C_6$ and then $d_0\ge4C_6/\kappa$ also meeting
the earlier thinning condition. The last term is at most
$(p_*\kappa\gamma L+e)/4$. These choices require only the
geometry of the particular class. Ordinary flags and data
units use absolute reach and hence can be priced before $T$.
Block differences, bad-wire observations and original units
use the original reach, fixed before $k$. Wire differences,
path units and external units use the final reach. This is
the order of Lemma~\ref{lem:joint}. Only the explicit time
factor needs the final conversion from dates to laboratory
time. The external $d_0$ is the constant $d_*$ of that lemma.

Since $\gamma\ge a/J_*$, there are fixed device-dependent
$M_0\ge1$ and $c>0$ such that, for every class,
\[
 h_j(P)+\ell(P)\le p_*\log B,\qquad
 B=M_0(1+t/L)e^{-caL}.
\]
If $B\le1$, then $p_*\ge1$ implies
$\sum_P\exp(h_j(P))\le B\sum_P\exp(-\ell(P))\le B$.
Thus each product with $s$ distinct classes costs at most
$B^s$, by summing the simultaneous bound over the separate
supports. There is no independence assumption. Adding all
nonempty products yields
\[
           \dn{\E}\le(1+B)^8-1\le255B .
\]

\subsection{Duality for arbitrary joint inputs}\label{sec:duality}

Let $\mathcal G=\N_t-\E$. In its expansion with multiplier
$1-F$, for every shift every nonzero resolved ket acts as a
scalar after syndrome correction and decoding. The measurement
retains only the matching syndrome on the bra. To see the
resulting linear form, keep the corrected ket resolutions fixed.
Expand remaining finite-dimensional operations
as a sum of left and right multiplications, refining on the
auxiliary and environment legs in matrix units. For a fixed
pair of input environment indices $i,j$ and a fixed resolved
term, the output on $X\otimes\ketbra{i}{j}$ has a scalar
left factor on the logical space and an arbitrary fixed right
factor. The scalar includes contractions on the other registers. Neither
factor depends on the logical matrix $X$. This uses the same
input-independent resolution as in Section~\ref{sec:geom}.

Summing and taking limits preserves this linear form, since
right multiplication maps form a closed subspace in finite
dimension. Write
\[
 \mathcal G(X\otimes\ketbra{i}{j})=X R_{ij},\qquad
 D=\sum_{i,j}R_{ij}\otimes\ketbra{j}{i}.
\]
The reversed indices give
$\mathcal G(W)=\Tr_E(WD)$ on \emph{all} joint inputs $W$.
By trace preservation of the physical $\N_t$,
\[
 \Tr[W(I-D)]=\Tr[\E(W)],\qquad
 \op{I-D}=\sup_{\|W\|_1\le1}|\Tr[W(I-D)]|\le\dn{\E}.
\]
This duality uses arbitrary complex matrices and requires no
Hermiticity of $D$. Right multiplication by $D-I$ has trace
norm cost at most $\op{D-I}$ also after tensoring with any
identity. Partial trace is contractive on all matrices by
duality with $Z\mapsto Z\otimes I_E$. We obtain
\[
 \dn{\N_t-\Tr_E}
   \le \dn{\E}+\dn{\mathcal G-\Tr_E}
   \le2\dn{\E}\le510B
\]
in the regime considered.

The difference of two channels always has diamond norm at
most two, which also suffices for $B>1$. If any tile side
exceeds $L$, then $aL<2J_*\max_j d_{0,j}$, since
$d<2d_0/\gamma$ for the unit classes. Increasing the fixed
prefactor to
\[
 C\ \ge\ \max\!\left\{510M_0,\,
               2\exp\!\left(2cJ_*\max_j d_{0,j}\right)\right\}
\]
covers this case as well. This reduces sufficiency to the
simultaneous parameter choices for Lemmas~\ref{lem:joint}
and~\ref{lem:walk}. The bounds throughout are uniform in
the shared environment, logical correlations and reference.

\section{A simultaneous choice of constants}\label{sec:scale-ledger}
Here is an explicit order for the inequalities in the fixed-law
argument. Let $\rho=u_-+u_+$ in laboratory units, so the elapsed
time in the proof is $u=\rho t$. Write $\widehat{\B}=\B/\rho$
and $\widehat\eta_\alpha=\eta_\alpha/\rho$. All generator prices
and design fields below are in these normalized units. We can
suppose $u>0$, since the channel at zero time is exact.

Use the thinning and pricing choices of
Section~\ref{sec:closing}. Choose $A_j,d_{0,j}$ with the
associated dyadic $d_D,d_I,d_N$ and $d_*=d_{0,V}$.
Put $C_t=\max_j C_{5,j}$. Among the counting parameters
only those for external units, including the contour,
tile side, shift range and witness mass threshold, need
depend on $\alpha$.
\boldhead{Contact and exclusion budgets}
Let $N$ be the number of elementary choices at one location,
respectively $N_o,N_b,2N_w,N_w$. Set
$\ell(A,N)=e^{-A}/(2e\max(1,N))$. For an elementary price
$x\le\ell(A,N)$ before compression, a compression log cost
at most one leaves
$(1+e x)^N-1\le2N e x\le e^{-A}$. Denote the four targets
by $\ell_o,\ell_b,\ell_p,\ell_w$. They can be set at their
respective stages below.

Let $g_*=\max(2,\sup_j|\Gamma_j|)$ and
$D_*=\sup_j|D_j|$. For the union of exclusions a valid
bound on original site-dates per elementary selection is
\[
 M_I=(W+2)\big((h+29)(1+g_* N_b)+D_*\big).
\]
Only ordinary and block selections demand original exclusions.
Thus we may take $K_I=M_I$ in the remnant bound.
Write $J_R$ for a bound on the number of wires with $R_j$
containing one fixed original site. The corresponding bound
for all compressed site-dates, including wire exclusions, is
\[
 M_N=\max\{(1+kJ_R)M_I,\ k(W_w+2)\}.
\]
Take $K_{\rm all}=M_N$.
A union of overlapping exclusions costs at most the sum of
these individual bounds. Thus it suffices to take
\begin{align*}
 E_I&=\min\{(2M_I)^{-1},(2n_0d_I^5)^{-1}\},
 & \epsilon_I&\le E_I,\\
 E_N&=\min\{(4M_N)^{-1},(2b^4d_N^5)^{-1}\},
 & \epsilon_N&\le E_N,\\
 \widehat c_0&=\min\{(4M_NTJ_*)^{-1},
              (b^4T(2d_*J_*)^5)^{-1}\},
 & \widehat\eta_\alpha&\le\widehat c_0 a^4 .
\end{align*}
Indeed $M_I\epsilon_I+M_N(\epsilon_N+TJ_*\widehat\eta_\alpha)
\le1$. The internal tile budgets follow from
\eqref{eq:internal-price} and the data choice below. Charge
both endpoints if they share a date. An allowed endpoint
gate channel $\mathcal U$ contributes
$\mathcal U+(m-1)(\mathcal U-\id)$ in place, and a forbidden
gate contributes $\id$. Thus there is no unmarked volume
charge. A shift costs at most twice the exponentially
weighted gate difference. This also applies when allowed and
forbidden gates alternate.

For an external label let $q$ count the selected sites of
$Y'$, with each site counted once. At each instant combine
the genuine shift and the real part of the scalar exponent
before summing absolute costs. With $v$ in reset units the
upper bound is
\[
 v\big(|m-1|^2+2\operatorname{Re}(m-1)\big)
 =v(e^{\beta q}-1)\le v\beta q e^{\alpha|Y|}.
\]
For forbidden labels the omitted square term is nonnegative,
and their compression remnants were already charged.
This uses $\beta=a/J_*$ and $q\le|Y'|\le J_*|Y|$.
For any selected site at most $J_*$ microscopic sites
(including wire and idle sites) have cones reaching it.
Thus summing over
the labels through that site costs at most
$\beta J_* \widehat\eta_\alpha$. No additional arity factor
is needed. Taking $d_*=d_{0,V}$ gives
\[
 \lambda_V d_V^5\le b^4 T\widehat c_0 a^5
               (2d_*J_*/a)^5\le1 .
\]
These bounds are uniform in the phases of the variables.

\boldhead{Order of the design choices}
First use the absolute geometry for ordinary flags and raw
data, obtaining $A_o,d_D$. The data insertion is the
unrotated one-site law. It cannot by itself make a block
unavailable in a future lookback. Only a protected vote on
its date can forbid it, and allowing the next date in the
marking rule is sufficient. Changes of this generator under
the circuits belong to the implementation budgets. Choose
\[
 0<T<1,\qquad 12eT\dn{\widehat{\B}}d_D^5\le1 .
\]
At this fixed $T,p$, take $h$ sufficiently large and odd
for Lemma~\ref{lem:ord} and $e^{-A_h/6}\le\ell_o$.
In particular, for $f_{\min}=1-e^{-9T/20}$ require
$2\pi/(3h f_{\min})<9T/20$ and
$2\pi^2/(9h f_{\min}^2)<\pi/12$. These ensure the
designated wait fits the date and the high-side probability
is at least $1/2$. Here $N_o$ is independent of $h$.
More explicitly, if the disjoint health and one-date
bounds per test are $\exp(-c_H h^{1/3})$ and $C_Fh^{-1/3}$
and $\chi$ colors suffice for the one-date conflicts,
one can take
\[
 A_h=\tfrac12\min\left\{
 \frac{c_Hh^{1/3}}{W+2},\quad
 \frac{(\log h)/3-\log C_F}{\chi}\right\}.
\]
Both entries diverge at fixed $T,p$.

Now fix the original architecture, $W$, the terminal lists,
the coarse routing spans and the bounds for the old circuit
cones, including $J_R$ and $R_*=\sup_j|R_j|$. Use the
resulting geometry for $A_b,A_p,d_I$. This also fixes $E_I$.
The original portion of $\epsilon_I$ excluding the conditional
wire terms can be bounded by
\[
  B_1/g+B_2(g)/\Lambda_0+B_3(g,\Lambda_0)\theta
                +B_4(g,\Lambda_0,\theta)/\Delta .
\]
The constants include support weights and both endpoints.
This follows from the two finite rotations in
Lemma~\ref{lem:rot}, smooth variation of the high-side
overlaps and the exact selected link at the inverse overlap.
Its divergent off-energy part enters $B_4$ only after
$\theta>0$ is fixed. Retained cross terms remain in the
reference Hamiltonian. Make each summand at most $E_I/8$,
in order, taking $\theta$ within the gap regime. Choose
$\Delta$ large enough also for
\[
 \delta_b\exp(2^{w_0}TJ_0)\le\ell_b .
\]
The contact constants are independent of $\Delta$. Even
for a contact on several selected blocks, the product of
the gap-choice factors is bounded by assigning a factor two
to each selected incidence, hence at most $2^{w_0}$ per
contact. A single contact is integrated only once.

Fixing these fields fixes $C_{\rm orig}$ in
\eqref{eq:cintegral}. Take a sufficiently large admissible
$k=2^r-1$ with
\[
 J_R e^{R_*}C_{\rm orig}k^{-1/8}\le E_I/2,\qquad
 \exp\!\left[-\frac{c_{\rm wire} k^{1/4}}{6(W_w+2)}\right]
 \le\ell_p .
\]
Use the constant of Lemma~\ref{lem:joint-wires} and choose
$W_w$ to be the least integer satisfying
\[
 W_w T\ge\max\{C'_p,3\}\log(k+1).
\]
Thus $W_w=O_{p,T}(\log(k+1))$ meets the mixing and drift bounds.
The conditional insertion is charged on $R_j$ alone. Its
wire label is preserved, so no factor $e^k$ enters the
first inequality. Both $N_w$ and the original reach for
bad-wire observations were fixed before this choice.

Fix the routing, $b$, the mirror couplings at port tolerance
$\sigma/(2k)$, and the final circuit bounds, enlarging
$J_*$ to at least one. Now choose $A_w,d_N,d_*$ by the final
geometry. This fixes $E_N$ and $\widehat c_0$. Put
\[
 Q_*=\sup_{j,u}\big(\op{Q_j(u)}+e^{|R_j|}\op{C_j(u)}\big).
\]
This is finite independently of the two remaining fields.
Only these contacts reach selected wire differences. A
contact costs twice its norm on splitting the commutator
and at most another factor two for telescoping. Its full
marked value is included here. For a complex multiplier $m$
split the Hermitian terms $Q_j$ and $C_j$ separately, keeping
$m$ as a scalar. It suffices that
\[
 \epsilon_N\le E_N,\qquad \delta_w e^{4TQ_*}\le\ell_w .
\]
Both errors are bounded for large fields by
$B_5/\sqrt{\Omega}+B_6(\Omega)/\Theta$ with finite constants
at this stage. For frequency differences with nonzero
exchange part $\omega$, take
$\Theta|\omega|\ge 2\Omega|d_j\omega_z|$ for each discarded
pair, where $\omega_z$ is the difference for the longitudinal
field. We may also impose $\Theta\ge\Omega^2$ and
$\Omega|\omega|\ge2d_j|\omega_z|$ for all these pairs,
as used in Section~\ref{sec:wires}. Pairs with zero exchange part use $\Omega$ alone.
The circuit bounds follow by the finite Taylor expansions
in Section~\ref{sec:wires}. Take $\Omega$ and then $\Theta$
to make each summand at most
$\min(E_N,\ell_w e^{-4TQ_*})/2$.
All circuit bounds can use maxima over local layer patterns,
since bounded depth and degree leave finitely many patterns,
even when the analytical gate ordering varies with $L$.

\subsection{Finite calibration tolerance}\label{sec:round-H}
We can even round all engineered coefficients once for all
volumes for this prescribed law. In the last minimum use $E_N/2$ in place of
$E_N$, leaving half the path budget unused. Keep the ideal
analysis circuits fixed. Combine all engineered terms at
each site and each unordered edge separately, including
the intrinsic cancellations. Change each resulting Hermitian
matrix by at most $\rho\delta$ in laboratory operator norm,
using the same choice on every translate and keeping zero
couplings zero. In normalized units include each resulting
commutator, conjugated intact, in $E_{\rm path}$ with the
full enlargement of its support. Its diamond norm is at most
$2\delta$ and its enlargement has size at most $2J_*$.
At most $9J_*$ such labels reach a given site by reverse
incidence and the degree bound of eight. Thus
\[
     18T J_* e^{2J_*}\delta\le E_N/2
\]
suffices. The actual generator still differs by a Hamiltonian
and the compression argument applies unchanged. This permits
dyadic real and imaginary entries in the fixed laboratory
basis, with a single positive tolerance independent of
$\alpha,L,t$. The prescribed generators $\B_i$ are unchanged.

\subsection{Return to physical units}\label{sec:lab}
Multiply the normalized design fields and $\widehat c_0$
by $\rho$. With the minimum over the eight classes set
\begin{align*}
 c&=\min_r\frac{\kappa_r}{4J_*},\qquad
 d_{\rm cap}=\max(d_D,d_I,d_N,2d_*J_*),\\
 C&=\max\{510 C_t\max(1,\rho/T),\,2e^{c d_{\rm cap}}\}.
\end{align*}
If any side exceeds $L$ then $aL\le d_{\rm cap}$. Otherwise
the per-support estimate and prefix sum use
$B=C_t(1+u/(TL))e^{-caL}$. For $B\le1$ the eight-class
union costs at most $255B$ and trace duality gives $510B$.
For $B>1$ the channel bound of two suffices. The external
counting parameters may depend on $\alpha$. The design, the
recovery and all three final constants precede $\alpha$. At
arity at most $m_0\ge1$, taking $\alpha=1/m_0$ costs at
most $e$ in the incident sum, giving the unweighted threshold
$\rho\widehat c_0/(e m_0^4)$.

These choices establish the positive direction of
Theorem~\ref{thm:main}. The opposite direction is proved in
Section~\ref{sec:reset-necessity}.\hfill$\square$

\section{Quantitative constraints on any design}\label{sec:limits}

Return to laboratory units. Throughout this section
the environment is trivial. Use the notation of
Section~\ref{sec:reset-necessity}. The Hamiltonian,
encoding and common readout may be arbitrary. Access to every
physical qubit at readout is allowed.

\subsection{The distance to unital generators}

\begin{proposition}\label{prop:unital-distance}
Put $\delta=\op{\B(I)}$. The diamond distance of a one-qubit
Lindblad generator $\B$ to the set of unital Lindblad generators
is exactly $\delta$.
\end{proposition}

\begin{proof}
Testing on $I/2$ gives the lower bound since $\B(I)$ is
traceless Hermitian and $\|\B(I)/2\|_1=\delta$.
The complex-linear involution
\[
 J(X)=\sigma_y X^{\mathsf T}\sigma_y=\Tr(X)I-X
\]
reverses multiplication and preserves adjoints. Thus
$J\D[L]J=\D[J(L^\dagger)]$, while
$J(-i[H,\cdot])J=-i[H,\cdot]$.
Consequently $\B_0=(\B+J\B J)/2$ is Lindblad.
Trace annihilation gives
\[
  \B_0(I)=0,\qquad (\B-\B_0)(X)=\Tr(X)\B(I)/2.
\]
After tensoring with an arbitrary identity map this difference
takes a partial trace and tensors with $\B(I)/2$. A partial
trace has induced trace norm one by operator norm duality,
also on non-Hermitian inputs. Tensoring multiplies the trace
norm by $\delta$, attaining the lower bound.
\end{proof}

\subsection{Cost on the entire register}\label{sec:global-cost}
With the environment trivial, even allowing multi-spin
signed terms, the exact minimum of $\eta_\alpha$ required to
make the entire generator unital is $e^\alpha\delta$.
For $\delta>0$ test the normalized identity against the
observable $\B(I)/\delta$ at site $i$, extended by identities.
Its operator norm is one. The Hamiltonian gives zero,
a perturbation on a set missing $i$ gives zero by the
traceless test there, and the native sum gives $\delta$.
Thus cancellation requires
\[
 \delta\le\sum_{Y\ni i}\dn{\V_Y}
          \le e^{-\alpha}\eta_\alpha .
\]
Replacing each law by $\B_0$ attains this bound. For zero
drift the minimum is zero. This is a cost for unitalization.
A different attack could destroy memory for less.

At $\alpha=1$ the allowed replacement
$\V_{\{i\}}=\B_0-\B$ on every spin costs exactly $e\delta$ in
\eqref{eq:strength}. The resulting total law is Lindblad, the environment law
is zero, and the separate signed differences are allowed.
If $c_0>e\delta$, the additional rate
$\nu=(c_0/e-\delta)/4$ leaves the price at most
$e(\delta+2\nu)<c_0$, and \eqref{eq:unital} contradicts
\eqref{eq:result}. The same replacement alone destroys storage at
equality when $\delta>0$.

\begin{corollary}\label{cor:endpoint}
Suppose $\delta>0$. There is a constant $\kappa>0$ depending
only on $\B$ such that for any Hamiltonian, replacing every
one-spin law by the $\B_0$ above gives
\[
 F(\rho_t)\le e^{-\kappa t}F(\rho_0),\qquad
 \|\rho_t-\tau\|_1\le\sqrt{2N\log 2}\,e^{-\kappa t/2}.
\]
Thus a positive threshold in Theorem~\ref{thm:main} necessarily
satisfies $c_0<e\delta$.
\end{corollary}

\begin{proof}
Choose traceless jumps $L_j=A_j+iB_j$ with Hermitian traceless
$A_j,B_j$. Subtracting a scalar is legitimate because
$\D[L+zI]-\D[L]$ is commutation with
$(\bar zL-zL^\dagger)/2$, an anti-Hermitian matrix.
Spin reversal replaces each such $L_j$ by $-L_j^\dagger$.
The dissipator of $\B_0$ is therefore
$\sum_j(\D[A_j]+\D[B_j])$. As
\[
 \B(I)=\sum_j[L_j,L_j^\dagger]=-2i\sum_j[A_j,B_j]\ne0,
\]
at least one pair has linearly independent real coefficient
vectors in the Pauli basis. The sum of the outer products of
all these vectors with themselves has rank at least two.
In its orthonormal eigenbasis the dissipator is
$\sum_{s=1}^3 q_s\D[P_s]$, where the $P_s$ are Pauli matrices
along orthogonal axes and $q_1\ge q_2\ge q_3\ge0$ with $q_2>0$.
This follows by expanding each quadratic dissipator in its
Pauli coefficients.

At a fixed site $i$ write $T_s(X)=(X+P_sXP_s)/2$, with the
identity implicit elsewhere. The first two conjugations
commute as maps, and $T_1T_2=T_2T_1=R_i$ by the Pauli twirl.
Each gain $G_s=S(T_s\rho)-S(\rho)$ equals
$D(\rho\Vert T_s\rho)$ because $\log(T_s\rho)$ is invariant
under that conjugation. By data processing,
\[
 S(R_i\rho)-S(T_1\rho)
 =D(T_1\rho\Vert T_1T_2\rho)
 \le D(\rho\Vert T_2\rho)=G_2 .
\]
Thus $G_1+G_2\ge S(R_i\rho)-S(\rho)$. Since
$\D[P_s]=2(T_s-\id)$, the entropy derivative from this site
is at least $2\sum_s q_sG_s$ by concavity along the segment
to $T_s\rho$. Equivalently one can use the identity
\eqref{eq:reset-production} with $R_i$ replaced by $T_s$.
The Hamiltonian contribution vanishes by cyclicity of trace.
Summing gives $\dot F\le-2q_2 F$ by \eqref{eq:reset-gains}.
The same full rank argument and Pinsker estimate as in
\eqref{eq:unital} give the claim with $\kappa=2q_2$.
At price $e\delta$ take $t_N=2\log(N)/\kappa$ and the same
two logical inputs to exclude equality.
\end{proof}

\subsubsection{Common thresholds}\label{sec:common-threshold}
The obstruction applies to any admissible homogeneous assignment.
It also gives $c_0<e\inf_{\B\in\mathcal A}\op{\B(I)}$
for a nonempty bounded family $\mathcal A$ sharing a design
and constants. To include an unattained infimum, take a
norm-convergent subsequence $\B_n\to\B_\infty$ approaching it.
The limit generates channels by continuity of exponentiation
and closedness of channels. If the infimum is zero then some
member already violates the preceding necessary condition.
Otherwise write $\delta_n=\op{\B_n(I)}$ and
$\delta_*=\op{\B_\infty(I)}>0$. At $c_0=e\delta_*$ choose
on each site the convex combination
\[
 (1-\delta_*/\delta_n)\B_n+(\delta_*/\delta_n)(\B_n)_0 .
\]
The price is exactly $e\delta_*$ and the new law converges to
$(\B_\infty)_0$. For each fixed $L,t$, the asserted bound
would pass to this limiting law by continuity in finite
dimension, before taking $L\to\infty$. This contradicts the
endpoint estimate. For the family in \eqref{eq:family} the
infimum is $\delta_0$, attained by scaling any member down to
that drift. The common homogeneous assignment and maximally
mixed auxiliaries are among the choices allowed there.

\subsection{An entropy budget for heterogeneous reservoirs}

Let $\B_i$ now denote possibly different one-spin generators
and put $\delta_i=\op{\B_i(I)}$. Add independent resets of
rate $\nu>0$ to every site. Define, for $x\ge0$,
\[
 g(x)=\sup_{-1<m<1}\{xm+\tfrac12\log(1-m^2)\}
 \le \min\{x,x^2/2\}.
\]
The linear upper bound uses $m\le1$ and the quadratic bound
uses $\log(1-m^2)\le-m^2$. The function being optimized has
negative second derivative and its unique maximizer is
$2x/(1+\sqrt{1+4x^2})$, including zero at $x=0$.

\begin{proposition}\label{prop:heterogeneous-budget}
For every initial state,
\begin{equation}\label{eq:biased-converse}
 F(\rho_t)\le e^{-\nu t}F(\rho_0)
      +(1-e^{-\nu t})\sum_i g(\delta_i/\nu).
\end{equation}
If $d$ equiprobable messages are recovered with average error
$\epsilon$ from the device alone, then
$(1-\epsilon)\log d-\log 2$ is at most the right side with
$F(\rho_0)$ replaced by $N\log2$.
\end{proposition}

\begin{proof}
Write $K$ for the native law, including the Hamiltonian.
Differentiate the data processing inequality
$D(e^{sK}\rho\Vert e^{sK}\tau)\le D(\rho\Vert\tau)$ at
$s=0^+$. Since $\tau=I/D_N$, the differential of the logarithm
there is multiplication by $D_N$. This gives
\[
 0\ge\Tr[K(\rho)\log\rho]-D_N\Tr[\rho K(\tau)],
 \qquad
 \dot F_{\rm native}\le\sum_i\Tr[\rho\B_i(I)] ,
\]
where the last expression embeds each one-spin operator at $i$.
For $\delta_i>0$ measure $\B_i(I)/\delta_i$, with outcomes
$\pm1$, and let $m_i$ be its expectation in $\rho$. Its
mean in $R_i\rho$ is zero. Data processing gives
\[
 D(R_i\rho\Vert\rho)\ge
 D\big((1/2,1/2)\Vert ((1+m_i)/2,(1-m_i)/2)\big)
 =-\tfrac12\log(1-m_i^2).
\]
For a zero drift site take $m_i=0$ and use nonnegativity.
Combining \eqref{eq:reset-production} and \eqref{eq:reset-gains}
gives $\dot F\le-\nu F+\nu\sum_i g(\delta_i/\nu)$.
Integration and the positive definite approximation used for
\eqref{eq:unital} prove \eqref{eq:biased-converse}.

Let $M$ be the uniform message, $\widehat M$ its estimate,
$\rho_m$ the conditional device outputs and $\bar\rho$ their
average. Conditioning on whether the estimate was correct gives
$H(M\mid\widehat M)\le\log2+\epsilon\log d$.
Apply data processing under the readout to $\rho_m,\bar\rho$
and average to obtain
\[
 (1-\epsilon)\log d-\log2
 \le I(M:\widehat M)
 \le d^{-1}\sum_m D(\rho_m\Vert\bar\rho)
 =d^{-1}\sum_m F(\rho_m)-F(\bar\rho).
\]
Use $F(\bar\rho)\ge0$ and $F(\rho_{m,0})\le N\log2$
for each initial message state to finish.
\end{proof}

Consequently, for fixed $\nu>0$ and $t_N\to\infty$, if
$\sum_i g(\delta_i/\nu)=o(N)$ then any message sequence with
$\liminf_N(\log d)/N>0$ must have success probability tending
to zero. This applies to $o(N)$ biased spins of uniformly bounded
drift. It does not preclude a fixed number of stored qubits.

\subsection{Information inequalities used in the converse}
\label{sec:converse-information}

Here are details that make the entropy argument independent of
any logarithmic Sobolev or hypercontractivity theorem.
For positive definite density matrices $\rho,\sigma$ the usual
integral for $-\log$ gives
\[
 D(\rho\Vert\sigma)=
 \int_0^\infty
 \left(\langle\rho,(L_\sigma+uR_\rho)^{-1}\rho\rangle
                 -\frac{1}{1+u}\right)du,
\]
where the inner product is Hilbert--Schmidt and $L_\sigma,R_\rho$
are left and right multiplication. In eigenbases of $\sigma$ on
the left and $\rho$ on the right, the first term is the sum of
$r_j|\langle i_\sigma|j_\rho\rangle|^2/(s_i/r_j+u)$ for
eigenvalues $s_i,r_j$, which verifies the formula.

For each $u>0$ the first term is the supremum over matrices $W$
of
\[
 2\operatorname{Re}\Tr(\rho W)
 -\Tr(\sigma WW^\dagger)-u\Tr(\rho W^\dagger W),
\]
by completing the square. For any channel $\Phi$, its adjoint
$\Phi^*$ is unital and completely positive, so
$\Phi^*(W^\dagger W)\ge\Phi^*(W)^\dagger\Phi^*(W)$ and similarly
for $WW^\dagger$. This follows by applying the amplified map to
the positive block matrix with rows $(W^\dagger W,W^\dagger)$ and
$(W,I)$ and taking its Schur complement. Each test $W$ on the
outputs is thus bounded by the test $\Phi^*(W)$ on the inputs.
Integration proves data processing,
$D(\Phi\rho\Vert\Phi\sigma)\le D(\rho\Vert\sigma)$.
One can restrict to the support of $\sigma$ at input and of
$\Phi\sigma$ at output when $\supp\rho\subseteq\supp\sigma$.
For singular $\rho$ within that support, mix it first with a
positive fraction of $\sigma$ and use continuity there. If
support containment fails, the right side is infinite.

Tracing to a scalar gives nonnegativity. Taking the partial
trace over $C$ in
$D(\rho_{ABC}\Vert\rho_A\otimes\rho_{BC})$ gives
$S(A\mid BC)\le S(A\mid B)$, where
$S(A\mid B)=S(AB)-S(B)$. This is the needed strong subadditivity.
Finally measure the positive spectral subspace of $\rho-\sigma$,
giving probabilities $p,q$ with $p-q=\|\rho-\sigma\|_1/2$.
Binary relative entropy as a function of $p$ vanishes with
its first derivative at $p=q$ and has second derivative
$1/[p(1-p)]\ge4$. Thus data processing gives Pinsker's inequality
$D(\rho\Vert\sigma)\ge2(p-q)^2=\|\rho-\sigma\|_1^2/2$,
with endpoints by continuity or the support convention.

\subsection{A direct proof of the faster entropy rate}
\label{sec:direct-fast-decay}
\begingroup
\newcommand{\QCEnt}{\operatorname{Ent}}
\newcommand{\QCEnergy}{\mathcal E}
The exponent $\kappa$ in Corollary~\ref{cor:endpoint} can be
increased to $4(q_2+q_3)$. We give details, including the
matrix estimate used for tensor products, to keep this refinement
independent of a hypercontractivity assumption. This
rate also follows from King's normalized Schatten inequality
\cite[Thm.~1, Eq.~(13)]{king}. For the product of the
dissipative evolutions the one-site gap is
$\lambda=2(q_2+q_3)$. Use exponents $p,q$ with
$q-1=e^{2\lambda t}(p-1)$ on $2^N\rho$ and take the
right derivative at $p=1$ of the log norms. For $W=2^N\rho$
it is
$\left.\frac{d}{dp}\log\big[(2^{-N}\Tr W^p)^{1/p}\big]\right|_{1^+}
=F(\rho)$, so the product step contracts $F$ by
$e^{-2\lambda t}$. Interleaved unitaries leave $F$
unchanged. The product formula gives the same estimate.
We include the direct proof because the exact drift dependence
will be useful below. All Schatten norms
in this subsection use the ordinary trace.

\paragraph{A block inequality.}
For $X=\left(\begin{smallmatrix}A&B\\ B^\dagger&C\end{smallmatrix}\right)
\ge0$ with square blocks of size $d$, set
\[
 S_p=
 \begin{pmatrix}\|A\|_p&\|B\|_p\\\|B\|_p&\|C\|_p\end{pmatrix}.
\]
We give a determinant proof of the following part of
King's compression inequality (\href{https://arxiv.org/abs/quant-ph/0302069v2}{arXiv:quant-ph/0302069v2}, Thm.~1, Eq.~(5)),
\begin{equation}\label{eq:qubit-compression}
 S_p\ge0,\qquad \Tr X^p\ge\Tr S_p^p,\qquad 1<p<2.
\end{equation}
Write $B=\sum_{j=1}^r b_j u_jv_j^\dagger$ using the positive
singular values, and set $a_j=u_j^\dagger Au_j$,
$c_j=v_j^\dagger Cv_j$. If $r=0$ the claim is immediate.
Otherwise $b_j^2\le a_j c_j$ by positivity of the corresponding
two-dimensional compression. Hence by Cauchy--Schwarz and scalar
Jensen in eigenbases of $A,C$,
\[
 \sum_j b_j^p\le
 \bigl(\textstyle\sum_j a_j^p\bigr)^{1/2}
 \bigl(\textstyle\sum_k c_k^p\bigr)^{1/2}
 \le(\Tr A^p\Tr C^p)^{1/2}.
\]
This proves $S_p\ge0$.

Complete both singular bases, padding the list with zeros.
For $t>0$, $X+tI$ in these bases is a Gram matrix of
independent vectors $f_i,g_i$ with
\[
 \|f_i\|^2=a_i+t,\qquad \|g_i\|^2=c_i+t,\qquad
 \langle f_i,g_j\rangle=b_i\delta_{ij}.
\]
Put $V_i=\operatorname{span}\{g_j:j<i\}$ and
$U=\operatorname{span}\{f_j:1\le j\le d\}$.
Write $h_i=\dist(g_i,V_i)^2$ and $k_i=\dist(g_i,V_i+U)^2$.
Gram--Schmidt in the order of all $f$'s followed by all $g$'s gives
\begin{equation}\label{eq:minor-comparison}
 D_t:=\frac{\det(X+tI)}{\det(A+tI)\det(C+tI)}
 =\prod_i\frac{k_i}{h_i}
 \le\prod_{i=1}^r\left(1-\frac{b_i^2}{(a_i+t)(c_i+t)}\right).
\end{equation}
Indeed $f_i\perp V_i$, so projecting out just this
extra direction reduces $h_i$ by $b_i^2/(a_i+t)$.
Since $h_i\le c_i+t$, the factorwise estimate follows.

For $1<p<2$ there is a positive constant $h_p$ such that
\[
 x^p=h_p\int_0^\infty t^{p-1}
 \bigl(x/t-\log(1+x/t)\bigr)\,dt,\qquad x\ge0 .
\]
This follows by scaling, with convergence at zero and infinity
from the two strict inequalities on $p$.
In the trace formula for $\Tr X^p-\Tr A^p-\Tr C^p$ the
linear terms cancel, and the remaining integrand after the
factor $h_pt^{p-1}$ is $-\log D_t$. Use the preceding bound
and substitute $t=b_j s$ separately for each $j$. The difference
of traces is bounded below by
\[
 h_p\int_0^\infty s^{p-1}
 \sum_{j=1}^r b_j^p\,\phi_s(a_j/b_j,c_j/b_j)\,ds,\qquad
 \phi_s(x,y)=-\log\left(1-\frac{1}{(s+x)(s+y)}\right).
\]
For $s>0$ this function is decreasing in each argument and
jointly convex on $x,y>0$, $xy\ge1$. Indeed the domain is
convex, and the power series for $-\log(1-z)$ gives a sum
of positive log-convex functions there. Write $b=\|B\|_p$.
Under the weights $b_j^p/b^p$ the mean of $a_j/b_j$ is at
most $\|A\|_p/b$ by H\"older and $\sum_j a_j^p\le\Tr A^p$.
The same holds for $c_j$ with $C$. Thus Jensen bounds the
sum in the integrand below by
$b^p\phi_s(\|A\|_p/b,\|C\|_p/b)$.
Reversing the change of variables for the scalar blocks of
$S_p$ gives exactly
$\Tr S_p^p-\|A\|_p^p-\|C\|_p^p$. This proves
\eqref{eq:qubit-compression}.

\paragraph{A logarithmic Sobolev inequality.}
For a positive matrix $Y$ of size $m$ define
\[
 \QCEnt_m(Y)=\Tr(Y\log Y)-(\Tr Y)\log(\Tr Y/m),
\]
with $0\log0=0$. Put $S=S_2$ in the block notation above.
At $p=2$ equality holds in \eqref{eq:qubit-compression}.
Taking the derivative from the left yields
\begin{equation}\label{eq:block-entropy}
 \QCEnt_{2d}(X^2)
 \le \QCEnt_2(S^2)
       +\sum_{\mu,\nu=1}^2 \QCEnt_d(|X_{\mu\nu}|^2).
\end{equation}
For clarity, the derivative of the left trace at $2$ is
$\tfrac12\Tr X^2\log X^2$. The derivative of the right trace
is $\tfrac12\Tr S^2\log S^2+2\Tr(SS'_2)$, with
$S'_2=(dS_p/dp)|_{p=2}$. For any nonzero block $W$, writing
$w=\|W\|_2$, one has
\[
 4w\,\frac{d}{dp}\|W\|_p\bigg|_{p=2}
   =\Tr(|W|^2\log |W|^2)-w^2\log w^2.
\]
Zero blocks contribute zero. Combining these identities and
$\Tr X^2=\Tr S^2$ gives \eqref{eq:block-entropy}. One can take
$X$ positive definite for the differentiation, where $S$ is
also positive definite by the strict two-dimensional
compression inequalities, then pass to the limit by continuity.

For $n$ qubits let
\[
 \QCEnergy_i(W)=\Tr W^\dagger(W-R_iW)
 =\tfrac18\sum_{P=I,X_{\rm P},Y_{\rm P},Z_{\rm P}}
          \|[W,P_i]\|_2^2,
\]
where $X_{\rm P},Y_{\rm P},Z_{\rm P}$ are the three Pauli axes.
We claim, for every matrix $W$,
\begin{equation}\label{eq:qubit-log-sobolev}
 \QCEnt_{2^n}(|W|^2)\le2\sum_{i=1}^n\QCEnergy_i(W).
\end{equation}
At each $n$ it suffices to prove the claim for positive matrices.
Indeed put $U=\left(\begin{smallmatrix}0&W\\ W^\dagger&0
\end{smallmatrix}\right)$. In an eigenbasis of $U$ the inequality
$\big||x|-|y|\big|\le|x-y|$ gives
$\|[|U|,V]\|_2\le\|[U,V]\|_2$ for every $V$.
Take $V=\operatorname{diag}(P_i,P_i)$ and sum the squares
over the Pauli conjugations. Then
\[
 \QCEnergy_i(|W|)+\QCEnergy_i(|W^\dagger|)\le2\QCEnergy_i(W).
\]
The two absolute values have the same spectrum. Averaging
the positive cases proves the general one.

For a positive $2$ by $2$ matrix with eigenvalues $a,b$, the
right side of \eqref{eq:qubit-log-sobolev} is $(a-b)^2$.
After division by $a^2+b^2>0$, the required inequality is
\[
 \tfrac12\bigl((1+v)\log(1+v)+(1-v)\log(1-v)\bigr)
 \le1-\sqrt{1-v^2},\qquad v=\frac{a^2-b^2}{a^2+b^2}.
\]
Both functions and their derivatives vanish at zero, and their
second derivatives are $(1-v^2)^{-1}$ and $(1-v^2)^{-3/2}$,
respectively. This proves the base case by continuity.

For the induction, decompose a positive $X$ by the first qubit
in \eqref{eq:block-entropy}. The first term is at most twice
the one-qubit energy of $S$, and
\[
 \Tr S^2-\tfrac12(\Tr S)^2
 \le\Tr X^2-\tfrac12\|A+C\|_2^2
 =\QCEnergy_1(X)
\]
by the triangle inequality. For the other terms apply induction
to the blocks, which may be non-Hermitian. For each remaining
site the block energies add to $\QCEnergy_i(X)$ since the reset
acts entry by entry on these blocks. This completes the proof of
\eqref{eq:qubit-log-sobolev}.

\paragraph{Entropy production.}
For a positive definite density matrix $\rho$ and a Hermitian
unitary $P$, diagonalize $\rho$ with eigenvalues $r_a$. Then
\begin{align*}
 \Tr[(\rho-P\rho P)\log\rho]
 &=\tfrac12\sum_{a,b}|P_{ab}|^2(r_a-r_b)(\log r_a-\log r_b)\\
 &\ge4\Tr\bigl[\sqrt\rho(\sqrt\rho-P\sqrt\rho P)\bigr].
\end{align*}
The scalar inequality follows by Cauchy--Schwarz applied to
$\int_y^x u^{-1/2}\,du$ for $x\ge y>0$. On one site the
positive operator $-\sum_s q_s\D[P_s]$ in Hilbert--Schmidt
space has eigenvalue zero on the identity and eigenvalues
$2\sum_{r\ne s}q_r$ on $P_s$. Thus its quadratic form is
bounded below by $\lambda\QCEnergy_i$ with
$\lambda=2(q_2+q_3)$, also with other sites present.
Summing the last display with weights $q_s$ on every site
and using \eqref{eq:qubit-log-sobolev} yields
\[
 -\dot F\ \ge\ 4\lambda\sum_i\QCEnergy_i(\sqrt\rho)
 \ \ge\ 2\lambda F(\rho).
\]
Hamiltonians contribute zero. Integration and approximation of
singular inputs prove the stated rate. This exponent is sharp for every fixed Hamiltonian, for
estimates on all physical states at all times with unit
prefactor. Indeed take $\rho_v=(I+vP_{1,i})/2^N$ on any one
axis of maximal $q_s$ at site $i$, with $0<v<1$. Then
\[
 F(\rho_v)=v^2/2+O(v^4),\qquad
 -\dot F(0)=\lambda v\operatorname{arctanh}v ,
\]
since the dissipator acts as $-\lambda$ on that Pauli
component and the Hamiltonian drops out of the derivative.
Their derivative-to-deficit ratio tends to $2\lambda$.
This optimality test concerns the entire register without a
reference. It need not be attained on the encoded subspace.

\endgroup

\subsection{Explicit endpoint rates from a bound on the law}
\label{sec:drift-norm-rate}
Let $\delta>0$ and $\dn{\B}\le M$. Then $M\ge2\delta$ and the
coefficients of Corollary~\ref{cor:endpoint} satisfy
\begin{equation}\label{eq:drift-norm-rate}
 4q_2\ge M-\delta-\sqrt{M(M-2\delta)}.
\end{equation}
In particular the faster exponent $4(q_2+q_3)$ is at least
the right side. The basic exponent $2q_2$ is at least half
the right side.

To prove this, write $P_w=w\cdot\boldsymbol\sigma$ using the
three Pauli matrices, $A_j=P_{a_j}$, $B_j=P_{b_j}$, and set
$G=\sum_j(a_ja_j^{\mathsf T}+b_jb_j^{\mathsf T})$.
The eigenvalues of $G$ are $q_1,q_2,q_3$. Write
$\B(I)=\delta P_n$ with $n$ a unit vector. The commutator
formula for the drift says
$\delta n=4\sum_j a_j\times b_j$.
Choose a unit $u\perp n$ also perpendicular to an eigenvector
of $G$ of eigenvalue $q_1$. Put $v=n\times u$,
$x=u^{\mathsf T}Gu$ and $y=v^{\mathsf T}Gv$. Then $x\le q_2$,
and by Cauchy--Schwarz
\[
 \delta/4=\sum_j\bigl((u\cdot a_j)(v\cdot b_j)
                  -(u\cdot b_j)(v\cdot a_j)\bigr)\le\sqrt{xy}.
\]
Test the law on $\rho_-=(I-P_n)/2$ and the observable $P_n$.
The Hamiltonian gives zero, the difference from $\B_0$ gives
$\delta$, and a Pauli term of weight $q_s$ along a unit
eigenvector $e_s$ gives $2q_s(1-(e_s\cdot n)^2)$. Hence
\[
 M\ge \Tr[P_n\B(\rho_-)]
   =\delta+2(\Tr G-n^{\mathsf T}Gn)
   =\delta+2(x+y)\ge2\delta .
\]
It follows that $x((M-\delta)/2-x)\ge\delta^2/16$.
The smaller root of the corresponding quadratic gives
\eqref{eq:drift-norm-rate}.

For every $M\ge2\delta>0$ both the coefficient bound and the
lower bound on the faster exponent are attained. Take
\[
 q_{1,2}=\tfrac14\bigl(M-\delta\ \pm\sqrt{M(M-2\delta)}\bigr),
 \qquad q_3=0,\qquad
 \B=\D[\sqrt{q_1}\,\sigma_x+i\sqrt{q_2}\,\sigma_y].
\]
For this jump $L$ the drift is
$4\sqrt{q_1q_2}\,\sigma_z=\delta\sigma_z$.
Since $\op L=\sqrt{q_1}+\sqrt{q_2}$, the elementary bound
$\dn{\D[L]}\le2\op{L}^2=M$ is met by
the preceding test on $\rho_-$. Taking the state with small
bias along the first axis shows sharpness of the entropy
exponent as above. In particular the bounded family with
$\dn{\B}\le M$ and $\op{\B(I)}\ge\delta_0>0$ is nonempty
exactly when $M\ge2\delta_0$.

\section{One device for an unknown common preparation}
\label{sec:uniform-blind}

We first give an intermediate device with a known law and
a different set of admissible preparations. We shall need
the parity construction, but not the exchangeability
corollary, for Theorem~\ref{thm:universal}.
In this part \emph{original} refers to the block spins and
the data before insertion of wires. A block comparison
refers to the first rotation and elimination construction
on those original spins.

\begin{theorem}[Unknown common preparation]\label{thm:uniform-blind}
For every prescribed nonunital one-qubit law $\B$ there is
one equal-rate nearest-neighbor device with the storage
estimate for every initial product $\rho^{\otimes N}$ on its
$N$ non-data sites. Here $\rho$ in this section denotes an arbitrary one-qubit
density matrix, with time still measured in reset units
unless stated otherwise. The private register is
independent of the logical and environment input.
The static periodic Hamiltonian, prescribed rate,
data encoder, readout and all constants are independent of
$\rho$. In particular with $a=\min(1,\alpha)$ and
$\eta_\alpha\le c_0 a^4$ the estimate is
\[
  \dn{\mathcal N_t-\Tr_E}
       \le \min\{2,C(1+t/L)e^{-caL}\}.
\]
It holds also for mixtures of such products.
\end{theorem}

We give the changes from the maximally mixed construction.
The wire argument will allow either sign of the initial
polarization. For the tag argument we use the parity of two
spins as one tag. Its passive probability of being one never
exceeds one half. This lets us keep the same targets for all
preparations. We first treat the transient on a wire, then
realize the parity condition by pair fields and verify the
records and probability estimates. Only the proof uses the
initial density.

\subsection{A wire with unknown initial polarization}\label{sec:blind-wire}

Use the same reset axis $n$, state $\tau_1=(I+\mu Z_n)/2$ and
$\mu=1-2p>0$. With $u$ in reset time units set
\begin{equation}\label{eq:blind-polar}
 \mu_0=\Tr(Z_n\rho),\qquad
 \mu(u)=\mu+(\mu_0-\mu)e^{-u},\qquad
 f(u)=\mu(u)/\mu,\qquad \sigma=k^{-3/8}.
\end{equation}
In particular $f'=1-f$, and $|f|,|f'|$ are bounded in terms
of the fixed law.

Let $\mathcal P$ pinch a wire in its rank-one joint labels of
exchange energy and magnetization, and let $\mathcal T$ pinch
just in magnetization along $n$. Let $R$ reset one uniformly
chosen wire spin to $\tau_1$, averaging the choice. For any
permutation-invariant density $X$,
\[
                         \mathcal P X=\mathcal T X .
\]
Indeed $\mathcal T X$ is still permutation invariant and
therefore commutes with the exchange Hamiltonian, a linear
combination of swaps and identity. The map $R$ preserves
permutation invariance and commutes with $\mathcal T$. By
iteration, after $j$ ticks the free population process has
density $\mathcal T R^j(\rho^{\otimes k})$ in the joint labels.
In particular $k(R-\id)$ generates
a tensor product of the one-spin reset semigroups.
Poisson summation at rate $k$ gives the population law at
time $u$ and the postjump law in the intensity integral as
\[
  \mathcal P(\rho_u^{\otimes k}),\qquad
  \mathcal P R(\rho_u^{\otimes k}),\qquad
  \rho_u=e^{-u}\rho+(1-e^{-u})\tau_1 .
\]

For either density $X$ before this last pinching, let $B$ be
the mean of $Z_n$ over the whole path or over its odd sites.
The exponential moments of its diagonal expectations obey
\[
 \sum_{\lambda,m}\bra{\lambda,m}X\ket{\lambda,m}
       e^{v\bra{\lambda,m}B\ket{\lambda,m}}
    \le \Tr\big((\mathcal P X)e^{vB}\big)
    = \Tr(Xe^{vB}).
\]
The inequality is Jensen's, and the equality follows from
$\mathcal P X=\mathcal T X$ and commutation of $B$ with
magnetization. This calculation applies also to a marginal with other
systems left as spectators. Independently summing the
allowed operations on the other registers is justified by
the label law of Section~\ref{sec:positive}.
The right hand side has the independent-spin
bound about $\mu(u)$, allowing one spin replacement for the
postjump law. For a mean on $N$ spins use the shift
$2/N\le\sigma/12$ for large $k$, since the input can be
inverted. The same exponential moment argument now proves
\eqref{eq:wireinitial} with the new $\mu(u)$, at the same
exceptional price. For example,
take the mesh spacing at most $\sigma/8$ since $|\mu'|\le2$.
In a full lookback from arbitrary input take its length large
enough also to have $2e^{-u}\le\sigma/4$ throughout the tested
date. The stationary test with tighter tolerances then suffices.

The signed-square calculation gives an error bound proportional
to
\[
                   \sigma+k\sigma^2
                         {\bf1}_{\{|\mu(u)|\le2\sigma\}} .
\]
In fact $|2m/k|\ge\sigma$ outside this set on a typical label,
and $|2m/k|\ge1/k$ everywhere by odd $k$. Since
$\mu'=\mu-\mu(u)$, the set has length at most
$4\sigma/(\mu-2\sigma)$ for large $k$, uniformly in $\mu_0$.
For $M=\sum_i\|P_i\|$, the unrestricted Hamiltonian error
is at most $(k+1)M^2/\mu$. On passing labels the integral of
twice the Hamiltonian error on a date is bounded by
\[
    \frac{2M^2}{\mu}
    \left(14T\sigma+\frac{36k\sigma^3}{\mu-2\sigma}\right).
\]
Indeed the linear part in the port identity of
Lemma~\ref{lem:wirezero} still costs at most $5\sigma$
and the residual at most $9\sigma^2/|2m/k|$, before scaling. This tends to zero even at a sign change. The
time-dependent terms remain diagonal in wire labels and their
small part is charged only on the original supports. As before use
wires for all engineered original fields as well as interactions,
keeping the cancellation of the raw intrinsic Hamiltonian
direct. The comparison has the same multiplier $f(u)$ on the
whole engineered original Hamiltonian.

\boldhead{Averaging through a zero}
The constant changes of basis still conjugate the same
Hamiltonian times $f(u)$. The original block comparison uses the
frequency average for its diagonal $D$ even if $f$ vanishes
somewhere. For a fixed nonzero frequency $\omega$, on any
subinterval of a date,
\[
    \left|\int \exp\Big(i\Delta\omega\int_0^u f(v)\,dv\Big)
              \,du\right|=O_\omega(\Delta^{-1/2}).
\]
The portion with $|f|\le\Delta^{-1/2}$ has length at most
$2\Delta^{-1/2}/(1-\Delta^{-1/2})$. On each remaining interval
integrate once by parts, using the monotonicity of $1/f$.
In the rotating frame the free propagators and their first
derivatives are bounded on a date independently of $\Delta$
and of $\mu_0$. Applying the integral estimate by parts in
Duhamel's formula gives the required small original block
difference uniformly on every gap. All contact bounds can
use $|f|\le1/\mu$. These arguments leave the order of
choices of the large scales unchanged.

\subsection{A pair field for parity tags}\label{sec:parity}

For now fix a target $q\in\{0,1\}^h$. A block has $2h$ tag
spins with computational bits $(w_i,y_i)$ in the common
reset basis. Use design coordinates $x_i=w_i\oplus q_i$ and
$y_i$. The low extreme is $x=y$, the high extreme
$x=\mathbf 1-y$. For each fixed $y$ put these two vectors
in one sector and give every other tag vector its own sector.
Different $y$ always give different sectors.

Write $z$ for the 29 program bits. Denote the additional
unary position by $0$, the two exits by $e_0,e_1$, and the
matched positions in the two unrotated triangular banks by
$A_j,B_j$ for $1\le j\le13$. Call the positions
\[
                U=\{0,e_0,e_1,B_1,\ldots,B_{13}\}
\]
public, meaning that a tag flip will distinguish their string
$z_U$. Write $\mathbf e_j$ for the single occupation at a
position $j$. The desired resonant spaces have the following
basis for each $y$,
\begin{align*}
 \mathcal A_y={}&\{(y,y,0)\}
       \ \cup\ \{(\mathbf 1-y,y,\mathbf e_j):j
                              \text{ a program position}\}\\
       &{}\cup\{(\mathbf 1-y,y,\mathbf e_{A_j}+\mathbf e_{B_j})
                                     :1\le j\le13\}.
\end{align*}

In formulas for physical operators the bits stand for number
projections in their indicated bases. Choose algebraically
independent positive numbers $H_i,\lambda_i,d$, positive
$b_j$ for $j\in U$ and positive $r_j$ for all program
positions, jointly over the rationals. Take $b_j=0$ on the
$A$ bank, $d>\sum_j b_j$, and the $H_i$ large enough for
every increasing $y_i$ gap to be positive in the diagonal
field at zero transverse coupling. Only finitely many
nonvanishings and strict inequalities are needed. Put
$b(z)=\sum_j b_j z_j$ and similarly $c(z)=\sum_j c_j z_j$.
With a small transverse parameter $\epsilon>0$ use the leading
physical field
\begin{align}
 D^{\rm phys}={}&
   \sum_i H_i y_i+\sum_j a_j z_j+\sum_{j<l}F_{jl}z_jz_l
                \nonumber\\
 &+\sum_i\lambda_i\big[d(x_i+y_i-2x_i y_i)+b(z)x_i+c(z)y_i
             +\epsilon(1+s b(z))X_{x_i}\big].
       \label{eq:blind-field}
\end{align}
Here $X_{x_i}$ flips the first spin of the pair. The bounded
scalar $s$ will equalize the magnitudes of two small overlaps.
All terms in this expression use at most two sites.

Set $L_\lambda=\sum_i\lambda_i$ and
\[
 R_y(b)=\sqrt{(d+(-1)^y b)^2+4\epsilon^2(1+s b)^2},
      \qquad R=R_0(0)
\]
for a single bit $y$. Choose
\begin{align*}
 c_j&=(R_0(b_j)-R_1(b_j))/2,&
 a_j&=-L_\lambda(b_j+R_0(b_j)+R)/2,\\
 F_{A_jB_j}&=L_\lambda R,&
 F_{jl}&=2r_j r_l+(b_j b_l+c_j c_l)/2
                       \quad\text{on other pairs}.
\end{align*}
In particular $b_j=c_j=0$ for $j$ in the $A$ bank.
At fixed $y,z$ diagonalize the $x$ spins by independent real
rotations tending to identity as $\epsilon\to0$. Write $D$
for the resulting diagonal field, retaining the original
labels for its eigenvectors. The energies per first spin after
division by $\lambda_i$ are
\[
          d/2+b(z)/2+c(z)y_i\ \pm\ R_{y_i}(b(z))/2 ,
\]
with the minus sign for $x_i=y_i$. It follows by substitution
that all positions of $\mathcal A_y$ have exactly the energy
$H\cdot y+L_\lambda(d-R)/2$.

\boldhead{Other degeneracies}
At $\epsilon=0$ the coefficients of $H_i$ fix $y$.
For $S=\{i:x_i=y_i\}$ the coefficient of $\lambda_i d$ is
\[
      {\bf1}_{i\notin S}-|z|+
                  \#\{\text{occupied matched pairs}\}.
\]
The coefficient of $\lambda_i b_j$ for $j\in U$ is
$ {\bf1}_{i\in S}(2y_i-1)z_j$. The monomials $r_j r_l$
record every occupied nonmatched pair. If any such pair is
occupied, their union determines $z$ since the matching is
disjoint. If none is occupied, the program is empty, a
singleton or a matched double. The $d$ coefficients then
determine $S$ except for the coincidence of the low empty
state and the high singles and matched doubles, precisely
$\mathcal A_y$. Whenever $S$ is nonempty, the $b$ coefficients
determine $z_U$. For $S$ empty outside $\mathcal A_y$, the
program is either empty or has an occupied nonmatched pair.

Thus each other energy fixes the full tags and public string.
The only extra degeneracies can be among singleton $A$ positions,
or between a singleton $B_j$ and its matched double. The
separations persist for small $\epsilon$ by finiteness. In fact
these extra degeneracies persist as well, since $b_{A_j}=c_{A_j}=0$
and $a_{A_j}+F_{A_jB_j}=0$.

Use the usual scalar links by $XX$, and legs
$X_{B_j}D_j$ and $X_{A_j}$ to the matched double, with their
specified coefficients. Here $D_j$ is the single-qubit data
Pauli in the triangular construction. Every scalar $XX$ link
uses at least one public position and is on a nonmatched
pair. Outside the spaces $\mathcal A_y$ no data term survives
the energy projection. The only surviving off-diagonal
Hamiltonian entries there can be the scalar $X_{A_j}$ links
between singleton $B_j$ and the double. In particular this
dormant dynamics preserves the public string and the vacuum.

\boldhead{An equal entrance amplitude}
Let $b=b_0$ and $D_*=2\epsilon$. Choose $s$ by
\[
  1+s b=Q,\qquad
  Q=\frac{2(d^2-b^2)}
          {d^2-D_*^2+\sqrt{(d^2-D_*^2)^2+4D_*^2(d^2-b^2)}}.
\]
Then $s\to-b/d^2$. Equality of tangents and smallness of the
angles give
\[
 \arctan\frac{D_*Q}{d+b}+\arctan\frac{D_*Q}{d-b}
                   =2\arctan\frac{D_*}{d}.
\]
Indeed $D_*^2Q^2+(d^2-D_*^2)Q=d^2-b^2$. The overlap of the
low empty and high unary-$0$ eigenvectors at a single tag pair
with second bit $y_i$ is
\[
 \sin\left(\tfrac12\arctan\frac{D_*Q}{d+(-1)^{y_i}b}
                -\tfrac12\arctan\frac{D_*}{d}\right).
\]
This follows by rotating the two real first-spin matrices in
the ordered basis $x_i=y_i,1-y_i$. The two choices have exactly
opposite signs and a common magnitude
$\beta=\epsilon b/d^2+O(\epsilon^3)>0$. Thus an $X$ field at
program position $0$, divided by $\beta^h$, gives the prescribed
entry magnitude in every $\mathcal A_y$, with sign
$\xi_y=(-1)^{h-|y|}$. There is no other resonant transition
of this field, since position $0$ has no matched double.
All high-to-high overlaps tend to one, and unwanted low-to-high
tap overlaps tend to zero at their fixed finite coefficients.

Consequently each retained matrix is the earlier 43-position
one, up to rephasing its low entrance by $\xi_y$ and the
arbitrarily small implementation terms. Use frequency $2h$
for the desired isolated rotation, matching the total tag
clock rate. Use $2h$ for the entire prefactor in \eqref{eq:goal29},
so $c_i=2hg^2$. Construct $Y$ and \eqref{eq:goal43} with
these coefficients before rephasing the entrance. The two eliminations act in direct sum over $y$,
with the same rephasing, and commute with $D$. All errors are
uniform over the finite set of $y$. Dormant scalar terms
commute with these gates. The cross terms on overlapping
blocks are still sandwiched on every participating block by
the projection on $\bigoplus_y\mathcal A_y$, so require
simultaneous extremes. The removal of nonresonant terms uses
the actual nonzero gaps at fixed $\epsilon$. The diagonalizing
rotations on the first spins are small implementation changes
on the bare jumps and endpoint gates. This leaves the same
choice order of the triangular and auxiliary scales, then
$\epsilon$ small and finally the leading field scale $\Delta$
large in the original construction.

\subsection{Records and isolated action}\label{sec:blind-records}

We check the frequency components of the unrotated one-bit
jumps under $D$. At $\epsilon=0$ increasing $x_i$ gaps are
\[
                  \lambda_i\big[(1-2y_i)d+b(z)\big].
\]
For known $y$ they have fixed sign and distinguish $z_U$.
Increasing $y_i$ gaps are
\[
                  H_i+\lambda_i\big[(1-2x_i)d+b(z)\big].
\]
They are positive and distinguish $x_i$ and $z_U$. All these
separations persist for small $\epsilon$. No tag flip has zero
frequency.

A nonzero frequency component at a tag site is a partial bit
flip. Opposite directions can occur together on different
backgrounds. Their input and output vectors are then disjoint,
so the summed effects give the ordinary reset probabilities,
using the reversed convention where $q_i=1$ on the first
spin. At zero frequency take the unchanged-bit projections
of the reset representation. The clock rate is one per spin.
For an $x_i$ flip the $y$ string is preserved and the recorded
frequency at that $y$ identifies the old and new $x_i$.
For a $y_i$ flip it identifies the old and new $y_i$ as well
as $x_i$. Either record identifies $z_U$ on the given path.
In a common frequency component keep all background
transitions of the original jump together until the
incoming sector is specified. For example, an upward
first-bit flip at $y_i=0$ can coincide in frequency
with a downward one at $y_i=1$ when $z_U$ is empty.
Their amplitudes belong to the same operator.
One known parity bit specifies the entire parity pattern if
it is extreme, at either end of the transition. Hence the
record takes each sector to a unique sector or zero, and it
is injective on its domain. A no-change record preserves
the sector. All the masks can use the same reconstruction
from records and final sectors as before.

\boldhead{Program resets}
For a public program bit $j$ away from the high string,
an increasing flip gap at $\epsilon=0$ has coefficient
$2y_i-1$ on $\lambda_i b_j$ for any $i\in S$. It does not
vanish and cannot equal the negative of another increasing
gap for this bit at the same tags. At the high string the
coefficients of $\lambda_i d$ are $-1$ or zero and those of
$r_j r_l$ on nonmatched pairs are nonnegative. The only zero
occurs between the singleton partner and the double. For
an $A_j$ bit the same latter argument applies at all tags.
The stated zero gaps persist by the field choices and the
other distinctions persist by smallness of $\epsilon$.
Program flips preserve the entire tag vector.

Use the same jump mixing and identity shifts at frequency
zero as for the original program. Their extra Hamiltonian
and loss terms at a zero flip are confined to the indicated
singleton and double. The jump effect at each primary position,
the low vacuum and the two high exits, is still 29 times
identity in total, with no coupling out of those positions
in the loss operator. The full program intensity is bounded
by an absolute constant for the fixed law, by frequency
pinching of the effects and the bounded identity shifts.
At nonextreme tags the public bits have ordinary rate-one
reset clocks with destination probabilities $1-p,p$.
This follows conditional on the known tags since opposite
orientations of a public flip are distinguished there.
The $A$ jumps and continuous dormant evolution preserve every
public bit. Once all $B$ bits are zero, the $A$ bits also
have ordinary reset clocks before the first entry.

\boldhead{A clean episode}
A low entry can leave the nonpublic part of the program
undetermined. On the mask with no program jump until departure,
its vacuum component undergoes the isolated two-coordinate
rotation. Every other low component stays low and acts on
private sites only. This follows from the dormant subspaces
and the loss operator just checked. Isolation here includes
the original collision and data protection conditions.
From the vacuum with data vector $v$, after elapsed time $s$
from entry at $u$ and before another tick the rotation has
coordinates, up to common scalars,
\[
   \cos\theta\,v,\qquad
   -i\xi_y\sin\theta\,(K_0v,K_1v),\qquad
        \theta=2h\int_u^{u+s}f(w)\,dw .
\]
The two-coordinate form is preserved under further rotations
because $\sum_l K_l^\dagger K_l=I$. A no-change $x$ tick
projects to one side. A no-change $y$ tick can preserve the
superposition and acts by a common scalar there. A low
departure therefore has identity data action, with possibly
different private factors from the vacuum and its complement.
A high departure can only come from the vacuum rotation,
and its record identifies the exit and hence the vote Kraus
operator. The conclusion holds by linearity with arbitrary
entangled input, without measuring the program at entry.
It suffices for the usual ket argument on the protected
work set.

\subsection{The ensemble and its tests}\label{sec:blind-tags}

Use the construction of Section~\ref{sec:uniform-tags} with
the following choices. Write $\theta_*=\mu T/100$ and take
\[
   q_*=\tfrac12-\theta_*^2/4,\qquad
   M_l=\Big\lfloor\nu\binom hl\Big\rfloor
       \quad(0\le l\le\lfloor hq_*\rfloor),\qquad
       \nu=h^{-2/3}.
\]
Use $M_l$ copies of any one target of weight $l$. Set
$E_j$ to be all full pairs of strings of block $j$ whose parity
string $w\oplus y$ is $q_j$ or $\bar q_j$, and $D_j^\pm$
to be their parity neighbors on the respective sides.
The passive kernel $P_s$ acts on the full $2h$ physical bits.
Use the same four profile tests as in Section~\ref{sec:uniform-tags}.
In this notation $D_j=D_j^-\cup D_j^+$ is a neighbor set
for block $j$. Here $D_j^+$ refers to the high side.
Take $B_{j,s}=P_s(\cdot,D_j)$ on the previous mesh,
$H_j$ the first-high probability by $T$ and $L_j$ the
first-low probability with the restriction below. Both
first events concern the first visit to either side.
Set all three functions to zero on $E_j$.
The data work set of a vote label is unchanged.

For an initial product the computational diagonal of the
tag marginal has independent bits. In a clipped window the
corresponding passive strings at time $u$ have independent
bits of parameter $(1-\mu(u))/2$, hence independent parities
of parameter
\[
                         v(u)=(1-\mu(u)^2)/2\le1/2.
\]
In a stationary comparison the corresponding parity parameter
is $(1-\mu^2)/2$. The bounds \eqref{eq:ut-masses} and
\eqref{eq:ut-near} on aggregate probabilities hold for every
parity parameter $0\le v\le1/2$. For the adjacency bounds,
one can avoid division by $v$ even when $v=0$. The probabilities
for a target and its neighbors depend only on its weight.
Drop floors and sum over all targets of the allowed weights
with coefficient $\nu$. Each string is a neighbor of exactly
$h$ possible targets on each side before the weight cutoff.
For the high side it must moreover have weight at least
$h-\lfloor hq_*\rfloor-1$. The binomial tail gives the stated
exponential gain.

In the first-low function $L_j$ keep only entry times $u$ in
the inner strip $I$ of the date with
\[
                             |f(u)|\ge T/100 .
\]
Here and below the strip is translated to the actual date and
$u$ is absolute elapsed time. This restriction is solely a
condition on the probability test in the proof. Since
$f'=1-f$, the removed portion has length at most
$2(T/100)/(1-T/100)$, leaving at least $6T/100$ of the strip.
There the passive parity parameter lies between a fixed
$c_{p,T}>0$ and $1/2-\theta_*^2/2$. Indeed each physical
bit value has positive probability bounded below uniformly
for $u\ge9T/20$. The stationary comparison satisfies the
same bounds. Consequently the aggregate low mass on these
times is at least $\nu/2$ for large $h$, by the binomial
upper tail and a rounding loss at most $(h+1)(1-c_{p,T})^h$.
Each of its $h$ neighbors has probability at least a fixed
multiple of the target mass. From a neighbor the entry rate
is between $2p$ and $2$, since either spin of the differing
pair can flip. Thus the integrated low arrival rate on the
retained times is at least $ch\nu$.

\boldhead{Branching comparison on pairs}
During an extreme the string $y$ is fixed until departure.
The tag clock has rate $2h$. For the classical choice of its
record one may first sample a latent side with its current
Born probabilities. Indeed departure records distinguish the
side, and every no-change record has diagonal effect on the
two sides. Hence the recorded probabilities agree with this
mixture. In particular, conditional on the sampled side the
chance of departure lies in $[p,1-p]$, and sites can be
sampled conditionally on that decision. Update the quantum
state using only the actual recorded Kraus operator. The
latent side is discarded, with no extra projection on the
state. In particular a no-change $y$ tick retains the correct
coherence. This describes exactly the record probabilities
and conditional states, including when the old side is
entangled with other systems.

Therefore the tree of Section~\ref{sec:uniform-tags} applies
with its two possible children per tick, using the full
neighboring strings, the common departure uniform and rate
$2h$. For a passive pair matching a target parity initially,
the chance to disagree at lag $s$ is between
$p(1-e^{-2s})$ and $(1-p)(1-e^{-2s})$, by conditioning on
the last reset of either spin. Pairs remain independent.
The bound $P_s(x,D_j)\le a_h(s)$ from a neighbor therefore
holds with adjusted constants. The passive return density
is at most $2a_h(s)$. The survival and mean child densities
of an extreme node are $e^{-2phs}$ and $4h e^{-2phs}$,
respectively. Thus the next-generation convolution still
has integral $O(1/h)$ and bounded supremum. In particular,
all repeats after first visits in the passive calculation
cost $O(\nu)$ in expectation, by the same geometric bound.
Subtracting these from the integrated low arrivals proves
the analogue of \eqref{eq:ut-low}.

For clarity, the relative smoothing estimate after $\tau$
now has density factor at most $(1+e^{-\tau}/p)^{2h}$,
and $b_j$ in the full window is at least $p^{2h}$.
Take the short-ancestry parameter of
Section~\ref{sec:uniform-tags} small for the new return
constant and $\zeta(B-1)>2\log(1/p)$ so the short-segment bound is
at most $C p^{2h}$. The weighted convolution estimates are
unchanged up to constants. In \eqref{eq:ut-leaves} use the
full physical product laws with the indicated parameters.
Complete refresh has probability $(1-e^{-\tau})^{2h}\ge1/2$.
For a clipped passive comparison starting in an extreme
sector, sample the conditional physical product string given
that sector and already count this block as visited. The
sector probabilities are the correct ones since the
projectors sum computational basis projections. Coherence
inside the sector is allowed. The adjacency test extends
from its mesh at cost at most $e^2$ by absence of a tick.
These observations give the same upper and lower health
estimates, and hence the same collision, program, first high,
repeat and end bounds as in Section~\ref{sec:uniform-tags}.
The initial extreme is tested with the same availability
condition and probability $O(\nu)$.

\boldhead{Vote opportunities}
A first low opportunity occurs after the first quarter of
the date. In the first eighth require one reset to zero on
each public bit. Require no subsequent public tick through
the first active tag tick. At the start of the second eighth
every $B$ bit is then zero and stays zero until entry, making
the $A$ clocks ordinary. In that second eighth require one
reset to zero on each $A$ bit and no subsequent such tick
through the first active tag tick. No condition on $A$ clocks
is imposed before the second eighth. Once reset, the vacuum
is preserved until entry. On a protected candidate the
primary jump intensities continue to be one per program
spin up to its first active tag tick in the absence of
program jumps. These exogenous clock and destination
requirements therefore have probability at least
$[(T/8)e^{-T}(1-p)]^{29}$. They can be sampled with independent
streams, used on the required branches and continued with
the conditional records. Until entry they impose no condition
on clock intensities in the high sector.

For an entry at time $u$ require the first active wait $s$ to
satisfy
\[
                 \frac{\pi}{3|f(u)|}\le 2hs
                            \le\frac{2\pi}{3|f(u)|}.
\]
The rate-$2h$ clock gives a fixed positive probability since
$T/100\le |f(u)|\le1/\mu$, and the tick lies within the date
for large $h$. The rotation angle differs from $2hsf(u)$
by $O_{\mu,T}(1/h)$. The high weight at that tick is at least
one half on an isolated opportunity. A fresh uniform below
one half can force the high side and an independent uniform
below $p$ forces departure. The completed vote is recognized
by its departure record. As in the earlier no-vote estimate,
a collision that interferes with the protected attempt already
excludes the tested mask. The independent potential coins
thus give the same absence cost $\exp(-ch\nu)$.

The proof for simultaneous observations on disjoint groups
uses the same independent streams. All tests are sector and
record predicates, with the trajectory reconstructed on its
tested side. There are still boundedly many ordinary predicates
per group. The logarithmic health lookback and ordinary
prices, and the order of the original and wire comparisons, are
therefore unchanged.

\subsection{The nearest-neighbor degree}\label{sec:blind-degree}

We verify the signed-square implementation before the old
changes of basis. With $\widetilde x_i=x_i+s\epsilon X_{x_i}$,
use the two squares
\[
  \left(\sum_i\lambda_i\widetilde x_i+\sum_j b_j z_j/2\right)^2
           -\left(\sum_i\lambda_i\widetilde x_i\right)^2
\]
and the corresponding two with $\widetilde x,b$ replaced
by $y,c$. Add $(\sum_j r_j z_j)^2$ and a separate correction
square for each matched pair. This gives the nonmatched
coefficients of \eqref{eq:blind-field} exactly. Each
$x_i y_i$ uses one pair square. Together with the necessary
one-site field wire, each tag spin has at most four incidences.

Use the original scalar $XX$ realization with the single
square for the entrance row and its Schur compensation.
Its remaining scalar links are between $A_{j-1}$ and $B_j$
for $2\le j\le6$ and $8\le j\le12$, then
\[
 (A_6,B_7),\ (A_6,B_{13}),\ (A_{12},B_{13}),\
 (A_6,e_0),\ (A_{12},e_0),\ (A_{13},e_1).
\]
Counting the entrance square on $0,e_0,B_1,B_7,B_{13}$,
each position has at most three scalar incidences.

At each data site and Pauli $P$, collect all taps
$p_j P X_{B_j}$ there across blocks and use just one square
\[
                \left(z_*P+\sum_j
                         \frac{p_j}{2z_*}X_{B_j}\right)^2 .
\]
Up to a scalar the excess is an old-site-only term of norm
$O(z_*^{-2})$ at fixed original coefficients. It is an original
implementation insertion, with original support after the old
rotations fixed before $z_*$. In detail the bound before discarding
a scalar is $(\sum_j|p_j|)^2/(4z_*^2)$ for this excess.
Thus $z_*$ can be chosen
large enough after the original scales, using the common bound
$|f|\le1/\mu$. Wire tolerances are chosen later. Each data
site has at most three such incidences.

A $B_j$ bit has four diagonal incidences including its
matched correction, at most three scalar links and one data
tap. Its remaining one-site field is a number field.
Include this field in the correction square by using
$(z_{B_j}+c' z_{A_j}+d'I)^2$. The cross coefficient sets
$c'$, then $d'$ sets the number field of $B_j$. The
identity is part of the $B_j$ operator, giving
$P_B=z_{B_j}+d'I_{B_j}$ and $P_A=c'z_{A_j}$. This
uses only the two indicated terminals. Compensate any
remaining $A_j$ field by one single-terminal square.
An $A_j$ bit has at most two diagonal, three scalar and
one residual field incidence. Position $0$ and either
exit have at most three diagonal, three scalar and one
residual field incidence. The raw intrinsic cancellations
remain direct static fields. Thus all original degrees are
at most eight and the same periodic routing applies.

All support counts for the original units are fixed before the
wire lengths, and the integrated small wire errors can be
chosen after all original coefficients. The bounds used to choose
these and all later parameters are uniform in $\mu_0$.
In Section~\ref{sec:scale-ledger} replace $h+29$ by $2h+29$,
use the revised $N_b,W$ and bounds on $|f|,|f'|$, and
reserve an additional share of $E_I$ for this tap excess.
For the wait put $m_*=T/100$, $F=1/\mu$, $D_*=1+F$,
using $D_*$ here as a derivative bound. Require
\[
 \frac{\pi}{3hm_*}<\frac{9T}{20},\qquad
 \frac{\pi^2D_*}{9hm_*^2}<\frac{\pi}{12}.
\]
Indeed the angle error is at most $D_*hs^2$, and the
minimum of $e^{-\pi/(3z)}-e^{-2\pi/(3z)}$ for
$m_*\le z\le F$ is positive. The additional conditional
price of the desired departure is at least $p/2$.
Use $E_I/8$ for each of the four original rotation terms.
The excess commutator costs at most
$2TF(\sum_j|p_j|)^2/(4z_*^2)$ per square before the
fixed support and incidence factors. Give this excess
$E_I/4$ in total by choosing $z_*$ large. For the passing
wires impose $J_R e^{R_*}C_{\rm orig}k^{-1/8}\le E_I/4$
using the integrated bound above. This is feasible with
all original supports and coefficients now fixed. The simultaneous argument of
Lemma~\ref{lem:ord} uses the same past-independent lower
comparison after the final complete refresh.
The same lifetime argument proves
Theorem~\ref{thm:uniform-blind}. Mixtures satisfy the estimate
by linearity and convexity of the diamond norm.\hfill$\square$

\subsection{Exchangeable initial states}

\begin{corollary}[Exchangeable preparation]\label{cor:uniform-exchangeable}
The same device satisfies the estimate of
Theorem~\ref{thm:uniform-blind} for every permutation-invariant
joint initial state of all its non-data spins, including
entangled states. It suffices that this state be invariant
under all permutations of the wire spins together, and under
separate permutations of the tag spins in each vote label
group. No symmetry is required on programs or idle sites.
The initial state of these private spins is supplied independently
of the logical and bath input. The constants are uniform in
the initial state.
\end{corollary}

\begin{proof}
We use a simple sampling bound. For $N$ exchangeable classical
bits conditional on total $K$, the law of $n\le2N/3$ specified
bits is bounded pointwise by an absolute constant times the
independent Bernoulli $r=K/N$ law. For $0<K<N$ the ratio on
a word with $l$ ones is
\[
 \frac{\Pr\{\operatorname{Bin}(N-n,r)=K-l\}}
      {\Pr\{\operatorname{Bin}(N,r)=K\}} .
\]
The denominator is at least $c/\sqrt{1+Nr(1-r)}$ by Stirling
at its mean. The numerator is at most
$C/\sqrt{1+(N-n)r(1-r)}$ by Fourier inversion, using
\[
   |1-r+r e^{it}|^{N-n}
            \le e^{-2(N-n)r(1-r)\sin^2(t/2)} .
\]
The deterministic cases are immediate. With separate permutation
groups the bound multiplies conditional on the vector of totals.

\boldhead{A narrow interval of wire polarization}
Write $N_{\rm spins}$ for the total number of wire spins. Partition the spectrum
of $N_{\rm spins}^{-1}\sum_i Z_{n,i}$ on these spins into $J$ intervals
of diameter at most $\sigma/100$, with
$J\le 2+200/\sigma$. This is independent of $L$. First suppose
the initial density is supported in one such interval and use
its center for $\mu_0$ in \eqref{eq:blind-polar}. Both
permutation symmetries are retained on restricting to an
interval. On the wire computational diagonal each possible
total now gives an initial spin mean within $\sigma/100$
of $\mu_0$.

Consider the simultaneous wire tests retained on one side
and at a common end date, with a lookback clipped at initialization.
From this list keep at most half of all wires, retaining at
least one third of the tests. There are at least two wires.
Given their initial joint population labels, the monitored
wire paths have independent transitions, unaffected by the
other allowed controls. Permutation invariance within each
retained wire gives the joint population law at times $u_j$
chosen separately on the wires by the following calculation.
Apply independent single-spin reset semigroups for the
respective lengths $u_j$ to the initial marginal. On any
wires where a postjump law is required, apply one additional
uniformly averaged reset. Finally pinch in all joint labels.
Indeed the commuting magnetization pinchings and the uniform
reset channels preserve the permutation invariances, so
the calculation for a single wire applies to each factor
also on entangled input. For a product of expected jump
counts on distinct wires the intensity integrals use these
same postjump laws, with factor $k$ per wire. This follows
by conditioning on the starting labels and using independent
rate-$k$ clocks.

On each of $d$ retained wires fix one of the two means $B_j$
used for \eqref{eq:wireinitial} and a sign. Jensen's inequality
on the joint eigenvectors bounds the exponential moment of
the weighted sum of their diagonal expectations by the
expectation of
\[
                  \exp\Big(\sum_j v_j B_j\Big)
\]
before the last pinching, since all means commute with the
magnetization pinchings. This last observable is diagonal
in the computational basis. The reset semigroups and uniform
resets here use only the initial computational diagonal to
compute its expectation. The retained spins number at most
$N_{\rm spins}/2$. By the sampling bound it suffices at a single
constant factor to use independent input spins at any
allowed total's mean. The shifted expectations differ from
$\mu(u_j)$ by at most $\sigma/100+O(1/k)$, including a
possible postjump replacement on each wire. Conditional on
the replacement sites the exponential moment centered at the
actual means is at most $\exp(C\sum_j v_j^2/k)$ by bounded
independence. Taking the chosen signs and
$|v_j|=c k\sigma$ for a small fixed $c$ shows that simultaneous
signed deviations of size $\sigma/3$ cost at most
$C\exp(-c'k\sigma^2d)$. Sum over the two tests and signs,
mesh points and postjump intensities on each wire. This
costs a polynomial in $k$ per wire, absorbed by the
$k^{1/4}$ exponent. Thus clipped windows have the same
simultaneous estimate up to constants. Full windows already
allow arbitrary input, and the usual thinning by end date
leaves disjoint lookbacks.

\boldhead{Tag groups}
The block and wire probability bounds were taken separately
on the comparison. In the block estimate only the initial
extreme tests and clipped health windows need changes.
Split the blocks in each such group into two halves. Put
$\lfloor M_l/2\rfloor$ copies of each weight $l$ into each
half and distribute the remaining copies to balance the
numbers. An upper profile violation forces one half to
exceed half the threshold. Failure of the lower test implies
that the first half alone fails at the full threshold, which
we choose sufficiently small. An initial extreme belongs to
one of the halves. Thus each required bound reduces to a
union of tests using at most two thirds of the tag spins in
that group.

Condition on the initial sectors of the indicated halves.
Their distribution is the computational diagonal with the
two extreme strings at fixed $y$ combined.
Do this initial resolution only inside a positive
estimate with its starting mask available. In particular
it does not change the physical input to the signed map. The controlled
path bounds from these sectors are uniform over all other
systems, including conditional quantum states within
extremes. Apply the sampling comparison to the resulting
nonnegative probability bounds as functions of the initial
sectors. For passive lower comparisons an initial extreme
already counts as a visit, so the string used for it may be
sampled from the conditional product law of that comparison.
Given all group totals this costs a constant per tested
group and reduces to independent tag strings at a possibly
different initial density for each group. Half the copies
still suffice in the aggregate lower estimate, with only
a constant loss and the same exponential rounding bound. Indeed the first
half loses at most one copy per weight from half the
unrounded multiplicity. At the retained times used below
each such target probability is exponentially small.
Since $\sum_l M_l$ grows exponentially while only $h+1$
copies remain to distribute, either half uses at most
two thirds of the tag spins for large $h$.

In detail, write $g(u)$ for the normalized passive tag spin
mean of any such group, satisfying $g'=1-g$ with
$g(0)\in[-1/\mu,1/\mu]$. In the proof of the lower bound
on the $L_j$ sum restrict the arrival rate calculation to
the part of the strip where both $|f(u)|$ and $|g(u)|$
are at least $T/100$. Each exclusion removes at most
$2(T/100)/(1-T/100)$ of its length. At least $T/20$ remains,
where the parity parameter $(1-\mu^2 g(u)^2)/2$ has the
required bounds. The test itself still uses only the
restriction on $f$. All upper and return estimates were
uniform in the initial parameter. These arguments apply
simultaneously to disjoint clipped groups, with the same
independent tree or passive randomness after comparison.
The constants and polynomial number of choices per group
are absorbed by the original price bounds.

\boldhead{Removing the interval restriction}
Let $\xi$ be the initial private density and $\xi'$ its
pinching in the $J$ intervals. We have $\xi\le J\xi'$ by
Cauchy--Schwarz on the sum of the projected vectors. Thus
for the induced physical storage channels
$\Phi_\xi\le_{\rm CP}J\Phi_{\xi'}$. The interval result
gives $\dn{\Phi_{\xi'}-\Tr_E}\le\varepsilon$ by convexity,
where $\varepsilon$ is the preceding lifetime bound.

Let $d_0$ be the fixed logical dimension, $V$ a Stinespring
isometry of $\Phi_\xi$, and $\ket{\Omega}$ a normalized
maximally entangled logical pair. For a bath vector $e$ put
\[
   We=(I\otimes V)(\ket{\Omega}\otimes e),\qquad
   A=(\bra{\Omega}\otimes I)W.
\]
The squared norm of the component of $We$ orthogonal to
$\ket{\Omega}$ on the logical pair is at most
$J\varepsilon\|e\|^2$ by the CP order and zero probability
of this outcome for the bath trace. Hence
$\op{I-A^\dagger A}\le J\varepsilon$. Expanding
$\ket{\Omega}$ gives
$\op{V-I\otimes A}\le d_0\sqrt{J\varepsilon}$.
Indeed on each logical basis vector tensored with $e$ the
error is at most $\sqrt{d_0J\varepsilon}\|e\|$, and summing
the basis errors uses Cauchy--Schwarz. Both operators are
contractions. Changing them one factor at a time and using
the missing effect $I-A^\dagger A$ gives
\[
     \dn{\Phi_\xi-\Tr_E}
                 \le 2d_0\sqrt{J\varepsilon}+J\varepsilon .
\]
Here $A$ acts on the environment input only.
The error map from the missing effect is
$X\mapsto\Tr_E[X(I\otimes(I-A^\dagger A))]$, of diamond
norm at most $J\varepsilon$ by duality.
Take $c'=c/2$ and $C'=2d_0\sqrt{JC}+JC$, using
$\sqrt{1+t/L}\le1+t/L$ and the trivial bound two. No dimension of the bath or size-dependent
preparation factor appears.
\end{proof}

\section{Unknown reservoirs in different cells}
\label{sec:orient}

We now prove Theorem~\ref{thm:universal}. We keep the
directed code, the parity tag energies and the counting
argument. The extra problems are physical. A fixed
polarization axis can be orthogonal to the drift, or have
a pure stationary state on its populations. Nearby
correction blocks can have completely different polarization
curves. The unknown input to each chain can reverse
its field, including in the middle of a repair. We must
handle all these cases with at most eight bonds on any
one spin.

Our approach has four parts.
\begin{enumerate}
\item Use three wire orientations. Only one needs to
supply enough votes. Each uses several choices of program
basis and a single tag design covering all possible
bias vectors. We keep upper bounds on spurious activity
even for groups never relied on for a successful vote.
\item Use even exchange chains with all their sites
equivalent to high accuracy. Only total magnetization
needs a probability estimate. This also allows arbitrary
laws on the short leads outside the prescribed cubes.
\item Use an adjacent relay spin for each required data
connection. An unknown sign in its output cancels by
two steps of the triangular computation. The static
Hamiltonian on all these spins at a data site has exact
double degeneracy.
\item For unknown entangled preparations we need a way
to use estimates of the initial polarization in each
cell in the proof. Some unused spins supply mathematical
records. A locality argument lets us use them even
though all those spins can be perturbed. This last
issue does not arise for maximally mixed auxiliaries.
\end{enumerate}
All specifications remain periodic and static. The
activity, sampling and retention choices below refer
solely to the analysis of this specification.

\subsection{Uniform one-site facts}\label{sec:uniform-rates}

Use the original laboratory time unit. In any fixed
oriented orthonormal frame with last axis $e$, write
$\sigma^-=\ketbra{0_e}{1_e}$ and $\sigma^+=(\sigma^-)^\dagger$.
By the calculation in Section~\ref{sec:axis}, the
longitudinal frequency average on that spin has, in
addition to a Hamiltonian along $e$, dissipative part
\begin{equation}\label{eq:rates}
 b_-\D[\sigma^-]+b_+\D[\sigma^+]+w\D[Z_e],\qquad
 \lambda=b_-+b_+,\quad p=b_+/\lambda,\quad
 \mu=1-2p .
\end{equation}
The last two symbols are used only if $\lambda>0$.
As before $b_--b_+=\mathbf b\cdot e$ for
$\B(I)=\mathbf b\cdot\boldsymbol\sigma$.
All coefficients, including the traceless Hamiltonian in
the traceless-jump convention, are bounded in terms of $M$.
For completeness the positive matrix
$\sum_s|\!J_s\rangle\!\rangle\langle\!\langle J_s\!|$
of vectorized traceless jumps is the compression of the
Choi matrix of the generator to the orthogonal complement
of the vectorized identity. Both anticommutator terms and
the Hamiltonian vanish in this compression. This bounds
the sum of the squared jump norms. Subtraction gives the
commutator, determining the traceless Hamiltonian with
a bounded linear inverse on its range. In particular
all the rates above are continuous functions of the law.
Here the continuity assertion for the quadratic rates uses
the entries of the compressed Choi matrix directly and
does not require a continuous choice of jump eigenvectors.
The bounded closed family \eqref{eq:family} is compact.

Uniformly on the family the following facts hold for
positive constants independent of gates and volumes.
\begin{enumerate}
\item $\lambda_*\le\lambda\le\lambda^*$ in every direction.
Indeed $\lambda=0$ would force all jumps to be diagonal,
giving $\B(I)=0$.
\item Among the three coordinate directions a strongest
projection of $\mathbf b$ has $|\mu|\ge
\mu_*=\delta_0/(\sqrt3\lambda^*)$.
Among the same three directions at least one, possibly
different, has both flip rates bounded away from zero.
For this last assertion, one nonzero traceless jump has
at most two eigenrays, so cannot have an eigenray on
each of three distinct unoriented axes. Use compactness
on the maximum of the three minima.

\item Among four fixed distinct unoriented axes at least
one has all three rates $b_-,b_+,w$ bounded below by
a positive constant. In addition to the possible exclusions
by eigenrays, $w$ can vanish on at most one such axis.
Indeed, if the real and imaginary parts of all traceless
Pauli coefficient vectors spanned at most a line then
all jumps would be normal and $\B(I)$ would vanish.
Thus their common orthogonal space has dimension at most
one. Again take a compact minimum.
\end{enumerate}
For each law resolve ties for the largest drift projection
and for the largest minimum program rate by the order of
the fixed list. Use the three coordinate axes and their normalized sum as
the four program choices, with fixed frames in advance.
No cancellation of intrinsic fields is used on any spin.

\subsection{Sources and activity}\label{sec:active}

Each vote label is assigned to a cell $v$ as in
Section~\ref{sec:hub}. Use three sources $(v,e)$ there
for $e=X,Y,Z$. For each label have four disjoint groups
per source, one for each program choice. The program
spins in one block all have that basis. In every block
assign a third of the tag pairs to each coordinate axis,
using that axis for both spins of the pair. Choose $h$
an odd multiple of three. The wires implementing \emph{all}
the designed original terms of this source have orientation
$e$. The period cell contains their long tails and the
private program and tag spins inside the prescribed
cube. All coefficients of the design are independent
of the rates in \eqref{eq:rates}.

For the proof write $\lambda,\mu$ for the wire-axis values
at the source, obtained from its own cube. A common center
$m_{ve}\in[-1,1]$ for its initial magnetization is the
mean of $Z_e$ in the initial one-site state in the
product case specified in Section~\ref{sec:wire-drift}. Otherwise use the records of
Section~\ref{sec:erase}. Use the multiplier
\begin{equation}\label{eq:unknown-f}
 f_{ve}(u)=
 \begin{cases}
 \mu+(m_{ve}-\mu)e^{-\lambda u}, & u<W_wT,\\
 \mu, & u\ge W_wT.
 \end{cases}
\end{equation}
At a date endpoint take one-sided values within the
respective dates. The number $W_w$ of dates is the
wire lookback, chosen large below. This is a common
multiplier on a \emph{source}, which includes every
term of each participating block and its own data taps.
It need not agree at two blocks sharing a data site.

Take $0<\chi<\mu_*/2$ sufficiently small after fixing the
data tap coefficients but before fixing $\Delta$. Use
the following active set on entire dates.
\begin{itemize}
\item If $|\mu|\ge\chi$, include the source always.
\item Otherwise, on a date starting at $u_0<W_wT$
include it only if
$|m_{ve}-\mu| e^{-\lambda u_0}>\chi$. Leave it out
from $W_wT$ on.
\end{itemize}
This set only decreases. Any active group used at the
end of a lookback has therefore been active on every
earlier date in the lookback. The rule uses one source
at a time. It never makes a physical decision during
the experiment. For an omitted source,
$|f_{ve}|\le2\chi$ on the whole date. After substituting
the intended deterministic interactions but \emph{before}
the original rotations, remove only its data taps
into the small original implementation list. Their
coefficient sums on every original support are fixed
independently of $\Delta$. In particular the large
diagonal and the fields for programming a block involve
only its own private spins. Keep these terms intact,
even in an omitted block. They can generate arbitrary
private physical dynamics. No other source acts on
that block in the intended interactions. The separate
wire discrepancies are treated on all sources as usual.

On an active date the averaging estimate for a free
block is uniform. If $|\mu|\ge\chi$, the portion with
$|f_{ve}|\le\varepsilon<\chi/2$ has length at most
$4\varepsilon/(\lambda_*\chi)$ by
$f'_{ve}=\lambda(\mu-f_{ve})$. For the other active
case the derivative has modulus at least
$\lambda_*\chi e^{-\lambda^*T}$ on the whole date.

Thus on every subinterval the oscillatory estimate
in Lemma~\ref{lem:gapcost} still holds with a constant
depending on $\chi$. Use $\varepsilon=\Delta^{-1/2}$
and monotonicity on either side of a zero. The bounded
intrinsic Hamiltonian is included together with the
bare dissipators in the oscillatory expansion. Its
energy-block diagonal survives, including any
zero-gap entries. All active single-block and cross
contact norms are bounded before taking $\Delta$
large, since $|f_{ve}|\le1$.

It remains to pay the ordinary prices, to produce the
claimed deterministic interactions up to small or rare
local errors, and to justify the comparison with all
records summed. We treat these issues in turn.

\section{Correction attempts without a known reset basis}
\label{sec:universal-tags}

We use the parity field \eqref{eq:blind-field}, extended
to the triangular system with relays. There are 83
program positions instead of 29, as described in
Section~\ref{sec:hub}. The numbers of matched and public
positions are fixed independently of $h$. Each block
uses the same two extremes per fixed string of second
bits, the same set of singleton and matched occupations,
and the same opposite rephasings at entry. Use isolated
coupling $A h$ in place of $2h$, where $A$ will be
chosen large after $T$ and before $h$. All statements
here concern active blocks. Constants $c_i,C_i,p_0$
in the clock estimates are local to this section.
The relay isometry and the enlarged matching used below
are verified algebraically in Section~\ref{sec:hub},
independently of the stochastic estimates.

\subsection{The averaged laws}\label{sec:family-records}

\boldhead{Tags}
Use the two flip rates of \eqref{eq:rates} with the
appropriate reversal for the target on a first bit.
A tag's diagonal jump can be taken to be $\sqrt w Z$,
with no shift, also if $w=0$. Intrinsic terms on the
tags surviving the energy average are diagonal. At a
known nonextreme string a true flip has its indicated
rate and reads the public program string in the sense
proved in Section~\ref{sec:uniform-blind}. The total
of its refined effects on this string equals that
rate times identity on the other spins. Thus we can
use an independent passive population path with resets
at rate $\lambda$ and parameter $p$ on each physical
bit, with the orientation of its own tag pair. A
population reset that leaves the bit unchanged can
simply be ignored. This is a representation of a
probability on a definite string. The actual gain
records before such conditioning are the frequency
components and the diagonal jump. In particular the
passive reset representation makes no fictitious
measurement on an extreme.

In an extreme, departure by a true flip distinguishes
the old side for a given second-bit string and specifies
the new sector. The nonzero-frequency components can
combine opposite flip directions on different backgrounds.
Their effects are diagonal, with no cross terms since
the images of distinct bit strings are orthogonal. Each
record is still a partial injection on sectors. Stays,
including all no-jump pieces, preserve the extreme sector.

Use a Poisson proposal clock of rate $C_1 h$ for
departures. On either definite side the total departure
rate is between $c_1 h$ and $C_1 h$ for fixed
$c_1>0$. A third of the pairs use an axis with both
flip rates bounded below, and all rates are uniformly
bounded. Order the mass at a proposal by first listing
the high departures, then low departures, then the
unused part. Each departure mass is its conditional
side weight times its definite-side rate divided by
$C_1h$. A uniform number below $p_0=c_1/C_1$ always
forces some departure. A number below $p_0/2$ forces a
high one whenever the high weight is at least one half.
Given departure from a side, the site distribution is
the normalized list of flip rates at that side's fixed
string. Then draw the record refinements conditionally.
Sample tag $Z$ jumps using separate clocks of total
rate at most $C_2 h$.

This thinning is valid also when the incoming states
are entangled with other systems. In a positive
comparison, conditioned on records so far, evolve
the normalized conditional state by the no-jump
evolution and the other actual records. Retain a
proposal at its current relative intensity. For a
rejected proposal leave that conditional evolution
unchanged. This samples the jump instrument since
the probabilities in an infinitesimal interval are
the specified conditional intensities times the
interval length, with simultaneous proposals of
second order. Equivalently the survival density
solves the scalar equation with minus the sum of
the conditional intensities. The norm loss of the
unnormalized no-jump evolution gives precisely that
equation. There is no projection on the old side at
a rejected proposal.

\boldhead{Programs}
On every program spin the zero-frequency jumps and
surviving intrinsic Hamiltonian have additional off-diagonal
terms only at the singleton-to-double edges described
in Section~\ref{sec:uniform-blind}. On a non-high tag
string the only zero edges connect a $B$ singleton to
its double by changing its $A$ partner. At a high tag
string the reverse roles of the banks give additional
edges. In either case the exceptional edges have neither
a vacuum nor an exit endpoint. The no-jump generator
therefore preserves the public bits on nonextreme
strings. At the low vacuum and high exits there are
no such off-diagonal entries, including in the loss.

The diagonal loss and intrinsic values agree on both high
exits because the program spins of a block have the same
law in the same basis and the high occupations are both
one. The total jump intensity on a block's program is
bounded by a constant $C_3$ independent of $h$ by pinching
the original effects as in Section~\ref{sec:program}.

For the lower probability estimate use a program choice
with $b_-,b_+,w$ all bounded below. We detail a
state-independent source of records resetting a bit to
zero. Fix a common $0<\kappa<\min(b_-,w)$ small enough
that $w'=w-\kappa/4$ stays uniformly positive. At zero
frequency mix the jumps, padding with zeros, so their
$Z$ coefficients are $\sqrt\kappa/2,\sqrt{w'},0,\ldots$.
Add real identity coefficients $\sqrt\kappa/2,c',0,\ldots$
where
\[
               c'=(b_--b_+-\kappa)/(4\sqrt{w'}).
\]
Off the exceptional zero edges the two resulting jumps
are
\[
                \sqrt\kappa\,\kb0,\qquad
                \sqrt{w'} Z+c'I .
\]
The compensating Hamiltonian for these real shifts is
confined to the zero edges. The total effect on such
a free bit is scalar, of rate $R_p$, since
\[
        b_++\kappa+(\sqrt{w'}+c')^2
                       = b_-+(-\sqrt{w'}+c')^2 .
\]
The shifts cost only a bounded increase in $C_3$.
A reset to zero on a free bit is the first displayed jump or a marked
fraction $\kappa/b_-$ of the downward flips. Split every
nonzero record with this fraction and count the first
copy only on a known downward flip. The two copies are
proportional to the entire component with amplitudes
$\sqrt{\kappa/b_-}$ and $\sqrt{1-\kappa/b_-}$.
This keeps coincident transitions coherent until a sector
is specified. At fixed nonextreme
tags the directions of a public flip are distinguishable,
as are the directions for the other bank once all $B$
bits are zero. In either application the reset effect is
$\kappa I$ and leaves that bit at zero.

\boldhead{Isolated action}
Condition on a low arrival and no program jump through
departure. The low vacuum component, with any data
and relay vector $\psi$, stays for a protected episode
in the two-coordinate form
\[
       \big(c_0\psi,c_1(K_0\psi,K_1\psi)\big)
\]
after factoring out the free relay phases. Indeed the
designed rotation has this property by isometry, the
tag $Z$ jumps give only side signs for fixed second
bits, and all additional no-jump terms are scalar on
each coordinate, including the two high exits together.
Any other low component stays low and acts only on
private spins. Thus the low departure acts as identity
on the data. A high departure specifies the exit and
acts by its vote Kraus operator, with a possible
private scalar. To apply Section~\ref{sec:positive} here,
write the two-coordinate ket generator, after removing
the common phases and rephasing the entrance, as
\[
 -iAh f_{ve}(u)\sigma_x+\diag(\gamma_0,\gamma_1),
 \qquad \operatorname{Re}\gamma_d\le0,\quad
 |\gamma_d|\le C(h+1).
\]
Unlike a scalar-loss rotation, its no-jump propagator
need only be a contraction. It is still a single
Kraus factor on the two coordinates, tensored with
identity on the input vector. Hence every Kraus
refinement of its product with the remote channel
has that same local factor, by the Choi range argument.
In particular conditioning on remote outcomes in a
protected interval leaves the normalized local direction
unchanged. These statements apply to every group,
even if it is never used in a probability lower bound.

\subsection{A distribution of targets valid for all biases}\label{sec:family-bias}

Put $n=h/3$. For a small $\theta_*>0$ chosen below let
\[
       q_*=\tfrac12-\theta_*^2/12,\qquad
       \nu=h^{-2/3},\qquad
       M_{\ell}=\left\lfloor
              \nu\prod_{i=1}^3\binom n{\ell_i}
                         \right\rfloor .
\]
For each triple $0\le\ell_i\le n$ with
$\sum_i\ell_i\le h q_*$ use $M_{\ell}$ copies of a
block with any one target of these three weights among
the corresponding pairs. The groups have the same
deterministic list on every cell. As in the parity
argument let $E_j$ be the full extreme strings in
block $j$ and $D_j^-,D_j^+$ the respective parity
neighbors, with $D_j$ their union. Write $P_{s,j}$
for the passive kernel on its $2h$ physical bits.
At an active label use the designated axis and program
choice of Section~\ref{sec:orient} for one designated
group, always active. In each active group use the
profile of Section~\ref{sec:uniform-tags} with neighbors
as just defined. On nonextreme strings use the mesh tests
$B_{j,s}(x)=P_{s,j}(x,D_j)$ and the probability $H_j(x)$
of a first visit by $T$ on the high side. Only in the
designated group impose the lower test on the probability
$L_j(x)$ of a first visit in the retained strip on the
low side. Set the functions to zero on extremes. The
thresholds are fixed uniformly in the laws and histories.

For a product of independent physical bits whose parameter
is constant within each of the three parts of the block,
write $g_i$ for their spin means. Parities then have parameters
$v_i=(1-g_i^2)/2\le1/2$. Use the same parameters across
all copies in a group. For \emph{all} such products $\pi$,
including at deterministic extremes, one has
\begin{align}
 \sum_j\pi(E_j)&\le 2\nu,\qquad&
 \sum_j\pi(\text{high in }j)&\le\nu e^{-ch},\nonumber\\
 \sum_j\pi(D_j)&\le 2h\nu,&
 \sum_j\pi(D_j^+)&\le h\nu e^{-ch}.\label{eq:three-upper}
\end{align}
Replace the multiplicities by $\nu$ times the number
of strings of each allowed triple. The mass of the
target, its complement and the sums over neighbors
are constant within each triple. Each parity string
is adjacent to at most $h$ targets on either side.
A high neighbor requires weight at least
$h(1-q_*)-1$, giving the exponential tail by Hoeffding's
inequality for independent parity indicators. No ratio involving a possibly zero
probability has been used.

For the lower bound within a label use a source with
$|\mu|\ge\mu_*$ and a program direction with all rates
positive uniformly. In the first-low function $L_j$ of
the entrance test restrict the inner strip of the date
to times with $|f_{ve}(u)|\ge\theta_*$. The other
groups need only the upper tests. To estimate this
function, consider passive motion from any of the
independent products with three initial parameters.
For elapsed time $s$ since its start,
\[
             g_i(s)=\mu_i+(g_i(0)-\mu_i)e^{-\lambda_i s}
\]
using the rates of the appropriate tag axis. In the
strip $s\ge9T/20$ and at least one third has both
physical bit probabilities bounded below by a positive
constant, because both its flip rates have a uniform
lower bound.

Also retain, just for the calculation, times when
$|g_e|\ge\theta_*$ on the strongest axis. Each excluded
portion for $g_e$ or $f_{ve}$ has length at most
$2\theta_*/(\lambda_*(\mu_*-\theta_*))$ by the
differential equation. Take $\theta_*<\mu_*/2$ so
small that their sum is less than $T/20$. At least
$T/20$ of the strip remains. The mean parity fraction
there is at most $1/2-\theta_*^2/6$. More explicitly, one can take
$0<\theta_*\le\min(\mu_*/4,\lambda_*\mu_*T/200)$.
Write $\beta_*>0$ for a uniform lower bound on both
rates on a suitable third of the pairs. Each physical
bit probability there is at least
$d=(\beta_*/\lambda^*)(1-e^{-9\lambda_*T/20})$.
Set $v_0=2d(1-d)>0$. In this class both parity masses
are at least $v_0$. The same concentration inequality with gap
$\theta_*^2/12$ to the cutoff gives the lower estimate
\[
 \sum_j\pi(\text{low in }j)\ge
 \nu\big(1-e^{-2h(\theta_*^2/12)^2}\big)
           -(n+1)^3(1-v_0)^n\ge\nu/2
\]
for all sufficiently large $h$. The last subtraction
uses a bound on each single pattern, so remains valid
even with two deterministic classes. Each of the $n$ parity
neighbors obtained by a change in that third has mass
at least $v_0/(1-v_0)$ times the target mass and entry
rate at least $2\beta_*$. Thus the integrated aggregate low
arrival rate on the retained times is at least $c h\nu$.
The stationary product satisfies the same estimates.

\subsection{Tree and profile estimates with a possibly pure direction}\label{sec:family-trees}

We supply the bounds replacing each use of a positive
lower bound on \emph{every} flip in
Section~\ref{sec:uniform-tags}.

\boldhead{Returns}
From a parity neighbor of either target at least
$n-1$ pairs in the third with both flip rates positive
match that target. Starting at a matching pair there,
the passive probability of a mismatch at time $s$ is
between
\[
   \min(p,1-p)(1-e^{-2\lambda s})
     \quad\text{and}\quad
   \max(p,1-p)(1-e^{-2\lambda s}).
\]
Condition on the last population reset on either spin.
These pairs remain independent. The bound on the
probability of adjacency to either target therefore
remains $a_h(s)=C(1+h\min(s,1))e^{-ch\min(s,1)}$,
by considering at most one mismatch or at most one
match in this subset. From a neighbor the entrance
rate is bounded above by a constant since only the
differing pair can flip into the target.

At each extreme start a node with a fresh rate $C_1h$
clock and uniforms until the first number below $p_0$.
At each proposal through that one spawn two children
as before, one for each possible side, sampling the
departing site conditionally on that definite side.
The true path is realized in this tree by the ordered
acceptance intervals. Other records are sampled
conditionally as needed. The survival and child bounds
are $e^{-c_1 h s}$ and $2C_1h e^{-c_1 h s}$.
Consequently the return density from a neighbor is
at most $C a_h$, with integral $O(1/h)$ up to any
fixed multiple of $\log(h+1)$. A first visit from any
nonextreme string costs at most $C/h$ by first stopping
at adjacency. The next-generation density is bounded
by the convolution of the child and return bounds.
Its supremum is bounded and its integral is $O(1/h)$.
All these trees have bounded expected size. With the
aggregate initial and entrance estimates
\eqref{eq:three-upper}, the total expected repeats
in the passive first-low calculation are $O(\nu)$.
Subtracting these proves $\sum_j \pi(L_j)\ge c h\nu$
for the designated group at all allowed initial products.
The subtraction uses a single date. There are at most
$C(\nu+h\nu T)$ expected first visits including the
initial extremes, and after a departure each further
visit costs at most $C/h$ by the return bound.

\boldhead{Upper profiles from an arbitrary past}
Take $\tau$ a multiple of $T$ at least
$4\log(h+1)/\lambda_*$ and within $T$ of that number.
At age $\tau$ or later, each bit probability from a
deterministic starting bit is at most its stationary
probability plus $h^{-3}$. Let $\widetilde\pi$ be
the independent product with parameters
\[
                  \widetilde p_i
                =\frac{p_i+h^{-3}}{1+2h^{-3}}.
\]
Every unconditioned passive kernel at such an age
is bounded pointwise by $2\widetilde\pi$ for large $h$
by taking products. The two bits in each pair still have
the same parameter. Every subsequent passive evolution
of this product also has parity probabilities at most
one half.

For each block the bound on first arrivals on segments
older than $\tau$ can thus use
$C\widetilde\pi(D_j)$ times the expected number of
segments. Summing gives $C h\nu$. Following descendants
with the same convolution and then the survival
factor gives aggregate density $O(h\nu)$ and
occupancy $O(\nu)$ from these arrivals. For the other
ancestries use the weighted bound of
Section~\ref{sec:uniform-tags} with weight
$e^{\lambda_h s}$, $\lambda_h=\xi h/\tau$.
For fixed small $\xi>0$ the return integral through
$\tau$ is still $O(1/h)$, and the weighted child
integral is bounded. After $B\tau$ the expected
number of entries and the occupancy from these
ancestries are at most $C e^{-\xi(B-1)h}$ per block.
Take $\xi(B-1)>\log4$ to make this at most $C4^{-h}$,
since the group has at most $2^h$ blocks. This avoids
the need for a lower bound on any individual stationary
target probability.

Use $(B+2)\tau$ for the health lookback. The leaf
bound \eqref{eq:ut-leaves} holds with $\widetilde\pi$
in the first term for full windows and the evolved
products for clipped windows. Indeed the age estimate
covers all long segments, and younger births use the
aggregate occupancy in the last $\tau$ interval.
The two integrals for adjacency and for first high
arrivals still cost $O(1/h)$ and $O(1/h^2)$,
respectively, before multiplication by $C h\nu$.
In the latter use
$\int_0^{(B+2)\tau+T}s a_h(s)\,ds=O(1/h^2)$.
The first terms use \eqref{eq:three-upper} and its
high-side exponential estimate. The mesh extension
uses the chance of no passive reset, costing at most
$e^{2\lambda^*}$ on the $1/h$ mesh. Thus the same
Chernoff estimates give upper profile failure probability
$e^{-ch\nu}$.

\boldhead{Lower profiles and simultaneous tests}
In a full lookback the independent passive comparison
over the last $\tau$ refreshes every bit of a block
with probability at least
$(1-e^{-\lambda_*\tau})^{2h}\ge1/2$.
Conditional on complete refresh the product is the
actual stationary product, which may have deterministic
bits. In a clipped lookback use the actual passive
products. For a fixed initial extreme sector count
an immediate visit. In the passive lower comparison
one can use the indicated product conditional on that
sector. As before, the expected number of affected
trees in this comparison is $O(h\nu\log h)$.
Except with probability $e^{-c h\nu}$ at most
$h^{2/3}$ are affected. This costs at most $C h^{-1/3}$
from the sum of the first-low functions. Therefore
the passive lower tail and the tree bound give the
same lower profile price for the designated group.

\boldhead{Clipped windows with entangled initialization}
Fix any positive-probability record on the disjoint
spectators used below.  Its instrument commutes with
permutations of the tag sites alone, so their separate
symmetries persist in the conditional initial density.
Within the positive trace through a continuously
monitored window we can sample the incoming sectors
as in Section~\ref{sec:ignore}.  Their probabilities are
obtained from the physical tag diagonal by combining
the two extreme strings at each fixed second string.
This calculation allows arbitrary conditional states
inside these sectors, including coherent ones.  Use
physical bits before the target-dependent relabeling.

Split each group's copies into two halves, dividing
each weight triple as evenly as possible and alternating
the surplus copies to balance the total counts.  Each
half uses at most two thirds of the physical tag spins
of each axis in the group for all large $h$.  An upper
violation forces one half above half its threshold.
A lower failure forces the first half alone below the
original threshold.  An initial extreme belongs to
one half.  Fix these choices for disjoint groups in a
simultaneous estimate.

For each group and each axis take the total number of
ones among \emph{all} its physical tag bits in that
basis.  Conditional on the vector of totals, the
classical strings are independent uniform fixed-total
strings by transitivity of the separate permutation
groups.  To bound the marginal on a given half, let
$N$ be an axis population with total $K$, $r=K/N$,
and let $a\le 2N/3$ positions be used.  The ratio of
the mass of a word with $l$ ones to its mass under
independent Bernoulli $r$ bits equals
\[
 \frac{\Pr\{\operatorname{Bin}(N-a,r)=K-l\}}
      {\Pr\{\operatorname{Bin}(N,r)=K\}}\le C .
\]
For $0<K<N$ the denominator is at least
$c/\sqrt{1+Nr(1-r)}$ by Stirling's bounds at the mean.
The numerator is at most
$C/\sqrt{1+(N-a)r(1-r)}$ by Fourier inversion and
$|1-r+r e^{it}|^{N-a}\le
\exp[-2(N-a)r(1-r)\sin^2(t/2)]$.
The two deterministic cases give identical laws.
This comparison costs at most $C^3$ per tested group.

Apply this pointwise domination to the nonnegative
probability bounds from the chosen incoming sectors.
Indeed the independent trees and passive streams on
the chosen blocks bound the required events uniformly
over the conditional quantum state and all choices on
the other blocks.  For an initially extreme sector
already count a visit.  Its hypothetical passive
starting string for the lower bound can be drawn from
the comparison product conditional on the sector,
since agreement with the actual path is required only
on blocks without a visit.  Thus the product calculation
uses one arbitrary initial physical parameter per axis
per group, common to both spins of each corresponding
pair and all its copies.  It needs no joint physical
one-spin state realizing three prescribed parameters.

Upper estimates only decrease on a half.  For the
first half each multiplicity is at least
$\frac{\nu}{2}\prod_{i=1}^3\binom n{\ell_i}-1$.
On the retained times of the lower calculation the
aggregate low mass is therefore at least
\[
        \frac{\nu}{2}(1-e^{-ch})-(n+1)^3(1-c)^n
                         \ge \nu/4
\]
for large $h$.  The same arrival and repeat estimates
give a lower sum at least $c'h\nu$ in expectation
before the tree loss, so use a sufficiently small
original lower threshold.  The half choices, the
constant comparison factor and the polynomial grid
cost are absorbed in $e^{-ch\nu}$ per specified
profile failure.  For initial extremes only the two
half choices and the constant comparison factor are
needed, giving $O(\nu)$ per group.  These estimates
multiply over the specified disjoint groups before
averaging the possibly correlated totals.  No factor
depends on the number of untested copies or cells.

\subsection{Votes, collisions and end tests}\label{sec:family-votes}

Use the ordinary events of Section~\ref{sec:events}
on all active groups. There is one absence test per
vote label, reading the entire relevant active
neighborhood and requiring no completed vote at that
label across its active groups. The number of groups
per label is at most twelve. The aggregate extreme
occupation and first visit estimates give, respectively,
the same $O(\nu)$ end, program, high and repeat costs
and $O(h\nu^2)$ collision cost. In detail, on a healthy
entrance free of initial extremes the entry density
sums to $O(h\nu)$ by adjacency, then by convolution
with the generation bounds. Convolution with survival
gives occupation $O(\nu)$. Distinct trees are independent
for the collision upper bound. Use independent program
proposal clocks of bounded intensity per block for
the occupation integral. For a full-date end allow
$h\nu$ incoming extremes. Each adds at most
$e^{-c_1 h T}+C/h$ by survival and the chance of returning.
For the short-date end require no incoming extremes
as before. Initial extremes in clipped tests have
aggregate probability $O(\nu)$.

To bound absence of a vote use only the designated
group. At a first opportunity in the retained strip
of a full date require one successful reset to zero
on each public bit in the first eighth, with no other
public clock through entry. Require the analogous
pattern for each $A$ bit starting in the second eighth,
without any condition on those bits earlier. At the
start of the second eighth the $B$ bits are all zero,
so the second-phase program clocks have the verified
scalar effects. This prepares vacuum on the protected
history. If the potential passive
entry is at elapsed time $v$ on the date, the probability
of these program streams is
\[
 (\kappa T/8)^{83}
  \exp[-R_p(43v+40(v-T/8))]
   \ \ge\ [(\kappa T/8)e^{-R_p T}]^{83}.
\]
There are 43 public clocks and 40 clocks in the other bank.
Before $T/8$ the latter need only preserve the public bits.
The program events can be sampled as state-independent
potential clocks and reset marks on the indicated
portions because their summed effects there are scalar.

For entry at $u$, put $f=f_{ve}(u)$. Require the
first departure proposal at delay $s$ in
\[
              \frac{\pi}{3|f|}\le Ah s\le
                                  \frac{2\pi}{3|f|}.
\]
Require no tag $Z$ or program proposal until this time.
These events jointly have uniformly positive probability,
since the departure rate is $C_1 h$ for proposals, the
other total proposal rates are at most $C_2h+C_3$,
and $\theta_*\le |f|\le1$. The wait stays in the date
for large $h$.

Within the two-coordinate space compare the unnormalized
no-jump evolution to the resonant rotation at $Ah f$,
including the rephasing. After the common free phases
are removed, the intrinsic detuning and loss have norm
at most $C(h+1)$ by the one-site bounds. The evolution
is contractive. By Duhamel and $|f'_{ve}|\le 2\lambda^*$,
the norm error at the proposal is at most
\[
         C(h+1)s+C A h s^2
              \le \frac{C'}{A\theta_*}
                       +\frac{C'}{A h\theta_*^2}.
\]
Choose $A$ large, then $h$ large, so this is below
$1/10$. The high amplitude is at least
$\sqrt3/2-1/10>1/\sqrt2$ even before normalization.
Other allowed records off the work set preserve this
calculation for arbitrary input vectors since they
commute through the isometry and act identically on
both coordinates. Thus a departure uniform below
$p_0/2$ suffices for a completed vote.

All sufficient conditions use independent potential
streams per block, with actual conditional record
refinements afterwards. On a no-vote mask an interfering
collision is already excluded. For some fixed $\gamma>0$ every block thus has a
potential success of probability at least $\gamma L_j(x_j)$.
A no-vote mask requires absence of all such successes.
Without conditioning on future protection, the lower entrance
test gives a probability at most
$\prod_j(1-\gamma L_j(x_j))\le e^{-ch\nu}$.
The bounded coloring, grouping of health windows,
and separate stream couplings for simultaneous tests
in Lemma~\ref{lem:ord} give its full ordinary price
with new constants. None depend on the particular
assignment of laws. No success estimate on an isolated
block at a zero of its own multiplier was required.

\section{Uniform ports on an even exchange chain}\label{sec:spin-even}

Take $s_i=\boldsymbol\sigma_i/2$ on site $i$, write
$S=\sum_i s_i$, and use the mirror-symmetric path
\[
 H_{\rm ex}=\sum_{i=1}^{n-1}j_i\,s_i\cdot s_{i+1},\qquad
                       j_i=j_{n-i}>0 .
\]
Call its spectrum simple if each energy space is one spin
multiplet. On the energy projection $P_\lambda$ of a simple
spectrum there are real numbers $c_{\lambda i}$ with
\begin{equation}\label{eq:port-even}
              P_\lambda s_i P_\lambda
                         =c_{\lambda i} S P_\lambda .
\end{equation}
For spin $J>0$ this follows by the occurrence of the vector
representation exactly once in $J\otimes J^*$. The coefficients
sum to one, and reflection commutes with rotations and thus
acts as a scalar on this space. In particular
$c_{\lambda i}=c_{\lambda,n+1-i}$. For $J=0$ both operators
in \eqref{eq:port-even} vanish and we set $c_{\lambda i}=1/n$.

\begin{lemma}[Uniform ports]\label{lem:path-even}
For every $n=2^r$, $r\ge1$, and every $\eta>0$ one can
choose positive mirror couplings with simple spectrum such
that
\[
                    |n c_{\lambda i}-1|<\eta
              \qquad\text{for every multiplet and site}.
\]
\end{lemma}

\subsection{Simple spectra at all even lengths}

We first construct a simple witness at each even length.
In addition to simplicity our inductive hypotheses use two
quantities. For a positive-spin multiplet require
$c_{\lambda1}\ne0$ and $T_\lambda\ne0$, where
$d=s_1-s_n$ and
\begin{align*}
 w_{\lambda\nu}
  &=\frac{\sum_{a=1}^3\Tr(P_\lambda d^aP_\nu d^a)}
                   {2J_\lambda+1},\\
 T_\lambda
  &=\sum_{\nu\ne\lambda}
       \frac{J_\lambda(J_\lambda+1)+2-J_\nu(J_\nu+1)}
            {(E_\lambda-E_\nu)^2}\, w_{\lambda\nu}.
\end{align*}
For a singlet require $\chi_\lambda\ne0$, with
\[
 \chi_\lambda=\sum_{\nu\ne\lambda}
    \frac{\sum_{a=1}^3\Tr(P_\lambda s_1^a P_\nu s_n^a)}
         {E_\lambda-E_\nu}.
\]
This quantity is real by reflection, which interchanges
the two ends. For $n=2$ the triplet has
$c_{\lambda1}=1/2$ and $T_\lambda=4/j_1^2$. The singlet has
$\chi_\lambda=3/(4j_1)$.

\boldhead{Adding the ends}
Take an inductive witness as the core and add spin-$1/2$
sites $L',R'$ coupled by
$\epsilon(s_{L'}\cdot s_1+s_{R'}\cdot s_n)$ for small
$\epsilon>0$. Write
$U=s_{L'}+s_{R'}$ and $d'=s_{L'}-s_{R'}$.
Within a core multiplet of spin $J>0$ and end coefficient
$c$, the first-order matrix is $c S\cdot U$. The outer
singlet keeps total spin $J$ and has zero shift. The
outer triplet gives spins $K=J+1,J,J-1$ with shifts
$cJ,-c,-c(J+1)$. These are distinct.

For a core singlet the first-order matrix vanishes. The
second-order matrix on the two ends has the form
\begin{equation}\label{eq:spin-second-even}
           \text{scalar}+\frac{2\chi_\lambda}{3}
                                     s_{L'}\cdot s_{R'} .
\end{equation}
Indeed project the coupling on either side of the reduced
resolvent $\sum_{\nu\ne\lambda} P_\nu/(E_\lambda-E_\nu)$.
By rotational invariance each tensor of two core spin
components in this singlet expectation is proportional to
$\delta_{ab}$. The two self terms are scalar. Each cross
term has coefficient $\chi_\lambda/3$ by taking the trace
over components and using reflection. This proves
\eqref{eq:spin-second-even}, splitting the outer singlet and
triplet since $\chi_\lambda\ne0$.

These expansions can be justified in total magnetization
zero, containing one vector per integer-spin multiplet.
For each core energy the separated cluster projection is
analytic near zero by the resolvent formula. Project a basis
and orthonormalize it analytically to identify this cluster
with its limiting space. In the core singlet case the
first-order correction outside the cluster is the reduced
resolvent times the coupling, giving \eqref{eq:spin-second-even}
on projection of the eigenvalue equation. After subtracting
the old energy and dividing by $\epsilon$ or $\epsilon^2$
respectively the limiting matrix has simple spectrum in
magnetization zero. Thus the branch projections are analytic
and the enlarged chain is simple for sufficiently small
positive $\epsilon$. The ordered spin labels persist by
rotational invariance.

\boldhead{New end coefficients}
For an outer triplet branch of total spin $K>0$ the
limiting new end coefficient is
\begin{equation}\label{eq:spinfrac-even}
        \frac{K(K+1)+2-J(J+1)}{4K(K+1)} .
\end{equation}
Indeed reflection gives half the coefficient of $U$,
and dotting $U$ with the full spin gives this formula.
It is nonzero for all the allowed $K>0$, including $K=1$
from a core singlet.

For an outer singlet with $J>0$ the new coefficient is
\begin{equation}\label{eq:spinsing-even}
           \frac{\epsilon^2 T_\lambda}{16J(J+1)}
                                 +O(\epsilon^3).
\end{equation}
To verify this use $U/2$ again. It annihilates the
outer singlet on both sides, so only the first-order
triplet amplitudes contribute at order $\epsilon^2$.
No triplet correction in the same core multiplet is
possible because of the opposite reflection parity.
In another core multiplet $\nu$ the first-order vector
is the projection of $d'\cdot d/2$ on that multiplet
divided by $E_\lambda-E_\nu$. The three components of
$d'$ applied to the outer singlet give an orthonormal
basis of the triplet. Thus the squared amplitude averaged
over the initial spin weights is
$w_{\lambda\nu}/(4(E_\lambda-E_\nu)^2)$. Each image still
has total spin $J$. Distinct core projections are orthogonal
and commute with the outer spin, so \eqref{eq:spinfrac-even}
with total $J$ and core $J_\nu$ gives \eqref{eq:spinsing-even}.

\boldhead{New positive-spin tests}
For $J>0$ the order-$\epsilon^{-2}$ coefficient of each
new $T$ comes from the other branches with the same core
multiplet. At zero coupling $d'$ switches the outer
singlet and triplet. For a triplet branch $K>0$ the
weight to the singlet branch is nonzero and the angular
numerator is nonzero by \eqref{eq:spinfrac-even}. From the
singlet branch the weights to triplet $K$ are
$(2K+1)/(2J+1)$ by the orthonormal basis just described.
These include $K=0$ when $J=1$. Up to a nonzero common
factor the sum with angular numerators and inverse squared
shifts is
\[
 -\frac{2J+3}{J}+(2J+1)+\frac{2J-1}{J+1}
                =(2J+1)\left(1-\frac3{J(J+1)}\right),
\]
nonzero at every positive integer $J$.
For $J=0$ the new triplet has a nonzero transition by
$d'$ to its singlet partner, with angular numerator four
and gap of order $\epsilon^2$. This term dominates the
bounded contributions from other core energies.

\boldhead{New singlet tests}
There are just two cases. From a core singlet, the
outer singlet has a gap of order $\epsilon^2$ to the
triplet. In $\chi$ the numerator for that partner tends
to $-3/4$, and all other denominators stay separated
from zero. From a core $J=1$, the outer triplet gives
a total singlet with first-order shift $-2c$. In the
same core only total spin one can contribute to its
$\chi$. Use $s_{L'}=(U+d')/2$ and $s_{R'}=(U-d')/2$.
On the outer triplet $U^2=2$ and $(d')^2=1$. The $U$
image stays in the triplet and has shift $-c$, and the
$d'$ image is in the outer singlet with shift zero.
The two numerators therefore tend to $2/4$ and $-1/4$,
respectively. Thus
\[
      \chi_{\rm new}
          =\frac14\left(\frac{2}{-c\epsilon}
                         -\frac{1}{-2c\epsilon}\right)+O(1)
          =-\frac{3}{8c\epsilon}+O(1).
\]
Both cases are nonzero for small positive $\epsilon$.
This completes the induction.

In particular simplicity is dense among positive mirror
couplings at every even length. The discriminant in
magnetization zero is a polynomial in the couplings and
the witness shows it is not identically zero.

\subsection{Proof of Lemma~\ref{lem:path-even}}

Use induction from length two. At length $2n$ place two
length-$n$ witnesses of the lemma in reflected order,
initially with the bond between them zero. Perturb arbitrarily
little within mirror symmetry to positive couplings with
simple spectrum. For a positive-spin multiplet we may
read $c_{\lambda i}$ as the expectation of $s_i^z$ at
magnetization one. Any converging subsequence of such
unit vectors as the perturbation vanishes limits to one
energy space of the sum of the two half-chain Hamiltonians.

Compress $s_i^z-s_j^z$ for two left sites to this energy
space. Distinct left energies have orthogonal right energies
there, so their cross terms vanish. In a fixed left
multiplet the norm is at most its coefficient difference
times $n/2$, hence at most the left tolerance $\eta_0$
on $|n c_{\lambda i}-1|$. This also holds in a left
singlet. Thus by compactness any two left coefficients in
the longer chain differ by at most $2\eta_0$ for small
enough perturbations. Reflection gives the same conclusion
for every pair. Since the coefficients sum to one, taking
$\eta_0<\eta/(4n)$ proves the desired bound. The singlet
convention already satisfies it.\hfill$\square$

\section{Three orientations at each data connection}
\label{sec:hub}

We give a static nearest-neighbor construction allowing
a separate wire multiplier for each source cell $v$ and
each of three wire orientations $e$. All program choices
for fixed $v,e$ can use the same data connections. We call
the additional spin at such a connection a hub. In this
section $P_y$ denotes one of the data Paulis $X_y,Z_y$,
whereas $X_H,Y_H,Z_H$ are Pauli matrices on hub $H$.

\subsection{Eight hubs suffice}

Index the primal vertices by integer vectors $v$, and the
dual vertices by $v$ at positions
$v+(1/2,1/2,1/2,1/2)$ in coarse coordinates. Assign each
label to the cell of its upper corner in its own grid.
All its program copies belong to that source cell. For
each data site $y$, Pauli $P_y$ and source cell $v$ using
that Pauli, put one hub $H=(y,P_y,v)$ adjacent to $y$.

Indeed, for a square of axes $i,j$ with upper corner $w$
the positive ends of its four edges are at $w,w-e_i,w-e_j$.
All primal check factors at a given data spin therefore
use at most three source cells and one Pauli. Its own
primal correction uses one source and the other Pauli.
The dual square gives the same count. Thus there are at
most eight hubs at $y$, including both checks and
corrections. No direct engineered field on data will
require a wire. Each hub has a single data neighbor and
at most three wire terminals, one per orientation.

The operator supplied at a tap by this construction will be
\begin{equation}\label{eq:hub-tap}
                      M_H=Z_H(2I+P_y).
\end{equation}
The sign of $Z_H$ is arbitrary. We first give the modified
triangular system to use this operator, then construct it.

\subsection{The program with hub taps}\label{sec:hub-program}

Write $P_i$ for the $i$th Pauli call of the original
recurrence, including $P_{13}$, and $H_i$ for its hub.
Let $x_0$ be the input vector and use the scalar combinations
\begin{align*}
 q_1&=x_0,\qquad q_i=x_{i-1}
                        \quad (2\le i\le6,\ 8\le i\le12),\\
 q_7&=(x_0-x_6)/2,\qquad
 q_{13}=(x_0-x_6-2x_{12})/4 .
\end{align*}
Use an explicit intermediate variable for $q_{13}$, with
this equation as its row. The other $q_i$ are substituted
directly wherever used. For each $i=1,\ldots,13$ use three
rows, in order,
\begin{equation}\label{eq:hub-rows}
         M_{H_i}u_i=q_i,\qquad
         M_{H_i}v_i=u_i,\qquad
         x_i=(5q_i-9v_i)/4 .
\end{equation}
Place the additional $q_{13}$ row immediately before those
for $i=13$. These are forty triangular rows. The diagonal
entries are $M_{H_i}$ or $I$, and the strict lower
coefficients are scalar. As $Z_H$ commutes with $P_y$ and
squares to identity, we have
\[
              M_H^{-2}=(5I-4P_y)/9,\qquad x_i=P_i q_i .
\]
Thus the unchanged output rows $3x_0/4+x_6/4+x_{12}/2$
and $x_{13}$ give precisely $K_0 x_0,K_1 x_0$ tensored
with identity on the hubs. No commutation of different
Pauli calls is needed. This is an operator identity on
the entire data and hub space. The inverse triangular matrix
has bounded norm by forward substitution since
$\op{M_H^{-1}}\le1$ and the number of rows is fixed.

Use a pair of bank positions $A_l,B_l$ for each row $l$,
along with program position $0$ and exits $E_0,E_1$.
There are 83 program spins, 124 selected positions at
each fixed string $y'$ of second tag bits, and
41 auxiliary positions in the first elimination. The
public positions are $0,E_0,E_1$ and all $B_l$. The
parity gaps and record argument use only this division
and a disjoint matching, so apply without any other
change. Program intensities and the number of pre-entry
reset requirements increase by fixed factors.

\boldhead{Compensating a nonunitary diagonal}
Let $M_l$ be the diagonal of row $l$ and $c$ the required
matched coefficient in the scaled bank matrix, so the
desired link is $c M_l$. With triangular parameter $g$
use the auxiliary row
\[
       Y_l\big|_{A_l}=g^{-1}M_l,\qquad
       Y_l\big|_{B_l}=-cgI .
\]
Its cross term in $Y^\dagger Y$ cancels the matched
link exactly. Its $B_l$ diagonal is scalar. Omit the
$A_l$ diagonal $g^{-2} M_l^2$ from the specified upper
block. This changes that matrix by at most $9/g^2$
in norm and is carried through subsequent rotations as
a small original implementation term. In particular no
data-dependent number field is required. Keep the original
auxiliary row $Y_0$ for the links out of $x_0$.
The first elimination at large $\Lambda_0$ for fixed $g$,
then the triangular elimination, work with this one
additional error. The required lower leg to a matched
double now uses $\Lambda_0 g^{-1}X_{B_l}M_l$ and the
other leg uses $-\Lambda_0 c g X_{A_l}$. For $M_l=I$
both are fields. Every designed block rotation now
commutes with all the $Z_H$ since its only hub dependence
is through \eqref{eq:hub-tap}.

\boldhead{Program incidence}
Use the parity field with the extended matching. In the parity implementation each $B_l$ has at most
four diagonal incidences (three collective and one matched).
Each $A_l$ has at most two since its $b,c$ vanish, and the
exits and $0$ at most three. The scalar links from the auxiliary row $Y_0$
and their compensation again use just one square,
now on
\[
        0,\ E_0,\ B_{u_1},\ B_{x_1},\
                      B_{u_7},\ B_{x_7},\ B_{q_{13}} .
\]
In fact the displayed positions besides $0$ are exactly
the nonzero entries of the entrance column away from the
entrance. Every other scalar $XX$ link corresponds to a
strict lower entry of \eqref{eq:hub-rows} or its extra
row, or to one of the output entries. Such a link always
has a public end and is nonmatched.

Counting the entrance square, a $B_{u_i}$ has at most
two scalar links and a $B_{v_i}$ one. They each have
one data connection through a hub. A $B_{x_i}$ or
$B_{q_{13}}$ has at most three scalar links and no data
connection. To see the maximal cases, $B_{x_7}$ uses
$A_{x_6},A_{v_7}$ and the entrance square, while
$B_{q_{13}}$ uses $A_{x_6},A_{x_{12}}$ and that square.
An $A_l$ has at most four scalar links, with
$A_{x_6}$ connected to $B_{u_7},B_{x_7},B_{q_{13}},E_0$.
An exit or $0$ has at most three such links. One additional
one-terminal square per spin supplies all its remaining
one-site fields, combining a number and an $X$ field
if needed. Thus the largest original degree is at most
eight. This count includes the one hardware terminal per
data-dependent $B_l$ described next.

\subsection{An exactly degenerate data doublet}

For every data site $y$ label its incident hubs by distinct
positive powers of two $d_H$ from a fixed list of eight.
Use the physical star Hamiltonian $R F_y(\delta)$ with
$R$ large and $\delta>0$ small, where
\begin{equation}\label{eq:hub-star}
          F_y(\delta)=\sum_{H\text{ at }y}
                           d_H(Z_H+\delta X_H P_y).
\end{equation}
The Pauli $P_y$ in a summand is the one specified by
that hub. These terms are on single sites and the direct
data-to-hub bonds. Different data stars are disjoint.
Each $F_y(\delta)$ commutes with the two operators
\[
       X_y\prod_{H:\,P_y=Z_y}Z_H,\qquad
       Z_y\prod_{H:\,P_y=X_y}Z_H .
\]
They are anticommuting Hermitian involutions, so every
eigenspace has even dimension. Indeed the second
involution interchanges the two signs of the first inside
each eigenspace. At $\delta=0$ the energies
$\sum_H d_H z_H$ for $z_H=\pm1$ are distinct and each
has multiplicity two from the data. Distinctness follows
from uniqueness of the subset sums of the powers of two. Consequently for all
sufficiently small $\delta$ the separated clusters still
have rank two and are each a single eigenvalue. This
degeneracy is exact at the chosen $\delta$.

Let $U_y(\delta)$ be an analytic unitary near identity
taking these cluster projections to the projections
$P_z$ of the hub strings at zero. One choice is the
unitary polar factor of $\sum_z P_z P_z(\delta)$ where
$P_z(\delta)$ are the perturbed projections. To justify analyticity,
integrate the resolvent over disjoint circles about the
unperturbed energies and expand its inverse by a Neumann
series. The indicated sum $W$ intertwines the two families
of projections and equals $I$ at zero. Since $W^\dagger W$
commutes with every $P_z(\delta)$, so does its inverse
square root, obtained by the convergent power series about
$I$. Thus $W(W^\dagger W)^{-1/2}$ gives the desired
analytic intertwiner. Then
\[
 U_y F_y(\delta)U_y^\dagger=\sum_z E_z(\delta)P_z,\qquad
 U_y=I+\frac{i\delta}{2}\sum_{H\text{ at }y} Y_H P_y
                                                     +O(\delta^2).
\]
For the expansion, the first derivative of the indicated
polar factor has no within-cluster block by differentiation
of the projections. Its off-block entries are uniquely
determined by canceling the first-order perturbation.
The displayed derivative does so since $[iY_H,Z_H]=-2X_H$.
In particular the rotated large field is a function of
hub signs alone, independent of the data to every order.

At hub $H$ use the physical terminal
\[
                   L_H=\delta^{-1}X_H+2 Z_H .
\]
Writing $\mathcal P_y$ for pinching in the $P_z$, we have
\begin{equation}\label{eq:hub-port}
  \mathcal P_y(U_y L_H U_y^\dagger)
                       = Z_H(2I+P_y)+O(\delta).
\end{equation}
Indeed the singular term has zero diagonal and its
first commutator contributes $[iY_H P_y/2,X_H]=Z_HP_y$.
All constants are uniform over the finite star types.

For hub $H=(y,P_y,v)$ use one signed-square path for
each wire orientation $e$ with a nonempty tap list.
Include all programs of $v,e$ using this hub. If their
required coefficients are $t_j$ on $X_{B_j}M_H$, the
square before wire substitution is
\begin{equation}\label{eq:hub-square}
             \left(z_* L_H+\sum_j
                         \frac{t_j}{2z_*}X_{B_j}\right)^2 .
\end{equation}
Here $j$ includes the block index. The hub self term
is scalar since $L_H^2=(\delta^{-2}+4)I$. The unwanted
term supported on the program bits has norm at most
$(\sum_j|t_j|)^2/(4z_*^2)$. The cross term after star
rotation and pinching is precisely the requested sum
up to an error of norm $O(\delta)\sum_j|t_j|$. The
deterministic multiplier $f_{v,e}$ multiplies this whole
square. All errors just listed can be chosen arbitrarily
small at the fixed original coefficients, using a common
bound on the multipliers.

\subsection{Order of the rotations}\label{sec:hub-order}

Use the wire rotations first, at fixed $R$. The bare star
terms \eqref{eq:hub-star} are now original terms of fixed
norm for this step, so their changes under the small wire
rotations are included among the usual path implementation
errors. Denote the actual effective wire interaction
diagonal in its wire labels by $A_j$ and its desired
unmultiplied square by $B_j$. For the paths
\eqref{eq:hub-square} apply the exact $U_y$ and remove
the off-block part of $U_y A_j U_y^\dagger$ with respect
to the hub strings. This step precedes the original
program rotations.

In detail let $G_y=\sum_z E_z(\delta)P_z$ and let $O_j$
be that off-block part. Solve
\[
                        [S_j,G_y]=-O_j
\]
by division by the nonzero gaps, taking $S_j$ anti-Hermitian
with zero diagonal blocks. Its support is the wire, the
star and the program terminals of the path. It is diagonal
in all wire labels and commutes exactly with the fast
exchange and longitudinal fields and all other $G_{y'}$.
For fixed $\delta,z_*,k$ and original parameters the
ordered circuit of $\exp(S_j/R)$ therefore removes the
off-block parts up to a sum of local remainders tending
to zero as $R$ increases. Indeed the first derivatives
of the conjugated $R G_y$ give the intended cancellations
and all higher terms on a fixed cone cost $O(1/R)$.
Changes of the bounded wire interactions, other terms
including native generators, and endpoint errors from
these gates have that same order. Their supports can
include whole wires. Take $R$ after fixing $k$ to meet
the microscopic weighted bounds. No fast field of larger
order enters these remainders.

The retained interaction on such a path is now
$\mathcal P_y(U_y A_j U_y^\dagger)$. Its difference from
$f_{v,e}\mathcal P_y(U_y B_j U_y^\dagger)$ on a typical
wire label is bounded by the original wire error there,
since conjugation and pinching are norm contractions.
This calculation applies to the full Hamiltonian,
including the scalar of the desired square until the
wire difference has been formed. Equation~\eqref{eq:hub-port}
then gives the designated deterministic tap, the small
original implementation remainders and the harmless
common scalar. This order avoids an error multiplied
by the large scale $R$. Neither $U_y$ nor $S_j$ depends
on the multiplier or on the time. In particular no
derivative of a changing multiplier is needed.
The star has just its initial and final change of frame,
with no extra gate between dates.

Next use the original program rotations. Their ideal
input data operators are exactly \eqref{eq:hub-tap}.
They commute with $R G_y$, as do all retained wire
interactions. Inactive taps, if any, can be charged at
their small deterministic coefficients times
$\op{M_H}=3$, independently of $R$. Carry all earlier
remainders through subsequent gates intact. The
$U_y$ changes of the native laws on the star and of the
endpoint gates have original supports and cost
$O(\delta)$. The additional wire-controlled rotations
have path supports, and their changes are in the path
class. In particular, if the transformations on the
original terms have already been estimated, the extra
conjugations near identity on wire and star gates can
be bounded by subtracting the evolution of each term
with just those conjugations omitted, inside its fixed
circuit cone.

The coefficient choices can be made in the following
order. Take the original triangular and auxiliary
parameters, transverse tilt, activation cutoff and
leading diagonal parameter with the modified row
coefficients. Choose $\delta$ small and $z_*$ large for
the remaining original tolerances. Take the port accuracy,
wire length and exchange couplings for all original
coefficients now fixed. Choose $R$ large, then the
longitudinal and exchange scales sufficiently large for
the remaining microscopic budgets. In the path free
difference estimate the only retained path contacts
are the pinched $A_j$ or their differences from prescribed
squares. Their norms are bounded independently of $R$
and both fast wire fields.

\boldhead{Hubs in the history comparison}
Count the unrotated native laws of the hubs in the same
class as the data laws. This increases the number of
such sites per coarse cell by at most a factor nine.
Include the hubs at a data site in its protected work
set, preserving the overlap graph. The large term
$R\sum_y G_y$ can always be subtracted before physical
compression and restored intact afterwards. It preserves
all monitored sectors and acts only on the hubs. It
commutes with the retained reference Hamiltonians and
every free block or wire choice. It is never a contact
of a selected free difference. During an isolated vote
on protected work sets, the two-coordinate identity
holds on data and hubs jointly and the extra evolution
from this term is common to the two coordinates.
The completed vote acts by the prescribed Kraus operator
tensored with identity on hubs up to this private evolution.
There is no assumption of a known hub sign. This use of the hub phases presumes that the
$Z_H$ signs are preserved by the intended dynamics only.
Touches that could change them in a protected episode
are charged just like touches on its data.
The only additional sites in gate cones arising from the star
and its pinching are in its bounded star and the prescribed
program and wire footprints.

\subsection{Local routing at a data site}

Use a disjoint cube for each data site, with center $y$
of odd checkerboard parity. Place its hubs at distinct
$y+r$ for signed axes $r=\pm e_i$ in four dimensions.
These hubs have even parity like the other original
terminals. With cyclic indices modulo four use the
following three ports for this hub, omitting unused ones,
\[
                   y+2r,\qquad y+r\pm e_{i+1}.
\]
We give two arms per port inside the cube. In coordinates
relative to $y$, take the cube half-side $N$ a large
multiple of four.
\begin{itemize}
\item At $2r$ go radially to $Nr$. The other arm goes
first to $2r+e_{i+2}$, then radially to
$(N/2)r+e_{i+2}$, then laterally to
$(N/2)r+(N/4)e_{i+2}$ and radially to
$Nr+(N/4)e_{i+2}$.
\item At $r+t$ with $t=\pm e_{i+1}$ take one arm toward
$2r+t$, continuing radially to $(N/2)r+t$, then
laterally to $(N/2)r+(N/4)t$ and radially to
$Nr+(N/4)t$. The other arm interchanges $r,t$ in this
prescription.
\end{itemize}
All the bent arms after their ports have two nonzero
coordinates with one strictly larger in magnitude.
The adjacent-axis supports identify $i$ uniquely and
the signs identify the port. The opposite-axis supports
of bent radial arms are disjoint from the adjacent
supports, and the larger coordinate identifies their
radial direction. Thus the arms are disjoint except at
their assigned ports and the boundary gates have distinct
separated continuum limits. Normal continuations out of
the cube and the remaining routing are as before. The
center parity can be obtained by an adjustment of one
lattice step without changing any continuum limit.
Every port has the same parity, as required when counting
positions along a path from the first port.

\section{Wires with unknown polarization}
\label{sec:wire-drift}

\subsection{Layout of the prescribed cubes}\label{sec:cubes}
Place all original private blocks of a source $v$ in
the prescribed cube in $v$, along with a separate
tail box for each of its paths. Place data and their
hubs outside these cubes. Reserve space in the cubes
for spectator sites as specified below. These choices
of disjoint continuum boxes and points are possible
for any fixed $0<\zeta<1$, since their number per
cell is finite. Use strictly interior boxes,
leaving room for rounding to the required parities.
For instance give the prescribed cube rational macroscopic
side $0<\rho_c<\zeta$. Even counting both boundary planes
gives $\rho_c b+1\le\zeta b$ for large $b$.
Reserve disjoint closed rational spectator boxes as
additional obstacles in the routing. Use the
disjoint path routing of Section~\ref{sec:route} with
the port changes in Section~\ref{sec:hub}. Start with a
common even multiple clearing all quarter offsets and
giving the original centers even parity. Shift the data
centers and their entire local boxes, arms and normal stubs
by one step along the first axis. Connect the shifted stub
tips to the original adjacent free vertices. These changes
of order one microscopic spacing preserve macroscopic
separations. Erase staircase loops separately within each
lifted connector. Hub centers and private terminals now
have even parity and every port has odd index. With the
last end free, there is no parity restriction on $k$.

Use $k=2^r$ and $b\asymp K k^{1/4}$ with the previous
divisibility conventions and sufficiently large fixed
$K$. Each path up to its tail has $O(b)$ sites with
constants set at the original architecture. Inside
the tail box continue normally to the corner of a
smaller four-dimensional grid box of side proportional
to $b$. For example, a private
tail box centered at $c$ with half-side $h' b$ is entered
at $c+h' b e_1$. Use $c$ as the first corner and the
smaller box
$c+[-h' b/2,0]\times[0,h' b/2]^3$.
The entering normal first meets the smaller box at this
corner, which is counted in the tail. Traverse the box by a serpentine
path, recursively using parallel slices in alternating
order so successive endpoints are adjacent. This visits
all sites once and can stop at the desired total
vertex count $k$. The capacity exceeds $k$ for large
$K$. Call the short part before the interior box
the lead. Its laws and initial states will not be used
for producing a bias.

Let $J_{ve}$ be the number of paths assigned to
source $(v,e)$. For each of the three orientations
$e$ reserve three sets of $4kJ_{ve}$ otherwise unused
spins in the prescribed cube, all these sets disjoint
also across orientations. This needs only a further
increase of $K$. In detail, take $K>2/h'$ for each tail
and $K>(4J_{ve})^{1/4}/s$ for each individual spectator box
of macroscopic side $s$. Round $K k^{1/4}$ up to the next
allowed multiple. The required counts now fit for all
large $k$, and the lead length is $o(k)$. Give each set a large one-site
field in one of the three coordinate directions,
one direction per set for each $e$. These are the
spectators. They have no pair terms. No spectator
is needed in the optional case where the \emph{joint}
initial marginal on the union of the cubes is
$\bigotimes_v\rho_v^{\otimes N}$, with $N$ sites per cube.
The general theorem makes no such assumption.

\subsection{Actual wire fields}
In the source frame, before relay pinching, replace
\eqref{eq:wire} by
\[
       \Theta H_{\rm ex}+s\Omega_j S_z+
                   \sqrt{k\Omega_j}\sum_i X_{a_i}\otimes P_i .
\]
Use the exchange chain of Lemma~\ref{lem:path-even}
with tolerance $\sigma=k^{-1/4}$. Here the labels of a
wire are $(\nu',m)$ for its exchange multiplet and
magnetization. The proof in Section~\ref{sec:wires},
now with no normalization by a polarization, gives
the additional term
\begin{equation}\label{eq:even-square}
 A_j=s\,\frac{2m}{k}
               \left(\sum_i k c_{\nu' a_i}P_i\right)^2.
\end{equation}
In particular this vanishes at $m=0$, also on
singlets. It is bounded in norm on \emph{all} labels
by $4(\sum_i\op{P_i})^2$. On labels satisfying the
single test
\begin{equation}\label{eq:even-test}
                    |2m/k-f_{ve}(u)|\le\sigma
\end{equation}
it differs from $s f_{ve}(u)(\sum_i P_i)^2$ by at
most $4\sigma(\sum_i\op{P_i})^2$. Indeed for $X=2m/k$, $f=f_{ve}(u)$,
$U=\sum_i k c_{\nu' a_i}P_i$ and $V=\sum_iP_i$, write
\[
 XU^2-fV^2=X\big[U(U-V)+(U-V)V\big]+(X-f)V^2 .
\]
Since $\op{U-V}\le\sigma\sum_i\op{P_i}$, the coefficient
can be taken to be $(3+\sigma)\sigma\le4\sigma$ even
for noncommuting matrices. There is no
loss near a reversal of the polarization. A passing
date uses \eqref{eq:even-test} throughout on both sides.

Use the actual one-spin laws on every wire site,
including every intrinsic Hamiltonian, in the free
wire difference. Their finite-gap estimates remain
uniform at fixed $k$ because all one-spin coefficients
are bounded and the frequency list is fixed. On a lead with
$\lambda=0$ use its two zero flip rates directly, with
no quotient defining $p$ or $\mu$.

\subsection{A single concentration estimate}\label{sec:drift-proof}

\boldhead{Loss on each label path}
Take the two frequency averages on a free wire.  In the
basis of the wire axis the first average gives
\eqref{eq:rates} at each site, with the actual law of that
site.  The second average refines the jumps by exchange
frequency.  The retained intrinsic Hamiltonians are diagonal
in the joint labels.  Write $\gamma(x)=(E_{\nu'},m)$ for the
eigenvalue pair of a label $x=(\nu',m)$, and $\Pi_x$ for
its rank-one projection.  Each refined jump has the form
\[
     J_{\alpha}=
       \sum_{\gamma(y)-\gamma(x)=\omega}
                     \Pi_y J\Pi_x
\]
for one site, one jump $J$ and one frequency pair $\omega$.
It is a weighted partial injection even when several
transitions have this frequency.  In particular the total
effect on wire $j$ is diagonal, with eigenvalues
\[
     q_j(x)=\sum_{\alpha,y}
           |\bra y J_{j,\alpha}\ket x|^2\le Ck .
\]
This sum includes records leaving the label unchanged.
The bound follows by summing over frequencies on each input
line and using the bounded one-site effects.

Here is the modification of Lemma~\ref{lem:joint-wires}
for these possibly label-dependent losses.  Fix a set $B$
of wires monitored throughout a window on one side of the
positive comparison.  With $x$ an incoming tuple, fix the
refined records on $B$.  They specify the paths $x_j(v)$
or give zero.  Between their jumps the loss due to these
records on the prescribed sector is scalar.  Its factor
on amplitudes over the window is
\[
            \exp\left(-\frac12\sum_{j\in B}
                        \int q_j(x_j(v))\,dv\right).
\]
After extracting this factor, all the other operations,
with unobserved outcomes stacked, are contractions on that
path by Section~\ref{sec:bothsides}.  They preserve the
labels between the specified jumps.  Distinct surviving
incoming tuples still have orthogonal outgoing labels.
Squaring therefore bounds the effect for this record
on each tuple by the product over wires of
\[
  \exp\left(-\int q_j(x_j(v))\,dv\right)
       \prod_{\text{jumps }a\text{ on }j}
       |\bra{x_j(v_a)}J_{j,\alpha_a}\ket{x_j(v_a-)}|^2 ,
\]
times the indicators of the required wire events.
The interleavings partition the product of the ordered
time simplices.  Thus for a specified event on each wire
the success effect is bounded by
\begin{equation}\label{eq:even-path-effect}
       \sum_x \Pi_x\prod_{j\in B} b_j(x_j),
\end{equation}
where $\Pi_x$ now projects on the tuple and $b_j$ is
the probability of that event under the single-wire
classical process with these rates.  All other
requirements can only decrease the bound.  This use of
independent transitions is prior to conditioning on any
success that might filter the labels.

\boldhead{Drift and fluctuations}
Put $X=2m/k$ on a single wire.  Its jumps have size at
most $2/k$.  Write $P_{a,i}$ for the projector onto bit
$i$ at site $a$ in the wire basis.  The generator $G$
on label functions satisfies
\begin{align}
 GX(x)
 &=\frac2k\sum_a\left(
       b_{-,a}\bra x P_{a,1}\ket x
           -b_{+,a}\bra x P_{a,0}\ket x\right)\nonumber\\
 &=\lambda(\mu-X(x))+r(x),\qquad
                 |r(x)|\le C k^{-3/4}. \label{eq:drift-c}
\end{align}
Indeed each raising or lowering operator has a fixed
magnetization change, and summing its squared amplitudes
over the possible final exchange labels recovers its
one-site effect.  The $Z$ jumps preserve $X$.  With the
tail law on every site the two populations sum separately
to $k/2-m$ and $k/2+m$.  Replacing the rates on the
$O(k^{1/4})$ lead sites by any allowed rates costs the
displayed error, uniformly in the exchange label.

Start at any label and let $v$ measure time from the
beginning of the window.  The compensated process
\[
               M_v=X_v-X_0-\int_0^v GX(x(w))\,dw
\]
is a martingale.  For $|z|\le k/2$ every possible jump
obeys $e^{z\Delta X}-1-z\Delta X\le C z^2/k^2$.
Multiplying by the rates and summing shows that
$\exp(zM_v-C'z^2v/k)$ is a nonnegative supermartingale
for $C'$ large.  Stop at the first crossing of $d$
for each sign of $M$, using $|z|=c'kd/(1+\ell)$ with
$c'>0$ small.  For a window of length $\ell$ and
$0<d\le1$ this gives
\[
       \Pr\{\sup_{0\le v\le\ell}|M_v|\ge d\}
                \le 2\exp[-ckd^2/(1+\ell)] .
\]
Solving \eqref{eq:drift-c} and using
$\int_0^v e^{-\lambda(v-w)}dM_w
=M_v-\lambda\int_0^v e^{-\lambda(v-w)}M_w\,dw$ gives
\[
 \sup_{0\le v\le\ell}
  |X_v-\mu-(X_0-\mu)e^{-\lambda v}|
       \le C k^{-3/4}/\lambda_*+2\sup_{0\le v\le\ell}|M_v|.
\]
All estimates include the incoming and final labels.

Take $W_w$ whole dates such that
$2e^{-\lambda_* W_w T}\le\sigma/8$ and
$W_wT=O(\log(k+1))$.  For a full lookback the center on
the tested date is $\mu$ and the initial transient there
is at most $\sigma/8$ from every starting label.  For
a lookback clipped at initialization compare with
\eqref{eq:unknown-f} from time zero.  An initial error
$|X_0-m_{ve}|\le\sigma/8$ never increases under the
deterministic relaxation.  The two one-sided centers
at the cutoff differ by at most $\sigma/8$.  With
$d=\sigma/8$ there is slack for both the lead error and
this endpoint convention, also on a short last date.
For sufficiently large $k$ put
\[
          p_{\rm dyn}=
              \exp[-c k\sigma^2/\log(k+1)] .
\]
The free probability of any violation of
\eqref{eq:even-test} on the tested date is bounded by
$p_{\rm dyn}$ in the full case.  In the clipped case
it is at most
\begin{equation}\label{eq:clipped-wire-label}
       p_{\rm dyn}
       +{\bf1}_{\{|X_0-m_{ve}|>\sigma/8\}} .
\end{equation}
In particular the bound has lost all dependence on the
initial exchange energy.  This will let us compare the
initial magnetizations with the spectator records.

\section{A local change of comparison at startup}
\label{sec:erase}

We give the remaining details of the map estimate. They
matter when there is unknown entanglement between different
cells, the initial center cannot be fixed deterministically,
and some of the orientations have arbitrarily small or
zero limiting polarization. All probabilities below
refer to the instruments of a proof of a map identity
or to their positive comparisons. No spin is read out
during the physical experiment.

\subsection{A choice of records}\label{sec:startup-records}

Omit this step and use the known initial centers in the
joint product case of Section~\ref{sec:wire-drift}. The
proof can use its value even though the device is fixed
in advance. For the more general case we have reserved
spectators. In a cube $v$, choose one of the three field
directions with both flip rates bounded below. Use the
spectators in this direction for the three disjoint samples,
one for each wire orientation. The other spectators need
no instruments. The choice depends on the law alone.

Write $\Psi$ for the exact free channel of one such spin
for a date of length $T$, using a sufficiently large fixed
one-spin field. There is $q>0$ common to all these choices
such that
\begin{equation}\label{eq:minor}
       \Psi=q\frac I2\Tr(\cdot)+(1-q)\Xi
\end{equation}
for some channel $\Xi$. Indeed in the interaction frame
the frequency average gives a channel with population reset
probability $1-s$, $s=e^{-\lambda T}$, and off-diagonal
multiplier of modulus $e^{-(\lambda/2+2w)T}$. Its unnormalized
Choi matrix has two isolated entries $p(1-s),(1-p)(1-s)$.
The remaining block has determinant at least
\[
  (1-p+ps)(p+(1-p)s)-s=p(1-p)(1-s)^2 .
\]
The least eigenvalue is thus uniformly positive. Convergence
in the averaging estimate is uniform by boundedness of
the one-site law. Output frame rotation preserves the
eigenvalues, so a fixed positive amount of the completely
mixed reset can be subtracted from the exact channel.

In the first summand use a record reading the sign on the
wire axis $e$, preparing $I/2$. In the second use no
sample. This gives the effects
$q\kb{0_e},q\kb{1_e},(1-q)I$. Take the sample mean
$m_{ve}$ of the signs, with value zero for an empty sample.
The choices of whether to sample are independent with
probability $q$, also on entangled inputs. Neither this
representation nor any use of a sample in an estimate
involves an operation in the device.

First consider a list of genuine external insertions, in
the expansion in Sections~\ref{sec:combine} and
\ref{sec:discount}. Call the samples of a cube missing if
any such insertion acts on its designated spectator sets
in date zero. This rule depends only on the given supports.
All Hamiltonian gates in the comparisons miss the
spectators. In every other cube commute their free maps
for date zero to initialization and use \eqref{eq:minor}
there. If the experiment ends in a short first date,
append the missing free duration on those spins just
before discarding them. In a missing cube keep the
physical spectator evolution intact and set its three
sample means to zero as a convention. Use the latter
convention only for defining the comparison. All source
wires of this cube are unavailable on the first $W_w$
dates. Later current-date availability depends only on
the current date. A selected bad-wire flag still requires
its earlier availability as in the original construction. An event requiring their availability then requires
the absence of a touch.

At any fixed list these are identities with the
spectator records summed over. Conditional on them, the
remaining initial density matrix can be used with its
ordinary probability as a prefactor. Include an isometric preparation of a purification
of this conditional state in both contractions in
Section~\ref{sec:bothsides}. The variational inputs
then involve only the logical register, the bath
and any reference. The preparation is
independent of the logical and bath input. The symmetries
of the tag spins within each group, separately on each
tag axis, are still valid. The wire estimates involving
samples must be used after averaging the records. We show
below how to do so without conditioning on the unobserved
external lists in a large device.

\subsection{Uniform wire probabilities}\label{sec:wire-sample}

Fix distinct wires $B$ at a common clipped end date on
one side of the comparison, chosen independently of the
spectator outcomes.  Take the list determining which
samples are missing as fixed.  A required clipped
observation with a missing sample is impossible.  In
the remaining case write $r$ for the spectator records,
$p_r$ for their probabilities and $P_r$ for the success
probability at these records, allowing a supremum over
the logical and environment input.  A record making a
requirement impossible contributes zero.

\boldhead{Reduction to a classical diagonal}
The initial private density conditional on $r$ is
independent of that input.  Endpoint insertions changing
the monitored labels are excluded.  Apply
\eqref{eq:even-path-effect} and \eqref{eq:clipped-wire-label}
to this density.  The new bound is constant on the
exchange labels at fixed magnetization.  Summing the
corresponding projections gives the spectral projection
of the total $Z_e$ on that wire.  Thus
\[
 \sum_r p_r P_r\ \le\
   \mathbb E\prod_{j\in B}
       \left(p_{\rm dyn}+
          {\bf1}_{\{|X_j(0)-m_{s(j)}|>\sigma/8\}}\right),
\]
where $s(j)=(v,e)$ denotes the source of $j$.  The
expectation uses just the initial computational signs
in the respective wire bases and the sampling rule in
\eqref{eq:minor}.  Indeed the spectator effects are
diagonal in these same bases on their own disjoint sets.
Equivalently, draw the signs first on all candidate sites
of the chosen sets and reveal each with an independent
coin of parameter $q$.  Other spectator outcomes sum
to identity.  No joint distribution of exchange energy
and individual spin signs was used.

Write $T_j$ for the tail sites, $n_j=|T_j|$ and
$\overline Y_j$ for their mean sign.  Pointwise,
\[
  |X_j(0)-\overline Y_j|\le 2(k-n_j)/k
                       \le \sigma/32
\]
for large $k$, regardless of the state of the leads.
We can now discard the leads from this estimate.

\boldhead{Several tails sharing a sample}
For each participating source $s$ take the union of
all its tails and its $4kJ_s$ chosen spectator sites,
where $J_s$ is the number of wires of that source.
These unions are disjoint, even for different axes in
the same cube.  Given their vector of sign totals, the
strings are independent uniform strings of those totals.
In fact the subgroup permuting each union separately acts
transitively on the product of the fixed-total sets, and
within each union the signs refer to the same basis.
This assertion concerns the initial diagonal before
conditioning on sampled values.  The totals themselves
may be arbitrarily dependent.

Here is a bound uniform in a total.  In a population of
$N$ signs of mean $m_*$ reveal $n$ specified positions
one by one.  For fixed weights $a_i=\pm1$ set
$F=\sum_{i=1}^n a_i(Y_i-m_*)$.  Its mean is zero.
At reveal $i$ the conditional means of $F$ for the two
possible signs differ by at most
\[
     2\left|a_i-\frac{\sum_{u=i+1}^n a_u}{N-i}\right|
                   \le 4 .
\]
This follows by updating the remaining mean.  A last
forced draw has zero increment.  Applying the bounded
exponential moment inequality to the successive
conditional expectations gives
$\mathbb E e^{zF}\le e^{2nz^2}$ and hence
$\Pr(F\ge nt)\le e^{-nt^2/8}$ for $t>0$.

Use $m_*$ for the mean of the union at this source.
The number of revealed spectators is at least $2qkJ_s$
except with probability $e^{-c kJ_s}$ by the independent
coin bound.  At every such size, condition on the mask
of revealed sites and use the preceding estimate with
each of the two common signs.  Thus, including the empty
sample convention,
\[
        \Pr\{|m_s-m_*|>\sigma/32\}
                          \le C e^{-c kJ_s\sigma^2}.
\]
For $l$ specified tails of this source use a constant
sign on each tail and sum over the $2^l$ choices.  Since
the total length is at least $kl/2$, this gives
\[
   \Pr\{|\overline Y_j-m_*|>\sigma/32
                \text{ for each of the }l\text{ tails}\}
                  \le 2^l e^{-c kl\sigma^2}.
\]
Both inequalities are conditional only on the totals,
with the sample mask averaged in the first one.

Let $d_s$ be the number of tested wires at $s$.  If the
sample is within tolerance, each initial indicator in
the product is bounded by the corresponding tail
indicator by the triangle inequality.  On a bad sample
bound all $d_s$ factors by $1+p_{\rm dyn}$.  Expanding
the resulting tail product and dropping any good-sample
requirement gives the bound
\[
   (p_{\rm dyn}+2 e^{-c k\sigma^2})^{d_s}
     + C(1+p_{\rm dyn})^{d_s} e^{-c kJ_s\sigma^2}
      \ \le\ e^{-c' k\sigma^2 d_s/\log(k+1)}
\]
for large $k$, since $d_s\le J_s$.  In particular no
independence between sample error and tail error at
one source is needed.  These bounds multiply given the
totals and hold uniformly after averaging them.  For the joint product case the tail signs in the
specified bases are independent. The independent-sign
estimate about $\Tr(\rho_v Z_e)$ therefore gives the same
result without spectators.

Individual product marginals would not justify this
shortcut. For example, draw one common
$K\sim\operatorname{Bin}(N,1/2)$ and use in every cube an
independent uniform $Z$ string with exactly $K$ plus signs,
conditional on $K$. Each cube has marginal $I/2^N$.
Yet on the event $K=N$, of probability $2^{-N}$ independent
of the number of cubes, every $Z$ tail has mean one. The
initial tests against the marginal mean zero can then fail
simultaneously in arbitrarily many cubes. The sampled
comparison above allows this dependence.

\boldhead{Several dates and both sides}
For $d$ prescribed tests on one side keep a largest
class of end dates modulo $W_w+2$, breaking ties before
seeing the samples.  Windows for distinct retained dates
are disjoint.  Each full window has effect at most
$p_{\rm dyn}^{|B|}I$ by \eqref{eq:even-path-effect}.
Pass these bounds backwards through the contractions and
complete instruments at fixed records.  Only the earliest
window can be clipped.  Apply the initial estimate there
and average over all spectator records.  With $P_r$ now
denoting the success bound for this side we obtain
\[
      \sum_r p_r P_r\le
       \exp\left[-\frac{c k\sigma^2 d}
                      {(W_w+2)\log(k+1)}\right].
\]
Taking the norm costs a square root, since
$\sum_r p_r\sqrt{P_r}\le(\sum_r p_rP_r)^{1/2}$.
Use this argument on each side separately.  The ordinary
bound holds at every fixed record by the tag symmetries.
After applying uniform list majorants before these
averages, take the geometric mean of the three norm
bounds as in \eqref{eq:geomean}.  This gives the same
ordinary exponent and replaces $k^{1/4}$ in the wire
exponents by $k\sigma^2/\log(k+1)$.  There is no
conditioning on acceptance of a contraction or on a
successful choice of samples.

\subsection{The chronological expansion}\label{sec:conditional-frame}

Use the wire and relay circuits first. They are constant
and independent of all records. In each date apply the
original circuit only to that date's active blocks, by
omitting all gates belonging to inactive blocks in a
fixed layered order. Denote this last change of basis by
$U_d$. Its choice is local in the orientation, the law
and the sample records. Never change it inside a date.
Include the inverse and forward gates at every date
boundary, expanded just as at the two endpoints in
Section~\ref{sec:combine}. Even when they cancel, this
convention is convenient. They cost at most two layers
of the original circuit per date in the incident
budget, meaning two copies of its full list of gates.

Assign the entry and exit gates of $U_d$ to the date
where it is used. An initial or final wire or relay gate
is charged to the path class, except for a bare small
star rotation on the data and relays, which may be charged
to the original class. Use the union of the possible cones
and supports for each declared term before deciding any
tests or marks. These cones have fixed size and incidence
for the final device. In particular an external label always
has the same monomial in \eqref{eq:mark}, independent of $U_d$.
All placements and all bounds can use the larger cones.
There are finitely many schedules on any fixed cone in a
date.

Use the raw one-site laws of both data and relays as data
units. Their changes under the bare small star and original
rotations are original implementation terms. For each
wire split the difference from its intended square with
multiplier $f_{ve}$ into $C_j,Q_j$ as in
Section~\ref{sec:combine}, taking the relay-band diagonal
for a relay square. The small deterministic error in
the band-diagonal terminal and the small excess from
the tap square are original implementation errors after
multiplication. For the $C_j$ bound one may therefore
use the exact band projection as the intended terminal
before those deterministic errors. Include scalar terms
in taking differences, since a scalar on the original
spins with a wire-dependent coefficient is still a wire
term. The exceptional Hamiltonian disappears on two passing
histories. The same $R_j$ convention includes the entire
star where needed. It is fixed before $k$. Treat an inactive
source's data taps as described in
Section~\ref{sec:orient}. No $C_j$ or $Q_j$ is dropped
from an inactive source. Include every such wire
when forming the incident set for tests on the private
registers or protected work sets of active labels.
In particular, an inactive program can share a data
connection with an active one. Its ideal tap has been
removed and an unsuppressed wire error there would
make the protection fail.

The result has the form of \eqref{eq:framed}, with the
following changes.
\begin{itemize}
\item The free laws include their intrinsic Hamiltonians.
The inactive private block Hamiltonians and laws are
physical and need no tests on those blocks. They touch no
data or relays. The large free diagonal on the relays
is kept exactly.

\item Each active reference contact and leading diagonal
carries its own source multiplier. The proof of
Lemma~\ref{lem:rot} conjugates each summand separately,
so no equality of multipliers between different blocks is
needed. Connected cross terms still require simultaneous
extremes. They and the single-block terms on active work
sets commute with the relay diagonal.
\item Keep the same four unit classes and four flag
classes, now using the active groups. Use a block difference
only for an active block. Use a wire difference only on
a wire eligible also under the rule for missing samples.
The missing-vote test protects the relays at the data
in the work set as well as the data. These relays are
included in $D$ for exclusions. The number of them per
face is bounded absolutely.
\end{itemize}

With these conventions, for each fixed external list
the expansion sums to the correct channel contribution.
The records of the free spectators have been resolved
only where that list permits, the frame changes are
identities with the endpoint gates included and all
other steps are the previous chronological identities.
This suffices for the exact expansion. Obtaining the
uniform norm estimate requires a further argument since
a fixed external list on the whole volume would be too
expensive.

\subsection{Eliminating unused spectator records}
\label{sec:erase-local}

Fix a finite experiment with $t>0$, the marking variables,
and a choice of elementary flags in the inclusion--exclusion
of Section~\ref{sec:resum}. We use the wire and relay frame
as a base. Its circuit and its two endpoint lists are fixed.
Only the final original circuit $\mathcal U_d=\operatorname{Ad}_{U_d}$
depends on spectator records, with both of its endpoint lists
charged to date $d$. Use the same ordered gate slots for every
active set, filling omitted slots by the identity. Index internal
terms by their original local contributions and branches of the
finite circuit expansions, with absent terms set to zero.
Use the union of the possible cones for each support and each
charge, including the charge $R_j$ for a conditional insertion.
In particular, no change of active set recolors the circuit or
regroups unrelated terms. An external label always has the
same enlarged support $Y'$ and the same monomial $m_Y$.

Let $\Sigma_v$ denote the union of the three designated
spectator sets of cube $v$, chosen from the law alone.
There is a deterministic set $\mathcal S$ of cubes such that
the norm estimate needs an explicit list only for the
date-zero external labels in the set
\[
 \mathcal Y=\{Y\text{ in date zero}:
        Y\cap\textstyle\bigcup_{v\in\mathcal S}\Sigma_v\ne\varnothing\}.
\]
Repeated labels remain distinct. Spectators participate in no
circuit gate, so using $Y'$ in this definition gives the same set.
Write $\mathcal C_0$ for the cell--dates with $d<W_w$.
Let $n_{\rm early}$ count selected elementary flags
with a possible test or prerequisite date in this interval. We may take
\begin{equation}\label{eq:sample-startup-size}
 |\mathcal S|\le C_*\left(n_{\rm early}+
      \sum_{\rho\in\{D,I,N\}}\sum_{Q\in P_\rho}|Q\cap \mathcal C_0|\right).
\end{equation}
Here a tile is a set of cell--dates. The constant is uniform
in $L,t,\alpha$, the initial state and the choices of laws
at the fixed design. In particular, writing $n_{\rm flags}$
for the total number of selected elementary flags,
\begin{equation}\label{eq:S-bound}
 |\mathcal S|\le C_*\left(n_{\rm flags}+
           \sum_{\rho\in\{D,I,N\}} d_\rho^5 |P_\rho|\right).
\end{equation}
No external tile occurs in the bound.

\paragraph{The map at a fixed external list.}
First fix the \emph{entire} list $\gamma$ of genuine external
factors with times. The scalar terms of \eqref{eq:mark} sum
to a common scalar exponential independent of records and
are suppressed in the identities below. Let $\mathsf R$ be the union
of the $\Sigma_v$ untouched by this list in date zero, applying
the rule to whole cubes. A touched cube has no instrument,
and its missing-sample convention is used in the expansion.
For each untouched cube, move its free spectator channel to
initialization as in \eqref{eq:minor}. For $t<T$ first append
the missing free time on these spins before their final trace.
Write $\mathcal M^{\mathsf R}_r$ for the \emph{unnormalized} instrument
on $\mathsf R$ at outcome $r$, extended by identity elsewhere.
The initial auxiliary state $\rho$ may be entangled.
The relevant sum is of the form
\[
       \sum_r \mathcal T_{\gamma,r}
         \bigl(Z\otimes\mathcal M^{\mathsf R}_r(\rho)\bigr),
\]
where $Z$ includes the logical and bath inputs, and encoding
and final discard are understood in $\mathcal T_{\gamma,r}$.
We first show locality of the choice of comparison in the
linear map $\mathcal T_{\gamma,r}$ on \emph{arbitrary} inputs.

At fixed records restore all unrestricted block evaluations
and then all unrestricted wire evaluations by the fixed-list
identity of Section~\ref{sec:resum}. This works also on an
inactive block or an ineligible wire since its original free
evaluation is already present. An unmet prerequisite
gives zero. A selected difference retains both signed
alternatives and supplies availability in neither. Determine $U,S,D,A,U_w,S_w,X$ for each date as
there, including active groups, protected relays and the
missing-sample prerequisites. Reject an external list if
$Y'\cap X\ne\varnothing$ for any of its factors at the
respective dates. Hold the signed alternatives for selected
differences separately and fix the monitored jump records
$\omega$. The remaining masks are maps
$Z'\mapsto P_L(\omega)Z'P_R(\omega)$ on the indicated registers.
These masks are applied inside the date before its exit circuit.
The letter $A$ now denotes the set of incident wires from
Section~\ref{sec:resum}, distinct from the pulse coefficient.

Let $L_d$ be the exact base generator without external terms
and, in date zero only, without the moved free generators on $\mathsf R$.
It is independent of the choices of means and active schedules
at this fixed $\mathsf R$. Denote the full list of internal generator
insertions by $\mathcal I_d$, including $\mathfrak h(C_j)$.
Write $L_\ell$ for their bare maps in the original circuit
frame, $m_\ell$ for their monomials, and $a_\ell=1$ if the
declared charge misses $X$, zero otherwise. Thus
$a_{\mathfrak h(C_j)}=0$ precisely on $A$.
Write $\bar F_i^\circ,\bar G_j^\circ$ for the averaged
generators with their monitored jump maps subtracted.
On a chosen difference register let $F_i^\epsilon$ or
$G_j^\epsilon$ denote its complete selected evaluation,
original or averaged. To compute the map with the specified
final masks we can use the following generator between
genuine factors and monitored jumps,
\[
     \mathcal U_d L_d\mathcal U_d^{-1}+\Delta_d ,
\]
where, with time arguments suppressed,
\begin{align*}
 \Delta_d={}&
    \sum_{i\in U}(\bar F_i^\circ-F_i)
       +\sum_{i\in S}(F_i^\epsilon-F_i)
       +\sum_{j\in U_w}(\bar G_j^\circ-G_j)
       +\sum_{j\in S_w}(G_j^\epsilon-G_j)\\
    &-\sum_{j\in A}\mathfrak h(Q_j)
       +\sum_{\ell\in\mathcal I_d}(a_\ell m_\ell-1)L_\ell .
\end{align*}
Indeed, at unit internal coefficients, with every internal
insertion allowed and all original free evaluations, the
full sum is $\mathcal U_dL_d\mathcal U_d^{-1}$. In that
identity the intended interactions, all their remainders
and both wire pieces restore each exact interaction.
The formula then changes the free evaluations, deletes the
exceptional terms on $A$ and sets every internal
coefficient to its required value. This deletion is an
identity after applying the masks. At each of the fixed
monitored records the surviving final labels reconstruct
the wire path on each side separately. Both paths pass
on $A$, so a factor $Q_j$ there acts by zero on either
side. The unrestricted generator can have nonzero $Q_j$.
It leaves the reference contacts in place, including contacts
on the selected difference registers. No compression has yet
been made.

Let $B'_d,E'_d$ denote the modified entry and exit lists
as maps and $\mathcal K_d$ the intervening product, including
the end masks. Insert the identity
\[
 E'_d\mathcal K_d B'_d
  =(E'_d\mathcal U_d)
    (\mathcal U_d^{-1}\mathcal K_d\mathcal U_d)
    (\mathcal U_d^{-1}B'_d).
\]
The circuit is constant during the date. In the middle
factor the generator becomes
$L_d+\mathcal U_d^{-1}\Delta_d\mathcal U_d$, and every
monitored jump or mask $J$ becomes
$\mathcal U_d^{-1}J\mathcal U_d$. If $V_Y^0$ denotes a
genuine external map in the base frame, each surviving
external factor becomes exactly
\[
 \mathcal U_d^{-1}
    \bigl[(2m_Y-m_Y^2)\mathcal U_d V_Y^0\mathcal U_d^{-1}\bigr]
    \mathcal U_d
           =(2m_Y-m_Y^2)V_Y^0 .
\]
This equality is valid even if $Y$ spans the device and the
factor acts on the whole bath. The rejection test uses its
declared support alone. Neither case requires reading
the schedules on all its sites.

For completeness let $g_1,\ldots,g_m$ be the entry gate maps
of this date in time order, and $B_l=g_l\cdots g_1$,
$B_0=\id$, so $B_m=\mathcal U_d$. Use $g_l'$ for the actual
entry factor at slot $l$ and $h_l'$ for the actual exit
factor replacing $g_l^{-1}$. The exit uses reverse order.
A banned slot gives $\id$ and an allowed slot with bare gate
$g$ and monomial $m'$ gives $\id+m'(g-\id)$. The residual
boundary products are
\begin{align*}
 B_m^{-1}g_m'\cdots g_1'
    &=\prod_{l=m}^{1} B_{l-1}^{-1}(g_l^{-1}g_l')B_{l-1},\\
 h_1'\cdots h_m' B_m
    &=\prod_{l=1}^{m} B_{l-1}^{-1}(h_l'g_l)B_{l-1}.
\end{align*}
Products are written in their left-to-right order.
Both identities follow by cancellation of adjacent prefixes.
They require inverses only of the unmodified gates.
An unchanged slot contributes identity even in the presence
of other modified slots. The fixed wire and relay endpoints
remain outside these products, with their own bans and marks.

\paragraph{Choice of the retained cubes.}
Take all possible registers and protected sites for the chosen
flags and prerequisites, including those needed to decide
an impossible choice. Include all candidate groups in each
local decision, the incident wires, and the sources deciding
missing-sample eligibility. Take the union over the possible
local choices of $X$ and $A$. Include the following entries
on their assigned dates.
\begin{itemize}
\item Take all indicated free evaluations, monitored jumps,
masks, exceptional terms on $A$ and any internal insertion
or endpoint slot that can be banned.
\item Add every internal insertion and endpoint slot whose
charge meets a marked tile of its own class.
\item Include the local data needed to specify each such
entry and the gates in its conjugation cone, using the
prefix cones above at boundaries. Include the sources
needed to decide whether these gates or entries are present.
\end{itemize}
Put in $\mathcal S$ all cubes whose missing status or
means can be read in this prescription. Each term of $\Delta_d$ with a potentially nonzero coefficient occurs
in the list. The support of a joint mask is contained in the union
of the registers of its individual tests. Its decisions use
the corresponding union of classical records. Even when
there are many tests, the cone of their union is contained
in the union of their cones. Each summand uses a single
circuit of bounded depth. The possible cones per local
entry and their reverse incidences are uniformly bounded.
In particular a large external label meeting $X$ adds
no sites to this prescription. Past date $W_w-1$ the means,
the active set and wire eligibility use no spectator data
on that date. Earlier prerequisites are counted on their
own dates. Each selected flag has boundedly many such
locations and each marked internal cell--date has boundedly
many incident entries. This proves \eqref{eq:sample-startup-size}.

It follows term by term at fixed $\omega$ and bracket
alternatives that every mean and eligibility convention
outside $\mathcal S$ can be replaced by a common dummy
choice there. For instance use zero means and declare
no missing samples there. This amounts to changing the
comparison outside the entries just listed. All remaining
unrestricted evolutions have canceled their changes of frame
exactly. No propagation bound on $L_d$ or $V_Y^0$ was used.
Summing the alternatives and integrating the jumps preserves
the equality by the absolute finite-experiment bounds in
Section~\ref{sec:combine}.

\paragraph{Summing the unused records.}
Write $\mathsf R=\mathsf R_{\rm in}\sqcup \mathsf R_{\rm out}$ according as the
cube lies in $\mathcal S$ or outside it. With the dummy
choices the map following the instruments is independent
of $r_{\rm out}$. At fixed $r_{\rm in}$ its input is summed
by the identity
\[
 \sum_{r_{\rm out}}
    \mathcal M^{\mathsf R}_{r_{\rm in},r_{\rm out}}(\rho)
    =
   \left(\bigotimes_{x\in \mathsf R_{\rm out}}\Psi_x(T)\right)
        \mathcal M^{\mathsf R_{\rm in}}_{r_{\rm in}}(\rho).
\]
The identity holds on entangled states. On $\mathsf R_{\rm out}$
no genuine list factor acts in date zero, and no internal
gate or residual factor acts there. Restore the displayed free
channels to their original intervals in that date, ending
at $T$ before any later genuine touch. If $t<T$, the residual
duration $T-t$ disappears under the final trace on these
spins. A cube outside $\mathcal S$ that was originally touched
already has its ordinary evolution. Thus in both cases
the outside spectator spins have their ordinary date-zero
evolution and their interactions later in the list
are left intact.

The order here matters. For example, take the allowed
two-cube state proportional to the projection onto
\[
  \ket{0}^{\otimes N_1}\ket{0}^{\otimes N_2}
      +\ket{1}^{\otimes N_1}\ket{1}^{\otimes N_2},
\]
in a common $Z$ basis. It is invariant under the prescribed
permutations. Apply just one spectator instrument sampling
a $Z$ sign in the first cube. Either sign, when observed,
fixes the full $Z$ string in the second. Therefore independence
of the subsequent \emph{map} from an outcome cannot imply
independence of the normalized input state from it.
The unnormalized instrument identity is what permits
the sum.

Now fix just $\gamma_{\mathcal Y}$, the sublist in
$\mathcal Y$. This determines $\mathsf R_{\rm in}$ and every
retained missing convention. For each remaining spectator
record, all other genuine factors can be resummed subject
to the usual bans. Partitioning full lists by their
$\mathcal Y$ sublist places the remaining factors in the
gaps of that sublist with their original time order.
The active comparison can be put back using the retained
and dummy choices. The settings in the resummation no longer
depend on any of the lists being summed. There is no sum
over a second choice of which cubes are missing.

\paragraph{Compression and the explicit list.}
Use the full unmarked physical generator for the
compression of Section~\ref{sec:compress}, before applying
the exclusions for $\mathcal Y$. Remove the indicated
reference and conditional Hamiltonians as there. Remove
also the free relay diagonal and restore it
after compression. In date zero use
$\widetilde X=X\cup \mathsf R_{\rm in}$ for compression.
The extra free spectator terms are thereby deleted since
each is trace annihilating. On the remaining spectator
sites the free laws are retained. The inactive private
dynamics off the protected registers can be kept whole.
For each bare external map $V'_Y$ in the current frame
write $c_Y=2m_Y-m_Y^2$. In addition to the compressed
comparison, use the following generator corrections for
the genuine external terms,
\[
 \begin{cases}
  -\Pi_{\widetilde X}(V'_Y),
      &Y\in\mathcal Y,\\
  -\Pi_{\widetilde X}(V'_Y),
      &Y\notin\mathcal Y,\quad Y'\cap X\ne\varnothing,\\
  (c_Y-1)V'_Y,
      &Y\notin\mathcal Y,\quad Y'\cap X=\varnothing .
 \end{cases}
\]
On later dates take $\widetilde X=X$ and $\mathcal Y$
empty for this rule. Insert the allowed factors of
$\gamma_{\mathcal Y}$ at their prescribed times as
$c_YV'_Y$. A forbidden occurrence makes the whole term
zero. There is no additional coefficient shift for these
explicit factors. Keep the scalar of \eqref{eq:mark}
once for \emph{every} label, even a forbidden one.
Indeed every label in $\mathcal Y$ has been subtracted
in full from the compressed generator, including when
compression left its bare map unchanged. Every other
allowed label misses $\widetilde X$ altogether.
This verifies the identity without assuming that deletion
of an arbitrary subset of external maps preserves positivity.

\paragraph{Order of the probability bounds.}
At a fixed explicit sublist let
$p_r=\Tr\mathcal M^{\mathsf R_{\rm in}}_r(\rho)$. These weights
sum to one and are independent of the logical and bath
inputs. For $p_r>0$ initialize the two contractions of
Section~\ref{sec:bothsides} with the same purification
of the normalized conditional state. The conditional
density matrix retains the required tag symmetries since
the instrument acts on disjoint sets. The purifying register
is left untouched. The explicit factors that survive
avoid $X$, and hence admit the same local completions.
Use the joint estimate's list and difference prices
uniformly in $r$. Only the bound on successes has to
be averaged. To spell out this order, first sum the
costs of the other lists at fixed $r$, retaining the
explicit factors' norms and one common majorant for
all the other costs. The other lists, their normalized operations and
their contractions may be chosen separately for each
record.

For each side $s$ retain a residue class of end dates
modulo $W_w+2$ containing the largest number of the
selected bad-wire observations, with
a fixed tie rule independent of $r$. There is at most
one end date with a clipped window. Write $b_s$ and
$g_s$ for the numbers of retained observations in
clipped and full windows respectively. If a clipped
source is missing, the selection is impossible for
that explicit list. Otherwise let $P_s(r)$ be the
free joint bad-event probability for the $b_s$ wires
in the clipped window starting with the conditional
label marginal, and put $P_s(r)=1$ for $b_s=0$.
By Section~\ref{sec:ignore}, accepting all other outcomes
bounds the success probability of every completed comparison
on side $s$ by
\[
                e^{-u g_s}P_s(r),
       \qquad u=c k\sigma^2/\log(k+1).
\]
Indeed the full windows give uniform effect bounds
backwards from the last window. In the initial window
the endpoint exclusions leave the prescribed label
marginal unchanged when all other outcomes are accepted.
The completed operations preserve the tested labels
between their free jumps. Consequently this upper bound
depends on no optimizing logical or bath input.
A record rendering a selection impossible costs zero,
which is bounded by the same expression.

By Section~\ref{sec:wire-sample},
$\sum_r p_r P_s(r)\le e^{-u b_s}$ after decreasing $c$
if necessary. The average over irrelevant retained
sample answers in this assertion is unrestricted.
Taking diamond norms by the two contractions gives
\[
     \sum_r p_r e^{-u g_s/2}\sqrt{P_s(r)}
         \le e^{-u(g_s+b_s)/2}.
\]
This is a bound for one side on the whole record sum.
Take the ordinary bound, uniform at fixed $r$, and
the two wire bounds separately, then take their
geometric mean on that same sum. If $d_o,d_\ell,d_r$
are the numbers of selected ordinary, left wire and
right wire observations, and $e^{-A_h d_o}$ is the
ordinary probability bound, the resulting norm factor is
\[
  \exp\!\left[-A_h d_o/6
           -u(d_\ell+d_r)/(6(W_w+2))\right].
\]
Here $g_s+b_s\ge d_s/(W_w+2)$ by the fixed choice of
residue class. No success probability has appeared
in a denominator.

\paragraph{Price.}
All these bounds are uniform over the explicit lists
apart from their individual factor costs. Sum those
ordered lists last. For a date-zero label in $\mathcal Y$
of bare norm $v$, the compressed remnant costs at most
$v$ per unit time in the logarithm of the estimate,
the explicit ordered lists cost at most $v|2m-m^2|$,
and the scalar exponential contributes $2v\operatorname{Re}(m-1)$.
Together these are at most
\begin{align*}
 v\bigl[1+|2m-m^2|+2\operatorname{Re}(m-1)\bigr]
 &\le v\bigl[2+|m-1|^2+2\operatorname{Re}(m-1)\bigr]\\
 &=2v+v(|m|^2-1).
\end{align*}
The last term is the usual discount \eqref{eq:discount}
on the full set of external labels. For labels outside
$\mathcal Y$ the usual discount and forbidden remnant
bounds apply directly. The only added log cost is bounded by
\[
 2\int_0^{\min(t,T)}\sum_{Y\in\mathcal Y}v_Y(u)\,du
       \le 2T n_*\eta_\alpha |\mathcal S|,
       \qquad n_*=\max_v |\Sigma_v|.
\]
A factor hitting several designated sets is kept only
once. The inequality uses incidence at actual spectator
sites. By \eqref{eq:sample-startup-size} and
$\eta_\alpha\le c_0 a^4$, the last choice of $c_0$
can absorb this cost in the reserved margins per
elementary flag and per marked internal tile,
uniformly in $\alpha$. With external tiles alone
the extra cost vanishes identically.

\subsection{Dirty labels and the order of choices}
\label{sec:universal-finish}

Only a never-increasing set of orientations is active.
Consequently every required active group has been active
through its entire lookback. An incoming extreme at a
later date still has the preceding end test or a missing
prerequisite, with changes of frame covered by the
endpoint rules. Availability of wire records can fail
for the extra reason of a missing sample in dates before
$W_w$. Then an external insertion hit an actual spectator
of this cube in date zero. Use a reach of
$2W_w+W+4$ subsequent dates for the final classes
in Section~\ref{sec:geom}, including the possible
wire and block lookbacks. The spatial footprint
includes the source for each lead and spectator.
The other classes keep their previous reaches.
There is no propagation of lack of a sample beyond the
startup interval through the reference choices, since
only the law is used from date $W_w$ on.

On a clean episode all gates in the intended transition
are diagonal on the relay strings. The logical action at
departure is identical on every such string, with no
relative correction depending on the string. This is
the point of the two appearances of the same inverse
in the relay construction. The large free diagonal
commutes through. Any visit of another relevant work set
is already covered as a collision. Any true touch on a
required relay is covered at its own data site.
Thus the reduction of Section~\ref{sec:geom} on the
ket remains valid for arbitrary entanglement of relays
with other registers. The missing-vote estimate ensures
at least one completed vote on every full clean date.

\subsection{Uniform budgets in laboratory units}\label{sec:U-budget}

Here are explicit replacements for the scale ledger in
Section~\ref{sec:scale-ledger}. We use that section's
notation for prices with $\rho=1$. All constant bounds
below can use worst cases over the bounded families of laws,
and all incidence bounds take the union of the possible local
schedules. Use a fixed list of tests including every possible
group. A test requiring an inactive group at a position
specified as active contributes zero. A missing-vote test
uses exactly the active groups in its specified neighborhood,
and a single index for its central label. The graph for
thinning simultaneous such tests can use the larger list of
all candidates. It still has bounded degree.

\boldhead{Dates and tags}
Take the same counting targets at their respective geometry
stages, with multiplicities $N_o,N_b,2N_w,N_w$ enlarged to
include the twelve groups per vote label and all paths.
Here $N_o$ counts tests per location and is independent of
$h$. Both $N_b$ and $N_w$ are fixed after $h$ and the
original term list, before $k$. The first reach uses
bounded vote neighborhoods for the ordinary and data
classes. It also covers the hub laws. Set
\[
 0<T<1,\qquad \lambda_D=108eTM,\qquad
                          \lambda_D d_D^5\le\tfrac12 .
\]
The factor counts at most $54$ raw laws per cell, with the
factor $2e$ for a change of mark. Choose the strip threshold
as in Section~\ref{sec:universal-tags}, and choose
$A>20C'/\theta_*$ for the pulse error there. Now take $h$
an odd multiple of three sufficiently large for the profile,
delay and tag bounds, including
\[
 C'/(Ah\theta_*^2)<1/20,\qquad
 2\pi/(3Ah\theta_*)<9T/20,\qquad e^{-A_h/6}\le\ell_o .
\]
For the uniform exponent of Lemma~\ref{lem:ord} use a
coloring bound $\chi_{\rm col}$ on the conflicts of all
candidate groups, distinct from the activity cutoff $\chi$.
The designated group is active for every $0<\chi<\mu_*/2$.
The strip and potential success bounds hold uniformly in
the initial means and cutoff date. Thus the ordinary
exponent and health lookback $W=O(\log(h+1))$ can be
fixed before $\chi$ and $k$.

\boldhead{Original supports and block brackets}
This determines the second reach, hence $A_b,A_p,d_I$.
Let $r$ bound sizes of all original supports and cones,
including $R_j$ for every path and the original cones starting
at stars. Use $J_R$ as before and let $J_U$ bound the number
of stars with such cones at an original site. Include hubs
in $n_0,D_*$ and take $g_*$ large enough to include the
whole neighborhood of groups used in a test.
It suffices to take
\[
 M_I=(W+2)\big[(2h+83)(1+g_*N_b)+D_*\big],\qquad
 E_I=\min\{(4M_I)^{-1},(4n_0d_I^5)^{-1}\}.
\]
These are the same exclusion counts as before with the
new private register sizes. An original difference uses one
block-date and an ordinary test can require the indicated
neighborhood over the whole lookback.

Write $S$ for the maximum over all hub squares of the sum
of absolute tap coefficients $|t_\ell|$. These coefficients
are $\Lambda_0/g$ in magnitude on the data rows. Write
$P$ for the maximum of $\sum_i\op{P_i}$ over all physical
squares, including the full singular hub terminal. Let
$C_U,C_{\rm port}$ bound respectively the distance of $U_y$
from identity and the error of \eqref{eq:hub-port}, divided
by $\delta$, for small $\delta$. The following bound on the
weighted original incident cost has eight nonnegative terms,
with the indicated dependencies at the fixed architecture.
\begin{align*}
 \epsilon_I\ \le{}&
 \frac{B_1}{g}+\frac{B_2(g)}{\Lambda_0}
   +B_3(g,\Lambda_0)\epsilon
   +\frac{B_4(g,\Lambda_0,\epsilon)}{\Delta}
   +12T e^r J_R S\chi\\
 &+e^r\big[(4+36MT)J_U C_U
              +2T J_R C_{\rm port} S\big]\delta\\
 &+2T e^r J_R S^2/(4z_*^2)+8T e^r J_R P^2 k^{-1/4}.
\end{align*}
Here $\epsilon$ is the parity tilt. The first four bounds
come from Lemma~\ref{lem:rot} with the larger matching,
including $9/g^2$ for $g\ge1$ and both copies of each
original gate on every date. For different multipliers
the cancellation on each large diagonal is separate.
For its generator the root commutator removes the
off-energy part with the very same multiplier.
Other roots commute with that diagonal. No division by a
multiplier occurs. An inactive private Hamiltonian after
removing its taps commutes with the active gates.

The inactive tap bound uses $|f_{ve}|\le2\chi$,
$\op{M_H}=3$ and a factor two for a commutator, after
pinching and separating the scalar. Dropping the whole
square could have produced a cost growing as
$\chi z_*^2/\delta^2$. The two bare star endpoint changes
cost at most $4 C_U\delta$, and the at most nine native
generator changes at a star cost at most $36MT C_U\delta$.
The remaining deterministic square errors are those of
Section~\ref{sec:hub}. The last term uses
\eqref{eq:even-test} and charges only $R_j$ for a
conditional commutator.

Make each summand at most $E_I/8$. First take $g,\Lambda_0$
large in that order, $\epsilon$ small in the gap regime,
then $0<\chi<\mu_*/2$ small for the omission price. Take
$\Delta$ large also for
$\delta_b\exp(2^{w_0}TJ_0)\le\ell_b$ and
$\Delta^{-1/2}<\chi/2$. The active reference contacts are
bounded before this choice and the free-interval estimate
uses Section~\ref{sec:orient}. Now take $\delta$ small and
$z_*$ large, fixing $P$. Choose the spectator field for
\eqref{eq:minor}. Fix the rational routing template, period
multiple and $K$ of Section~\ref{sec:wire-drift}. This gives
a common bound $C_{\rm lead} k^{1/4}$ on all lead lengths.
With $C$ from \eqref{eq:drift-c}, require
\[
  2 C_{\rm lead} k^{-3/4}\le \sigma/32,\qquad
  C k^{-3/4}/\lambda_*\le\sigma/8 .
\]
Take $k=2^m$ sufficiently large for these conditions,
the last summand and
\[
 W_w=\left\lceil\frac{\log(16/\sigma)}{\lambda_*T}\right\rceil,
 \qquad
 \exp\left[-\frac{c_{\rm wire} k^{1/2}}
              {6(W_w+2)\log(k+1)}\right]\le\ell_p .
\]
Here $\sigma=k^{-1/4}$ and $c_{\rm wire}>0$ is from
Section~\ref{sec:wire-sample}. The exponent in magnitude
diverges. The bad-wire flag still marks failure in its
current date. The longer reach for \emph{lack} of
availability enters only in the final classes.

\boldhead{Final supports and wire brackets}
Freeze the exchange couplings with the prescribed tolerance,
the routing, $b$ and the final reach. Set $J_*,A_w,d_N,d_*$
accordingly and use
\[
 M_N=\max\{(1+kJ_R)M_I,\ k(W_w+2)\},\qquad
 E_N=\min\{(4M_N)^{-1},(4b^4 d_N^5)^{-1}\}.
\]
Extra compressed spectator sites are paid for below.
The bound $Q_*\le(5+5e^r)P^2$ follows by bounding the
whole interaction and intended square on each label.
In particular the constant $Q_*$ does not involve the last
three field scales. The estimates of Sections~\ref{sec:wires}
and~\ref{sec:hub} allow
\[
 \epsilon_N\le \frac{B_R}{R}+
       B_F(R)(\Omega^{-1/2}+\Omega^{3/2}/\Theta),
 \qquad \delta_w\le K_w/\Omega.
\]
The first term includes the rotations that commute with
both fast fields. The change of the bare star by the wire
rotations can cost order $R$ in $B_F(R)$. The order of
parameter selection matters here. Choose sufficiently large
fields with
\begin{align*}
 R&\ge \max(1,2B_R/E_N),\\
 \Omega&\ge\max\{1,(4B_F(R)/E_N)^2,K_w e^{4TQ_*}/\ell_w\},\\
 \Omega|\xi|&\ge 2d_j|\zeta'|\quad\text{for every discarded pair }
           (\xi,\zeta')\text{ with }\xi\ne0,\qquad
 \Theta\ge\Omega^2 .
\end{align*}
Here $(\xi,\zeta')$ are the exchange and magnetization
frequency differences, including those for the intrinsic
Hamiltonians. These inequalities imply $\epsilon_N\le E_N$
and $\delta_w e^{4TQ_*}\le\ell_w$.

\boldhead{Final threshold}
Take $c_0>0$ small enough for
\begin{align*}
 M_N T J_* c_0&\le\tfrac14,\qquad
 b^4 T c_0(2d_*J_*)^5\le1,\\
 2T n_* C_*c_0\max\{1,d_D^5,d_I^5,d_N^5\}&\le\tfrac14 .
\end{align*}
The ordinary remnant costs contribute at most $1/4$ each
from original implementation, path implementation and
external terms per elementary flag. Section~\ref{sec:erase-local}
contributes at most another $1/4$. Data, original and path
prices per marked internal tile are at most $1/2$ before
the latter charge and at most $3/4$ afterwards. Thus one
may use the enlarged tile coefficients with
$\lambda_j d_j^5\le1$ in \eqref{eq:main-joint}.
No additional cost is attached to the external tiles.
In particular their bound is still
$b^4T c_0 a^5(2d_*J_*/a)^5\le1$.

This completes the simultaneous choices. Apply the counting,
duality and final constants of Sections~\ref{sec:closing}
and~\ref{sec:lab} with $\rho=1$. They are uniform over the
assigned laws, the preparation, the experiment and the
reference, with the claimed error for every $\alpha>0$.
This proves Theorem~\ref{thm:universal}.\hfill$\square$

\section{Conclusions and limitations}\label{sec:end}

The criterion singles out the motion of $I/2$ because this is the
state available on every auxiliary at startup. If the motion
vanishes, a weak local perturbation erases the distinguishability
of any two logical inputs in time of order $\log N$. If the
motion is nonzero, a collection of rare transitions can respond
before a typical auxiliary has relaxed. The passage from that
short interval to the storage bound uses two distinct facts.
A prescribed set of failures has a small \emph{joint map} after
unrestricted histories have been summed. A failure of the logical
channel requires such a set along a short walk. Keeping the
unrestricted evolution intact is essential in the presence of
a common quantum environment.

The result leaves three quantitative questions open. First, the
strict upper bound $c_0<e\op{\B(I)}$ controls the approach to
unitality from one side. The construction does not determine the
optimal rate at which a threshold can vanish. Second, the sufficient
$k^{-4}$ dependence for arity $k$ need not be sharp. Third, even
with the calibration tolerance of Section~\ref{sec:round-H}, the
cell period and coupling hierarchy may preclude a practical
implementation. Whether a lower-dimensional device can meet the
same requirements remains open.

\boldhead{Operational scope}
The memory stores six qubits in $(bL)^4$ spins. The encoder and
one final recovery are ideal. Repeated nondestructive readout and
logical computation during storage lie outside the claim. Each
experiment has a finite environment. An infinite bath with unbounded
operators would require additional hypotheses. The local incident
bound controls each spin separately. A spatial range bound or a
global average alone would leave that hypothesis unverified.

\boldhead{Uniformity}
The family construction tolerates unknown static assignments in
the specified regions. It retains the permutation symmetry of the
initial auxiliary state and its independence from the input.
It gives no guarantee for arbitrary initial correlations with
the logical system or for rapid time variation of the native laws.
The sharp entropy exponent in Section~\ref{sec:limits} concerns
a particular unitalization with unit prefactor.

\section*{Statements and Declarations}
\boldhead{Funding} The author received no funding for this work.
\boldhead{Competing interests} The author declares no competing interests.
\boldhead{Data availability} This is a theoretical study. The proofs
and definitions are contained in the article. No experimental or
simulation data are needed to establish its claims.

\phantomsection
\end{document}